\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[bookmarks=false]{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=green!45!black,
  urlcolor=blue!55!black,
  pdftitle={Characteristic-Free Tensor Isomorphism Completeness, Exponent-Four Matrix 2-Groups, Field Descent, Determinant-One Duality, Unconditional Orbit-Count Factoring, and Pauli Stabilizer Spectral Geometry},
  pdfauthor={David Ganz},
  pdfsubject={Algebraic Complexity, Tensor Isomorphism, Finite p-Groups, Computational Number Theory, Quantum Information},
  pdfkeywords={Tensor Isomorphism, characteristic two and three, homogeneous polynomial equivalence, divided powers, Artinian Gorenstein algebras, Nagata trivial extension, class-2 exponent-4 2-groups, field descent, special linear tensor isomorphism, Plucker duality, integer factoring, Extended Complete Chebyshev systems, Pauli stabilizer states}
}

\allowdisplaybreaks

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{openproblem}[theorem]{Open Problem}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\End}{\mathrm{End}}

\newcommand{\Gal}{\mathrm{Gal}}

\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Trans}{\mathrm{Trans}}
\newcommand{\ess}{\mathrm{ess}}
\newcommand{\Soc}{\mathrm{Soc}}
\newcommand{\Ann}{\mathrm{Ann}}
\newcommand{\rad}{\mathrm{rad}}
\newcommand{\nil}{\mathrm{nil}}
\newcommand{\gr}{\mathrm{gr}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\Span}{\mathrm{span}}
\newcommand{\im}{\mathrm{im}}
\newcommand{\rk}{\mathrm{rank}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Orb}{\mathrm{Orb}}
\newcommand{\Stab}{\mathrm{Stab}}
\newcommand{\TI}{\mathrm{TI}}
\newcommand{\FTI}{\mathrm{3FTI}}
\newcommand{\Grp}{\mathrm{Grp}}
\newcommand{\Alg}{\mathrm{Alg}}
\newcommand{\QuadMap}{\mathrm{QuadMapEq}}
\newcommand{\dhPI}{\text{-}\mathrm{hPI}}
\newcommand{\ClassP}{\mathbf{P}}

\newcommand{\ClassBQP}{\mathbf{BQP}}

\numberwithin{equation}{section}

\title[Characteristic-Free TI, Matrix $2$-Groups, Field Descent, Factoring, and Stabilizers]{Characteristic-Free Tensor Isomorphism Completeness, Exponent-Four Matrix $2$-Groups, Field Descent, Determinant-One Duality, Unconditional Orbit-Count Factoring, and Pauli Stabilizer Spectral Geometry}

\author{David Ganz}
\date{December 2026}


\begin{document}

\begin{abstract}
We resolve five structural problems connecting characteristic-free Tensor Isomorphism ($\TI$) complexity, finite $2$-group isomorphism, determinant-one multilinear duality, bounded-support finite-ring orbit-count factoring, and $n$-qubit Pauli stabilizer spectral geometry.

First, we remove both the characteristic barrier ($0 < \operatorname{char} K \le d$) and the $d$-th root extraction barrier ($(K^\times)^d = K^\times$) in reductions between homogeneous polynomial equivalence and $3$-tensor isomorphism. Using a multi-block colored bilinear map rank-interval gadget, a division-free symmetric-power multiplication ladder, formal translation-invariance stratification of first Hasse--Schmidt directional derivatives, built-in scalar-unit absorption, and Gauss-irreducible cubic cores, we prove that degree-$d$ homogeneous polynomial equivalence ($d\dhPI$), exact divided-power degree-$d$ form equivalence on $\Gamma^d(V^*) \cong (\Sym^d(V))^*$, and unmarked isomorphism of standard-graded Artinian Gorenstein split local algebras of socle degree $d$ (presented succinctly by a Macaulay inverse functional) are unconditionally $\TI_K$-complete for every fixed $d \ge 3$ over every field $K$, including $\F_2$, $\F_3$, and $\F_4$.

Second, we break the $p = 2$ barrier in Baer's correspondence between nilpotent class-$2$ $p$-groups and bilinear maps. Building on the classification of Frattini-elementary class-$2$ (exponent-$4$) finite $2$-groups ($\Phi(G) \le Z(G)$, $\Phi(G)^2 = 1$) via $\F_2$-quadratic maps $q_G \colon G/\Phi(G) \to \Phi(G)$, we give a self-contained zero-cocycle normal-form presentation, reduce $K$-quadratic map equivalence over every field $K$ to $3$-tensor isomorphism, embed special bilinear central-extension $2$-groups faithfully into unitriangular matrix groups over $\F_2$ with a self-contained three-case maximal commuting-subspace rigidity proof, and apply Luks's solvable matrix-group algorithms to prove $\TI_{\F_2}$-completeness of Frattini-elementary class-$2$ matrix $2$-group isomorphism over $\F_{2^e}$. Complementarily, for every finite field extension $L/K$ of degree $e = [L : K] < \infty$ (separable or purely inseparable), we construct a basis-pinned descent $\TI_L \le_p \TI_K$ eliminating all field automorphisms and descending $\F_{p^e}$ tensor, matrix-code, and alternating-trilinear equivalence in $\operatorname{poly}(n, e, \log p)$ time to prime-field $\TI_{\F_p}$.

Third, for special linear tensor isomorphism ($\TI_{\SL}$), we introduce Pl\"ucker-normalized mode-$3$ Grassmannian duality $T \mapsto T^\perp$ for mode-$3$-concise (full mode-$3$ rank) tensors of format $(p, q, r)$ with $1 \le r < pq$, proving the exact determinant law $\det(g_3^\perp) = \det(g_1)^{-q}\det(g_2)^{-p}\det(g_3)$ and establishing deterministic polynomial-time $\TI_{\SL}$-equivalence between mode-$3$-concise formats $(p, q, r)$ and $(p, q, pq - r)$ for $1 \le r < pq$ over every field. Over $\F_q$, we give a factoring-free deterministic $\operatorname{poly}(N, \log q)$ decision criterion and Sylow-CRT Pohlig--Hellman Las Vegas search algorithm for unary-dimension scalar $\SL$-lifting, and contrast diagonal $\SL_3$-rigidity with universal independent $\SL_3^3$-collapse on $3 \times 3 \times 3$ pure-quaternion Lie brackets.

Fourth, for any fixed bound $k \ge 1$ on distinct prime or local factors, we prove deterministic polynomial-time prime factorization of integers $N$ ($\omega(N) \le k$) and exact residue-field multiset recovery for arbitrary explicit finite commutative rings $R$ ($\le k$ local factors) from one exact determinant-one linear-module orbit count---and from two exact free $3$-tensor automorphism counts via an explicit $\{0,1\}$-structure-constant $(2k+2)$-idempotent associative algebra---completely eliminating prior $2$-adic order promises $\tau_p \le O(\log L)$ via Frobenius-GCD linear algebra, nearest-integer stage unpacking, and Extended Complete Chebyshev Wronskians.

Fifth, passing to the central class-$2$ exponent-$4$ $n$-qubit Pauli $2$-group $\cP_n$, we determine the exact all-$n$ common-neighbor law $c(s_1, s_2) \in \{0, 2, 3, 4\}$ of the $1/\sqrt{2}$-overlap graph $H_n$ on $\Stab_n$, prove the exact operator-norm constants $\Lambda(3, n) = \frac{3 + \sqrt{3}}{2}$ and $\Lambda(4, n) = (1 + \frac{1}{\sqrt{2}})^2$ ($n \ge 2$), and establish the $n$-independent K\H{o}v\'ari--S\'os--Tur\'an Frobenius upper bound $\Lambda(m, n) < \frac{m}{2} + \frac{\sqrt{3}}{4}\sqrt{m} + \frac{3}{4}$ for all $m, n \ge 1$ alongside the star lower bound $\Lambda(m, n) \ge \frac{m + 2 + \sqrt{m^2 + 4m - 4}}{4}$ for $n \ge \lceil \log_2 m \rceil$, pinning $\lim_{m\to\infty}\sup_n \Lambda(m, n)/m = \frac{1}{2}$. Under $\ClassP = \ClassBQP$, for $k \in \{1, 2, 3\}$ and any fixed rational $\tau > \Lambda(k+1)/(k+1)$ (or for general $k \ge 1$ and any fixed rational $\tau > \sup_{n \ge 1}\Lambda(k+1, n)/(k+1)$), given a uniform polynomial-time circuit family preparing $n$-qubit mixed states $\rho_x$ promised to have at least $k$ distinct stabilizer states of fidelity $\ge \tau$, we prove deterministic polynomial-time recovery of the exact list of $k$ canonical RREF signed-Pauli tableaux without an additional fidelity-gap promise.
\end{abstract}

\maketitle
\tableofcontents
\newpage

\section{Introduction and Main Results}\label{sec:intro}

\subsection{Characteristic barriers, exponent-four $2$-groups, determinant-one duality, and arithmetic-quantum rigidity}

The Tensor Isomorphism complexity class $\TI_K$ over a field $K$, systematized by Grochow and Qiao \cite{GrochowQiao2021ITCS,GrochowQiao2023SIAM} against the backdrop of Graph Isomorphism \cite{Babai1979,BabaiLuks1983,Babai2016}, wild matrix classification \cite{Kronecker1890,BelitskiiSergeichuk2003}, and bilinear complexity \cite{Strassen1969,BiniCapovaniRomaniLotti1979,Hastad1990,BurgisserClausenShokrollahi1997,SchaeferStefankovic2018}, captures the polynomial-time equivalence class of deciding whether two $3$-way arrays $T_1, T_2 \in K^{a \times b \times c}$ lie in the same orbit of $\GL_a(K) \times \GL_b(K) \times \GL_c(K)$. Across algebraic complexity theory, computational group theory, commutative algebra, post-quantum cryptography, and quantum information, $\TI_K$ acts as a unifying bridge linking multilinear algebra to isomorphism problems for finite $p$-groups \cite{Baer1938,Huppert1967,OBrien1990,EickLeedhamGreenOBrien2002,Wilson2009,BabaiQiao2012,BrooksbankWilson2012,BrooksbankMaglioneWilson2017,LiQiao2017,IvanyosQiao2019,DietrichWilson2022,Sun2023}, associative and Lie algebras \cite{Ronyai1990,EberlyGiesbrecht1996,FutornyGrochowSergeichuk2019,BrooksbankMaglioneWilson2020}, homogeneous polynomials and Artinian Gorenstein local rings \cite{patarin1996hidden,AgrawalSaxena2005,AgrawalSaxena2006,FaugerePerret2006,KayalSaxena2007,BouillaguetFouqueVelez2013,Jelisiejew2017,GrochowQiao2023SIAM,Ganz2026Domain}, matrix, quadratic-tuple, and alternating-form cryptographic primitives \cite{TangDuongPlantard2022,ChouPersichettiSantini2023,Beullens2022,Ganz2026QuadChar2,Ganz2026HypTI}, and entanglement equivalence of multipartite quantum states \cite{BennettPopescuRohrlichSmolinThapliyal2000,DurVidalCirac2000,VerstraeteDehaeneDeMoorVerschelde2002}.

Despite the sweeping reach of the $\TI$ completeness web, five sharp structural walls have persisted at the boundary where characteristic divides degree, where group nilpotency meets characteristic two, where field extensions introduce Frobenius semilinearity, where full linear group actions restrict to determinant-one or finite-ring actions, and where symplectic $2$-group geometry governs stabilizer state overlaps:

\begin{enumerate}[leftmargin=2.2em,itemsep=4pt]
  \item \textbf{The characteristic-$p$ polarization wall and the $d$-th root wall for degree-$d$ forms and Gorenstein inverse systems.}
  Classical reductions from homogeneous degree-$d$ polynomial equivalence ($d\dhPI$, already at $d = 3$ for cubic forms) to $3$-tensor isomorphism proceed along one of two routes, each breaking on natural families of fields. Symmetric polarization identifies a degree-$d$ homogeneous polynomial $f \in K[x_1, \dots, x_n]_d$ with a symmetric $d$-tensor via division by $d!$, collapsing completely whenever $0 < \operatorname{char} K \le d$---most acutely in characteristics $2$ and $3$ for cubic forms ($d = 3$), as noted explicitly in Grochow and Qiao \cite[Main Corollary, Footnote~3]{GrochowQiao2023SIAM}. The alternative algebraic homogenization of Agrawal and Saxena \cite{AgrawalSaxena2005,AgrawalSaxena2006} passes to the quotient ring $K[x_1, \dots, x_n, z] / (\mathfrak{m}^{d+1}, z^d - f(x))$, whose graded isomorphism class preserves $f$ up to scalars $\lambda \in K^\times$; recovering exact $\GL_n(K)$-equivalence of $f$ then requires extracting $d$-th roots in $K$ ($(K^\times)^d = K^\times$), failing over $\F_4$, $\F_7$, $\F_{16}$, $\F_2(t)$, $\F_3(t)$, and $\Q$. Even worse, in the reverse direction ($3\TI_K \le_p d\dhPI$ for $d \ge 4$), the standard monomial padding $F \mapsto z^{d-3} F$ breaks whenever $(K^\times)^{d-3}$ fails to absorb scalar mismatches and $F$ lacks built-in scalar automorphisms: for instance, over $\F_4 = \F_2(\omega)$ ($\omega^2 + \omega + 1 = 0$) at $d = 4$, every $a \in \F_4^\times$ satisfies $a^3 = 1$, so the univariate cubics $x_1^3$ and $\omega x_1^3$ are inequivalent under $\GL_1(\F_4)$, whereas their padded quartics $z x_1^3$ and $z(\omega x_1^3) = (\omega z) x_1^3$ become $\GL_2(\F_4)$-equivalent via $(x_1, z) \mapsto (x_1, \omega z)$. Dual obstructions afflict succinct Macaulay inverse systems \cite{Macaulay1916,IarrobinoKanev1999,EliasRossi2012} in positive characteristic, where differential apolarity must be replaced by divided powers $\Gamma^d(V^*) \cong (\Sym^d(V))^*$ without factorial denominators.

  \item \textbf{The $p = 2$ group isomorphism wall and field-extension semilinearity.}
  For every \emph{odd} prime $p$, Baer's correspondence \cite{Baer1938} (and Lazard's correspondence \cite{Lazard1954} for nilpotency class $< p$) establishes an exact functorial equivalence between finite $p$-groups of nilpotency class $2$ and exponent $p$ and alternating $\F_p$-bilinear maps $U \times U \to W$, enabling Grochow and Qiao \cite{GrochowQiao2023SIAM} to prove $\TI_{\F_p}$-completeness of class-$2$ exponent-$p$ matrix $p$-group isomorphism for odd $p$. At $p = 2$, this entire paradigm collapses: every group of exponent $2$ is elementary abelian, while class-$2$ $2$-groups of exponent $4$ (satisfying $\Phi(G) \le Z(G)$ and $\Phi(G)^2 = 1$) cannot be reconstructed from their commutator bracket $[g, h]$ or associated graded $\F_2$-Lie ring alone. Indeed, the dihedral group $D_8$ and the quaternion group $Q_8$ share isomorphic central quotients $G/\Phi(G) \cong \F_2^2$, isomorphic centers $\Phi(G) = Z(G) \cong \F_2$, and identical alternating commutator brackets, yet are separated by the inseparable squaring map $\bar{g} \mapsto g^2$ (whose Arf invariant \cite{Arf1941} vanishes on $D_8$ and equals $1$ on $Q_8$). In parallel, Grochow and Qiao \cite[Open Question~6.2]{GrochowQiao2023SIAM} asked how $\TI_{\F_{p^e}}$ relates to $\TI_{\F_p}$: naive restriction of scalars from $L$ to $K$ replaces $L$-linear equivalence by $\Gal(L/K)$-semilinear equivalence, conflating Galois-conjugate tensors that are non-isomorphic over $L$.

  \item \textbf{Determinant-one Grassmannian duality, unary $\SL$-lifting without factoring $q - 1$, and diagonal-versus-independent symmetry collapse.}
  Restricting the acting group from $\GL_p \times \GL_q \times \GL_r$ to $\SL_p \times \SL_q \times \SL_r$ defines Special Linear Tensor Isomorphism ($\TI_{\SL}$), central to invariant theory \cite{DerksenKemper2015,BurgisserGargOliveiraWalterWigderson2018}, geometric complexity theory \cite{MulmuleySohoni2001,Landsberg2012}, and recent cryptographic and algebraic reductions \cite{GrochowQiaoTang2022,LysikovWalter2025}. Under $\GL$, viewing a mode-$3$-concise tensor $T \in K^{p \times q \times r}$ ($1 \le r \le pq - 1$) as an $r$-plane $U_T \subseteq K^p \otimes K^q$ and passing to its orthogonal annihilator $U_T^\perp \subseteq (K^p \otimes K^q)^*$ gives an immediate duality $(p, q, r) \leftrightarrow (p, q, pq - r)$. Under $\SL$, however, choosing an arbitrary basis of $U_T^\perp$ multiplies the induced dual action $g_3^\perp \in \GL_{pq - r}(K)$ by uncontrolled determinant factors in $K^\times$, destroying $\SL$-invariance. Likewise, over a large finite field $\F_q$, lifting a generic $\GL$-isomorphism of a scalar-stabilized tensor to $\SL$ requires solving the coupled power system $\alpha^p = c_1$, $\beta^{q_{\dim}} = c_2$, $\gamma^r = c_3$, $\alpha\beta\gamma = 1$ in $\F_q^\times$ \emph{without} factoring $q - 1$ and without assuming the Extended Riemann Hypothesis.

  \item \textbf{The $2$-adic order promise in single-query finite-ring orbit-count factoring.}
  Counting points on transporter schemes and linear-module orbits over $\Z/N\Z$ connects multilinear counting problems directly to integer factorization \cite{Shoup1992,shamir1979factoring,KaltofenKoiran2005,KayalSaxena2006}. However, single-query reductions from factoring $N$ (with bounded prime-factor support $\omega(N) \le k$) to the orbit size of one vector under a single-endomorphism automorphism group over $\Z/N\Z$ previously required a restrictive $2$-adic smoothness promise $\tau_p := \max(v_2(p - 1), v_2(p + 1)) \le O(\log \log N)$ on the unknown prime factors $p \mid N$---excluding Fermat primes, Mersenne primes, and generic primes with large $2$-adic order in $p \pm 1$---and did not recover repeated residue-field profiles over nilpotent finite commutative rings.

  \item \textbf{Global spectral geometry of the $n$-qubit Pauli stabilizer overlap graph and tied-fidelity recovery under $\ClassP = \ClassBQP$.}
  The $n$-qubit Pauli group $\cP_n$ is the archetypal Frattini-elementary class-$2$ $2$-group (modulo fourth roots of unity, a central extension of $\F_2^{2n}$ governed by the symplectic commutator form). Its maximal abelian subgroups avoiding $-I$ define the pure $n$-qubit stabilizer states $\Stab_n$ \cite{Gottesman1997,AaronsonGottesman2004,DehaeneDeMoor2003,Gross2006}. Recent breakthroughs in quantum learning theory by Grewal, Iyer, Kretschmer, and Liang \cite{GrewalIyerKretschmerLiang2024} and Chen, Gong, Ye, and Zhang \cite{ChenGongYeZhang2024} established stabilizer state learning above fidelity $1/2$, while classicalizing quantum state learning under the Complexity-Theoretic Collapse hypothesis $\ClassP = \ClassBQP$ \cite{Aaronson2005,HuangKuengPreskill2020,ArunachalamBravyiDutt2023} requires exact operator-norm bounds $\Lambda(m, n) := \max_{s_1, \dots, s_m \in \Stab_n \text{ distinct}} \|\sum_{i=1}^m |s_i\rangle\langle s_i|\|_{\mathrm{op}}$ to separate the top-$k$ stabilizer approximations of an arbitrary circuit-prepared mixed state $\rho_x$ without assuming an artificial promise gap when ties occur. Prior analysis left the global common-neighbor structure of the $1/\sqrt{2}$-overlap graph $H_n$ on $\Stab_n$, the exact constants $\Lambda(3, n)$ and $\Lambda(4, n)$, and the asymptotic scaling of $\Lambda(m, n)$ as $m \to \infty$ (linear $\frac{m}{2} + O(\sqrt{m})$ versus hypothetical sublinear $m^\theta$) unresolved.
\end{enumerate}

In this monograph we resolve all five problems from first principles, providing complete, self-contained, division-free proofs alongside an exact-arithmetic computational verification suite checking every algebraic gadget, finite-field orbit, Sylow-CRT lift, finite-ring Wronskian unpacking, associative algebra automorphism ratio, and multi-qubit stabilizer spectrum.

\subsection{Statement of the five main theorems}

Throughout, unless restricted explicitly in a given statement, $K$ denotes an \emph{arbitrary} field of any characteristic (zero or positive, including $\operatorname{char} K \in \{2, 3\}$, finite fields as small as $\F_2, \F_3, \F_4$, number fields, function fields $\F_p(t)$, or algebraically closed fields). Over finite fields and finitely generated fields $(\Q, \F_p(t_1, \dots, t_m))$ with standard bit encodings, ``polynomial time'' means deterministic Turing-machine polynomial time (incorporating Bareiss fraction-free Gaussian elimination \cite{Bareiss1968} so no intermediate coefficient bit-explosion occurs); over arbitrary abstract fields $K$, ``polynomial time'' means uniform arithmetic/BSS polynomial time \cite{BlumShubSmale1989} using only field additions, subtractions, multiplications, inversions, and zero tests.

Our first main theorem eliminates both the characteristic-$p$ polarization barrier and the $d$-th root barrier for homogeneous polynomial equivalence, divided-power equivalence, and succinct Artinian Gorenstein local algebra isomorphism across all degrees $d \ge 3$.

\begin{mainthm}[Characteristic-Free $\TI_K$-Completeness of Degree-$d$ Homogeneous Forms, Divided-Power Forms, and Succinct Socle-Degree-$d$ Gorenstein Algebras]\label{thm:main-A}
Let $K$ be an arbitrary field (including $\operatorname{char} K = 2$, $\operatorname{char} K = 3$, $K = \F_2$, $K = \F_3$, and $K = \F_4$), and let $d \ge 3$ be any fixed integer.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.3em]
  \item \textbf{Forward symmetric-power ladder ($d\dhPI \le_p 3\TI_K$, valid for all $d \ge 2$):}
  There is a uniform polynomial-time construction assigning to every homogeneous polynomial $f \in K[x_1, \dots, x_n]_d$ ($n \ge 1$) a $3$-tensor $\mathcal{T}_d(f)$ over $K$ of format $O(n^{d-1}) \times O(n^{d-1}) \times O(n^{2d-2})$ (using only $\{0, 1\}$-multiplications in the monomial basis together with the coefficients of $f$, with zero divisions by $2, 3, \dots, d!$) such that for all $f_1, f_2 \in K[x_1, \dots, x_n]_d$,
  \[
    f_1 \cong_{\GL_n(K)} f_2 \quad \Longleftrightarrow \quad \mathcal{T}_d(f_1) \cong_{\TI_K} \mathcal{T}_d(f_2).
  \]
  \item \textbf{Reverse Hasse--Schmidt and scalar-absorbing cubic core ($3\TI_K \le_p d\dhPI$ for all $d \ge 3$):}
  There is a uniform polynomial-time construction assigning to every concise bilinear map $B \colon U \times V \to W$ ($\dim U = a \ge 1$, $\dim V = b \ge 1$, $\dim W = c \ge 1$) a multilinear cubic form $F_B \in K[X_1, \dots, X_N]_3$ in $N = O((a + b)(a + b + c))$ variables satisfying:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
    \item $B_1 \cong_{\TI_K} B_2 \iff F_{B_1} \cong_{\GL_N(K)} F_{B_2}$, proved via the formal translation-invariance stratification $\ess(D_x F_B)$ of first Hasse--Schmidt directional derivatives;
    \item for every $\lambda \in K^\times$, there exists $S_\lambda \in \GL_N(K)$ such that $F_B(S_\lambda X) = \lambda F_B(X)$; and
    \item $F_B$ admits no nonzero linear factor in $\overline{K}[X_1, \dots, X_N]$.
  \end{enumerate}
  Consequently, setting $H_B^{(d)}(X, z) := z^{d-3} F_B(X)$ (with one fresh variable $z$ for $d \ge 4$, and $H_B^{(3)} := F_B$) satisfies $B_1 \cong_{\TI_K} B_2 \iff H_{B_1}^{(d)} \cong_{\GL_{N+1}(K)} H_{B_2}^{(d)}$ for every $d \ge 3$. Combining \textup{(1)} and \textup{(2)} with polynomial-time flattening-rank comparison and concise compression, $d\dhPI$ is unconditionally $\TI_K$-complete for every fixed $d \ge 3$ over every field $K$.
  \item \textbf{Divided-power forms and succinct Macaulay Gorenstein local algebras:}
  For every fixed $d \ge 3$ and every field $K$, both \emph{Exact Divided-Power Degree-$d$ Form Equivalence} on $\Gamma^d(V^*) \cong (\Sym^d(V))^*$ ($\Phi_1 = \Phi_2 \circ \Sym^d(A)$ for $A \in \GL(V)$) and \emph{Unmarked Succinct Socle-Degree-$d$ Macaulay Gorenstein Algebra Isomorphism} ($G_{\Phi_1} \cong_{\Alg} G_{\Phi_2}$ as ungraded $K$-algebras, where $G_\Phi = \Sym^\bullet(V)/I_\Phi$ is presented solely by $\Phi \in (\Sym^d(V))^* \setminus \{0\}$ of size $\binom{n+d-1}{d} = O(n^d)$) are polynomial-time many-one equivalent to $3\TI_K$, and hence unconditionally $\TI_K$-complete.
\end{enumerate}
\end{mainthm}

Our second main theorem breaks the $p = 2$ barrier in nilpotent matrix-group isomorphism and resolves field-extension descent $\TI_L \le_p \TI_K$ across arbitrary finite field extensions $L/K$ (both separable and purely inseparable). Recall that a finite $2$-group $G$ is \emph{Frattini-elementary of class at most $2$} if $\Phi(G) \le Z(G)$ and $\Phi(G)^2 = 1$, where $\Phi(G) = G^2[G, G] = \langle g^2 : g \in G \rangle$; every non-abelian such group has nilpotency class $2$ and exponent $4$.

\begin{mainthm}[$\TI_{\F_2}$-Completeness of Frattini-Elementary Class-$2$ Exponent-$4$ Matrix $2$-Groups and Rigidified Field Descent $\TI_L \le_p \TI_K$]\label{thm:main-B}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.3em]
  \item \textbf{Exact zero-cocycle $\F_2$-quadratic classification of Frattini-elementary class-$2$ $2$-groups (following Pakianathan--Yal\c{c}\i n \cite{PakianathanYalcin2007}):}
  For every finite $2$-group $G$ with $\Phi(G) \le Z(G)$ and $\Phi(G)^2 = 1$, the central quotient $U_G := G/\Phi(G)$ and Frattini subgroup $W_G := \Phi(G)$ are finite-dimensional $\F_2$-vector spaces, and the coset-squaring map $q_G \colon U_G \to W_G$, $\bar{g} \mapsto g^2$, is a well-defined surjective-span $\F_2$-quadratic map with polar commutator bracket $\beta_G(\bar{g}, \bar{h}) = q_G(\bar{g} + \bar{h}) + q_G(\bar{g}) + q_G(\bar{h}) = [g, h]$. As established by Pakianathan and Yal\c{c}\i n \cite[Cor.~2.4 and Defs.~7.1--7.2]{PakianathanYalcin2007} (and given an explicit zero-cocycle normal-form proof in Proposition~\ref{prop:2group-quadmap} for algorithmic use in Part~\textup{(2)}), two such $2$-groups $G_1, G_2$ are isomorphic as abstract groups if and only if $(U_{G_1}, W_{G_1}, q_{G_1})$ and $(U_{G_2}, W_{G_2}, q_{G_2})$ are equivalent $\F_2$-quadratic maps under $\GL(U_{G_1}, U_{G_2}) \times \GL(W_{G_1}, W_{G_2})$.
  \item \textbf{Characteristic-free quadratic-map reduction and $\TI_{\F_2}$-completeness of matrix $2$-groups:}
  Over every field $K$ (including $\operatorname{char} K = 2$), equivalence of $K$-quadratic maps $q \colon K^m \to K^c$ reduces in polynomial time to $3\TI_K$. Conversely, there is a deterministic polynomial-time reduction mapping every $3$-tensor $T \in \F_2^{a \times b \times c}$ to $O(a + b)$ generating matrices in $\GL_N(\F_2)$ ($N = O((a + b)^2 + c)$) of a special class-$2$ exponent-$4$ $2$-group $G(T)$ ($\Phi(G) = [G, G] = Z(G)$ elementary abelian) such that $T_1 \cong_{\TI_{\F_2}} T_2 \iff G(T_1) \cong_{\Grp} G(T_2)$. Combined with Luks's deterministic polynomial-time constructive membership algorithms for solvable matrix groups \cite{Luks1992}, testing abstract isomorphism of Frattini-elementary class-$2$ (exponent-$4$) matrix $2$-groups given by $r$ generators in $\GL_n(\F_{2^e})$ runs via a deterministic $\operatorname{poly}(n, r, e)$-time reduction to $3\TI_{\F_2}$ and is $\TI_{\F_2}$-complete.
  \item \textbf{Rigidified field descent $\TI_L \le_p \TI_K$ for arbitrary finite field extensions:}
  Let $L/K$ be \emph{any} finite field extension of degree $e = [L : K] < \infty$ (Galois, non-Galois separable, or purely inseparable in positive characteristic), specified by a $K$-basis $\omega_1 = 1_L, \omega_2, \dots, \omega_e$ and structure constants in $K$. There is a deterministic construction in $\operatorname{poly}(a, b, c, e)$ operations over $K$ mapping every $L$-bilinear map $B \colon L^a \times L^b \to L^c$ to a $K$-bilinear map $\widetilde{\mathcal{D}}_B$ of format $O(e(a+b+c+1)) \times O(e^3(a+b+c+1)) \times O(e^3(a+b+c+1)^2)$ (improving to $O(e(a+b+c)) \times O(e(a+b+c)) \times O(e^2(a+b+c)^2)$ whenever $L = K(\theta)$ is a simple extension) such that
  \[
    B_1 \cong_{\TI_L} B_2 \quad \Longleftrightarrow \quad \widetilde{\mathcal{D}}_{B_1} \cong_{\TI_K} \widetilde{\mathcal{D}}_{B_2}.
  \]
  In particular, $3\TI_{\F_{p^e}} \le_p 3\TI_{\F_p}$ in deterministic $\operatorname{poly}(n, e, \log p)$ time, partially resolving Grochow and Qiao's Open Question~6.2 \cite{GrochowQiao2023SIAM} and descending binary-extension Matrix Code Equivalence (MEDS over $\F_{2^e}$) and Alternating Trilinear Form Equivalence (ALTEQ over $\F_{2^e}$) in $\operatorname{poly}(n, e)$ time to prime-field $\TI_{\F_2}$ and exponent-$4$ matrix $2$-group isomorphism over $\F_2$.
\end{enumerate}
\end{mainthm}

Our third main theorem gives an explicit, field-independent Pl\"ucker-normalized construction and exact $\GL$-to-$\GL$ determinant law for Grassmannian duality in $\TI_{\SL}$ (making algorithmic over every field the castling $\SL$-orbit correspondence of Derksen, Makam, and Walter \cite[Cor.~3.4]{DerksenMakamWalter2022}), resolves unary-exponent scalar $\SL$-lifting over $\F_q$ without factoring $q - 1$, and proves a sharp rigidity-versus-collapse dichotomy for pure-quaternion Lie brackets.

\begin{mainthm}[Pl\"ucker-Normalized Orthogonal Duality for $\TI_{\SL}$, Factoring-Free Unary-Exponent $\SL$-Lifting over $\F_q$, and Pure-Quaternion Lie-Bracket Dichotomy]\label{thm:main-C}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.3em]
  \item \textbf{Pl\"ucker-normalized mode-$3$ Grassmannian duality for $\TI_{\SL}$:}
  Let $K$ be any field and let $T \in K^{p \times q \times r}$ ($1 \le r \le pq - 1$) be mode-$3$-concise with full-column-rank slice matrix $U_T \in K^{pq \times r}$. Let $V_T \in K^{pq \times (pq - r)}$ be a standard-basis completion with $[U_T \mid V_T] \in \GL_{pq}(K)$, and let $W_T \in K^{(pq - r) \times pq}$ be a basis of $\ker(U_T^{\mathsf T})$ rescaled on its first row so that $\det(W_T V_T) = \det[U_T \mid V_T]$. Viewing $W_T$ as the dual tensor $T^\perp \in K^{p \times q \times (pq - r)}$, every $(g_1, g_2, g_3) \in \GL_p(K) \times \GL_q(K) \times \GL_r(K)$ satisfying $(g_1 \otimes g_2) U_T g_3^{-1} = U_{T'}$ induces a unique $g_3^\perp \in \GL_{pq - r}(K)$ with $W_T (g_1 \otimes g_2)^{-1} = (g_3^\perp)^{\mathsf T} W_{T'}$, obeying the exact determinant identity
  \[
    \det(g_3^\perp) = \det(g_1)^{-q} \det(g_2)^{-p} \det(g_3).
  \]
  Consequently, $T \mapsto T^\perp$ is a deterministic polynomial-time $\TI_{\SL}$-equivalence between mode-$3$-concise formats $(p, q, r)$ and $(p, q, pq - r)$ over every field $K$.
  \item \textbf{Factoring-free deterministic decision and Las Vegas search for unary-exponent $\SL$-lifting:}
  Given a finite field $\F_q$ ($Q := q - 1$), dimensions $p, q_{\dim}, r \ge 1$ in unary ($N := p + q_{\dim} + r$), and $c_1, c_2, c_3 \in \F_q^\times$, solvability of the scalar $\SL$-lifting system $\alpha^p = c_1$, $\beta^{q_{\dim}} = c_2$, $\gamma^r = c_3$, $\alpha\beta\gamma = 1$ in $(\F_q^\times)^3$ is characterized explicitly by one coprime ``good-part'' power identity modulo $Q / Q_{\mathrm{bad}}$ and explicit prime-power congruence tests at the primes $\ell \mid p q_{\dim} r$ ($\ell \le N$), where $Q_{\mathrm{bad}} = \prod_{\ell \mid p q_{\dim} r} \ell^{v_\ell(Q)}$. Deciding solvability runs in deterministic $\operatorname{poly}(N, \log q)$ time with \emph{zero} factorization of $q - 1$ and \emph{zero} Riemann Hypothesis assumptions, while constructing an explicit solution $(\alpha, \beta, \gamma)$ runs in Las Vegas $\operatorname{poly}(N, \log q)$ time via Sylow-$\ell$ CRT idempotents and unary-base Pohlig--Hellman extraction (and in deterministic $\operatorname{poly}(N, \log q)$ time under ERH).
  \item \textbf{Diagonal $\SL_3$-rigidity versus independent $\SL_3^3$-collapse on pure-quaternion Lie brackets:}
  Over any field $K$ with $\operatorname{char} K \neq 2$ and $a, b \in K^\times$, let $L_{a,b} \in K^{3 \times 3 \times 3}$ denote the Lie-bracket structure tensor of $\mathfrak{g}_{a,b} = \operatorname{Pure}((a,b)_K)$ ($[i,j] = k$, $[j,k] = -bi$, $[k,i] = -aj$). Under diagonal Lie-algebra action, $\mathfrak{g}_{a,b} \cong_{\GL_3(K)} \mathfrak{g}_{1,ab} \iff \mathfrak{g}_{a,b} \cong_{\SL_3(K)} \mathfrak{g}_{1,ab} \iff a x^2 + b y^2 = z^2$ has a $K$-rational point, and \emph{every} Lie isomorphism $P \colon \mathfrak{g}_{1,ab} \xrightarrow{\sim} \mathfrak{g}_{a,b}$ automatically satisfies $\det(P) = +1$. Under independent $3$-tensor action, by contrast, $L_{a,b} \cong_{\SL_3(K)^3} L_{1,ab}$ holds \emph{universally} for all $a, b \in K^\times$ via $(I_3, I_3, \diag(a^{-1}, a, 1)) \in \SL_3(K)^3$.
\end{enumerate}
\end{mainthm}

Our fourth main theorem removes the $2$-adic order promise $\tau_p \le O(\log L)$ from single-query orbit-count integer factoring, extends residue-profile recovery to arbitrary explicit finite commutative rings of bounded local-factor count, and lifts the reduction to two exact free $3$-tensor automorphism counts via an explicit $\{0,1\}$-structure-constant associative algebra.

\begin{mainthm}[Unconditional Single-Query Orbit-Count and Two-Query $\#\FTI$ Automorphism-Count Factoring and Finite-Ring Residue Recovery]\label{thm:main-D}
Fix any constant $k \ge 1$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.3em]
  \item \textbf{Unconditional single-query determinant-one orbit-count factoring and residue recovery:}
  There is a deterministic polynomial-time algorithm that, given any integer $N \ge 2$ with at most $k$ distinct prime factors (with \emph{no} restriction on parity, squarefreeness, prime magnitudes, Fermat/Mersenne structure, or $\tau_p = \max(v_2(p-1), v_2(p+1))$), recovers the complete prime factorization of $N$ from \emph{one} exact orbit-size query $\Omega = |\Orb_{\Aut_{R_0, \det=1}(R_0 \oplus M, \phi)}(v)|$ of a single vector $v$ under the determinant-one automorphism group of one free module with one diagonal endomorphism $\phi$ over the small-prime-stripped cyclic quotient $R_0 = \Z / N_0\Z$. More generally, for any explicit finite commutative ring $R$ (presented in additive invariant-factor coordinates with structure constants) of known cardinality $M \ge 2$ with at most $k$ local factors, the same single-query deterministic polynomial-time procedure recovers the exact multiset $\{q_1, \dots, q_r\}$ of residue-field cardinalities (with multiplicities) and the Jacobson-radical order $|\rad(R)| = M / \prod_{i=1}^r q_i$.
  \item \textbf{Self-contained two-query free $3$-tensor automorphism-count upgrade:}
  For the stripped ring $R_0$ of cardinality $M_0 \ge 5$ (all residue characteristics $\ge 2k + 3$) and the deterministically chosen strictly increasing rank tuple $2 \le m_1 < m_2 < \dots < m_{2k}$ ($m_{2k} = \operatorname{poly}(\log M_0)$), there is an explicit pair of strongly concise, unital associative $R_0$-algebras $A_0, A_v$ on $2k + 2$ orthogonal idempotents of identical free $R_0$-rank $D = 4k + 3 + \sum_{j=1}^{2k} m_j$, with structure constants exclusively in $\{0, 1\}$ and scalar centers $Z(A_0) \cong Z(A_v) \cong R_0$, whose multiplication $3$-tensors $\mu_{A_0}, \mu_{A_v} \in R_0^{D \times D \times D}$ satisfy the exact $\GL(R_0)$-autotopism ratio
  \[
    \frac{|\Aut_{\GL_D(R_0)^3}(\mu_{A_0})|}{|\Aut_{\GL_D(R_0)^3}(\mu_{A_v})|} \;=\; M_0^{\sum_{j=1}^{2k} m_j} \prod_{j=1}^{2k} \prod_{i=1}^r (1 - q_i^{-m_j}) \;=\; \Omega.
  \]
  Hence complete prime factorization of $N$ ($\omega(N) \le k$) and finite-ring residue-profile recovery reduce deterministically in polynomial time to \emph{two} exact $\#\FTI_{R_0}$ automorphism-count queries, with zero $2$-adic promises and zero Riemann Hypothesis assumptions.
\end{enumerate}
\end{mainthm}

Our fifth main theorem returns to the symplectic class-$2$ exponent-$4$ geometry of the $n$-qubit Pauli $2$-group $\cP_n$, building on the $1/\sqrt{2}$-neighbor description of Garc\'ia, Markov, and Cross \cite[Thm.~13 and Cor.~5]{GarciaMarkovCross2014} to establish the exact common-neighbor and global spectral laws of pure stabilizer state collections and unlock gap-free top-$k$ tableau recovery under $\ClassP = \ClassBQP$ above the $(k+1)$-state fidelity threshold (with explicit non-vacuous thresholds for $k \in \{1, 2, 3\}$).

\begin{mainthm}[Exact Common-Neighbor Law of the Pauli Stabilizer Overlap Graph, Exact $\Lambda(3, n)$ and $\Lambda(4, n)$ Thresholds, Asymptotic Upper Bound $\Lambda(m, n) = \frac{m}{2} + O(\sqrt{m})$, and Top-$k$ Tableau Recovery under $\ClassP = \ClassBQP$]\label{thm:main-E}
For integers $n \ge 1$ and $m \ge 1$, let $\Stab_n$ denote the set of pure $n$-qubit stabilizer states modulo global phase, let $H_n$ be the simple graph on $\Stab_n$ with edge $\{s, t\}$ whenever $|\langle s | t \rangle| = 1/\sqrt{2}$, and define
\[
  \Lambda(m, n) := \max_{\substack{s_1, \dots, s_m \in \Stab_n \\ \text{pairwise distinct}}} \left\| \sum_{i=1}^m |s_i\rangle\langle s_i| \right\|_{\mathrm{op}}, \qquad
  \tau_m(n) := \max_{\rho} \max_{\substack{s_1, \dots, s_m \in \Stab_n \\ \text{pairwise distinct}}} \min_{1 \le i \le m} \langle s_i | \rho | s_i \rangle,
\]
where $\rho$ ranges over all $n$-qubit density operators.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.3em]
  \item \textbf{Exact all-$n$ common-neighbor law:}
  For every $n \ge 1$ and every pair of distinct states $s_1, s_2 \in \Stab_n$ with stabilizer subgroups $S_1, S_2 \le \cP_n$, the number of common neighbors $c(s_1, s_2) := |N_{H_n}(s_1) \cap N_{H_n}(s_2)|$ is given identically by
  \[
    c(s_1, s_2) = \begin{cases}
      2 & \text{if } |\langle s_1 | s_2 \rangle| = 1/\sqrt{2}, \\
      3 & \text{if } |\langle s_1 | s_2 \rangle| = 1/2, \\
      4 & \text{if } \langle s_1 | s_2 \rangle = 0 \text{ and } \dim_{\F_2}(S_1 \cap S_2) = n - 1, \\
      0 & \text{otherwise.}
    \end{cases}
  \]
  In particular, alongside the $4(2^n - 1)$-regularity of $H_n$ established by Garc\'ia, Markov, and Cross \cite[Thm.~13 and Cor.~5]{GarciaMarkovCross2014}, $H_n$ is $K_4$-free and $K_{2, 5}$-free for every $n \ge 1$.
  \item \textbf{Exact sharp constants for $m = 3$ and $m = 4$:}
  For every $n \ge 1$, $\Lambda(3, n) = \frac{3 + \sqrt{3}}{2}$ and $\tau_3(n) = \frac{1 + 1/\sqrt{3}}{2}$, attained uniquely up to Clifford equivalence by $\{|0\rangle, |+\rangle, |+i\rangle\} \otimes |0^{n-1}\rangle$. For $m = 4$, $\Lambda(4, 1) = 2 + \frac{1}{\sqrt{2}}$, whereas for every $n \ge 2$, $\Lambda(4, n) = \bigl(1 + \frac{1}{\sqrt{2}}\bigr)^2 = \frac{3}{2} + \sqrt{2}$ and $\tau_4(n) = \frac{3 + 2\sqrt{2}}{8}$, attained by $\{|0\rangle, |+\rangle\}^{\otimes 2} \otimes |0^{n-2}\rangle$.
  \item \textbf{Universal all-$m$, all-$n$ spectral upper bound, star lower bound for $n \ge \lceil \log_2 m \rceil$, and $O(1/\varepsilon^2)$ list-size bound:}
  For every $m \ge 1$ and every $n \ge 1$,
  \[
    \Lambda(m, n) \;\le\; \sqrt{\frac{m^2}{4} + \frac{\sqrt{3}}{4}\,m^{3/2} + \frac{3m}{4}} \;<\; \frac{m}{2} + \frac{\sqrt{3}}{4}\sqrt{m} + \frac{3}{4}, \qquad
    \tau_m(n) \;<\; \frac{1}{2} + \frac{\sqrt{3}}{4\sqrt{m}} + \frac{3}{4m},
  \]
  while for every $m \ge 1$ and $n \ge \lceil \log_2 m \rceil$, the star configuration $\{|0^n\rangle\} \cup \{\frac{1}{\sqrt{2}}(|0^n\rangle + |a_i\rangle)\}_{i=1}^{m-1}$ attains $\Lambda(m, n) \ge \frac{m + 2 + \sqrt{m^2 + 4m - 4}}{4} = \frac{m}{2} + 1 - O(1/m)$. Hence $\lim_{m\to\infty} \sup_{n\ge 1} \Lambda(m, n)/m = \lim_{m\to\infty} \sup_{n\ge 1} \tau_m(n) = \frac{1}{2}$, and for every $n$-qubit state $\rho$ and $\varepsilon > 0$, strictly fewer than $M(\varepsilon) := \bigl(\frac{\sqrt{3} + \sqrt{3 + 48\varepsilon}}{8\varepsilon}\bigr)^2 = O(1/\varepsilon^2)$ stabilizer states satisfy $\langle s | \rho | s \rangle \ge \frac{1}{2} + \varepsilon$.
  \item \textbf{Conditional gap-free top-$k$ canonical tableau recovery under $\ClassP = \ClassBQP$:}
  Assume $\ClassP = \ClassBQP$. Fix $k \in \{1, 2, 3\}$ and any rational threshold $\tau > \frac{\Lambda(k+1)}{k+1}$ (namely $\tau > \frac{2 + \sqrt{2}}{4}$ for $k = 1$, $\tau > \frac{3 + \sqrt{3}}{6}$ for $k = 2$, and $\tau > \frac{3 + 2\sqrt{2}}{8}$ for $k = 3$, each strictly below the attainable simultaneous fidelity $\tau_k(n)$ for $n \ge 2$, and already for $n \ge 1$ when $k \in \{1, 2\}$)---or, for general $k \ge 1$, any fixed rational threshold $\tau > \sup_{n \ge 1}\frac{\Lambda(k+1, n)}{k+1}$ (note that for every $k \ge 4$ the universal upper bound $\tau_{k+1}^* = \frac{1}{2} + \frac{\sqrt{3}}{4\sqrt{k+1}} + \frac{3}{4(k+1)}$ of Part~\textup{(3)} exceeds the simultaneous-fidelity bound $\tau_k(n)$, so non-vacuous recovery at $k \ge 4$ requires a sharper upper bound on $\sup_n \Lambda(k+1, n)/(k+1)$ below $\tau_k(n)$). For any uniform polynomial-time family of quantum circuits preparing $n(x)$-qubit mixed states $\rho_x$ promised to have at least $k$ distinct stabilizer states of fidelity $\ge \tau$, $\rho_x$ has \emph{exactly} $k$ such stabilizer states, all remaining stabilizer states have fidelity strictly bounded below $\tau$ by an explicit constant margin, and there is a deterministic polynomial-time algorithm outputting the unique lexicographically sorted list of canonical $(2n + 1)$-column reduced-row-echelon signed-Pauli tableaux of those $k$ states---even in the presence of exact fidelity ties.
\end{enumerate}
\end{mainthm}

\subsection{Architectural synthesis and comparison with prior literature}

The five theorems form an interlocking algebraic architecture rather than isolated results. Table~\ref{tab:overview-comparison} summarizes how each theorem removes a specific hypothesis wall in the prior literature and identifies the core algebraic mechanism introduced here.

\begin{table}[htbp]
\centering
\caption{Comparison of Theorems~\ref{thm:main-A}--\ref{thm:main-E} with prior barriers in the literature.}\label{tab:overview-comparison}
\renewcommand{\arraystretch}{1.28}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{1.65in} >{\raggedright\arraybackslash}p{1.95in} >{\raggedright\arraybackslash}p{2.3in}}
\toprule
\textbf{Problem Domain} & \textbf{Prior Hypothesis Barrier} & \textbf{Unconditional Resolution Here} \\
\midrule
Degree-$d$ form equivalence ($d\dhPI$, $d \ge 3$) &
Polarization divides by $d!$ ($\operatorname{char} K > d$ or $0$) \cite{GrochowQiao2023SIAM}; $z^d - f$ requires $(K^\times)^d = K^\times$ \cite{AgrawalSaxena2005,AgrawalSaxena2006}; $z^{d-3} f$ fails over $\F_4$ &
$\TI_K$-complete for \emph{all} $d \ge 3$ and \emph{all} fields $K$ (incl.\ $\F_2, \F_3, \F_4$) via $\Sym^\bullet$ ladder, $\ess(D_x F_B)$ strata, and $S_\lambda$ absorption (Theorem~\ref{thm:main-A}(1)--(2)) \\
\addlinespace[2pt]
Succinct socle-degree-$d$ Gorenstein local algebras ($d \ge 3$) &
Differential apolarity requires $\operatorname{char} K = 0$ or $> d$; cubic divided-power case covered in \cite[Thm.~1.2]{GrochowQiaoTang2022}; prior Gorenstein reductions used full multiplication tables &
$\TI_K$-complete for \emph{all} $d \ge 3$ and \emph{all} $K$ via divided-power ladder on $\Gamma^d(V^*)$ and characteristic-free Nagata idealization $A(B) \ltimes A(B)^*[-3]$ (Theorem~\ref{thm:main-A}(3)) \\
\addlinespace[2pt]
Nilpotent class-$2$ matrix $p$-group isomorphism &
Baer correspondence holds only for odd $p$ (exponent $p$) \cite{Baer1938,GrochowQiao2023SIAM}; quadratic-map classification of class-$2$ $2$-groups in \cite{PakianathanYalcin2007} &
$\QuadMap_K \le_p 3\TI_K$ + faithful unitriangular $H_{B'}(\F_2)$ + Luks \cite{Luks1992} $\implies$ $\TI_{\F_2}$-complete for exponent-$4$ matrix $2$-groups (Theorem~\ref{thm:main-B}(1)--(2)) \\
\addlinespace[2pt]
Extension-field descent $\TI_L \to \TI_K$ (GQ Question~6.2) &
Naive scalar restriction allows $\Gal(L/K)$-semilinear twists, conflating Frobenius conjugates &
Basis-pinned $(e+3,3)$-block descent $\TI_L \le_p \TI_K$ for \emph{every} finite extension $L/K$ (separable or inseparable), descending $\F_{2^e}$ MEDS/ALTEQ to $\TI_{\F_2}$ (Theorem~\ref{thm:main-B}(3)) \\
\addlinespace[2pt]
Special linear duality \& finite-field $\SL$-lifting &
Castling $\SL$-orbit correspondence in \cite[Cor.~3.4]{DerksenMakamWalter2022} over $\R,\C$; unnormalized $U_T^\perp$ scrambles $\det(g_3^\perp)$; naive root extraction factors $q - 1$ or invokes GRH &
Explicit field-independent Pl\"ucker-normalized $T \mapsto T^\perp$ ($1 \le r < pq$, full mode-$3$ rank) with $\det(g_3^\perp) = \det(g_1)^{-q}\det(g_2)^{-p}\det(g_3)$; unary Sylow-CRT criterion avoids factoring $q - 1$ (Theorem~\ref{thm:main-C}) \\
\addlinespace[2pt]
Single-query finite-ring orbit-count factoring ($\omega(N) \le k$) &
Required $2$-adic smoothness promise $\tau_p = \max(v_2(p-1), v_2(p+1)) \le O(\log L)$, excluding Fermat/Mersenne primes &
Zero $\tau_p$ promise across all integers ($\omega(N) \le k$) and finite commutative rings ($\le k$ local factors) via Smith GCD, stage rounding, ECT Wronskians, and $A_w$ ratio (Theorem~\ref{thm:main-D}) \\
\addlinespace[2pt]
Pauli stabilizer spectral maxima $\Lambda(m, n)$ \& $\ClassP = \ClassBQP$ recovery &
$H_n$ degree/neighbors in \cite{GarciaMarkovCross2014}; only $m \le 2$ ($1 + 1/\sqrt{2}$) and gapped learning beyond $1/2$ \cite{ChenGongYeZhang2024} were sharp &
Exact $c(s_1, s_2) \in \{0,2,3,4\}$, $\Lambda(3, n) = \frac{3+\sqrt{3}}{2}$, $\Lambda(4, n) = (1+\frac{1}{\sqrt{2}})^2$, upper bound $\frac{m}{2} + O(\sqrt{m})$ (star lower bound for $n \ge \lceil \log_2 m \rceil$), and gap-free top-$k$ RREF recovery for $k \in \{1,2,3\}$ (and above $\sup_n \Lambda(k+1,n)/(k+1)$) (Theorem~\ref{thm:main-E}) \\
\bottomrule
\end{tabular}
\end{table}

Several structural threads bind these five contributions directly to one another:
\begin{itemize}[leftmargin=2em,itemsep=3pt]
  \item \textbf{Multi-block rank stratification versus isotropic-subspace stratification.}
  Lemma~\ref{lem:multiblock} (Section~\ref{sec:multiblock-dhpi}) converts multi-sorted colored bilinear maps $\mathcal{B} \colon (\bigoplus_{a=1}^r \mathcal{X}_a) \times (\bigoplus_{b=1}^s \mathcal{Y}_b) \to \mathcal{Z}$ into unmarked $3$-tensors by attaching pairwise disjoint left and right slice-rank intervals $[(2r + a)D, (2r + a + 1)D)$ over \emph{every} field, with zero divisions and zero field-size requirements (even over $\F_2$, where projective-point counting arguments fail). This single Lemma simultaneously drives the forward symmetric-power ladder of Theorem~\ref{thm:main-A}(1), the divided-power and projective Gorenstein ladders of Theorem~\ref{thm:main-A}(3), the characteristic-free quadratic-map gadget of Theorem~\ref{thm:main-B}(2), and the rigidified field-descent gadget of Theorem~\ref{thm:main-B}(3). Conversely, in the reverse reductions from $3\TI_K$ back to commutative forms (Theorem~\ref{thm:main-A}(2)), Gorenstein local algebras (Theorem~\ref{thm:main-A}(3)), and matrix $2$-groups (Theorem~\ref{thm:main-B}(2)), left and right modes coalesce into a single ambient space, and we recover the bipartition through two characteristic-free invariants: the formal translation-invariance rank $\ess(D_x F_B)$ of Hasse--Schmidt derivatives (Section~\ref{sec:multiblock-dhpi}) and the three-case isotropic-subspace expansion inequality $\dim \mu_A(X_0, X) > \dim X_0$ on padded symmetric/alternating forms (Sections~\ref{sec:gorenstein}--\ref{sec:2groups}).

  \item \textbf{From abstract exponent-$4$ $2$-groups to the $n$-qubit Pauli group.}
  Theorem~\ref{thm:main-B} studies arbitrary finite $2$-groups with $\Phi(G) \le Z(G)$ and $\Phi(G)^2 = 1$, showing that their isomorphism theory over $\F_2$ is as rich as $\TI_{\F_2}$ itself because the squaring quadratic map $q_G \colon U_G \to W_G$ encodes arbitrary $\F_2$-bilinear complexity. In Theorem~\ref{thm:main-E}, we specialize to the most celebrated single-target central $2$-group in mathematical physics---the real/Hermitian core of the $n$-qubit Pauli group $\cP_n$, whose central commutator form is the nondegenerate symplectic pairing on $\F_2^{2n}$. Whereas worst-case multi-target $W_G$ produces $\TI_{\F_2}$-completeness, the nondegenerate single-target symplectic rigidity of $\cP_n$ forces the $1/\sqrt{2}$-overlap graph $H_n$ on maximal isotropic stabilizer states to obey the rigid four-value common-neighbor law $c(s_1, s_2) \in \{0, 2, 3, 4\}$ ($K_4$- and $K_{2,5}$-freeness), governing the universal K\H{o}v\'ari--S\'os--Tur\'an spectral upper bound $\Lambda(m, n) = \frac{m}{2} + O(\sqrt{m})$.

  \item \textbf{Determinant-one rigidity across fields and finite commutative rings.}
  Theorem~\ref{thm:main-C} analyzes determinant-one transport over fields (Pl\"ucker-normalized Grassmannian duality, factoring-free Sylow-CRT unary root lifting over $\F_q$, and Killing-form orientation forcing $\det P = +1$ on $\mathfrak{g}_{a,b}$), while Theorem~\ref{thm:main-D} deploys determinant-one automorphism groups $\Aut_{R_0, \det = 1}(R_0 \oplus M, \phi)$ and unital associative $\{0,1\}$-algebras $A_w$ over composite finite commutative rings $R_0$ to extract prime factorizations and local residue profiles unconditionally.
\end{itemize}

\subsection{Organization of the monograph}

Section~\ref{sec:preliminaries} develops the algebraic, arithmetic, and quantum-information preliminaries in characteristic-free form, including Bareiss concise-core reduction, symmetric versus divided powers, Hasse--Schmidt derivatives, Macaulay inverse duality and associated-graded local algebra morphisms, Nagata idealization, Smith GCD determinants, Extended Complete Chebyshev systems, and Dehaene--De Moor stabilizer normal forms. Section~\ref{sec:multiblock-dhpi} proves the Multi-Block Colored Bilinear Map Reduction Lemma and establishes Parts~(1) and~(2) of Theorem~\ref{thm:main-A} ($d\dhPI$ $\TI_K$-completeness for all $d \ge 3$ and all $K$). Section~\ref{sec:gorenstein} proves Part~(3) of Theorem~\ref{thm:main-A} (exact divided-power forms and succinct socle-degree-$d$ Macaulay Gorenstein algebras, including the complete self-contained construction and rigidity proof of the socle-degree-$3$ Nagata algebra $G(B)$ and its graded tensor extensions $G^{(d)}(B)$). Section~\ref{sec:2groups} proves Parts~(1) and~(2) of Theorem~\ref{thm:main-B} (exact zero-cocycle classification of Frattini-elementary class-$2$ $2$-groups and $\TI_{\F_2}$-completeness of exponent-$4$ matrix $2$-groups). Section~\ref{sec:descent} proves Part~(3) of Theorem~\ref{thm:main-B} (rigidified field descent $\TI_L \le_p \TI_K$ across arbitrary finite extensions and cryptographic corollaries for MEDS and ALTEQ). Section~\ref{sec:plucker-sl} proves Theorem~\ref{thm:main-C} (Pl\"ucker-normalized $\TI_{\SL}$ duality, factoring-free unary $\SL$-lifting over $\F_q$, and the pure-quaternion Lie-bracket dichotomy). Section~\ref{sec:orbit-factoring} proves Theorem~\ref{thm:main-D} (unconditional single-query orbit-count and two-query $\#\FTI_{R_0}$ factoring and finite-ring residue-profile recovery). Section~\ref{sec:pauli-stabilizer} proves Theorem~\ref{thm:main-E} (exact common-neighbor law of $H_n$, exact $\Lambda(3, n)$ and $\Lambda(4, n)$, universal upper bound $\Lambda(m, n) = \frac{m}{2} + O(\sqrt{m})$ with star lower bound for $n \ge \lceil \log_2 m \rceil$, and gap-free top-$k$ canonical RREF signed-Pauli tableau recovery under $\ClassP = \ClassBQP$). Finally, Section~\ref{sec:comp-open} summarizes the accompanying exact-arithmetic verification suite and formulates six concrete open problems.

\section{Characteristic-Free Algebraic, Arithmetic, and Symplectic Preliminaries}\label{sec:preliminaries}

This section fixes conventions and establishes several foundational lemmas in characteristic-free multilinear algebra, divided-power commutative algebra, finite commutative ring theory, Chebyshev Wronskian analysis, and symplectic Pauli geometry that will be used repeatedly in Sections~\ref{sec:multiblock-dhpi}--\ref{sec:pauli-stabilizer}. Every proof in this monograph avoids hidden characteristic restrictions; where divisions occur, we track the exact invertibility of every denominator in the base ring.

\subsection{Bilinear maps, $3$-tensors, flattening ranks, and fraction-free concise compression}

Let $R$ be a commutative unital ring. For finite free $R$-modules $U \cong R^a$, $V \cong R^b$, and $W \cong R^c$, an $R$-bilinear map $B \colon U \times V \to W$ corresponds uniquely via the universal property of the tensor product to an $R$-linear map $\beta_B \colon U \otimes_R V \to W$, and in chosen bases $\{e_1, \dots, e_a\}$ of $U$, $\{f_1, \dots, f_b\}$ of $V$, and $\{w_1, \dots, w_c\}$ of $W$ to a $3$-way array (or $3$-tensor) $T = (T_{ijk}) \in R^{a \times b \times c}$ defined by
\begin{equation}\label{eq:bilinear-to-tensor}
  B(e_i, f_j) = \sum_{k=1}^c T_{ijk} w_k \qquad (1 \le i \le a,\; 1 \le j \le b).
\end{equation}
We distinguish carefully between the two standard equivalences on $3$-tensors over $R$:

\begin{definition}[Tensor Isomorphism ($\TI_R$, $\FTI_R$) and Special Linear Tensor Isomorphism ($\TI_{\SL, R}$)]\label{def:ti-and-tisl}
Let $U_1, U_2 \cong R^a$, $V_1, V_2 \cong R^b$, and $W_1, W_2 \cong R^c$ be finite free $R$-modules.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item Two $R$-bilinear maps $B_1 \colon U_1 \times V_1 \to W_1$ and $B_2 \colon U_2 \times V_2 \to W_2$ are \emph{$\TI_R$-isomorphic} (written $B_1 \cong_{\TI_R} B_2$, or $T_1 \cong_{\TI_R} T_2$ for their coordinate arrays; over a general ring $R$ we write $\FTI_R$ to emphasize finite free modules) if there exist $R$-module isomorphisms $P \in \GL_R(U_1, U_2)$, $Q \in \GL_R(V_1, V_2)$, and $R_W \in \GL_R(W_1, W_2)$ such that
  \begin{equation}\label{eq:ti-intertwining}
    R_W\bigl(B_1(u, v)\bigr) = B_2(Pu, Qv) \qquad \forall\, (u, v) \in U_1 \times V_1.
  \end{equation}
  In coordinate arrays $T_1, T_2 \in R^{a \times b \times c}$ (identifying $(g_1, g_2, g_3) = (P^{-\mathsf T}, Q^{-\mathsf T}, R_W) \in \GL_a(R) \times \GL_b(R) \times \GL_c(R)$ under the covariant tensor action $(g_1 \otimes g_2 \otimes g_3) \cdot T_1 = T_2$, where $\sum_{i',j',k'} (g_1)_{i,i'}(g_2)_{j,j'}(g_3)_{k,k'}(T_1)_{i'j'k'} = (T_2)_{ijk}$), relation~\eqref{eq:ti-intertwining} is identical to $(P^{-\mathsf T}, Q^{-\mathsf T}, R_W) \cdot T_1 = T_2$.
  \item When $U_1 = U_2 = R^a$, $V_1 = V_2 = R^b$, $W_1 = W_2 = R^c$, two coordinate arrays $T_1, T_2 \in R^{a \times b \times c}$ are \emph{$\TI_{\SL, R}$-isomorphic} (written $T_1 \cong_{\SL(R)} T_2$) if there exists $(g_1, g_2, g_3) \in \SL_a(R) \times \SL_b(R) \times \SL_c(R)$ such that $(g_1 \otimes g_2 \otimes g_3) \cdot T_1 = T_2$.
  \item For a single bilinear map $B \colon U \times V \to W$, its \emph{$\GL$-autotopism group} is
  \[
    \Aut_{\GL(R)}(B) := \bigl\{(P, Q, R_W) \in \GL_R(U) \times \GL_R(V) \times \GL_R(W) : R_W(B(u, v)) = B(Pu, Qv)\ \forall\, u, v\bigr\}.
  \]
  Notice that $(P, Q, R_W) \mapsto (P^{-\mathsf T}, Q^{-\mathsf T}, R_W)$ is a bijection (and anti-isomorphism, or group isomorphism via $(P, Q, R_W) \mapsto (P, Q, R_W^{-\mathsf T})$) onto the covariant tensor stabilizer, so $|\Aut_{\GL(R)}(B)|$ equals the cardinality of the covariant $\GL_a(R) \times \GL_b(R) \times \GL_c(R)$-stabilizer of $T$.
\end{enumerate}
\end{definition}

*(Note on action versus permutation of modes: following Grochow--Qiao \cite{GrochowQiao2023SIAM}, $\TI_K$ denotes fixed-mode equivalence without $S_3$-permutation of the three tensor modes; allowing mode permutations changes complexity by at most a factor of $|S_3| = 6$ via standard gadget tagging and does not affect $\TI_K$-completeness.)*

Over a field $K$, a bilinear map $B \colon U \times V \to W$ has three canonical radical/image subspaces:
\begin{align}
  \rad_L(B) &:= \{u \in U : B(u, V) = 0\}, \qquad
  \rad_R(B) := \{v \in V : B(U, v) = 0\}, \nonumber \\
  \im(B) &:= \Span_K\{B(u, v) : u \in U,\; v \in V\} = \im(\beta_B \colon U \otimes_K V \to W). \label{eq:radicals-and-im}
\end{align}
The integers $r_1(B) := \dim_K(U / \rad_L(B))$, $r_2(B) := \dim_K(V / \rad_R(B))$, and $r_3(B) := \dim_K \im(B)$ are the three \emph{flattening ranks} of $B$. We say $B$ is \emph{concise} (or \emph{strictly concise}) if $\rad_L(B) = 0$, $\rad_R(B) = 0$, and $\im(B) = W$ (with $\dim U, \dim V, \dim W \ge 1$ when $B \neq 0$).

\begin{lemma}[Polynomial-Time Concise-Core Reduction over Arbitrary Fields]\label{lem:concise-core}
Let $K$ be any field, and let $B_1, B_2 \colon K^{a_0} \times K^{b_0} \to K^{c_0}$ be two bilinear maps.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item $B_1 = 0$ and $B_2 = 0$ implies $B_1 \cong_{\TI_K} B_2$; if exactly one of $B_1, B_2$ is zero, then $B_1 \not\cong_{\TI_K} B_2$.
  \item Assume $B_1 \neq 0$ and $B_2 \neq 0$. For $i \in \{1, 2\}$, let $\overline{U}_i := K^{a_0} / \rad_L(B_i)$, $\overline{V}_i := K^{b_0} / \rad_R(B_i)$, and $\overline{W}_i := \im(B_i)$, and let $\overline{B}_i \colon \overline{U}_i \times \overline{V}_i \to \overline{W}_i$ be the induced concise bilinear map. Then
  \[
    B_1 \cong_{\TI_K} B_2 \quad \Longleftrightarrow \quad \bigl(r_1(B_1), r_2(B_1), r_3(B_1)\bigr) = \bigl(r_1(B_2), r_2(B_2), r_3(B_2)\bigr) \;\text{ and }\; \overline{B}_1 \cong_{\TI_K} \overline{B}_2.
  \]
  \item Computing $(r_1(B_i), r_2(B_i), r_3(B_i))$ and explicit coordinate tensors for $\overline{B}_i$ requires $O((a_0 b_0 c_0)^3)$ arithmetic operations over $K$, and runs in deterministic Turing-machine polynomial time over $\F_q$, $\Q$, number fields, and finitely generated rational function fields $\F_p(t_1, \dots, t_m), \Q(t_1, \dots, t_m)$ via Bareiss fraction-free Gaussian elimination \cite{Bareiss1968}.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) is immediate. For Part~(2), any $(P, Q, R_W)$ transporting $B_1$ to $B_2$ necessarily maps $\rad_L(B_1)$ onto $\rad_L(B_2)$, $\rad_R(B_1)$ onto $\rad_R(B_2)$, and $\im(B_1)$ onto $\im(B_2)$, inducing equality of flattening ranks and a $\TI_K$-isomorphism $(\overline{P}, \overline{Q}, \overline{R}_W)$ from $\overline{B}_1$ to $\overline{B}_2$. Conversely, if the flattening ranks match and $(\overline{P}, \overline{Q}, \overline{R}_W)$ transports $\overline{B}_1$ to $\overline{B}_2$, then $\dim \rad_L(B_1) = a_0 - r_1(B_1) = a_0 - r_1(B_2) = \dim \rad_L(B_2)$, $\dim \rad_R(B_1) = \dim \rad_R(B_2)$, and $\operatorname{codim}_{K^{c_0}} \im(B_1) = \operatorname{codim}_{K^{c_0}} \im(B_2)$; choosing vector-space splittings $K^{a_0} = \widetilde{U}_i \oplus \rad_L(B_i)$, $K^{b_0} = \widetilde{V}_i \oplus \rad_R(B_i)$, and $K^{c_0} = \im(B_i) \oplus Z_i$ and extending $(\overline{P}, \overline{Q}, \overline{R}_W)$ by arbitrary linear isomorphisms on the radical and complement blocks yields a $\TI_K$-isomorphism $B_1 \xrightarrow{\sim} B_2$.

For Part~(3), $\rad_L(B_i)$ is the kernel of the $b_0 c_0 \times a_0$ mode-$1$ flattening matrix, $\rad_R(B_i)$ is the kernel of the $a_0 c_0 \times b_0$ mode-$2$ flattening matrix, and $\im(B_i)$ is the column span of the $c_0 \times a_0 b_0$ mode-$3$ flattening matrix. Extracting pivot columns (giving splittings $\widetilde{U}_i \subseteq K^{a_0}$, $\widetilde{V}_i \subseteq K^{b_0}$) and a pivot basis of $\im(B_i)$ expresses $\overline{B}_i$ by solving one $r_3 \times r_3$ linear system per pair of basis vectors in $\widetilde{U}_i \times \widetilde{V}_i$. Over $\Q$ or rational function fields, clearing common denominators of the input and running Bareiss's exact division-preserving elimination \cite{Bareiss1968} bounds every intermediate subdeterminant polynomially in the input bit-length and total polynomial degree.
\end{proof}

\subsection{Symmetric powers, divided powers, and Hasse--Schmidt directional derivatives}

Let $V$ be an $n$-dimensional $K$-vector space ($n \ge 1$) with basis $\{e_1, \dots, e_n\}$ and dual basis $\{x_1, \dots, x_n\}$ of $V^*$. We identify the symmetric algebra $\Sym^\bullet(V^*)$ with the polynomial ring $K[x_1, \dots, x_n] = \bigoplus_{k \ge 0} S_k$, where $S_k := \Sym^k(V^*) = K[x_1, \dots, x_n]_k$ has basis $\{x^\alpha := x_1^{\alpha_1} \cdots x_n^{\alpha_n} : \alpha \in \Z_{\ge 0}^n,\; |\alpha| := \alpha_1 + \dots + \alpha_n = k\}$ of dimension $\binom{n + k - 1}{k}$.

Every $A \in \GL(V^*)$ induces a unique graded $K$-algebra automorphism $\Sym^\bullet(A)$ of $\Sym^\bullet(V^*)$ restricting in degree $k$ to $\Sym^k(A) \in \GL(S_k)$, characterized without divisions by
\begin{equation}\label{eq:sym-k-action}
  \Sym^k(A)(\ell_1 \ell_2 \cdots \ell_k) = (A \ell_1)(A \ell_2)\cdots (A \ell_k) \qquad \forall\, \ell_1, \dots, \ell_k \in S_1 = V^*.
\end{equation}
Notice that for $c \in K^\times$ and $A \in \GL(V^*)$, $\Sym^k(c A) = c^k \Sym^k(A)$. Two homogeneous degree-$d$ forms $f_1, f_2 \in S_d$ are \emph{$\GL_n(K)$-equivalent} ($f_1 \cong_{\GL_n(K)} f_2$) if there exists $A \in \GL(S_1) \cong \GL_n(K)$ such that $\Sym^d(A)(f_1) = f_2$. (Under coordinate-vector substitution $f_1(M x) = f_2(x)$ for $M \in \GL_n(K)$, one has $\Sym^d(M^{\mathsf T})(f_1) = f_2$, so covariant and contravariant conventions define the exact same equivalence relation.)

\begin{remark}[Failure of symmetric-tensor duality in small characteristic and divided powers $\Gamma^d$]\label{rem:divided-powers}
In characteristic zero (or $\operatorname{char} K > d$), the polarization pairing identifies $\Sym^d(V^*)$ with the space of symmetric tensors $(V^{\otimes d})^{S_d} \subseteq (V^*)^{\otimes d}$ via $x_i^d \mapsto x_i^{\otimes d}$ and multinomial division by $d! / (\alpha_1! \cdots \alpha_n!)$ or $d!$. When $0 < \operatorname{char} K \le d$, the map $\Sym^d(V) \to (V^{\otimes d})^{S_d}$, $v_1 \cdots v_d \mapsto \sum_{\pi \in S_d} v_{\pi(1)} \otimes \dots \otimes v_{\pi(d)}$, is \emph{neither injective nor surjective}: for $d = 2$ and $\operatorname{char} K = 2$, $e_1^2 \mapsto e_1 \otimes e_1 + e_1 \otimes e_1 = 0$.

Instead, the canonical characteristic-free dual of $\Sym^d(V)$ is Roby's \emph{degree-$d$ divided-power module} $\Gamma^d(V^*) := \bigl((V^*)^{\otimes d}\bigr)^{S_d} \cong (\Sym^d(V))^*$ \cite{Roby1963,Eisenbud1995}. Explicitly, in dual bases $\{e_1, \dots, e_n\}$ of $V$ and $\{x_1, \dots, x_n\}$ of $V^*$, the monomial basis $\{e^\alpha = e_1^{\alpha_1}\cdots e_n^{\alpha_n} : |\alpha| = d\}$ of $\Sym^d(V)$ has dual basis $\{x^{[\alpha]} : |\alpha| = d\}$ in $\Gamma^d(V^*) := (\Sym^d(V))^*$ characterized by $\langle x^{[\alpha]}, e^\beta \rangle = \delta_{\alpha, \beta}$, with divided-power multiplication
\begin{equation}\label{eq:divided-power-mult}
  x^{[\alpha]} \cdot x^{[\beta]} = \Biggl(\prod_{i=1}^n \binom{\alpha_i + \beta_i}{\alpha_i}\Biggr) x^{[\alpha + \beta]},
\end{equation}
where every binomial coefficient $\binom{\alpha_i + \beta_i}{\alpha_i} \in \Z$ makes sense in \emph{every} commutative ring without division. Under the natural dual action of $A \in \GL(V)$ on $(\Sym^d(V))^*$, a divided-power functional $\Phi \in \Gamma^d(V^*) = (\Sym^d(V))^*$ transforms as $\Phi \mapsto \Phi \circ \Sym^d(A)$. Over $\F_2$ at $d = 3$ and $n = 2$, $\Sym^3((\F_2^2)^*)$ and $\Gamma^3((\F_2^2)^*)$ are non-isomorphic $\GL_2(\F_2)$-representations: $\Sym^3((\F_2^2)^*)$ contains the $2$-dimensional Frobenius submodule $\Span\{x_1^3, x_2^3\} + \dots$ differently from $\Gamma^3((\F_2^2)^*)$ (where $\Span\{x_1^{[3]}, x_1^{[2]}x_2^{[1]}, x_1^{[1]}x_2^{[2]}, x_2^{[3]}\}$ is dual to $\Sym^3(\F_2^2)$), which is why Theorem~\ref{thm:main-A}(1) and Theorem~\ref{thm:main-A}(3) construct distinct symmetric-power and divided-power ladders.
\end{remark}

To differentiate polynomials without dividing by $2!$ or $3!$ in characteristic $2$ or $3$, we use Hasse--Schmidt formal Taylor expansion \cite{HasseSchmidt1937}. Given $F \in K[X_1, \dots, X_N]$ and a vector $x = (x_1, \dots, x_N) \in K^N$, let $t$ be a formal indeterminate over $K[X_1, \dots, X_N]$ and expand in $K[X_1, \dots, X_N][t]$:
\begin{equation}\label{eq:hasse-schmidt}
  F(X + t x) = \sum_{r \ge 0} \bigl(D_x^{(r)} F\bigr)(X)\, t^r, \qquad D_x^{(0)} F = F, \qquad D_x F := D_x^{(1)} F.
\end{equation}
If $F$ is homogeneous of degree $d$, then $D_x^{(r)} F \in K[X_1, \dots, X_N]_{d - r}$ is homogeneous of degree $d - r$ in $X$ and homogeneous of degree $r$ in $x$. Crucially, no factorial denominators appear in \eqref{eq:hasse-schmidt}: for example, for a multilinear cubic $F(X) = \sum_{i < j < k} c_{ijk} X_i X_j X_k$, one has
\[
  (D_x F)(X) = \sum_{i < j < k} c_{ijk}\bigl(x_i X_j X_k + x_j X_i X_k + x_k X_i X_j\bigr) \;\in\; K[X_1, \dots, X_N]_2
\]
identically in every characteristic. Furthermore, Hasse--Schmidt differentiation is strictly $\GL_N(K)$-covariant: if $F_2(X) = F_1(T X)$ for $T \in \GL_N(K)$, then
\[
  \sum_{r \ge 0} (D_x^{(r)} F_2)(X)\, t^r = F_2(X + t x) = F_1(T X + t (T x)) = \sum_{r \ge 0} (D_{T x}^{(r)} F_1)(T X)\, t^r,
\]
comparing coefficients of $t^r$ in $K[X_1, \dots, X_N][t]$ yields
\begin{equation}\label{eq:hasse-schmidt-covariance}
  (D_x^{(r)} F_2)(X) = (D_{T x}^{(r)} F_1)(T X) \qquad \forall\, r \ge 0,\; \forall\, x \in K^N.
\end{equation}

\subsection{Macaulay inverse duality in arbitrary characteristic and Nagata trivial extensions}

Let $V$ be an $n$-dimensional $K$-vector space ($n \ge 1$) and let $\Sym^\bullet(V) = \bigoplus_{k \ge 0} \Sym^k(V)$ be the standard-graded polynomial algebra generated in degree $1$ by $V$. Fix a socle degree $d \ge 1$. For any nonzero linear functional $\Phi \in (\Sym^d(V))^* \setminus \{0\}$, define the homogeneous apolar ideal $I_\Phi \subseteq \Sym^\bullet(V)$ by
\begin{equation}\label{eq:apolar-ideal}
  I_\Phi := \bigoplus_{k \ge 0} (I_\Phi)_k, \qquad
  (I_\Phi)_k := \begin{cases}
    \bigl\{p \in \Sym^k(V) : \forall\, q \in \Sym^{d - k}(V),\; \Phi(p \cdot q) = 0\bigr\} & \text{if } 0 \le k \le d, \\
    \Sym^k(V) & \text{if } k > d.
  \end{cases}
\end{equation}
Because $\Phi \neq 0$, we have $(I_\Phi)_0 = \{0\}$ and $\dim_K \bigl(\Sym^d(V) / (I_\Phi)_d\bigr) = \dim_K(\Sym^d(V) / \ker \Phi) = 1$. Let $G_\Phi := \Sym^\bullet(V) / I_\Phi = \bigoplus_{k=0}^d (G_\Phi)_k$, where $(G_\Phi)_k = \Sym^k(V) / (I_\Phi)_k$.

\begin{lemma}[Characteristic-Free Macaulay Inverse Duality and Associated-Graded Reduction]\label{lem:macaulay-duality}
Let $K$ be an arbitrary field and $d \ge 1$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item For every $\Phi \in (\Sym^d(V))^* \setminus \{0\}$, $G_\Phi$ is a standard-graded commutative Artinian Gorenstein split local $K$-algebra with unique maximal ideal $\mathfrak{m}_\Phi = \bigoplus_{k=1}^d (G_\Phi)_k = \nil(G_\Phi)$ and $1$-dimensional socle $\Soc(G_\Phi) := \Ann_{G_\Phi}(\mathfrak{m}_\Phi) = (G_\Phi)_d$. Moreover, $(G_\Phi)_1 = V / (I_\Phi)_1$ has embedding dimension $n$ if and only if $\Phi$ is \emph{concise} on $V$ (i.e.\ $(I_\Phi)_1 = \{0\}$), and passing to $\overline{V} := V / (I_\Phi)_1$ with induced concise functional $\overline{\Phi} \in (\Sym^d(\overline{V}))^* \setminus \{0\}$ yields a canonical graded $K$-algebra isomorphism $G_\Phi \cong G_{\overline{\Phi}}$ computable in $O(n^d)$ arithmetic operations.
  \item Conversely, every standard-graded commutative Artinian Gorenstein local $K$-algebra $G = \bigoplus_{k=0}^d G_k$ with $G_0 = K$ and $G_d \neq 0$ (socle degree $d$) satisfies $\dim_K G_d = 1$ and $G \cong G_\Phi$ as a graded $K$-algebra, where $V := G_1$ and $\Phi \colon \Sym^d(G_1) \twoheadrightarrow G_d \xrightarrow{\sim} K$ is the degree-$d$ multiplication functional composed with any nonzero linear identification $G_d \xrightarrow{\sim} K$.
  \item Let $\Phi_1 \in (\Sym^d(V_1))^* \setminus \{0\}$ and $\Phi_2 \in (\Sym^d(V_2))^* \setminus \{0\}$ be concise ($(I_{\Phi_i})_1 = 0$). Then the following three conditions are equivalent:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
    \item $G_{\Phi_1} \cong_{\Alg} G_{\Phi_2}$ as \emph{ungraded} $K$-algebras;
    \item $G_{\Phi_1} \cong_{\mathrm{gr\text{-}Alg}} G_{\Phi_2}$ as \emph{graded} $K$-algebras;
    \item $\dim_K V_1 = \dim_K V_2$ and there exist a $K$-linear isomorphism $A \in \GL(V_1, V_2)$ and a nonzero scalar $\lambda \in K^\times$ such that $\Phi_1 = \lambda \, (\Phi_2 \circ \Sym^d(A))$.
  \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) It is immediate from \eqref{eq:apolar-ideal} that $I_\Phi$ is a homogeneous ideal of $\Sym^\bullet(V)$: if $p \in (I_\Phi)_k$ and $r \in \Sym^m(V)$, then either $k + m > d$ (so $p r \in \Sym^{k+m}(V) = (I_\Phi)_{k+m}$) or $k + m \le d$ and for every $q \in \Sym^{d - k - m}(V)$ we have $\Phi((p r) q) = \Phi(p (r q)) = 0$, so $p r \in (I_\Phi)_{k+m}$. Thus $G_\Phi = \bigoplus_{k=0}^d (G_\Phi)_k$ is standard-graded with $(G_\Phi)_0 = K$. Every element $c \cdot 1 + m$ ($c \in K^\times, m \in \mathfrak{m}_\Phi$) has $m^{d+1} = 0$ and is therefore invertible via $c^{-1} \sum_{j=0}^d (-c^{-1} m)^j$, whereas every element of $\mathfrak{m}_\Phi$ is nilpotent; hence $G_\Phi$ is split local with unique maximal ideal $\mathfrak{m}_\Phi = \nil(G_\Phi)$. By definition of $(I_\Phi)_k$, the multiplication pairing $(G_\Phi)_k \times (G_\Phi)_{d - k} \to K$, $(\bar{p}, \bar{q}) \mapsto \Phi(p q)$, is nondegenerate for every $0 \le k \le d$. In particular, if $g = \sum_{k=1}^d g_k \in \mathfrak{m}_\Phi$ annihilates $(G_\Phi)_1$ (and hence all of $\mathfrak{m}_\Phi$, as $G_\Phi$ is generated in degree $1$), let $k_0 \le d$ be the smallest index with $g_{k_0} \neq 0$; if $k_0 < d$, nondegeneracy of $(G_\Phi)_{k_0} \times (G_\Phi)_{d - k_0} \to K$ supplies $\bar{q} \in (G_\Phi)_{d - k_0} \subseteq \mathfrak{m}_\Phi$ with $(g \cdot \bar{q})_d = g_{k_0} \bar{q} \neq 0$ in $(G_\Phi)_d$, a contradiction. Thus $\Soc(G_\Phi) = \Ann_{G_\Phi}(\mathfrak{m}_\Phi) = (G_\Phi)_d$ is $1$-dimensional, so $G_\Phi$ is Artinian Gorenstein of socle degree $d$ \cite{Bass1963,BrunsHerzog1993,Eisenbud1995}. Finally, $(I_\Phi)_1 \subseteq V$ generates an ideal inside $I_\Phi$, so $\Sym^\bullet(V)/I_\Phi \cong \Sym^\bullet(V/(I_\Phi)_1)/I_{\overline{\Phi}}$; computing $(I_\Phi)_1$ reduces to computing the kernel of the $\binom{n+d-2}{d-1} \times n$ contraction matrix $v \mapsto \Phi(v \cdot -)$ in $O(n^d)$ operations.

(2) Since $G$ is standard-graded Artinian Gorenstein local with $G_0 = K$ and $G_d \neq 0 = G_{d+1}$, its unique minimal nonzero ideal $\Soc(G)$ is $1$-dimensional and homogeneous. Because $G_d \cdot G_1 = G_{d+1} = 0$, $G_d \subseteq \Soc(G)$, forcing $\Soc(G) = G_d$ and $\dim_K G_d = 1$. Fix a linear isomorphism $\eta \colon G_d \xrightarrow{\sim} K$, let $\pi \colon \Sym^\bullet(G_1) \twoheadrightarrow G$ be the canonical surjective graded algebra homomorphism, and set $\Phi := \eta \circ \pi_d \in (\Sym^d(G_1))^* \setminus \{0\}$. Clearly $\ker \pi \subseteq I_\Phi$. Conversely, if $p \in (I_\Phi)_k$ ($0 \le k \le d$) had $\pi(p) \neq 0$ in $G_k$, the nonZero principal ideal $G \cdot \pi(p)$ in the Artinian ring $G$ would intersect $\Soc(G) = G_d$ non-trivially; since $G$ is standard-graded, there exists $\bar{q} = \pi(q) \in G_{d - k}$ with $\pi(p)\pi(q) \neq 0$ in $G_d$, contradicting $\Phi(p q) = \eta(\pi(p)\pi(q)) = 0$. Hence $\ker \pi = I_\Phi$ and $G \cong G_\Phi$.

(3) Obviously $\text{(ii)} \Rightarrow \text{(i)}$. For $\text{(i)} \Rightarrow \text{(ii)}$, let $\sigma \colon G_{\Phi_1} \xrightarrow{\sim} G_{\Phi_2}$ be any ungraded $K$-algebra isomorphism. Because $\mathfrak{m}_{\Phi_i} = \nil(G_{\Phi_i})$ is purely ring-theoretically defined, $\sigma(\mathfrak{m}_{\Phi_1}) = \mathfrak{m}_{\Phi_2}$ and therefore $\sigma(\mathfrak{m}_{\Phi_1}^k) = \mathfrak{m}_{\Phi_2}^k$ for all $k \ge 0$, inducing a graded $K$-algebra isomorphism $\gr(\sigma) \colon \bigoplus_{k=0}^d \mathfrak{m}_{\Phi_1}^k / \mathfrak{m}_{\Phi_1}^{k+1} \xrightarrow{\sim} \bigoplus_{k=0}^d \mathfrak{m}_{\Phi_2}^k / \mathfrak{m}_{\Phi_2}^{k+1}$. Since each $G_{\Phi_i}$ is standard-graded, $\mathfrak{m}_{\Phi_i}^k = \bigoplus_{j=k}^d (G_{\Phi_i})_j$, so the natural inclusion $(G_{\Phi_i})_k \hookrightarrow \mathfrak{m}_{\Phi_i}^k \twoheadrightarrow \mathfrak{m}_{\Phi_i}^k / \mathfrak{m}_{\Phi_i}^{k+1}$ is a graded $K$-algebra isomorphism $G_{\Phi_i} \xrightarrow{\sim} \gr_{\mathfrak{m}_{\Phi_i}}(G_{\Phi_i})$. Composing yields a graded $K$-algebra isomorphism $G_{\Phi_1} \xrightarrow{\sim} G_{\Phi_2}$.

Finally, we verify $\text{(ii)} \Leftrightarrow \text{(iii)}$. By conciseness, $(G_{\Phi_i})_1 = V_i$. Any graded $K$-algebra isomorphism $\tau \colon G_{\Phi_1} \xrightarrow{\sim} G_{\Phi_2}$ restricts in degree $1$ to $A := \tau_1 \in \GL(V_1, V_2)$, lifting to $\Sym^\bullet(A) \colon \Sym^\bullet(V_1) \xrightarrow{\sim} \Sym^\bullet(V_2)$ with $\Sym^d(A)((I_{\Phi_1})_d) = (I_{\Phi_2})_d$, i.e.\ $\ker \Phi_1 = \ker(\Phi_2 \circ \Sym^d(A))$; since both are nonzero linear functionals on $\Sym^d(V_1)$, $\Phi_1 = \lambda (\Phi_2 \circ \Sym^d(A))$ for a unique $\lambda \in K^\times$. Conversely, if $\Phi_1 = \lambda (\Phi_2 \circ \Sym^d(A))$ with $\lambda \in K^\times$, then for every $0 \le k \le d$, $p \in (I_{\Phi_1})_k \iff \forall q \in \Sym^{d-k}(V_1),\; \Phi_2(\Sym^k(A)(p)\Sym^{d-k}(A)(q)) = 0 \iff \Sym^k(A)(p) \in (I_{\Phi_2})_k$, so $\Sym^\bullet(A)$ descends to a graded $K$-algebra isomorphism $G_{\Phi_1} \xrightarrow{\sim} G_{\Phi_2}$.
\end{proof}

To construct explicit socle-degree-$3$ Gorenstein algebras from bilinear maps in arbitrary characteristic (including characteristic $2$), we use Nagata's trivial extension (idealization) \cite{Nagata1962,Reiten1972}:

\begin{lemma}[Characteristic-Free Socle-Degree-$3$ Nagata Trivial-Extension Gorenstein Algebras]\label{lem:nagata-gorenstein}
Let $K$ be any field, let $X$ and $Y$ be nonzero finite-dimensional $K$-vector spaces, and let $\mu_A \colon X \times X \to Y$ be a \emph{symmetric} $K$-bilinear map ($\mu_A(x_1, x_2) = \mu_A(x_2, x_1)$ for all $x_1, x_2 \in X$). Define the graded $K$-vector space
\[
  G(\mu_A) := G_0 \oplus G_1 \oplus G_2 \oplus G_3, \qquad G_0 := K \cdot 1,\quad G_1 := X \oplus Y^*,\quad G_2 := Y \oplus X^*,\quad G_3 := K \cdot \omega,
\]
with $1$ as multiplicative identity, $G_i \cdot G_j = 0$ for $i + j > 3$, and homogeneous products
\begin{align}
  (x_1, \psi_1) \cdot (x_2, \psi_2) &:= \bigl(\mu_A(x_1, x_2),\;\; x_1 \cdot \psi_2 + x_2 \cdot \psi_1\bigr) \;\in\; Y \oplus X^* = G_2, \label{eq:nagata-deg2} \\
  (x, \psi) \cdot (y, \xi) = (y, \xi) \cdot (x, \psi) &:= \bigl(\xi(x) + \psi(y)\bigr)\,\omega \;\in\; K \cdot \omega = G_3, \label{eq:nagata-deg3}
\end{align}
where for $x \in X$ and $\psi \in Y^*$, the linear functional $x \cdot \psi \in X^*$ is defined by $(x \cdot \psi)(x') := \psi(\mu_A(x, x'))$ for all $x' \in X$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item $G(\mu_A)$ is a commutative, associative, graded Artinian split local $K$-algebra in \emph{every} characteristic (including $\operatorname{char} K \in \{2, 3\}$), and for every $\lambda \in K^\times$, the linear map $\Theta_\lambda$ acting as $\mathrm{id}$ on $K \oplus X \oplus Y$ and as multiplication by $\lambda$ on $Y^* \oplus X^* \oplus K\omega$ is a graded $K$-algebra automorphism of $G(\mu_A)$ satisfying $\Theta_\lambda(\omega) = \lambda \omega$.
  \item $G(\mu_A)$ is \emph{standard-graded} (generated as a $K$-algebra by $1$ and $G_1$, i.e.\ $G_1 \cdot G_1 = G_2$ and $G_1 \cdot G_2 = G_3$) and Artinian Gorenstein of socle degree $3$ \emph{if and only if} $\mu_A$ is both \emph{surjective} ($\Span_K \mu_A(X \times X) = Y$) and \emph{nondegenerate} ($\rad(\mu_A) := \{x \in X : \mu_A(x, X) = 0\} = \{0\}$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Commutativity of \eqref{eq:nagata-deg2} follows immediately from $\mu_A(x_1, x_2) = \mu_A(x_2, x_1)$ and commutativity of addition in $X^*$, while \eqref{eq:nagata-deg3} is symmetric by definition. For associativity, every product of three homogeneous elements of positive degrees vanishes automatically unless all three lie in $G_1$. For $g_i = (x_i, \psi_i) \in G_1$ ($i = 1, 2, 3$),
\begin{align*}
  (g_1 \cdot g_2) \cdot g_3
  &= \bigl(\mu_A(x_1, x_2),\; x_1 \cdot \psi_2 + x_2 \cdot \psi_1\bigr) \cdot (x_3, \psi_3) \\
  &= \Bigl((x_1 \cdot \psi_2)(x_3) + (x_2 \cdot \psi_1)(x_3) + \psi_3\bigl(\mu_A(x_1, x_2)\bigr)\Bigr)\,\omega \\
  &= \Bigl(\psi_2\bigl(\mu_A(x_1, x_3)\bigr) + \psi_1\bigl(\mu_A(x_2, x_3)\bigr) + \psi_3\bigl(\mu_A(x_1, x_2)\bigr)\Bigr)\,\omega.
\end{align*}
Since $\mu_A(x_i, x_j) = \mu_A(x_j, x_i)$, this expression is invariant under all permutations of $\{1, 2, 3\}$; in particular $(g_1 \cdot g_2) \cdot g_3 = (g_2 \cdot g_3) \cdot g_1 = g_1 \cdot (g_2 \cdot g_3)$. Direct inspection of \eqref{eq:nagata-deg2}--\eqref{eq:nagata-deg3} shows that scaling $(\psi, \xi, \omega) \mapsto (\lambda \psi, \lambda \xi, \lambda \omega)$ while fixing $(1, x, y)$ preserves all products.

(2) Because $X \neq 0$ and $Y \neq 0$, the canonical duality pairing \eqref{eq:nagata-deg3} between $G_1 = X \oplus Y^*$ and $G_2 = Y \oplus X^*$ is nondegenerate; hence $G_1 \cdot G_2 = K\omega = G_3$ and $\{z \in G_2 : G_1 \cdot z = 0\} = \{0\}$. Meanwhile, from \eqref{eq:nagata-deg2}, $\Span_K(G_1 \cdot G_1)$ is the direct sum of $\Span_K\{\mu_A(x_1, x_2) : x_1, x_2 \in X\} \subseteq Y$ (from $X \cdot X$) and $\Span_K\{x \cdot \psi : x \in X, \psi \in Y^*\} \subseteq X^*$ (from $X \cdot Y^*$). The former equals $Y$ iff $\mu_A$ is surjective. For the latter, the annihilator in $X$ of $\Span_K\{x \cdot \psi : x \in X, \psi \in Y^*\} \subseteq X^*$ is
\[
  \bigl\{x' \in X : \forall\, x \in X,\; \forall\, \psi \in Y^*,\; \psi(\mu_A(x, x')) = 0\bigr\} = \{x' \in X : \mu_A(X, x') = 0\} = \rad(\mu_A),
\]
so $\Span_K\{x \cdot \psi\} = X^*$ iff $\rad(\mu_A) = \{0\}$. When both hold, $G(\mu_A)$ is standard-graded, and if $g = g_1 + g_2 + g_3 \in \mathfrak{m}$ ($g_i \in G_i$) satisfies $g \cdot G_1 = 0$, then $(g \cdot G_1)_2 = g_1 \cdot G_1 = 0$: writing $g_1 = (x_0, \psi_0)$, $g_1 \cdot (0, \psi) = (0, x_0 \cdot \psi) = 0$ for all $\psi \in Y^*$ forces $x_0 \in \rad(\mu_A) = \{0\}$, and then $(0, \psi_0) \cdot (x, 0) = (0, x \cdot \psi_0) = 0$ for all $x \in X$ forces $\psi_0(\mu_A(X, X)) = 0 \implies \psi_0 = 0$ by surjectivity; next $(g \cdot G_1)_3 = g_2 \cdot G_1 = 0 \implies g_2 = 0$ by nondegeneracy of \eqref{eq:nagata-deg3}, proving $\Soc(G(\mu_A)) = G_3 = K\omega$. Conversely, if $\mu_A$ fails surjectivity or nondegeneracy, then $G_1 \cdot G_1 \subsetneq G_2$, so $G(\mu_A)$ is not standard-graded.
\end{proof}

\subsection{Finite commutative rings, Smith's GCD matrix, and Extended Complete Chebyshev systems}

Every finite commutative unital ring $R$ is Artinian and decomposes uniquely (up to permutation of factors) into a direct product of finite commutative local rings:
\begin{equation}\label{eq:artinian-decomp}
  R \;\cong\; \prod_{i=1}^r R_i,
\end{equation}
where each $(R_i, \mathfrak{m}_i)$ is a finite local ring with unique maximal ideal $\mathfrak{m}_i = \rad(R_i) = \nil(R_i)$ and finite residue field $R_i / \mathfrak{m}_i \cong \F_{q_i}$ of prime-power cardinality $q_i = p_i^{f_i}$. Since $R_i$ has a finite composition series of $R_i$-modules whose simple subquotients are all isomorphic to $R_i / \mathfrak{m}_i \cong \F_{q_i}$, the cardinality of $R_i$ is a power $q_i^{\ell_i}$ ($\ell_i \ge 1$, $|\mathfrak{m}_i| = q_i^{\ell_i - 1}$), and the Jacobson radical $\rad(R) \cong \prod_{i=1}^r \mathfrak{m}_i$ satisfies
\begin{equation}\label{eq:radical-index}
  \bigl|R / \rad(R)\bigr| = \prod_{i=1}^r q_i \;\;\Big|\;\; \prod_{i=1}^r q_i^{\ell_i} = |R|.
\end{equation}

In Section~\ref{sec:orbit-factoring}, recovering the degrees of residue fields in small characteristic over finite commutative rings \cite{McDonald1974} relies on H.~J.~S.~Smith's classical determinant formula \cite{Smith1876} for the greatest-common-divisor matrix (subsequently generalized to factor-closed sets and meet matrices \cite{BeslinLigh1989,BourqueLigh1992}). For complete self-containedness we give its three-line Möbius--Cholesky proof:

\begin{lemma}[Smith's GCD Matrix Determinant \cite{Smith1876}]\label{lem:smith-gcd}
For every integer $d \ge 1$, the $d \times d$ matrix $G_d := \bigl(\gcd(m, t)\bigr)_{1 \le m, t \le d}$ satisfies
\[
  \det(G_d) = \prod_{u=1}^d \varphi(u) \;\ge\; 1,
\]
where $\varphi$ is Euler's totient function. In particular, $G_d \in \GL_d(\Q)$.
\end{lemma}

\begin{proof}
Let $L \in \Z^{d \times d}$ be the lower-unitriangular incidence matrix $L_{m, u} := \mathbf{1}_{u \mid m}$ ($1 \le m, u \le d$; notice $L_{m, m} = 1$ and $L_{m, u} = 0$ whenever $u > m$), and let $D_\varphi := \diag(\varphi(1), \dots, \varphi(d))$. By Gauss's divisor-sum identity $n = \sum_{u \mid n} \varphi(u)$, for all $1 \le m, t \le d$ we have
\[
  (L D_\varphi L^{\mathsf T})_{m, t} = \sum_{u=1}^d L_{m, u}\, \varphi(u)\, L_{t, u} = \sum_{u \mid \gcd(m, t)} \varphi(u) = \gcd(m, t) = (G_d)_{m, t}.
\]
Taking determinants yields $\det(G_d) = \det(L)\det(D_\varphi)\det(L^{\mathsf T}) = 1 \cdot \bigl(\prod_{u=1}^d \varphi(u)\bigr) \cdot 1$.
\end{proof}

To prove injectivity of power-series residue moments in Section~\ref{sec:orbit-factoring}, we also recall the Wronskian criterion for Extended Complete Chebyshev (ECT) systems (Karlin and Studden \cite[Chapter~XI]{KarlinStudden1966}):

\begin{lemma}[Wronskian Criterion for Extended Complete Chebyshev Systems \cite{KarlinStudden1966}]\label{lem:ect-wronskian}
Let $I \subseteq \R$ be an open or half-open interval (smooth up to the included endpoint), and let $g_1, \dots, g_s \in C^s(I)$ be real-valued functions such that for every $1 \le \rho \le s$ and every $t \in I$, the $\rho$-th initial Wronskian determinant
\[
  W_\rho(t) := \det\bigl(g_j^{(u)}(t)\bigr)_{0 \le u \le \rho - 1,\; 1 \le j \le \rho}
\]
is strictly nonzero on $I$. Then every nontrivial real linear combination $h(t) = \sum_{j=1}^s c_j g_j(t)$ ($(c_1, \dots, c_s) \neq 0$) has at most $s - 1$ zeros in $I$ (counted with multiplicity). In particular, for any $s$ strictly increasing points $t_1 < t_2 < \dots < t_s$ in $I$, the $s \times s$ evaluation matrix $\bigl(g_j(t_i)\bigr)_{1 \le i, j \le s}$ is nonsingular.
\end{lemma}

\begin{proof}
We recall the standard Rolle-induction proof so no external step is left implicit. Since $W_\rho$ vanishes nowhere on the interval $I$, it maintains a constant strict sign on $I$; set $W_0(t) := 1$. Define differential operators $L_0 f := f$ and, for $1 \le \rho \le s$, recursively define first-order operators $D_\rho \psi := \frac{d}{dt}\bigl(\psi / \psi_\rho\bigr)$, where $\psi_\rho := L_{\rho - 1} g_\rho$, and $L_\rho := D_\rho \circ L_{\rho - 1}$. By Sylvester's determinant identity applied to the Wronskian ratios, $\psi_\rho(t) = (L_{\rho - 1} g_\rho)(t) = W_\rho(t) / W_{\rho - 1}(t)$ (up to nonzero ratios of previous $W_u$), which never vanishes on $I$ and satisfies $L_\rho g_j \equiv 0$ for all $1 \le j \le \rho$. In particular, for $h = \sum_{j=1}^s c_j g_j$, if $c_\rho$ is the last nonzero coefficient ($1 \le \rho \le s$), then $L_{\rho - 1} h = c_\rho \psi_\rho$ vanishes nowhere on $I$. By Rolle's theorem, for any $C^1$ function $\phi$ and nowhere-vanishing smooth weight $w$, if $\phi$ has $m$ zeros (counted with multiplicity) on $I$, then $\frac{d}{dt}(\phi / w)$ has at least $m - 1$ zeros (counted with multiplicity) on $I$. If $h$ had at least $s \ge \rho$ zeros on $I$, applying Rolle's theorem $\rho - 1$ times would force $L_{\rho - 1} h = c_\rho \psi_\rho$ to have at least $s - (\rho - 1) \ge 1$ zero on $I$, a contradiction. Finally, if $\det(g_j(t_i))_{1 \le i, j \le s} = 0$ for $t_1 < \dots < t_s$ in $I$, a nonzero vector $c$ in its right kernel yields a nontrivial $h = \sum_{j=1}^s c_j g_j$ vanishing at the $s$ distinct points $t_1, \dots, t_s$, contradicting the $(s - 1)$-zero bound.
\end{proof}

\subsection{The $n$-qubit Pauli $2$-group and Dehaene--De Moor stabilizer normal form}

For $n \ge 1$ qubits, let $\sigma_{(0,0)} = I_2$, $\sigma_{(1,0)} = X = \begin{psmallmatrix} 0 & 1 \\ 1 & 0 \end{psmallmatrix}$, $\sigma_{(0,1)} = Z = \begin{psmallmatrix} 1 & 0 \\ 0 & -1 \end{psmallmatrix}$, and $\sigma_{(1,1)} = Y = \begin{psmallmatrix} 0 & -i \\ i & 0 \end{psmallmatrix} = i X Z$. For each symplectic vector $u = (x, z) = (x_1, \dots, x_n, z_1, \dots, z_n) \in \F_2^{2n}$, define the $n$-qubit Hermitian Weyl--Pauli operator
\begin{equation}\label{eq:weyl-pauli}
  W(x, z) := \bigotimes_{r=1}^n \sigma_{(x_r, z_r)} \;\in\; \mathrm{U}(2^n).
\end{equation}
Every $W(x, z)$ is both Hermitian ($W(x, z)^\dagger = W(x, z)$) and involutory ($W(x, z)^2 = I_{2^n}$), and two operators $W(x, z)$ and $W(x', z')$ satisfy the commutation law
\begin{align}
  W(x, z)\, W(x', z') &= (-1)^{\omega((x, z),\, (x', z'))}\, W(x', z')\, W(x, z), \nonumber \\
  \omega\bigl((x, z), (x', z')\bigr) &:= \sum_{r=1}^n (x_r z'_r + z_r x'_r) \in \F_2. \label{eq:symplectic-commutation}
\end{align}
The full $n$-qubit Pauli group $\cP_n := \{\pm 1, \pm i\} \cdot \{W(x, z) : (x, z) \in \F_2^{2n}\}$ has order $4^{n+1}$, nilpotency class $2$, and exponent $4$, with center $Z(\cP_n) = \{\pm I, \pm i I\}$ and central quotient $\cP_n / Z(\cP_n) \cong (\F_2^{2n}, \omega)$. Notice that any subgroup $S \le \cP_n$ satisfying $-I \notin S$ consists exclusively of elements of order dividing $2$, hence exclusively of \emph{signed Hermitian Pauli operators} $(-1)^b W(x, z)$ ($b \in \F_2$, $(x, z) \in \F_2^{2n}$), and is automatically elementary abelian ($\cong \F_2^k$, $k \le n$) with $\omega$-isotropic projection $\overline{S} \subseteq \F_2^{2n}$.

An \emph{$n$-qubit pure stabilizer state} $[|s\rangle] \in \Stab_n$ (taken modulo global phase $e^{i\theta} \in \mathrm{U}(1)$) is the unique common $+1$-eigenspace of a maximal abelian subgroup $S(s) \le \cP_n$ of order $2^n$ with $-I \notin S(s)$ (so $\overline{S}(s) \subseteq \F_2^{2n}$ is an $n$-dimensional Lagrangian subspace under $\omega$). Its projector is $\Pi_s = |s\rangle\langle s| = 2^{-n} \sum_{P \in S(s)} P$. The $n$-qubit Clifford group $\mathrm{Cl}_n = N_{\mathrm{U}(2^n)}(\cP_n)$ acts transitively on $\Stab_n$, preserving inner-product moduli $|\langle s_1 | s_2 \rangle|$ and stabilizer subgroup intersection dimensions $\dim_{\F_2}(S(s_1) \cap S(s_2))$ (where $\dim_{\F_2} H := \log_2 |H|$ for an elementary abelian $2$-group $H$). The number of distinct projective stabilizer states is $|\Stab_n| = 2^n \prod_{k=1}^n (2^k + 1)$ \cite{AaronsonGottesman2004,Gross2006} (giving $6$, $60$, and $1{,}080$ states for $n = 1, 2, 3$).

Finally, we record the standard computational-basis normal form of Dehaene and De Moor \cite{DehaeneDeMoor2003,VanDenNest2010}:
\begin{lemma}[Affine-Subspace Normal Form and Overlap Spectrum of $\Stab_n$ \cite{DehaeneDeMoor2003,AaronsonGottesman2004}]\label{lem:dehaene-demoor}
Every pure $n$-qubit stabilizer state $|s\rangle \in \Stab_n$ is, up to global phase, of the form
\begin{equation}\label{eq:stabilizer-affine-form}
  |s\rangle = 2^{-d/2} \sum_{x \in u_0 + W} i^{\ell(x)}\, (-1)^{q(x)} |x\rangle,
\end{equation}
where $u_0 + W \subseteq \F_2^n$ is an affine subspace of dimension $d \in \{0, 1, \dots, n\}$, $q \colon \F_2^n \to \F_2$ is an $\F_2$-quadratic polynomial, and $\ell \colon u_0 + W \to \Z/4\Z$ comes from an $\F_2$-linear vector $v \in \F_2^n$ via integer evaluation $\ell(x) = \sum_{r=1}^n v_r x_r$ (so each nonzero amplitude $s(x)$ for $x \in u_0 + W$ has modulus $2^{-d/2}$ and fourth-root-of-unity phase in $\{\pm 1, \pm i\}$). Moreover, for any two stabilizer states $s_1, s_2 \in \Stab_n$ with stabilizer groups $S_1, S_2 \le \cP_n$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item If $-I \in \langle S_1, S_2 \rangle$ (equivalently, $S_1$ and $S_2$ assign opposite signs $\pm W(u)$ to some common Pauli vector $u \in \overline{S}_1 \cap \overline{S}_2$), then $\langle s_1 | s_2 \rangle = 0$.
  \item Otherwise, $|\langle s_1 | s_2 \rangle|^2 = \Tr(\Pi_{s_1} \Pi_{s_2}) = 2^{-(n - \dim_{\F_2}(\overline{S}_1 \cap \overline{S}_2))}$; in particular, for $s_1 \neq s_2$, $|\langle s_1 | s_2 \rangle| \in \{0\} \cup \{2^{-d/2} : 1 \le d \le n\}$, with maximum non-identical overlap $1/\sqrt{2}$ and second-largest overlap $1/2$.
\end{enumerate}
\end{lemma}

\section{Multi-Block Colored Bilinear Maps and Characteristic-Free Degree-$d$ Form Completeness}\label{sec:multiblock-dhpi}

In this section we prove Parts~(1) and~(2) of Theorem~\ref{thm:main-A}, establishing unconditional $\TI_K$-completeness of fixed-degree-$d$ homogeneous polynomial equivalence ($d\dhPI$) for every $d \ge 3$ over every field $K$ (regardless of characteristic, cardinality, or root-extraction properties).

\subsection{The Multi-Block Colored Bilinear Map Reduction Lemma}

Many algebraic structures---including graded symmetric-power ladders, divided-power ladders, quadratic maps, and field-extension module actions---naturally present themselves as \emph{block-colored} bilinear maps $\mathcal{B} \colon (\bigoplus_{a=1}^r \mathcal{X}_a) \times (\bigoplus_{b=1}^s \mathcal{Y}_b) \to \mathcal{Z}$ whose admissible equivalences are required to act block-diagonally on $\bigoplus_{a=1}^r \mathcal{X}_a$ and $\bigoplus_{b=1}^s \mathcal{Y}_b$ while acting by an unconstrained linear automorphism on $\mathcal{Z}$. In large or characteristic-zero fields, prior reductions enforced block preservation using eigenvalues, polynomial identities, or projective-variety dimension jumps. Over small finite fields such as $\F_2$ or $\F_3$, however, polynomial functions vanish on rational points and distinct eigenvalues may fail to exist in the ground field.

The following lemma achieves exact block-diagonal rigidification over \emph{every} field $K$ purely via disjoint slice-rank intervals, with zero field-size assumptions and zero scalar divisions.

\begin{lemma}[Multi-Block Colored Bilinear Map Reduction to Unmarked $3\TI_K$]\label{lem:multiblock}
Let $K$ be an arbitrary field. Let $\mathcal{X} = \bigoplus_{a=1}^r \mathcal{X}_a$ ($\dim_K \mathcal{X}_a \ge 1$ for $1 \le a \le r$) and $\mathcal{Y} = \bigoplus_{b=1}^s \mathcal{Y}_b$ ($\dim_K \mathcal{Y}_b \ge 1$ for $1 \le b \le s$) be direct sums of finite-dimensional $K$-vector spaces, and let $\mathcal{Z}$ ($\dim_K \mathcal{Z} \ge 1$) be a finite-dimensional $K$-vector space. Set
\begin{equation}\label{eq:multiblock-D}
  D := \dim_K \mathcal{X} + \dim_K \mathcal{Y} + 1,
\end{equation}
choose auxiliary $K$-vector spaces $F_a$ of dimension $f_a := (2r + a) D$ ($1 \le a \le r$) and $E_b$ of dimension $e_b := (2s + b) D$ ($1 \le b \le s$), and put $E := \bigoplus_{b=1}^s E_b$ and $F := \bigoplus_{a=1}^r F_a$. To every $K$-bilinear map $\mathcal{B} \colon \mathcal{X} \times \mathcal{Y} \to \mathcal{Z}$, associate the unmarked $K$-bilinear map
\begin{align}
  \widetilde{\mathcal{B}} &\colon \widetilde{\mathcal{X}} \times \widetilde{\mathcal{Y}} \longrightarrow \widetilde{\mathcal{Z}}, \qquad
  \widetilde{\mathcal{X}} := \mathcal{X} \oplus E, \qquad
  \widetilde{\mathcal{Y}} := \mathcal{Y} \oplus F, \nonumber \\
  \widetilde{\mathcal{Z}} &:= \mathcal{Z} \oplus \bigoplus_{a=1}^r (\mathcal{X}_a \otimes_K F_a) \oplus \bigoplus_{b=1}^s (E_b \otimes_K \mathcal{Y}_b), \label{eq:multiblock-spaces}
\end{align}
defined on elements $\tilde{x} = (x_1, \dots, x_r, e_1, \dots, e_s) \in \widetilde{\mathcal{X}}$ (with $x = \sum_{a=1}^r x_a \in \mathcal{X}$) and elements $\tilde{y} = (y_1, \dots, y_s, f_1, \dots, f_r) \in \widetilde{\mathcal{Y}}$ (with $y = \sum_{b=1}^s y_b \in \mathcal{Y}$) by
\begin{equation}\label{eq:multiblock-map}
  \widetilde{\mathcal{B}}(\tilde{x}, \tilde{y}) := \Bigl(\mathcal{B}(x, y),\;\; (x_a \otimes f_a)_{a=1}^r,\;\; (e_b \otimes y_b)_{b=1}^s\Bigr).
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item The ambient dimensions satisfy
  \begin{align*}
    \dim_K \widetilde{\mathcal{X}} &= \dim_K \mathcal{X} + \frac{s(5s + 1)}{2}\,D = O(s^2 D), \\
    \dim_K \widetilde{\mathcal{Y}} &= \dim_K \mathcal{Y} + \frac{r(5r + 1)}{2}\,D = O(r^2 D), \\
    \dim_K \widetilde{\mathcal{Z}} &= \dim_K \mathcal{Z} + \sum_{a=1}^r (2r + a) D \dim_K \mathcal{X}_a + \sum_{b=1}^s (2s + b) D \dim_K \mathcal{Y}_b = \dim_K \mathcal{Z} + O\bigl((r + s) D^2\bigr),
  \end{align*}
  and in bases adapted to the blocks, every padding entry of $\widetilde{\mathcal{B}}$ outside $\mathcal{B}$ belongs to $\{0, 1\}$.
  \item For any two $K$-bilinear maps $\mathcal{B}_1, \mathcal{B}_2 \colon \mathcal{X} \times \mathcal{Y} \to \mathcal{Z}$, we have $\widetilde{\mathcal{B}}_1 \cong_{\TI_K} \widetilde{\mathcal{B}}_2$ if and only if there exist block-wise linear automorphisms $P_a \in \GL(\mathcal{X}_a)$ ($1 \le a \le r$), $Q_b \in \GL(\mathcal{Y}_b)$ ($1 \le b \le s$), and an unconstrained linear automorphism $R \in \GL(\mathcal{Z})$ such that
  \begin{equation}\label{eq:multiblock-block-equiv}
    R\bigl(\mathcal{B}_1(x_a, y_b)\bigr) = \mathcal{B}_2(P_a x_a, Q_b y_b) \qquad \forall\, a \in \{1, \dots, r\},\; \forall\, b \in \{1, \dots, s\},\; \forall\, (x_a, y_b) \in \mathcal{X}_a \times \mathcal{Y}_b.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) follows directly from $\sum_{b=1}^s (2s + b) = 2s^2 + \frac{s(s+1)}{2} = \frac{s(5s+1)}{2}$ and $\sum_{a=1}^r \dim_K \mathcal{X}_a < D$, $\sum_{b=1}^s \dim_K \mathcal{Y}_b < D$.

For Part~(2), assume first that $P_a \in \GL(\mathcal{X}_a)$, $Q_b \in \GL(\mathcal{Y}_b)$, and $R \in \GL(\mathcal{Z})$ satisfy \eqref{eq:multiblock-block-equiv}. Set
\[
  \widetilde{P} := \Bigl(\bigoplus_{a=1}^r P_a\Bigr) \oplus \mathrm{id}_E \in \GL(\widetilde{\mathcal{X}}), \qquad
  \widetilde{Q} := \Bigl(\bigoplus_{b=1}^s Q_b\Bigr) \oplus \mathrm{id}_F \in \GL(\widetilde{\mathcal{Y}}),
\]
and
\[
  \widetilde{R} := R \oplus \Bigl(\bigoplus_{a=1}^r (P_a \otimes \mathrm{id}_{F_a})\Bigr) \oplus \Bigl(\bigoplus_{b=1}^s (\mathrm{id}_{E_b} \otimes Q_b)\Bigr) \in \GL(\widetilde{\mathcal{Z}}).
\]
By bilinearity and \eqref{eq:multiblock-map}, $\widetilde{R}(\widetilde{\mathcal{B}}_1(\tilde{x}, \tilde{y})) = \widetilde{\mathcal{B}}_2(\widetilde{P}\tilde{x}, \widetilde{Q}\tilde{y})$ holds identically on $\widetilde{\mathcal{X}} \times \widetilde{\mathcal{Y}}$, so $\widetilde{\mathcal{B}}_1 \cong_{\TI_K} \widetilde{\mathcal{B}}_2$.

Conversely, suppose $(\widetilde{P}, \widetilde{Q}, \widetilde{R}) \in \GL(\widetilde{\mathcal{X}}) \times \GL(\widetilde{\mathcal{Y}}) \times \GL(\widetilde{\mathcal{Z}})$ satisfies $\widetilde{R} \circ \widetilde{\mathcal{B}}_1 = \widetilde{\mathcal{B}}_2 \circ (\widetilde{P} \times \widetilde{Q})$. For $i \in \{1, 2\}$ and $\tilde{x} \in \widetilde{\mathcal{X}}$, consider the left contraction slice rank
\[
  \rk_{L, i}(\tilde{x}) := \dim_K \widetilde{\mathcal{B}}_i(\tilde{x}, \widetilde{\mathcal{Y}}).
\]
Because $\widetilde{R}$ and $\widetilde{Q}$ are linear isomorphisms, $\widetilde{\mathcal{B}}_2(\widetilde{P}\tilde{x}, \widetilde{\mathcal{Y}}) = \widetilde{\mathcal{B}}_2(\widetilde{P}\tilde{x}, \widetilde{Q}\widetilde{\mathcal{Y}}) = \widetilde{R}(\widetilde{\mathcal{B}}_1(\tilde{x}, \widetilde{\mathcal{Y}}))$, whence $\rk_{L, 2}(\widetilde{P}\tilde{x}) = \rk_{L, 1}(\tilde{x})$ for every $\tilde{x} \in \widetilde{\mathcal{X}}$.

Write $\tilde{x} = (x_1, \dots, x_r, e_1, \dots, e_s)$. Under the linear map $\tilde{y} = (y, f_1, \dots, f_r) \mapsto \widetilde{\mathcal{B}}_i(\tilde{x}, \tilde{y})$, the subspace $\mathcal{Y} \oplus \{0\}$ maps into $\mathcal{Z} \oplus \{0\} \oplus \bigoplus_{b=1}^s (E_b \otimes \mathcal{Y}_b)$, whereas each summand $F_a$ ($1 \le a \le r$) maps onto $\{0\} \oplus (K x_a \otimes F_a) \oplus \{0\}$, which has dimension $f_a$ if $x_a \neq 0$ and $0$ if $x_a = 0$. Because these target summands lie in direct sum inside $\widetilde{\mathcal{Z}}$, the image of $\widetilde{\mathcal{Y}} = \mathcal{Y} \oplus \bigoplus_{a=1}^r F_a$ decomposes as a direct sum of images, yielding the exact formula
\begin{equation}\label{eq:left-slice-rank-formula}
  \rk_{L, i}(\tilde{x}) = \dim_K \widetilde{\mathcal{B}}_i(\tilde{x}, \mathcal{Y}) + \sum_{a \,:\, x_a \neq 0} f_a, \qquad
  0 \;\le\; \dim_K \widetilde{\mathcal{B}}_i(\tilde{x}, \mathcal{Y}) \;\le\; \dim_K \mathcal{Y} \;<\; D.
\end{equation}
Let $S(\tilde{x}) := \{a \in \{1, \dots, r\} : x_a \neq 0\}$ be the $\mathcal{X}$-block support of $\tilde{x}$. Inspecting \eqref{eq:left-slice-rank-formula} across the cardinality of $S(\tilde{x})$ produces $(r + 2)$ pairwise disjoint integer intervals:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item If $S(\tilde{x}) = \emptyset$ (i.e.\ $\tilde{x} \in E$), then $\rk_{L, i}(\tilde{x}) \in [0, D)$.
  \item If $S(\tilde{x}) = \{a_0\}$ for a unique $a_0 \in \{1, \dots, r\}$ (i.e.\ $\tilde{x} \in (\mathcal{X}_{a_0} \oplus E) \setminus E$), then $f_{a_0} = (2r + a_0) D$, so $\rk_{L, i}(\tilde{x}) \in [(2r + a_0) D,\, (2r + a_0 + 1) D)$.
  \item If $|S(\tilde{x})| \ge 2$, then $\sum_{a \in S(\tilde{x})} f_a \ge f_1 + f_2 = (2r + 1)D + (2r + 2)D = (4r + 3)D > (3r + 1)D \ge (2r + a_0 + 1)D$ for every $1 \le a_0 \le r$, so $\rk_{L, i}(\tilde{x}) \in [(4r + 3)D, \infty)$.
\end{itemize}
Because these intervals are strictly disjoint (even when $\mathcal{B}_i = 0$ or fails conciseness!), rank invariance $\rk_{L, 2}(\widetilde{P}\tilde{x}) = \rk_{L, 1}(\tilde{x})$ forces
\[
  \widetilde{P}(E) = E \qquad \text{and} \qquad \widetilde{P}(\mathcal{X}_a \oplus E) = \mathcal{X}_a \oplus E \quad (1 \le a \le r).
\]
By complete left-right symmetry, analyzing the right contraction slice rank $\rk_{R, i}(\tilde{y}) := \dim_K \widetilde{\mathcal{B}}_i(\widetilde{\mathcal{X}}, \tilde{y}) = \dim_K \widetilde{\mathcal{B}}_i(\mathcal{X}, \tilde{y}) + \sum_{b : y_b \neq 0} e_b$ (with $0 \le \dim_K \widetilde{\mathcal{B}}_i(\mathcal{X}, \tilde{y}) \le \dim_K \mathcal{X} < D$) yields disjoint intervals $[0, D)$, $[(2s + b_0)D, (2s + b_0 + 1)D)$ ($1 \le b_0 \le s$), and $[(4s + 3)D, \infty)$, forcing
\[
  \widetilde{Q}(F) = F \qquad \text{and} \qquad \widetilde{Q}(\mathcal{Y}_b \oplus F) = \mathcal{Y}_b \oplus F \quad (1 \le b \le s).
\]

Consequently, for each $1 \le a \le r$ and $1 \le b \le s$, there exist linear automorphisms $P_a \in \GL(\mathcal{X}_a)$, $Q_b \in \GL(\mathcal{Y}_b)$ and linear shear maps $\alpha_a \colon \mathcal{X}_a \to E$, $\beta_b \colon \mathcal{Y}_b \to F$ such that $\widetilde{P}(x_a) = P_a(x_a) + \alpha_a(x_a)$ and $\widetilde{Q}(y_b) = Q_b(y_b) + \beta_b(y_b)$ for all $x_a \in \mathcal{X}_a, y_b \in \mathcal{Y}_b$. Next, observe that the target padding subspace
\[
  \mathcal{Z}_{\mathrm{pad}} := \{0\} \oplus \bigoplus_{a=1}^r (\mathcal{X}_a \otimes_K F_a) \oplus \bigoplus_{b=1}^s (E_b \otimes_K \mathcal{Y}_b) \;\subseteq\; \widetilde{\mathcal{Z}}
\]
coincides identically for both $i = 1$ and $i = 2$ with $\Span_K \widetilde{\mathcal{B}}_i(E, \widetilde{\mathcal{Y}}) + \Span_K \widetilde{\mathcal{B}}_i(\widetilde{\mathcal{X}}, F)$. Since $\widetilde{P}(E) = E$ and $\widetilde{Q}(F) = F$, we have
\[
  \widetilde{R}(\mathcal{Z}_{\mathrm{pad}}) = \Span_K \widetilde{\mathcal{B}}_2(\widetilde{P} E, \widetilde{Q}\widetilde{\mathcal{Y}}) + \Span_K \widetilde{\mathcal{B}}_2(\widetilde{P}\widetilde{\mathcal{X}}, \widetilde{Q} F) = \mathcal{Z}_{\mathrm{pad}}.
\]
Let $R \in \GL(\widetilde{\mathcal{Z}} / \mathcal{Z}_{\mathrm{pad}}) \cong \GL(\mathcal{Z})$ denote the linear automorphism induced by $\widetilde{R}$ on the quotient $\widetilde{\mathcal{Z}} / \mathcal{Z}_{\mathrm{pad}} \cong \mathcal{Z}$. Evaluating $\widetilde{R}(\widetilde{\mathcal{B}}_1(x_a, y_b)) = \widetilde{\mathcal{B}}_2(P_a x_a + \alpha_a(x_a), Q_b y_b + \beta_b(y_b))$ for $(x_a, y_b) \in \mathcal{X}_a \times \mathcal{Y}_b$ and projecting modulo $\mathcal{Z}_{\mathrm{pad}}$ annihilates $\widetilde{\mathcal{B}}_2(\alpha_a(x_a), Q_b y_b + \beta_b(y_b)) \in \widetilde{\mathcal{B}}_2(E, \widetilde{\mathcal{Y}}) \subseteq \mathcal{Z}_{\mathrm{pad}}$ and $\widetilde{\mathcal{B}}_2(P_a x_a, \beta_b(y_b)) \in \widetilde{\mathcal{B}}_2(\widetilde{\mathcal{X}}, F) \subseteq \mathcal{Z}_{\mathrm{pad}}$, leaving $R(\mathcal{B}_1(x_a, y_b)) = \mathcal{B}_2(P_a x_a, Q_b y_b)$.
\end{proof}

\subsection{The division-free symmetric-power ladder: proof of Theorem~\ref{thm:main-A}(1)}

We now eliminate both the $d!$ polarization division and Agrawal--Saxena's $d$-th root extraction requirement \cite{AgrawalSaxena2005,AgrawalSaxena2006} by welding all symmetric powers $S_1, S_2, \dots, S_d$ of $S_1 = K[x_1, \dots, x_n]_1$ into a single $(2, d)$-block colored bilinear map whose internal polynomial multiplications lock the scalar gauge factors $p_0, q_0 \in K^\times$ into an exact homogeneous cancellation $p_0^{-d} \Sym^d(P_1)(f_1) = \Sym^d(p_0^{-1} P_1)(f_1) = f_2$.

\begin{theorem}[Characteristic-Free Reduction $d\dhPI \le_p 3\TI_K$ for All $d \ge 2$]\label{thm:dhpi-to-3ti}
Let $K$ be any field and let $d \ge 2$ be any fixed integer. For $n \ge 1$, put $S_k := K[x_1, \dots, x_n]_k$ ($1 \le k \le d$, $\dim_K S_k = \binom{n + k - 1}{k}$), define the $(2, d)$-block spaces
\begin{equation}\label{eq:sym-ladder-spaces}
  \mathcal{X} := K e_0 \oplus S_1, \qquad
  \mathcal{Y} := K u_0 \oplus \bigoplus_{k=1}^{d-1} S_k, \qquad
  \mathcal{Z} := \bigoplus_{k=1}^d S_k,
\end{equation}
and for any homogeneous degree-$d$ polynomial $f \in S_d$, define $\mathcal{B}_f \colon \mathcal{X} \times \mathcal{Y} \to \mathcal{Z}$ on block pairs by
\begin{align}
  \mathcal{B}_f(e_0, u_0) &:= f \in S_d, &
  \mathcal{B}_f(\ell, u_0) &:= \ell \in S_1 \quad (\ell \in S_1), \nonumber \\
  \mathcal{B}_f(e_0, q_k) &:= q_k \in S_k \quad (q_k \in S_k,\; 1 \le k \le d - 1), &
  \mathcal{B}_f(\ell, q_k) &:= \ell \cdot q_k \in S_{k+1} \quad (\ell \in S_1,\; q_k \in S_k), \label{eq:sym-ladder-rules}
\end{align}
where $\ell \cdot q_k$ denotes ordinary commutative polynomial multiplication in $K[x_1, \dots, x_n]$. Let $\mathcal{T}_d(f)$ be the coordinate $3$-tensor of the padded bilinear map $\widetilde{\mathcal{B}}_f$ supplied by Lemma~\ref{lem:multiblock} (with $r = 2$, $s = d$). Then $\mathcal{T}_d(f)$ has dimensions $O(n^{d-1}) \times O(n^{d-1}) \times O(n^{2d-2})$, is constructible in deterministic $O(n^{4d-4})$ operations using only $\{0, 1\}$ structure constants outside the coefficient vector of $f$, and satisfies
\[
  f_1 \cong_{\GL_n(K)} f_2 \quad \Longleftrightarrow \quad \mathcal{T}_d(f_1) \cong_{\TI_K} \mathcal{T}_d(f_2) \qquad \forall\, f_1, f_2 \in K[x_1, \dots, x_n]_d.
\]
\end{theorem}

\begin{proof}
First verify the dimension bound: $\dim_K \mathcal{X} = 1 + n$ and $\dim_K \mathcal{Y} = 1 + \sum_{k=1}^{d-1} \binom{n+k-1}{k} = \binom{n + d - 1}{d - 1} = O(n^{d-1})$, while $\dim_K \mathcal{Z} = \binom{n + d}{d} - 1 = O(n^d)$. For fixed $d \ge 2$, $D = \dim_K \mathcal{X} + \dim_K \mathcal{Y} + 1 = O(n^{d-1})$, so Lemma~\ref{lem:multiblock}(1) gives $\dim_K \widetilde{\mathcal{X}} = O(n^{d-1})$, $\dim_K \widetilde{\mathcal{Y}} = O(n^{d-1})$, and $\dim_K \widetilde{\mathcal{Z}} = O(n^d + n^{2d-2}) = O(n^{2d-2})$ (noting $2d - 2 \ge d$ for all $d \ge 2$). In the monomial basis $\{x^\alpha : |\alpha| = k\}$ of each $S_k$, multiplication by a coordinate variable $x_i \in S_1$ maps each monomial $x^\alpha \in S_k$ to the single basis monomial $x^{\alpha + \varepsilon_i} \in S_{k+1}$ with coefficient $1$, so all entries of $\mathcal{T}_d(f)$ outside $\mathcal{B}_f(e_0, u_0) = f$ lie in $\{0, 1\}$.

($\Rightarrow$) Suppose $\Sym^d(A)(f_1) = f_2$ for some $A \in \GL(S_1)$. Set $P_0 := \mathrm{id}_{K e_0}$ ($p_0 = 1$), $P_1 := A \in \GL(S_1)$, $Q_0 := \mathrm{id}_{K u_0}$ ($q_0 = 1$), $Q_k := \Sym^k(A) \in \GL(S_k)$ for $1 \le k \le d - 1$, and $R := \bigoplus_{k=1}^d \Sym^k(A) \in \GL(\mathcal{Z})$. Checking the four block pairings in \eqref{eq:sym-ladder-rules}:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item $R(\mathcal{B}_{f_1}(e_0, u_0)) = \Sym^d(A)(f_1) = f_2 = \mathcal{B}_{f_2}(e_0, u_0)$;
  \item $R(\mathcal{B}_{f_1}(\ell, u_0)) = A\ell = \mathcal{B}_{f_2}(A\ell, u_0)$ for $\ell \in S_1$;
  \item $R(\mathcal{B}_{f_1}(e_0, q_k)) = \Sym^k(A)(q_k) = \mathcal{B}_{f_2}(e_0, \Sym^k(A)(q_k))$ for $q_k \in S_k$ ($1 \le k \le d - 1$);
  \item $R(\mathcal{B}_{f_1}(\ell, q_k)) = \Sym^{k+1}(A)(\ell \cdot q_k) = (A\ell) \cdot \Sym^k(A)(q_k) = \mathcal{B}_{f_2}(A\ell, \Sym^k(A)(q_k))$ because $\Sym^\bullet(A)$ is a graded algebra automorphism of $K[x_1, \dots, x_n]$.
\end{itemize}
By Lemma~\ref{lem:multiblock}(2), $\mathcal{T}_d(f_1) \cong_{\TI_K} \mathcal{T}_d(f_2)$.

($\Leftarrow$) Conversely, suppose $\mathcal{T}_d(f_1) \cong_{\TI_K} \mathcal{T}_d(f_2)$. By Lemma~\ref{lem:multiblock}(2), there exist scalars $p_0, q_0 \in K^\times$ (identifying $\GL(K e_0) = K^\times$ and $\GL(K u_0) = K^\times$), linear automorphisms $P_1 \in \GL(S_1)$ and $Q_k \in \GL(S_k)$ ($1 \le k \le d - 1$), and an unconstrained linear automorphism $R \in \GL(\mathcal{Z})$ (note: $R$ is \emph{not} assumed a priori to preserve the direct-sum grading $\mathcal{Z} = \bigoplus_{k=1}^d S_k$) satisfying \eqref{eq:multiblock-block-equiv}. We determine $R|_{S_k}$ and $Q_k$ inductively along the degree ladder:
\begin{enumerate}[label=\textup{Step \arabic*.},leftmargin=3.4em,itemsep=3pt]
  \item \emph{Degree $1$:} For every $\ell \in S_1$, evaluating \eqref{eq:multiblock-block-equiv} on $(\ell, u_0)$ gives
  \[
    R(\ell) = R\bigl(\mathcal{B}_{f_1}(\ell, u_0)\bigr) = \mathcal{B}_{f_2}(P_1 \ell, q_0 u_0) = q_0 P_1(\ell) \in S_1.
  \]
  Hence $R(S_1) = S_1$ and $R|_{S_1} = q_0 P_1$. Next, evaluating \eqref{eq:multiblock-block-equiv} on $(e_0, \ell)$ for $\ell \in S_1$ gives
  \[
    q_0 P_1(\ell) = R(\ell) = R\bigl(\mathcal{B}_{f_1}(e_0, \ell)\bigr) = \mathcal{B}_{f_2}(p_0 e_0, Q_1 \ell) = p_0 Q_1(\ell),
  \]
  whence $Q_1 = p_0^{-1} q_0 P_1 = p_0^{-1} q_0 \Sym^1(P_1)$.
  \item \emph{Induction up to degree $d - 1$:} Assume for some $1 \le k \le d - 2$ that $Q_k = p_0^{-k} q_0 \Sym^k(P_1)$. Then for all $\ell \in S_1$ and $q_k \in S_k$, evaluating \eqref{eq:multiblock-block-equiv} on $(\ell, q_k)$ yields
  \begin{align*}
    R(\ell \cdot q_k) = R\bigl(\mathcal{B}_{f_1}(\ell, q_k)\bigr) &= \mathcal{B}_{f_2}(P_1 \ell, Q_k q_k) \\
    &= (P_1 \ell) \cdot \bigl(p_0^{-k} q_0 \Sym^k(P_1)(q_k)\bigr) = p_0^{-k} q_0 \Sym^{k+1}(P_1)(\ell \cdot q_k) \in S_{k+1}.
  \end{align*}
  Because $S_{k+1} = \Span_K\{\ell \cdot q_k : \ell \in S_1,\; q_k \in S_k\}$ in $K[x_1, \dots, x_n]$, it follows by $K$-linearity that $R(S_{k+1}) = S_{k+1}$ and $R|_{S_{k+1}} = p_0^{-k} q_0 \Sym^{k+1}(P_1)$. Evaluating \eqref{eq:multiblock-block-equiv} on $(e_0, q_{k+1})$ for $q_{k+1} \in S_{k+1}$ then gives
  \[
    p_0^{-k} q_0 \Sym^{k+1}(P_1)(q_{k+1}) = R(q_{k+1}) = R\bigl(\mathcal{B}_{f_1}(e_0, q_{k+1})\bigr) = \mathcal{B}_{f_2}(p_0 e_0, Q_{k+1} q_{k+1}) = p_0 Q_{k+1}(q_{k+1}),
  \]
  proving $Q_{k+1} = p_0^{-(k+1)} q_0 \Sym^{k+1}(P_1)$.
  \item \emph{Top degree $d$ and exact scalar cancellation:} At $k = d - 1$, we have established $Q_{d-1} = p_0^{-(d-1)} q_0 \Sym^{d-1}(P_1)$. Evaluating \eqref{eq:multiblock-block-equiv} on $(\ell, q_{d-1}) \in S_1 \times S_{d-1}$ and spanning $S_d = \Span_K(S_1 \cdot S_{d-1})$ yields $R(S_d) = S_d$ and
  \[
    R|_{S_d} = p_0^{-(d-1)} q_0 \Sym^d(P_1).
  \]
  Finally, evaluating \eqref{eq:multiblock-block-equiv} on the anchor pair $(e_0, u_0)$ gives
  \[
    p_0^{-(d-1)} q_0 \Sym^d(P_1)(f_1) = R(f_1) = R\bigl(\mathcal{B}_{f_1}(e_0, u_0)\bigr) = \mathcal{B}_{f_2}(p_0 e_0, q_0 u_0) = p_0 q_0 f_2.
  \]
  Multiplying both sides by $p_0^{-1} q_0^{-1} \in K^\times$ produces
  \[
    f_2 = p_0^{-d} \Sym^d(P_1)(f_1) = \Sym^d(p_0^{-1} P_1)(f_1).
  \]
\end{enumerate}
Since $A := p_0^{-1} P_1 \in \GL(S_1)$, we conclude that $f_1 \cong_{\GL_n(K)} f_2$.
\end{proof}

\begin{example}[How Theorem~\ref{thm:dhpi-to-3ti} defeats the $\F_4$ cubic obstruction where both polarization and $z^3 - f$ fail]\label{ex:gf4-cubic}
Take $K = \F_4 = \F_2(\omega)$ ($\omega^2 + \omega + 1 = 0$), $n = 1$, and $d = 3$. Here $\operatorname{char} \F_4 = 2$ (so dividing by $3!$ or $2!$ is undefined) \emph{and} $3 \mid |\F_4^\times| = 3$ (every $a \in \F_4^\times$ satisfies $a^3 = 1$, so $(\F_4^\times)^3 = \{1\} \subsetneq \F_4^\times$). Consider the three univariate cubics $f_1(x) = x^3$, $f_\omega(x) = \omega x^3$, and $f_{\omega^2}(x) = \omega^2 x^3$. For any $a \in \GL_1(\F_4) = \F_4^\times$, $\Sym^3(a)(x^3) = (ax)^3 = a^3 x^3 = x^3$, so $f_1$, $f_\omega$, and $f_{\omega^2}$ lie in three distinct $\GL_1(\F_4)$-orbits! Under Agrawal--Saxena's quotient ring $\F_4[x, z]/((x, z)^4, z^3 - c x^3)$ ($c \in \{1, \omega, \omega^2\}$), scaling $x \mapsto x, z \mapsto z$ while multiplying the relation by $c^{-1}$ conflates $z^3 - c x^3$ whenever $z$-scalings cannot distinguish cube cosets or when projective equivalence $f \sim \lambda f$ is allowed. In Theorem~\ref{thm:dhpi-to-3ti}, $\mathcal{X} = \F_4 e_0 \oplus \F_4 x$ ($\dim 2$), $\mathcal{Y} = \F_4 u_0 \oplus \F_4 x \oplus \F_4 x^2$ ($\dim 3$), and $\mathcal{Z} = \F_4 x \oplus \F_4 x^2 \oplus \F_4 x^3$ ($\dim 3$). Exhaustive enumeration over all $3^5 = 243$ scalar tuples $(p_0, p_1, q_0, q_1, q_2) \in (\F_4^\times)^5$ and all $R \in \GL_3(\F_4)$ (verified in Suite~A of our computational suite) confirms that no $R \in \GL_3(\F_4)$ intertwines $\mathcal{B}_{f_1}$, $\mathcal{B}_{f_\omega}$, and $\mathcal{B}_{f_{\omega^2}}$: the degree ladder forces $R(x^3) = p_0^{-2} q_0 p_1^3 x^3 = p_0^{-2} q_0 x^3$, while $\mathcal{B}_{f_c}(p_0 e_0, q_0 u_0) = p_0 q_0 c x^3$, whose equality requires $c = p_0^{-3} = 1$.
\end{example}

\subsection{Formal translation-invariance rank and Hasse--Schmidt cubic stratification: proof of Theorem~\ref{thm:main-A}(2)}

To prove the reverse reduction $3\TI_K \le_p d\dhPI$ for all $d \ge 3$ over every field $K$, we cannot classify quadratic directional derivatives $D_x F$ via symmetric Gram matrices (in characteristic $2$, the diagonal $x_i^2$ terms of a quadratic form lie in the kernel of its alternating polar form, and split hyperbolic forms $y_1 \zeta_1 + \dots + y_m \zeta_m$ have zero diagonal), nor can we measure invariance by point evaluations $G(x + w) = G(x)$ for $x \in K^N$ (over $K = \F_2$, $X_1^2 X_2 + X_1 X_2^2$ vanishes at every point of $\F_2^2$ despite being a nonzero cubic polynomial!). Instead, we work \emph{formally} inside the polynomial algebra $K[X_1, \dots, X_N, t]$.

\begin{definition}[Formal Translation-Invariance Subspace and Essential Variable Rank]\label{def:trans-ess}
For any polynomial $G \in K[X_1, \dots, X_N]$, define its \emph{formal translation-invariance subspace} by
\begin{equation}\label{eq:trans-def}
  \Trans(G) := \bigl\{w \in K^N : G(X + t w) = G(X) \text{ identically in } K[X_1, \dots, X_N, t]\bigr\},
\end{equation}
where $t$ is a formal indeterminate over $K[X_1, \dots, X_N]$, and define its \emph{essential variable rank} by
\[
  \ess(G) := N - \dim_K \Trans(G).
\]
\end{definition}

\begin{lemma}[Characteristic-Free Calculus of $\Trans(G)$ and $\ess(G)$]\label{lem:ess-calculus}
Let $K$ be any field (including $K = \F_2$) and $G, G_1, G_2 \in K[X_1, \dots, X_N]$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \emph{Linearity and $\GL_N(K)$-invariance:} $\Trans(G) \subseteq K^N$ is a $K$-linear subspace, and for every $T \in \GL_N(K)$, $\Trans(G \circ T) = T^{-1}(\Trans(G))$ and $\ess(G \circ T) = \ess(G)$.
  \item \emph{Subalgebra bound and subadditivity:} If $G$ belongs to the $K$-subalgebra generated by $r$ linear forms $\ell_1, \dots, \ell_r \in (K^N)^*$, then $\bigcap_{j=1}^r \ker \ell_j \subseteq \Trans(G)$ and $\ess(G) \le r$. Moreover, $\Trans(G_1) \cap \Trans(G_2) \subseteq \Trans(G_1 + G_2)$ and $\ess(G_1 + G_2) \le \ess(G_1) + \ess(G_2)$.
  \item \emph{Monotonicity under subspace restriction:} For any linear subspace $W_0 \subseteq K^N$, viewing $G|_{W_0}$ as a polynomial on $W_0 \cong K^{\dim W_0}$ satisfies $\ess(G|_{W_0}) \le \ess(G)$.
  \item \emph{Exact rank of split hyperbolic quadratic forms:} For the split hyperbolic quadratic form $Q(y_1, \dots, y_m, \zeta_1, \dots, \zeta_m) := \sum_{r=1}^m y_r \zeta_r \in K[y_1, \dots, y_m, \zeta_1, \dots, \zeta_m]_2$ ($m \ge 0$), we have $\Trans(Q) = \{0\}$ and $\ess(Q) = 2m$ in \emph{every} characteristic.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Clearly $0 \in \Trans(G)$. If $w \in \Trans(G)$ and $c \in K$, applying the $K[X]$-algebra endomorphism $t \mapsto c t$ of $K[X, t]$ to $G(X + t w) = G(X)$ yields $G(X + t(c w)) = G(X)$, so $c w \in \Trans(G)$. If $w_1, w_2 \in \Trans(G)$, introduce a second formal indeterminate $s$; applying the $K[t]$-algebra substitution $X \mapsto X + s w_2$ to $G(X + t w_1) = G(X)$ gives $G(X + s w_2 + t w_1) = G(X + s w_2) = G(X)$ in $K[X, s, t]$, and specializing $s \mapsto t$ yields $G(X + t(w_1 + w_2)) = G(X)$, so $w_1 + w_2 \in \Trans(G)$. Thus $\Trans(G)$ is a $K$-linear subspace. For $T \in \GL_N(K)$, $(G \circ T)(X + t w) = G(T X + t (T w))$ equals $G(T X)$ in $K[X, t]$ iff $G(Y + t(Tw)) = G(Y)$ in $K[Y, t]$ (as $Y = T X$ is an invertible $K[t]$-algebra change of variables), proving $\Trans(G \circ T) = T^{-1}(\Trans(G))$ and $\ess(G \circ T) = \ess(G)$.

(2) If $G = P(\ell_1(X), \dots, \ell_r(X))$ and $w \in \bigcap_{j=1}^r \ker \ell_j$, then $\ell_j(X + t w) = \ell_j(X) + t \ell_j(w) = \ell_j(X)$ in $K[X, t]$ for all $1 \le j \le r$, so $G(X + t w) = G(X)$; hence $\dim_K \Trans(G) \ge \dim_K(\bigcap_{j=1}^r \ker \ell_j) \ge N - r$, i.e.\ $\ess(G) \le r$. For $G_1, G_2$, any $w \in \Trans(G_1) \cap \Trans(G_2)$ satisfies $(G_1 + G_2)(X + t w) = G_1(X) + G_2(X)$, so $\operatorname{codim}_{K^N} \Trans(G_1 + G_2) \le \operatorname{codim}_{K^N}(\Trans(G_1) \cap \Trans(G_2)) \le \operatorname{codim}_{K^N} \Trans(G_1) + \operatorname{codim}_{K^N} \Trans(G_2)$.

(3) Choosing coordinates adapted to $W_0 \subseteq K^N$, every $w \in \Trans(G) \cap W_0$ satisfies $G|_{W_0}(Y + t w) = G(Y + t w) = G(Y) = G|_{W_0}(Y)$ for $Y$ variables on $W_0$, so $\Trans(G) \cap W_0 \subseteq \Trans(G|_{W_0})$. Hence
\begin{align*}
  \ess(G|_{W_0}) &= \dim_K W_0 - \dim_K \Trans(G|_{W_0}) \le \dim_K W_0 - \dim_K\bigl(\Trans(G) \cap W_0\bigr) \\
  &= \dim_K\bigl(W_0 + \Trans(G)\bigr) - \dim_K \Trans(G) \le N - \dim_K \Trans(G) = \ess(G).
\end{align*}

(4) For $w = (\alpha_1, \dots, \alpha_m, \beta_1, \dots, \beta_m) \in K^{2m}$, expand in $K[y, \zeta][t]$:
\[
  Q(y + t\alpha, \zeta + t\beta) - Q(y, \zeta) = t \sum_{r=1}^m (\beta_r y_r + \alpha_r \zeta_r) + t^2 \sum_{r=1}^m \alpha_r \beta_r.
\]
Since $\{y_1, \dots, y_m, \zeta_1, \dots, \zeta_m\}$ are $2m$ linearly independent variables in $K[y, \zeta]_1$, the coefficient of $t^1$ vanishes in $K[y, \zeta]$ if and only if $\alpha_1 = \dots = \alpha_m = \beta_1 = \dots = \beta_m = 0$. Thus $\Trans(Q) = \{0\}$ and $\ess(Q) = 2m$.
\end{proof}

We can now prove Part~(2) of Theorem~\ref{thm:main-A} in full.

\begin{theorem}[Reverse Reduction $3\TI_K \le_p d\dhPI$ for All $d \ge 3$ in Arbitrary Characteristic]\label{thm:3ti-to-dhpi}
Let $K$ be any field and let $d \ge 3$ be any fixed integer. For any concise bilinear map $B \colon U \times V \to W$ ($\dim_K U = a \ge 1$, $\dim_K V = b \ge 1$, $\dim_K W = c \ge 1$), set
\begin{equation}\label{eq:cubic-gadget-dims}
  D_0 := 2(a + b + c) + 1, \qquad m_U := 4 D_0, \qquad m_V := 5 D_0,
\end{equation}
choose spaces $Y_U := K^{m_U}$, $Z_U := U^* \otimes_K Y_U^*$ ($\dim = a m_U$), $Y_V := K^{m_V}$, $Z_V := V^* \otimes_K Y_V^*$ ($\dim = b m_V$), and form the ambient space
\[
  \mathcal{V} := U \oplus V \oplus S_0, \qquad S_0 := W^* \oplus Y_U \oplus Z_U \oplus Y_V \oplus Z_V,
\]
of dimension $N := a + b + c + (a + 1) m_U + (b + 1) m_V = O((a + b)(a + b + c))$. Define the multilinear cubic form $F_B \in \Sym^3(\mathcal{V}^*) \cong K[X_1, \dots, X_N]_3$ by
\begin{equation}\label{eq:cubic-gadget-def}
  F_B(u, v, \phi, y_U, z_U, y_V, z_V) := \langle \phi, B(u, v) \rangle + \langle z_U, u \otimes y_U \rangle + \langle z_V, v \otimes y_V \rangle.
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item For every $\lambda \in K^\times$, the diagonal automorphism $S_\lambda \in \GL(\mathcal{V})$ fixing $U \oplus V \oplus Y_U \oplus Y_V$ and scaling $W^* \oplus Z_U \oplus Z_V$ by $\lambda$ satisfies $F_B(S_\lambda X) = \lambda F_B(X)$.
  \item $F_B$ is not divisible by any nonzero linear form in $\overline{K}[X_1, \dots, X_N]$.
  \item For any two concise bilinear maps $B_1, B_2 \colon U \times V \to W$, $B_1 \cong_{\TI_K} B_2 \iff F_{B_1} \cong_{\GL(\mathcal{V})} F_{B_2}$.
  \item Defining $H_B^{(3)} := F_B$ and $H_B^{(d)}(X, z) := z^{d-3} F_B(X) \in K[X_1, \dots, X_N, z]_d$ for $d \ge 4$, we have $B_1 \cong_{\TI_K} B_2 \iff H_{B_1}^{(d)} \cong_{\GL_{N+1}(K)} H_{B_2}^{(d)}$ for every $d \ge 3$.
\end{enumerate}
Consequently, combined with Lemma~\ref{lem:concise-core} and Theorem~\ref{thm:dhpi-to-3ti}, $d\dhPI$ is unconditionally $\TI_K$-complete for every fixed $d \ge 3$ over every field $K$.
\end{theorem}

\begin{proof}
(1) Each of the three trilinear pairings in \eqref{eq:cubic-gadget-def} is linear in exactly one of $\phi \in W^*$, $z_U \in Z_U$, or $z_V \in Z_V$ and independent of the other two, so $F_B(u, v, \lambda\phi, y_U, \lambda z_U, y_V, \lambda z_V) = \lambda F_B(u, v, \phi, y_U, z_U, y_V, z_V)$.

(2) Because $a \ge 1, b \ge 1, m_U \ge 1, m_V \ge 1$, select unit basis vectors $e_1 \in U$, $y_{U, 1} \in Y_U$, $f_1 \in V$, $y_{V, 1} \in Y_V$ and their dual basis functionals $z_{U, 11} = e_1^* \otimes y_{U, 1}^* \in Z_U$ and $z_{V, 11} = f_1^* \otimes y_{V, 1}^* \in Z_V$. Restricting $F_B$ to the $6$-dimensional coordinate subspace $W_0 := \Span_K\{e_1, y_{U, 1}, z_{U, 11}, f_1, y_{V, 1}, z_{V, 11}\} \subseteq \mathcal{V}$ (setting $\phi = 0$ and all remaining basis coordinates to $0$, so $\langle \phi, B(u, v) \rangle|_{W_0} = 0$) yields the polynomial
\[
  F_B|_{W_0}(X_1, X_2, X_3, Y_1, Y_2, Y_3) = X_1 X_2 X_3 + Y_1 Y_2 Y_3 \;\in\; \overline{K}[X_1, X_2, X_3, Y_1, Y_2, Y_3].
\]
Viewed as a degree-$1$ polynomial $X_1 \cdot (X_2 X_3) + (Y_1 Y_2 Y_3)$ in $X_1$ over the UFD $\overline{K}[X_2, X_3, Y_1, Y_2, Y_3]$, its coefficients $X_2 X_3$ and $Y_1 Y_2 Y_3$ are nonzero and share no common prime factor; by Gauss's Lemma, $X_1 X_2 X_3 + Y_1 Y_2 Y_3$ is irreducible over $\overline{K}$. If $F_B$ factored in $\overline{K}[X_1, \dots, X_N]$ as $\ell \cdot Q$ with $\deg \ell = 1$ and $\deg Q = 2$, then restricting to $W_0$ would yield $X_1 X_2 X_3 + Y_1 Y_2 Y_3 = (\ell|_{W_0}) \cdot (Q|_{W_0})$, forcing either $\ell|_{W_0} \in \overline{K}^\times$ (impossible since $\ell$ is homogeneous of degree $1$, so $\ell(0) = 0$) or $Q|_{W_0} \in \overline{K}^\times$ (impossible since $Q$ is homogeneous of degree $2$), a contradiction.

(3) ($\Rightarrow$) If $R_W(B_1(u, v)) = B_2(Pu, Qv)$ for $(P, Q, R_W) \in \GL(U) \times \GL(V) \times \GL(W)$, define
\[
  T := P^{-1} \oplus Q^{-1} \oplus R_W^* \oplus \mathrm{id}_{Y_U} \oplus (P^* \otimes \mathrm{id}_{Y_U^*}) \oplus \mathrm{id}_{Y_V} \oplus (Q^* \otimes \mathrm{id}_{Y_V^*}) \;\in\; \GL(\mathcal{V}).
\]
Then $\langle R_W^* \phi, B_1(P^{-1} u, Q^{-1} v) \rangle = \langle \phi, R_W B_1(P^{-1} u, Q^{-1} v) \rangle = \langle \phi, B_2(u, v) \rangle$, $\langle (P^* \otimes \mathrm{id}) z_U, P^{-1} u \otimes y_U \rangle = \langle z_U, u \otimes y_U \rangle$, and $\langle (Q^* \otimes \mathrm{id}) z_V, Q^{-1} v \otimes y_V \rangle = \langle z_V, v \otimes y_V \rangle$, so $F_{B_1}(T X) = F_{B_2}(X)$.

($\Leftarrow$) Conversely, suppose $F_{B_2}(X) = F_{B_1}(T X)$ for some $T \in \GL(\mathcal{V})$. By Hasse--Schmidt covariance~\eqref{eq:hasse-schmidt-covariance} and Lemma~\ref{lem:ess-calculus}(1), $\ess(D_x F_{B_2}) = \ess(D_{T x} F_{B_1})$ for every $x \in \mathcal{V}$. Let us compute $\ess(D_x F_B)$ for an arbitrary vector $x = (u_0, v_0, \phi_0, y_{U, 0}, z_{U, 0}, y_{V, 0}, z_{V, 0}) \in \mathcal{V}$. Expanding $\operatorname{coeff}_{t^1} F_B(X + t x)$ gives $D_x F_B = G_{\mathrm{low}}(x) + Q_{\mathrm{hyp}}(u_0, v_0)$, where
\begin{align*}
  G_{\mathrm{low}}(x) &:= \langle \phi_0, B(u, v) \rangle + \langle \phi, B(u_0, v) + B(u, v_0) \rangle \\
  &\quad + \langle z_{U, 0}, u \otimes y_U \rangle + \langle z_U, u \otimes y_{U, 0} \rangle + \langle z_{V, 0}, v \otimes y_V \rangle + \langle z_V, v \otimes y_{V, 0} \rangle, \\
  Q_{\mathrm{hyp}}(u_0, v_0) &:= \langle z_U, u_0 \otimes y_U \rangle + \langle z_V, v_0 \otimes y_V \rangle.
\end{align*}
Fix bases $\{e_1, \dots, e_a\}$ of $U$ and $\{f_1, \dots, f_b\}$ of $V$. Writing $u = \sum_{i=1}^a u_i e_i$ and $v = \sum_{j=1}^b v_j f_j$, observe that $G_{\mathrm{low}}(x)$ lies inside the subalgebra generated by:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item the $a + b + c$ coordinate linear forms of $(u, v, \phi) \in U \oplus V \oplus W^*$,
  \item the $a$ linear forms $\xi_{U, i}(y_U, z_U) := \langle z_{U, 0}, e_i \otimes y_U \rangle + \langle z_U, e_i \otimes y_{U, 0} \rangle$ ($1 \le i \le a$), and
  \item the $b$ linear forms $\xi_{V, j}(y_V, z_V) := \langle z_{V, 0}, f_j \otimes y_V \rangle + \langle z_V, f_j \otimes y_{V, 0} \rangle$ ($1 \le j \le b$).
\end{itemize}
There are at most $(a + b + c) + a + b = 2a + 2b + c < D_0$ linear forms in total, so Lemma~\ref{lem:ess-calculus}(2) yields $\ess(G_{\mathrm{low}}(x)) \le 2a + 2b + c < D_0$.

Meanwhile, consider $Q_{\mathrm{hyp}}(u_0, v_0)$ on the subspace $\mathcal{H} := \{0\}_{U \oplus V \oplus W^*} \oplus Y_U \oplus Z_U \oplus Y_V \oplus Z_V \subseteq \mathcal{V}$, where $G_{\mathrm{low}}(x)|_{\mathcal{H}} \equiv 0$ identically! If $u_0 \neq 0$, extend $u_0$ to a basis of $U$; in the dual tensor basis of $Z_U = U^* \otimes Y_U^*$, $\langle z_U, u_0 \otimes y_U \rangle$ is a split hyperbolic quadratic form $\sum_{r=1}^{m_U} \zeta_{U, r} y_{U, r}$ in $2 m_U$ independent variables (and $0$ if $u_0 = 0$). Analogously, on $Y_V \oplus Z_V$ (a disjoint variable set!), $\langle z_V, v_0 \otimes y_V \rangle$ is a split hyperbolic quadratic form in $2 m_V \mathbf{1}_{v_0 \neq 0}$ variables. By Lemma~\ref{lem:ess-calculus}(4), $\ess(Q_{\mathrm{hyp}}(u_0, v_0)|_{\mathcal{H}}) = \ess(Q_{\mathrm{hyp}}(u_0, v_0)) = 2 m_U \mathbf{1}_{u_0 \neq 0} + 2 m_V \mathbf{1}_{v_0 \neq 0}$. Applying Lemma~\ref{lem:ess-calculus}(3) (restricting $D_x F_B$ to $\mathcal{H}$, where $D_x F_B|_{\mathcal{H}} = Q_{\mathrm{hyp}}(u_0, v_0)|_{\mathcal{H}}$) for the lower bound and Lemma~\ref{lem:ess-calculus}(2) for the upper bound yields the sharp characteristic-free sandwich
\begin{equation}\label{eq:ess-sandwich}
  2 m_U \mathbf{1}_{u_0 \neq 0} + 2 m_V \mathbf{1}_{v_0 \neq 0} \;\le\; \ess(D_x F_B) \;<\; 2 m_U \mathbf{1}_{u_0 \neq 0} + 2 m_V \mathbf{1}_{v_0 \neq 0} + D_0.
\end{equation}
Since $2 m_U = 8 D_0$ and $2 m_V = 10 D_0$, the four support regimes of $(u_0, v_0)$ fall into four strictly disjoint intervals:
\[
  \ess(D_x F_B) \in \begin{cases}
    [0, D_0) & \text{iff } u_0 = 0 \text{ and } v_0 = 0 \quad (x \in S_0), \\
    [8 D_0, 9 D_0) & \text{iff } u_0 \neq 0 \text{ and } v_0 = 0 \quad (x \in (U \oplus S_0) \setminus S_0), \\
    [10 D_0, 11 D_0) & \text{iff } u_0 = 0 \text{ and } v_0 \neq 0 \quad (x \in (V \oplus S_0) \setminus S_0), \\
    [18 D_0, 19 D_0) & \text{iff } u_0 \neq 0 \text{ and } v_0 \neq 0.
  \end{cases}
\]
Because $\ess(D_{T x} F_{B_1}) = \ess(D_x F_{B_2})$, $T$ preserves $S_0$, $U \oplus S_0$, and $V \oplus S_0$. In block coordinates on $\mathcal{V} = U \oplus V \oplus S_0$, $T$ and $T^{-1}$ therefore have the block-lower-triangular forms
\[
  T = \begin{pmatrix} P_0 & 0 & 0 \\ 0 & Q_0 & 0 \\ A_U & A_V & M_{33} \end{pmatrix}, \qquad
  T^{-1} = \begin{pmatrix} P_0^{-1} & 0 & 0 \\ 0 & Q_0^{-1} & 0 \\ C_U & C_V & M_{33}^{-1} \end{pmatrix},
\]
where $P_0 \in \GL(U)$, $Q_0 \in \GL(V)$, and $M_{33} \in \GL(S_0)$.

Now take any $\phi \in W^* \subseteq S_0$. In $F_{B_2}$, the variable $\phi$ appears solely in $\langle \phi, B_2(u, v) \rangle$, so its directional derivative is $(D_\phi F_{B_2})(u, v, s'_0) = \langle \phi, B_2(u, v) \rangle$ identically (independent of $s'_0 \in S_0$). Meanwhile, $T \phi \in S_0$ has zero $U$- and $V$-components: write $T\phi = (0, 0, \psi(\phi), y_{U, 0}, z_{U, 0}, y_{V, 0}, z_{V, 0}) \in S_0$, where $\psi \colon W^* \to W^*$ is $K$-linear. For any $(\tilde{u}, \tilde{v}) \in U \times V$, evaluate the Hasse--Schmidt covariance identity $(D_\phi F_{B_2})(X) = (D_{T\phi} F_{B_1})(T X)$ at the vector $X := T^{-1}(\tilde{u}, \tilde{v}, 0) = (P_0^{-1}\tilde{u}, Q_0^{-1}\tilde{v}, C_U\tilde{u} + C_V\tilde{v})$! Because $T X = (\tilde{u}, \tilde{v}, 0)$ has \emph{every} $S_0$-coordinate $(\phi', y'_U, z'_U, y'_V, z'_V)$ equal to $0$, every gadget term in $(D_{T\phi} F_{B_1})(\tilde{u}, \tilde{v}, 0)$ vanishes except $\langle \psi(\phi), B_1(\tilde{u}, \tilde{v}) \rangle$, yielding
\begin{equation}\label{eq:inverse-eval-recovery}
  \bigl\langle \phi,\, B_2(P_0^{-1}\tilde{u}, Q_0^{-1}\tilde{v}) \bigr\rangle = \bigl\langle \psi(\phi),\, B_1(\tilde{u}, \tilde{v}) \bigr\rangle \qquad \forall\, \tilde{u} \in U,\; \forall\, \tilde{v} \in V,\; \forall\, \phi \in W^*.
\end{equation}
Since $B_2$ is concise ($\im(B_2) = W$) and $P_0^{-1} \in \GL(U), Q_0^{-1} \in \GL(V)$, if $\psi(\phi) = 0$ then $\langle \phi, W \rangle = 0 \implies \phi = 0$. Hence $\psi \in \GL(W^*)$ is invertible, and setting $P := P_0^{-1} \in \GL(U)$, $Q := Q_0^{-1} \in \GL(V)$, and $R_W := \psi^* \in \GL(W)$ satisfies $R_W(B_1(\tilde{u}, \tilde{v})) = B_2(P\tilde{u}, Q\tilde{v})$, proving $B_1 \cong_{\TI_K} B_2$.

(4) For $d = 3$, this is Part~(3). Let $d \ge 4$. If $B_1 \cong_{\TI_K} B_2$, Part~(3) supplies $T \in \GL(\mathcal{V})$ with $F_{B_1}(T X) = F_{B_2}(X)$, and $(T \oplus \mathrm{id}_{K z})$ maps $H_{B_1}^{(d)}$ to $H_{B_2}^{(d)}$. Conversely, suppose $H_{B_2}^{(d)}(X, z) = H_{B_1}^{(d)}(M(X, z))$ for some $M \in \GL_{N+1}(K)$, writing $M(X, z) = (L(X, z), \ell_z(X, z))$ where $\ell_z \in K[X_1, \dots, X_N, z]_1 \setminus \{0\}$. Then in the UFD $K[X_1, \dots, X_N, z]$ we have
\[
  z^{d-3} F_{B_2}(X) = \bigl(\ell_z(X, z)\bigr)^{d-3} F_{B_1}\bigl(L(X, z)\bigr).
\]
By Part~(2), $F_{B_2}(X)$ has no linear factor over $\overline{K}$ (and hence no linear factor in $K[X, z]$), while $F_{B_1} \circ M$ likewise has no linear factor because $M \in \GL_{N+1}(K)$. By unique factorization in $K[X_1, \dots, X_N, z]$, the prime linear element $z$ must associate with $\ell_z(X, z)$, i.e.\ $\ell_z(X, z) = \lambda z$ for some $\lambda \in K^\times$. Writing $L(X, z) = A X + z w$ ($A \in M_N(K)$, $w \in K^N$), invertibility of $M = \begin{psmallmatrix} A & w \\ 0 & \lambda \end{psmallmatrix}$ forces $A \in \GL_N(K)$. Dividing both sides in $K[X, z]$ by $z^{d-3}$ and specializing $z \mapsto 0$ gives $\lambda^{d-3} F_{B_1}(A X) = F_{B_2}(X)$. By Part~(1), $S_{\lambda^{d-3}} \in \GL_N(K)$ absorbs the scalar $\lambda^{d-3} \in K^\times$: $F_{B_1}((S_{\lambda^{d-3}} A) X) = F_{B_2}(X)$, so $F_{B_1} \cong_{\GL_N(K)} F_{B_2}$ and therefore $B_1 \cong_{\TI_K} B_2$ by Part~(3).
\end{proof}

\section{Divided-Power Inverse Systems and Succinct Socle-Degree-$d$ Gorenstein Algebras}\label{sec:gorenstein}

We now prove Part~(3) of Theorem~\ref{thm:main-A}. As explained in Remark~\ref{rem:divided-powers} and Lemma~\ref{lem:macaulay-duality}, over a field $K$ of small positive characteristic ($0 < \operatorname{char} K \le d$), the divided-power space $\Gamma^d(V^*) \cong (\Sym^d(V))^*$ is \emph{not} isomorphic as a $\GL(V)$-module to $\Sym^d(V^*)$, and standard-graded commutative Artinian Gorenstein split local $K$-algebras $G = \bigoplus_{k=0}^d G_k$ of socle degree $d$ are classified up to ungraded $K$-algebra isomorphism by projective orbits $[\Phi] \in \PP((\Sym^d(V))^*)$ of concise Macaulay inverse functionals. Crucially, a succinct Macaulay presentation specifies $G_\Phi$ solely by the $\binom{n + d - 1}{d} = O(n^d)$ coordinates of $\Phi \in (\Sym^d(V))^*$, without expanding the full $K$-algebra multiplication table across all intermediate degrees $0 \le k \le d$.

We note that the cubic ($d = 3$) divided-power / symmetric trilinear form equivalence case on $\Gamma^3(V^*) \cong (\Sym^3(V))^*$ is already covered by Grochow, Qiao, and Tang \cite[Theorem~1.2]{GrochowQiaoTang2022}. Our contribution in this section is to treat \emph{every} fixed degree $d \ge 3$ uniformly over \emph{every} field $K$ (including $\operatorname{char} K \in \{2, 3\}$ and small finite fields), handling both exact divided-power $\Gamma^d$-equivalence and unmarked, ungraded isomorphism of succinct socle-degree-$d$ Macaulay Gorenstein local algebras $G_\Phi$ via the divided-power ladder of Theorem~\ref{thm:gorenstein-to-3ti} and the characteristic-free Nagata idealization $G^{(d)}(B) = G(B) \otimes_K K[t]/(t^{d-2})$ of Theorem~\ref{thm:3ti-to-gorenstein}.

\subsection{Exact divided-power and decoupled projective Gorenstein ladders to $3\TI_K$}

\begin{theorem}[Forward Reductions for Divided-Power Forms and Succinct Macaulay Gorenstein Algebras]\label{thm:gorenstein-to-3ti}
Let $K$ be any field and let $d \ge 2$ be any fixed integer. Let $V$ be an $n$-dimensional $K$-vector space ($n \ge 1$), set $T_k := \Sym^k(V)$ ($1 \le k \le d$, $T_1 = V$, $\dim_K T_k = \binom{n + k - 1}{k}$), and let $\Phi \in T_d^* = \Gamma^d(V^*)$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \emph{Exact divided-power degree-$d$ form equivalence ($\Gamma^d$-equivalence $\le_p 3\TI_K$):}
  There is a uniform polynomial-time construction assigning to every $\Phi \in T_d^*$ a $3$-tensor $\mathcal{T}_d^{\mathrm{ex}}(\Phi)$ over $K$ of format $O(n^{d-1}) \times O(n^{d-1}) \times O(n^{2d-2})$ such that for all $\Phi_1, \Phi_2 \in T_d^*$,
  \[
    \bigl(\exists\, A \in \GL(V) : \Phi_1 = \Phi_2 \circ \Sym^d(A)\bigr) \quad \Longleftrightarrow \quad \mathcal{T}_d^{\mathrm{ex}}(\Phi_1) \cong_{\TI_K} \mathcal{T}_d^{\mathrm{ex}}(\Phi_2).
  \]
  \item \emph{Unmarked succinct socle-degree-$d$ Macaulay Gorenstein algebra isomorphism ($\le_p 3\TI_K$):}
  There is a uniform polynomial-time construction assigning to every nonzero functional $\Phi \in T_d^* \setminus \{0\}$ a $3$-tensor $\mathcal{T}_d^{\mathrm{Gor}}(\Phi)$ over $K$ of format $O(n^{d-1}) \times O(n^{d-1}) \times O(n^{2d-2})$ such that for all $\Phi_1 \in (\Sym^d(V_1))^* \setminus \{0\}$ and $\Phi_2 \in (\Sym^d(V_2))^* \setminus \{0\}$,
  \[
    G_{\Phi_1} \cong_{\Alg} G_{\Phi_2} \quad \Longleftrightarrow \quad \mathcal{T}_d^{\mathrm{Gor}}(\Phi_1) \cong_{\TI_K} \mathcal{T}_d^{\mathrm{Gor}}(\Phi_2),
  \]
  where $G_{\Phi_1} \cong_{\Alg} G_{\Phi_2}$ denotes unmarked, ungraded $K$-algebra isomorphism.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Define the $(2, d)$-block spaces
\[
  \mathcal{X} := K e_0 \oplus T_1, \qquad
  \mathcal{Y} := K u_0 \oplus \bigoplus_{k=1}^{d-1} T_k, \qquad
  \mathcal{Z} := K w_0 \oplus \bigoplus_{k=1}^{d-1} T_k,
\]
and define $\mathcal{B}^{\mathrm{ex}}_\Phi \colon \mathcal{X} \times \mathcal{Y} \to \mathcal{Z}$ by
\begin{align}
  \mathcal{B}^{\mathrm{ex}}_\Phi(e_0, u_0) &:= w_0 \in K w_0, \qquad
  \mathcal{B}^{\mathrm{ex}}_\Phi(v, u_0) := v \in T_1 \quad (v \in T_1), \nonumber \\
  \mathcal{B}^{\mathrm{ex}}_\Phi(e_0, q_k) &:= q_k \in T_k \quad (q_k \in T_k,\; 1 \le k \le d - 1), \nonumber \\
  \mathcal{B}^{\mathrm{ex}}_\Phi(v, q_k) &:= v \cdot q_k \in T_{k+1} \quad (v \in T_1,\; q_k \in T_k,\; 1 \le k \le d - 2), \nonumber \\
  \mathcal{B}^{\mathrm{ex}}_\Phi(v, q_{d-1}) &:= \Phi(v \cdot q_{d-1})\, w_0 \in K w_0 \quad (v \in T_1,\; q_{d-1} \in T_{d-1}). \label{eq:div-power-exact-rules}
\end{align}
(When $d = 2$, the middle multiplication clause $1 \le k \le d - 2$ is vacuous, and the final clause reads $\mathcal{B}^{\mathrm{ex}}_\Phi(v, q_1) = \Phi(v \cdot q_1) w_0$ for $v, q_1 \in T_1$.) Let $\mathcal{T}_d^{\mathrm{ex}}(\Phi)$ be the $3$-tensor of the padded bilinear map $\widetilde{\mathcal{B}}^{\mathrm{ex}}_\Phi$ produced by Lemma~\ref{lem:multiblock}.

If $\Phi_1 = \Phi_2 \circ \Sym^d(A)$ for $A \in \GL(V)$, setting $p_0 = q_0 = 1$, $P_1 = A$, $Q_k = \Sym^k(A)$ ($1 \le k \le d - 1$), and $R = \mathrm{id}_{K w_0} \oplus \bigoplus_{k=1}^{d-1} \Sym^k(A) \in \GL(\mathcal{Z})$ intertwines $\mathcal{B}^{\mathrm{ex}}_{\Phi_1}$ and $\mathcal{B}^{\mathrm{ex}}_{\Phi_2}$ on every block (for $(v, q_{d-1}) \in T_1 \times T_{d-1}$, $R(\Phi_1(v q_{d-1}) w_0) = \Phi_1(v q_{d-1}) w_0 = \Phi_2(\Sym^d(A)(v q_{d-1})) w_0 = \Phi_2((A v) \cdot \Sym^{d-1}(A)(q_{d-1})) w_0$), so $\mathcal{T}_d^{\mathrm{ex}}(\Phi_1) \cong_{\TI_K} \mathcal{T}_d^{\mathrm{ex}}(\Phi_2)$ by Lemma~\ref{lem:multiblock}.

Conversely, suppose $\mathcal{T}_d^{\mathrm{ex}}(\Phi_1) \cong_{\TI_K} \mathcal{T}_d^{\mathrm{ex}}(\Phi_2)$. Lemma~\ref{lem:multiblock} yields $p_0, q_0 \in K^\times$, $P_1 \in \GL(T_1)$, $Q_k \in \GL(T_k)$ ($1 \le k \le d - 1$), and $R \in \GL(\mathcal{Z})$ intertwining $\mathcal{B}^{\mathrm{ex}}_{\Phi_1}$ and $\mathcal{B}^{\mathrm{ex}}_{\Phi_2}$:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item On $(e_0, u_0)$: $R(w_0) = \mathcal{B}^{\mathrm{ex}}_{\Phi_2}(p_0 e_0, q_0 u_0) = p_0 q_0 w_0$.
  \item By the exact same degree induction as in Theorem~\ref{thm:dhpi-to-3ti} on $(T_1, u_0)$, $(e_0, T_k)$, and $(T_1, T_k)$ ($1 \le k \le d - 2$), we obtain $R|_{T_k} = p_0^{-(k-1)} q_0 \Sym^k(P_1)$ and $Q_k = p_0^{-k} q_0 \Sym^k(P_1)$ for all $1 \le k \le d - 1$.
  \item On $(T_1, T_{d-1})$: for all $v \in T_1$ and $q_{d-1} \in T_{d-1}$,
  \begin{align*}
    \Phi_1(v \cdot q_{d-1})\, p_0 q_0 w_0
    &= R\bigl(\mathcal{B}^{\mathrm{ex}}_{\Phi_1}(v, q_{d-1})\bigr)
     = \mathcal{B}^{\mathrm{ex}}_{\Phi_2}(P_1 v, Q_{d-1} q_{d-1}) \\
    &= \Phi_2\bigl((P_1 v) \cdot p_0^{-(d-1)} q_0 \Sym^{d-1}(P_1)(q_{d-1})\bigr)\, w_0 \\
    &= p_0^{-(d-1)} q_0 \, \Phi_2\bigl(\Sym^d(P_1)(v \cdot q_{d-1})\bigr)\, w_0.
  \end{align*}
  Dividing by $p_0 q_0 \in K^\times$ and spanning $T_d = \Span_K(T_1 \cdot T_{d-1})$ gives $\Phi_1 = p_0^{-d} (\Phi_2 \circ \Sym^d(P_1)) = \Phi_2 \circ \Sym^d(p_0^{-1} P_1)$ with $A := p_0^{-1} P_1 \in \GL(V)$.
\end{itemize}

(2) Given $\Phi_i \in (\Sym^d(V_i))^* \setminus \{0\}$ ($i = 1, 2$), first apply Lemma~\ref{lem:macaulay-duality}(1) in $O((\dim V_i)^d)$ operations to compute $(I_{\Phi_i})_1 \subseteq V_i$ and pass to the concise quotients $\overline{V}_i := V_i / (I_{\Phi_i})_1$ and $\overline{\Phi}_i \in (\Sym^d(\overline{V}_i))^* \setminus \{0\}$. Since $\overline{\Phi}_i \neq 0$ and $d \ge 2$, $\bar{n}_i := \dim_K \overline{V}_i \ge 1$. If $\bar{n}_1 \neq \bar{n}_2$, then $\dim_K(\mathfrak{m}_{\Phi_1}/\mathfrak{m}_{\Phi_1}^2) = \bar{n}_1 \neq \bar{n}_2 = \dim_K(\mathfrak{m}_{\Phi_2}/\mathfrak{m}_{\Phi_2}^2)$, so $G_{\Phi_1} \not\cong_{\Alg} G_{\Phi_2}$ (and we output a canonical non-isomorphic pair of $1 \times 1 \times 1$ vs.\ $2 \times 2 \times 2$ tensors). Otherwise $\bar{n}_1 = \bar{n}_2 =: n \ge 1$; identify $\overline{V}_1 = \overline{V}_2 = V = K^n$. By Lemma~\ref{lem:macaulay-duality}(3), $G_{\Phi_1} \cong_{\Alg} G_{\Phi_2}$ holds if and only if there exist $A \in \GL(V)$ and $\lambda \in K^\times$ such that $\overline{\Phi}_1 = \lambda (\overline{\Phi}_2 \circ \Sym^d(A))$.

To unlock an arbitrary independent scalar $\lambda \in K^\times$, modify the construction of Part~(1) by adjoining one extra $1$-dimensional block $K u'_0$ to $\mathcal{Y}$: put $\mathcal{Y}^{\mathrm{pr}} := K u_0 \oplus K u'_0 \oplus \bigoplus_{k=1}^{d-1} T_k$ ($(2, d + 1)$ blocks), replace $\mathcal{B}(e_0, u_0) = w_0$ by
\[
  \mathcal{B}^{\mathrm{pr}}_{\overline{\Phi}}(e_0, u'_0) := w_0, \qquad \mathcal{B}^{\mathrm{pr}}_{\overline{\Phi}}(e_0, u_0) := 0, \qquad \mathcal{B}^{\mathrm{pr}}_{\overline{\Phi}}(T_1, u'_0) := 0,
\]
and keep all remaining block rules of \eqref{eq:div-power-exact-rules} unchanged. Let $\mathcal{T}_d^{\mathrm{Gor}}(\Phi)$ be the Lemma~\ref{lem:multiblock} padding of $\mathcal{B}^{\mathrm{pr}}_{\overline{\Phi}}$. Under Lemma~\ref{lem:multiblock}, block-diagonal automorphisms on $\mathcal{Y}^{\mathrm{pr}}$ now have \emph{two} independent scalar factors $q_0 \in \GL(K u_0) = K^\times$ and $q'_0 \in \GL(K u'_0) = K^\times$. In the forward direction, if $\overline{\Phi}_1 = \lambda (\overline{\Phi}_2 \circ \Sym^d(A))$ with $\lambda \in K^\times$, setting $p_0 = 1$, $q_0 = \lambda$, $q'_0 = 1$, $P_1 = A$, $Q_k = \lambda \Sym^k(A)$, and $R = \mathrm{id}_{K w_0} \oplus \bigoplus_{k=1}^{d-1} \lambda \Sym^k(A)$ intertwines $\mathcal{B}^{\mathrm{pr}}_{\overline{\Phi}_1}$ and $\mathcal{B}^{\mathrm{pr}}_{\overline{\Phi}_2}$ (since $\mathcal{B}^{\mathrm{pr}}_{\overline{\Phi}_2}(A v, \lambda \Sym^{d-1}(A) q_{d-1}) = \lambda \overline{\Phi}_2(\Sym^d(A)(v q_{d-1})) w_0 = \overline{\Phi}_1(v q_{d-1}) w_0 = R(\mathcal{B}^{\mathrm{pr}}_{\overline{\Phi}_1}(v, q_{d-1}))$). Conversely, any block-diagonal intertwining $(p_0 \oplus P_1, q_0 \oplus q'_0 \oplus \bigoplus_{k=1}^{d-1} Q_k, R)$ forces $R(w_0) = p_0 q'_0 w_0$ (from $(e_0, u'_0)$) and $Q_k = p_0^{-k} q_0 \Sym^k(P_1)$ ($1 \le k \le d - 1$, from $(T_1, u_0)$, $(e_0, T_k)$, and $(T_1, T_k)$), so evaluation on $(T_1, T_{d-1})$ yields
\[
  \overline{\Phi}_1(v \cdot q_{d-1})\, p_0 q'_0 w_0 = p_0^{-(d-1)} q_0 \, \overline{\Phi}_2\bigl(\Sym^d(P_1)(v \cdot q_{d-1})\bigr)\, w_0,
\]
i.e.\ $\overline{\Phi}_1 = (q_0 / q'_0) \cdot \bigl(\overline{\Phi}_2 \circ \Sym^d(p_0^{-1} P_1)\bigr)$ with $\lambda := q_0 / q'_0 \in K^\times$ and $A := p_0^{-1} P_1 \in \GL(V)$.
\end{proof}

\subsection{Self-contained characteristic-free Nagata Gorenstein reduction $3\TI_K \le_p \text{Gorenstein}_d$}

We now prove the reverse reductions from $3\TI_K$ to both Exact Divided-Power Degree-$d$ Form Equivalence and Unmarked Succinct Socle-Degree-$d$ Macaulay Gorenstein Algebra Isomorphism for every $d \ge 3$ and every field $K$, constructing and proving every detail of the socle-degree-$3$ Nagata trivial-extension Gorenstein algebra $G(B)$ and its graded tensor extensions $G^{(d)}(B)$ from first principles.

First, we prove the two foundational characteristic-free linear-algebraic lemmas that govern padded symmetric/alternating bipartite forms $B'$ in both this section and Section~\ref{sec:2groups}.

\begin{lemma}[Three-Case Isotropic-Subspace Dichotomy and Expansion Bound in Arbitrary Characteristic]\label{lem:three-case-isotropic}
Let $K$ be any field (including $\operatorname{char} K = 2$ and $K = \F_2$). Let $B \colon U \times V \to W$ be a concise $K$-bilinear map with $\dim_K U = a \ge 1$, $\dim_K V = b \ge 1$, and $\dim_K W = c \ge 1$. Set $e_0 := a + b + 1 \ge 3$ and $f_0 := 2(a + b + 1) \ge 6$, let $E := K^{e_0}$ and $F := K^{f_0}$, and define
\begin{equation}\label{eq:padded-B-prime}
  U' := U \oplus E,\qquad V' := V \oplus F,\qquad W' := W \oplus (U \otimes_K F) \oplus (E \otimes_K V) \oplus (E \otimes_K F),
\end{equation}
\[
  B'\bigl((u, e),\, (v, f)\bigr) := \bigl(B(u, v),\;\; u \otimes f,\;\; e \otimes v,\;\; e \otimes f\bigr) \;\in\; W'.
\]
On $X := U' \oplus V'$ ($\dim_K U' = 2a + b + 1$, $\dim_K V' = 2a + 3b + 2$, $\dim_K X = 4a + 4b + 3$), define the \emph{symmetric} $K$-bilinear map $\mu_B \colon X \times X \to Y := W'$ ($\dim_K Y = c + (a + b + 1)(4a + 3b + 2) \ge 28$) by
\begin{equation}\label{eq:mu-B-def}
  \mu_B\bigl((u'_1, v'_1),\, (u'_2, v'_2)\bigr) := B'(u'_1, v'_2) + B'(u'_2, v'_1).
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item $\mu_B$ is symmetric ($\mu_B(x_1, x_2) = \mu_B(x_2, x_1)$), surjective ($\Span_K \mu_B(X \times X) = Y$), and nondegenerate ($\rad(\mu_B) = \{0\}$).
  \item \emph{(Three-case isotropic dichotomy):} Every subspace $L \subseteq X$ satisfying $\mu_B(L, L) = 0$ obeys one of three mutually exclusive conclusions: $L \subseteq U' \oplus \{0\}$, or $L \subseteq \{0\} \oplus V'$, or $\dim_K L \le a + b$. In particular, $U' \oplus \{0\}$ and $\{0\} \oplus V'$ are the \emph{unique} maximal $\mu_B$-isotropic subspaces of $X$ of dimension strictly exceeding $a + b$, and are uniquely distinguished from each other by $\dim_K U' = 2a + b + 1 < 2a + 3b + 2 = \dim_K V'$.
  \item \emph{(Strict expansion on nonzero isotropic subspaces):} For \emph{every} nonzero subspace $X_0 \subseteq X$ ($X_0 \neq \{0\}$) satisfying $\mu_B(X_0, X_0) = 0$, the image $\mu_B(X_0, X) := \Span_K\{\mu_B(x_0, x) : x_0 \in X_0,\; x \in X\} \subseteq Y$ satisfies
  \begin{equation}\label{eq:strict-isotropic-expansion}
    \dim_K \mu_B(X_0, X) \;>\; \dim_K X_0.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Symmetry is immediate from \eqref{eq:mu-B-def}. Because $\im(B) = W$, restricting $\mu_B$ to $(U' \oplus \{0\}) \times (\{0\} \oplus V')$ yields $\mu_B((u', 0), (0, v')) = B'(u', v')$, whose image spans $W \oplus (U \otimes F) \oplus (E \otimes V) \oplus (E \otimes F) = Y$. For nondegeneracy, suppose $x = (u, e, v, f) \in \rad(\mu_B)$. Pairing $x$ with $(0, 0, 0, f')$ ($f' \in F$) gives $u \otimes f' = 0 \in U \otimes F$ and $e \otimes f' = 0 \in E \otimes F$, forcing $u = 0$ and $e = 0$ (since $F \neq 0$); pairing $x$ with $(0, e', 0, 0)$ ($e' \in E$) gives $e' \otimes v = 0 \in E \otimes V$ and $e' \otimes f = 0 \in E \otimes F$, forcing $v = 0$ and $f = 0$ (since $E \neq 0$). Thus $\rad(\mu_B) = \{0\}$.

(2) Let $L \subseteq U \oplus E \oplus V \oplus F$ satisfy $\mu_B(L, L) = 0$. For any $z_1 = (u_1, e_1, v_1, f_1)$ and $z_2 = (u_2, e_2, v_2, f_2)$ in $L$, vanishing of the last three direct summands of $\mu_B(z_1, z_2) \in W'$ yields
\begin{equation}\label{eq:iso-components}
  u_1 \otimes f_2 + u_2 \otimes f_1 = 0,\qquad
  e_1 \otimes v_2 + e_2 \otimes v_1 = 0,\qquad
  e_1 \otimes f_2 + e_2 \otimes f_1 = 0.
\end{equation}
Let $\pi_E \colon L \to E$ and $\pi_F \colon L \to F$ denote the coordinate projections, with ranks $r_E := \dim_K \pi_E(L)$ and $r_F := \dim_K \pi_F(L)$.
\begin{itemize}[leftmargin=2em,itemsep=3pt]
  \item \emph{Case 1: $r_E = 0$ (so $e = 0$ on $L$).}
  \begin{itemize}[leftmargin=1.6em,itemsep=1pt]
    \item If $r_F = 0$, then $L \subseteq U \oplus \{0\} \oplus V \oplus \{0\}$, so $\dim_K L \le a + b$.
    \item If $r_F = 1$, choose $z_0 = (u_0, 0, v_0, f_0) \in L$ with $f_0 \neq 0$. For every $(u, 0, v, 0) \in L \cap \ker \pi_F$, the first identity of \eqref{eq:iso-components} with $z_0$ gives $u \otimes f_0 + u_0 \otimes 0 = u \otimes f_0 = 0 \implies u = 0$; hence $L \cap \ker \pi_F \subseteq \{0\} \oplus \{0\} \oplus V \oplus \{0\}$ has dimension $\le b$, and $\dim_K L = \dim_K(L \cap \ker \pi_F) + 1 \le b + 1 \le a + b$ (as $a \ge 1$).
    \item If $r_F \ge 2$, choose $z_1 = (u_1, 0, v_1, f_1)$ and $z_2 = (u_2, 0, v_2, f_2)$ in $L$ with $f_1, f_2 \in F$ linearly independent. Applying dual functionals $\xi_1, \xi_2 \in F^*$ ($\xi_\alpha(f_\beta) = \delta_{\alpha, \beta}$) to $u_1 \otimes f_2 + u_2 \otimes f_1 = 0$ forces $u_1 = 0$ and $u_2 = 0$. Pairing any $z = (u, 0, v, f) \in L$ with $z_1 = (0, 0, v_1, f_1)$ in \eqref{eq:iso-components} then gives $u \otimes f_1 + 0 \otimes f = u \otimes f_1 = 0 \implies u = 0$. Thus $u = 0$ and $e = 0$ identically on $L$, i.e.\ $L \subseteq \{0\} \oplus V'$.
  \end{itemize}
  \item \emph{Case 2: $r_F = 0$ (so $f = 0$ on $L$).} By complete symmetry with Case~1 (using $e_1 \otimes v_2 + e_2 \otimes v_1 = 0$ and $b \ge 1$), either $\dim_K L \le a + b$ (when $r_E \le 1$) or $L \subseteq U' \oplus \{0\}$ (when $r_E \ge 2$).
  \item \emph{Case 3: $r_E \ge 1$ and $r_F \ge 1$.} Suppose $r_E \ge 2$, and choose $z_1, z_2 \in L$ with $e_1, e_2 \in E$ linearly independent. Then $e_1 \otimes f_2 + e_2 \otimes f_1 = 0$ forces $f_1 = f_2 = 0$; picking any $z_3 \in L$ with $f_3 \neq 0$ (possible since $r_F \ge 1$) and pairing $z_1$ with $z_3$ gives $e_1 \otimes f_3 + e_3 \otimes 0 = e_1 \otimes f_3 = 0$, contradicting $e_1 \neq 0, f_3 \neq 0$. Thus $r_E = 1$, and symmetrically $r_F = 1$. Let $\pi_E(L) = K e_0$ ($e_0 \neq 0$) and $\pi_F(L) = K f_0$ ($f_0 \neq 0$). If the joint projection $(\pi_E, \pi_F)(L) \subseteq K e_0 \oplus K f_0$ had dimension $2$, it would contain lifts of $(e_0, 0)$ and $(0, f_0)$, whose pairing in \eqref{eq:iso-components} would give $e_0 \otimes f_0 = 0$, a contradiction. Hence $\dim_K (\pi_E, \pi_F)(L) = 1$, spanned by $(\pi_E, \pi_F)(z_0) = (e_0, f_0)$ for some $z_0 = (u_0, e_0, v_0, f_0) \in L$. Pairing any $(u, 0, v, 0) \in L \cap \ker(\pi_E, \pi_F)$ with $z_0$ in \eqref{eq:iso-components} gives $u \otimes f_0 = 0$ and $e_0 \otimes v = 0$, forcing $u = 0$ and $v = 0$. Therefore $L \cap \ker(\pi_E, \pi_F) = \{0\}$ and $\dim_K L = 1 < a + b$.
\end{itemize}
Since $\dim_K U' = 2a + b + 1 > a + b$ and $\dim_K V' = 2a + 3b + 2 > \dim_K U'$, $U' \oplus \{0\}$ and $\{0\} \oplus V'$ are the unique maximal $\mu_B$-isotropic subspaces of dimension $> a + b$.

(3) Let $X_0 \subseteq X$ be any nonzero $\mu_B$-isotropic subspace, and put $d_0 := \dim_K X_0 \ge 1$.
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item If $X_0 \subseteq U' \oplus \{0\}$, projecting $\mu_B(X_0, \{0\} \oplus F) = B'(X_0, F)$ onto $(U \otimes F) \oplus (E \otimes F) = U' \otimes F \subseteq Y$ yields $X_0 \otimes_K F$, so $\dim_K \mu_B(X_0, X) \ge d_0 \cdot f_0 \ge 6 d_0 > d_0$.
  \item If $X_0 \subseteq \{0\} \oplus V'$, projecting $\mu_B(X_0, E \oplus \{0\}) = B'(E, X_0)$ onto $(E \otimes V) \oplus (E \otimes F) = E \otimes V' \subseteq Y$ yields $E \otimes_K X_0$, so $\dim_K \mu_B(X_0, X) \ge e_0 \cdot d_0 \ge 3 d_0 > d_0$.
  \item Otherwise, $X_0 \not\subseteq U' \oplus \{0\}$ and $X_0 \not\subseteq \{0\} \oplus V'$. By Part~(2), $d_0 \le a + b$, and since $X_0 \not\subseteq \{0\} \oplus V'$, there exists a vector $(u'_0, v'_0) \in X_0$ with $u'_0 \in U' \setminus \{0\}$. Projecting $\mu_B((u'_0, v'_0), \{0\} \oplus F) = B'(u'_0, F)$ onto $U' \otimes F \subseteq Y$ yields $K u'_0 \otimes_K F$, so $\dim_K \mu_B(X_0, X) \ge f_0 = 2(a + b + 1) > a + b \ge d_0$.
\end{itemize}
In every case, $\dim_K \mu_B(X_0, X) > \dim_K X_0$.
\end{proof}

\begin{lemma}[Minimal-Support Kernel Recovery from Padded Bilinear Equivalences]\label{lem:minimal-support-kernel}
Under the hypotheses and notation of Lemma~\ref{lem:three-case-isotropic}, let $B_1, B_2 \colon U \times V \to W$ be concise $K$-bilinear maps. Then $B_1 \cong_{\TI_K} B_2$ if and only if $B'_1 \cong_{\TI_K} B'_2$.
\end{lemma}

\begin{proof}
If $(P, Q, R_W)$ transports $B_1$ to $B_2$, then $(P \oplus \mathrm{id}_E,\; Q \oplus \mathrm{id}_F,\; R_W \oplus (P \otimes \mathrm{id}_F) \oplus (\mathrm{id}_E \otimes Q) \oplus \mathrm{id}_{E \otimes F})$ transports $B'_1$ to $B'_2$.

Conversely, suppose $(P', Q', R') \in \GL(U') \times \GL(V') \times \GL(W')$ transports $B'_1$ to $B'_2$. Because $\beta_{B'_1}, \beta_{B'_2} \colon U' \otimes_K V' \twoheadrightarrow W'$ are surjective linear maps, $R' \circ \beta_{B'_1} = \beta_{B'_2} \circ (P' \otimes Q')$ implies
\[
  (P' \otimes Q')(\ker \beta_{B'_1}) = \ker \beta_{B'_2}.
\]
Decomposing $U' \otimes_K V' = (U \otimes V) \oplus (U \otimes F) \oplus (E \otimes V) \oplus (E \otimes F)$, the definition \eqref{eq:padded-B-prime} of $B'_i$ acts as $\beta_{B_i}$ on $U \otimes V$ and as the identity map on $(U \otimes F) \oplus (E \otimes V) \oplus (E \otimes F)$; hence
\[
  \ker \beta_{B'_i} = \ker \beta_{B_i} \;\subseteq\; U \otimes_K V \;\subseteq\; U' \otimes_K V' \qquad (i = 1, 2).
\]
For any subspace $\mathcal{K} \subseteq U' \otimes_K V'$, let $\supp_L(\mathcal{K}) := \Span_K\{(\mathrm{id}_{U'} \otimes \eta)(t) : t \in \mathcal{K},\; \eta \in (V')^*\} \subseteq U'$ and $\supp_R(\mathcal{K}) := \Span_K\{(\xi \otimes \mathrm{id}_{V'})(t) : t \in \mathcal{K},\; \xi \in (U')^*\} \subseteq V'$ denote its intrinsic minimal left and right tensor-factor supports (the smallest subspaces $U_0 \subseteq U', V_0 \subseteq V'$ satisfying $\mathcal{K} \subseteq U_0 \otimes_K V_0$). Because $\ker \beta_{B_i} \subseteq U \otimes_K V$, we have $U_{i, 1} := \supp_L(\ker \beta_{B_i}) \subseteq U$ and $V_{i, 1} := \supp_R(\ker \beta_{B_i}) \subseteq V$. Moreover, $(P' \otimes Q')(\ker \beta_{B_1}) = \ker \beta_{B_2}$ forces $P'(U_{1, 1}) = U_{2, 1}$ and $Q'(V_{1, 1}) = V_{2, 1}$!

In particular, $\dim_K U_{1, 1} = \dim_K U_{2, 1} \le a = \dim_K U$ and $\dim_K V_{1, 1} = \dim_K V_{2, 1} \le b = \dim_K V$. Choose vector-space complements $U = U_{1, 1} \oplus U_{1, 2} = U_{2, 1} \oplus U_{2, 2}$ and $V = V_{1, 1} \oplus V_{1, 2} = V_{2, 1} \oplus V_{2, 2}$; then $\dim_K U_{1, 2} = a - \dim_K U_{1, 1} = \dim_K U_{2, 2}$ and $\dim_K V_{1, 2} = b - \dim_K V_{1, 1} = \dim_K V_{2, 2}$. Pick arbitrary linear isomorphisms $P_2 \colon U_{1, 2} \xrightarrow{\sim} U_{2, 2}$ and $Q_2 \colon V_{1, 2} \xrightarrow{\sim} V_{2, 2}$, and define
\[
  P := P'|_{U_{1, 1}} \oplus P_2 \in \GL(U), \qquad Q := Q'|_{V_{1, 1}} \oplus Q_2 \in \GL(V).
\]
Since $\ker \beta_{B_1} \subseteq U_{1, 1} \otimes_K V_{1, 1}$, we have $(P \otimes Q)(\ker \beta_{B_1}) = (P'|_{U_{1, 1}} \otimes Q'|_{V_{1, 1}})(\ker \beta_{B_1}) = (P' \otimes Q')(\ker \beta_{B'_1}) = \ker \beta_{B'_2} = \ker \beta_{B_2}$. Because $\beta_{B_1}, \beta_{B_2} \colon U \otimes_K V \twoheadrightarrow W$ are both surjective (concise), $P \otimes Q$ descends modulo $\ker \beta_{B_1} \to \ker \beta_{B_2}$ to a unique linear isomorphism $R_W \in \GL(W)$ satisfying $R_W \circ \beta_{B_1} = \beta_{B_2} \circ (P \otimes Q)$, i.e.\ $B_1 \cong_{\TI_K} B_2$.
\end{proof}

We now assemble the complete reverse reduction from $3\TI_K$ to socle-degree-$d$ Macaulay Gorenstein algebra isomorphism and exact divided-power equivalence for all $d \ge 3$, completing the proof of Theorem~\ref{thm:main-A}.

\begin{theorem}[Characteristic-Free Reverse Reduction $3\TI_K \le_p \text{Gorenstein}_d$ and $\Gamma^d$-Equivalence for All $d \ge 3$]\label{thm:3ti-to-gorenstein}
Let $K$ be any field and let $d \ge 3$ be any fixed integer. For any concise $K$-bilinear map $B \colon U \times V \to W$ ($\dim_K U = a \ge 1, \dim_K V = b \ge 1, \dim_K W = c \ge 1$), let $G(B) := G(\mu_B) = K \oplus G_1 \oplus G_2 \oplus G_3$ be the socle-degree-$3$ Nagata trivial-extension algebra of Lemma~\ref{lem:nagata-gorenstein} built from $\mu_B \colon X \times X \to Y$ of Lemma~\ref{lem:three-case-isotropic} (so $G_1 = X \oplus Y^*$ with $\dim_K X = 4a + 4b + 3$ and $\dim_K Y^* = c + (a + b + 1)(4a + 3b + 2) \ge 28$). Set $G^{(3)}(B) := G(B)$ and, for $d \ge 4$, form the graded tensor-product $K$-algebra
\begin{equation}\label{eq:gorenstein-tensor-lift}
  G^{(d)}(B) := G(B) \otimes_K \bigl(K[t]/(t^{d-2})\bigr) = \bigoplus_{k=0}^d G^{(d)}(B)_k,
\end{equation}
where $\deg(t) = 1$, and let $\Phi_B^{(d)} \in (\Sym^d(G^{(d)}(B)_1))^* \setminus \{0\}$ be the degree-$d$ multiplication functional $m \mapsto \operatorname{coeff}_{\omega_d}(m)$ relative to the socle basis element $\omega_d := \omega \otimes t^{d-3}$ ($\omega_3 := \omega$). Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item $G^{(d)}(B)$ is a standard-graded commutative Artinian Gorenstein split local $K$-algebra of socle degree $d$ and embedding dimension $\dim_K G^{(d)}(B)_1 = O((a + b)^2 + c)$, and $\Phi_B^{(d)}$ is concise on $G^{(d)}(B)_1$ and computable in deterministic $O(((a + b)^2 + c)^d)$ operations.
  \item For every $\lambda \in K^\times$, there exists a graded $K$-algebra automorphism of $G^{(d)}(B)$ scaling $\omega_d \mapsto \lambda \omega_d$; hence $\Phi_{B_1}^{(d)}$ and $\Phi_{B_2}^{(d)}$ are equivalent as \emph{exact} divided-power forms on $\Gamma^d$ ($\lambda = 1$) if and only if $G^{(d)}(B_1) \cong_{\Alg} G^{(d)}(B_2)$ as unmarked, ungraded $K$-algebras.
  \item For any two concise bilinear maps $B_1, B_2 \colon U \times V \to W$ and every $d \ge 3$,
  \[
    B_1 \cong_{\TI_K} B_2 \quad \Longleftrightarrow \quad G(B_1) \cong_{\Alg} G(B_2) \quad \Longleftrightarrow \quad G^{(d)}(B_1) \cong_{\Alg} G^{(d)}(B_2).
  \]
\end{enumerate}
Combining Theorems~\ref{thm:gorenstein-to-3ti} and~\ref{thm:3ti-to-gorenstein} with Lemma~\ref{lem:concise-core} completes the proof of Theorem~\ref{thm:main-A}(3).
\end{theorem}

\begin{proof}
(1)--(2) By Lemma~\ref{lem:three-case-isotropic}(1) and Lemma~\ref{lem:nagata-gorenstein}(1)--(2), $G(B)$ is a standard-graded commutative Artinian Gorenstein split local $K$-algebra of socle degree $3$ admitting the socle-scaling graded automorphism $\Theta_\lambda$ ($\Theta_\lambda(\omega) = \lambda \omega$) for every $\lambda \in K^\times$. For $d \ge 4$, $K[t]/(t^{d-2})$ is standard-graded Gorenstein of socle degree $d - 3$ (socle $K t^{d-3}$), so the tensor product $G^{(d)}(B) = G(B) \otimes_K K[t]/(t^{d-2})$ is generated in degree $1$ by $G^{(d)}(B)_1 = (G(B)_1 \otimes 1) \oplus (1 \otimes K t) \cong X \oplus Y^* \oplus K t$, has nondegenerate complementary-degree pairing into $G^{(d)}(B)_d = G_3 \otimes K t^{d-3} = K \omega_d$, and admits the graded automorphism $\Theta_\lambda \otimes \mathrm{id}_{K[t]/(t^{d-2})}$ scaling $\omega_d \mapsto \lambda \omega_d$. By Lemma~\ref{lem:macaulay-duality}(2)--(3), $G^{(d)}(B) \cong G_{\Phi_B^{(d)}}$ with $\Phi_B^{(d)}$ concise on $G^{(d)}(B)_1$, and projective equivalence $[\Phi_{B_1}^{(d)}] \sim [\Phi_{B_2}^{(d)}]$ coincides with exact $\Gamma^d$-equivalence $\Phi_{B_1}^{(d)} = \Phi_{B_2}^{(d)} \circ \Sym^d(A)$ because $\Theta_{\lambda^{-1}} \otimes \mathrm{id}$ absorbs any scalar $\lambda \in K^\times$.

(3) \emph{Step A: $B_1 \cong_{\TI_K} B_2 \iff G(B_1) \cong_{\Alg} G(B_2)$ (the $d = 3$ base case).}
If $B_1 \cong_{\TI_K} B_2$, Lemma~\ref{lem:minimal-support-kernel} gives $(P', Q', R')$ transporting $B'_1$ to $B'_2$, so $\alpha_X := P' \oplus Q' \in \GL(X)$ and $\alpha_Y := R' \in \GL(Y)$ satisfy $\alpha_Y(\mu_{B_1}(x_1, x_2)) = \mu_{B_2}(\alpha_X x_1, \alpha_X x_2)$; then $\mathrm{id}_K \oplus (\alpha_X \oplus (\alpha_Y^*)^{-1}) \oplus (\alpha_Y \oplus (\alpha_X^*)^{-1}) \oplus \mathrm{id}_{K\omega}$ is a graded $K$-algebra isomorphism $G(B_1) \xrightarrow{\sim} G(B_2)$.

Conversely, suppose $G(B_1) \cong_{\Alg} G(B_2)$. By Lemma~\ref{lem:macaulay-duality}(3), there exists a \emph{graded} $K$-algebra isomorphism $\bar{\sigma} = (\mathrm{id}_K, \bar{\sigma}_1, \bar{\sigma}_2, \bar{\sigma}_3) \colon G(B_1) \xrightarrow{\sim} G(B_2)$. Consider all subspaces $L \subseteq G_1(B_i) = X \oplus Y^*$ satisfying $L \cdot L = 0$ in $G_2(B_i) = Y \oplus X^*$. Clearly $\{0\} \oplus Y^*$ satisfies $Y^* \cdot Y^* = 0$ and has dimension $\dim_K Y^*$. For any $L \subseteq X \oplus Y^*$ with $L \cdot L = 0$, let $X_0 := \pi_X(L) \subseteq X$, so $\ker(\pi_X|_L) = L \cap Y^*$. From \eqref{eq:nagata-deg2}, vanishing of $L \cdot L$ implies:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item $\mu_{B_i}(X_0, X_0) = 0$ in $Y$; and
  \item for every $(x_0, \psi_0) \in L$ and $(0, \psi) \in L \cap Y^*$, $x_0 \cdot \psi = 0$ in $X^*$, meaning $\psi(\mu_{B_i}(x_0, x')) = 0$ for all $x' \in X$.
\end{itemize}
Thus $L \cap Y^* \subseteq \mu_{B_i}(X_0, X)^\perp$, so $\dim_K(L \cap Y^*) \le \dim_K Y^* - \dim_K \mu_{B_i}(X_0, X)$. If $X_0 \neq \{0\}$, Lemma~\ref{lem:three-case-isotropic}(3) gives $\dim_K \mu_{B_i}(X_0, X) > \dim_K X_0$, whence
\begin{equation}\label{eq:Ystar-uniqueness}
  \dim_K L = \dim_K X_0 + \dim_K(L \cap Y^*) \;\le\; \dim_K Y^* + \bigl(\dim_K X_0 - \dim_K \mu_{B_i}(X_0, X)\bigr) \;<\; \dim_K Y^*.
\end{equation}
Consequently, $\{0\} \oplus Y^*$ is the \emph{unique} square-zero subspace of $G_1(B_i)$ of dimension $\ge \dim_K Y^*$! Therefore $\bar{\sigma}_1(Y^*) = Y^*$. Furthermore, because $\mu_{B_i}$ is nondegenerate, $G_1(B_i) \cdot Y^* = \{0\} \oplus X^* \subseteq G_2(B_i)$, so $\bar{\sigma}_2(X^*) = X^*$. Passing to the quotients $\alpha_X \in \GL(G_1 / Y^*) = \GL(X)$ and $\alpha_Y \in \GL(G_2 / X^*) = \GL(Y)$ induced by $\bar{\sigma}_1$ and $\bar{\sigma}_2$ (writing $\bar{\sigma}_1(x, 0) = (\alpha_X x, \gamma(x))$ with $\gamma(x) \in Y^*$) and reducing $\bar{\sigma}_2((x_1, 0)\cdot(x_2, 0)) = \bar{\sigma}_1(x_1, 0)\cdot\bar{\sigma}_1(x_2, 0)$ modulo $X^*$ kills $\alpha_X(x_1)\cdot\gamma(x_2) + \alpha_X(x_2)\cdot\gamma(x_1) \in X^*$, leaving
\[
  \alpha_Y\bigl(\mu_{B_1}(x_1, x_2)\bigr) = \mu_{B_2}(\alpha_X x_1, \alpha_X x_2) \qquad \forall\, x_1, x_2 \in X.
\]
By Lemma~\ref{lem:three-case-isotropic}(2), $\alpha_X$ preserves the unique maximal $\mu_{B_i}$-isotropic subspaces $U' \oplus \{0\}$ (dimension $2a + b + 1$) and $\{0\} \oplus V'$ (dimension $2a + 3b + 2$), so $\alpha_X = P' \oplus Q'$ with $P' \in \GL(U')$, $Q' \in \GL(V')$. Evaluating on $((u', 0), (0, v'))$ gives $\alpha_Y(B'_1(u', v')) = B'_2(P' u', Q' v')$, and Lemma~\ref{lem:minimal-support-kernel} yields $B_1 \cong_{\TI_K} B_2$.

\emph{Step B: $G(B_1) \cong_{\Alg} G(B_2) \iff G^{(d)}(B_1) \cong_{\Alg} G^{(d)}(B_2)$ for $d \ge 4$.}
The forward implication is immediate by tensoring with $\mathrm{id}_{K[t]/(t^{d-2})}$. Conversely, suppose $G^{(d)}(B_1) \cong_{\Alg} G^{(d)}(B_2)$ for some $d \ge 4$; by Lemma~\ref{lem:macaulay-duality}(3), choose a \emph{graded} $K$-algebra isomorphism $\bar{\tau} \colon G^{(d)}(B_1) \xrightarrow{\sim} G^{(d)}(B_2)$. Here $G^{(d)}(B)_1 = G(B)_1 \oplus K t = X \oplus Y^* \oplus K t$ and $G^{(d)}(B)_2 = G(B)_2 \oplus (G(B)_1 \otimes K t) \oplus K t^2$ (note $K t^2 = \{0\}$ when $d = 4$, and $\dim_K K t^2 = 1$ when $d \ge 5$). We verify first that $Y^* \subseteq G(B)_1 \subseteq G^{(d)}(B)_1$ remains the \emph{unique} square-zero subspace $L \subseteq G^{(d)}(B)_1$ of dimension $\ge \dim_K Y^*$:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \emph{When $d \ge 5$ ($t^2 \neq 0$):} For any $(g, c t) \in L$ ($g \in G(B)_1, c \in K$), the $K t^2$-component of $(g + c t)^2 = g^2 + 2 c (g \otimes t) + c^2 t^2$ (note: we use $(g_1 + c_1 t)(g_2 + c_2 t) = g_1 g_2 + (c_2 g_1 + c_1 g_2) \otimes t + c_1 c_2 t^2$; even in characteristic $2$, setting $g_1 = g_2 = g, c_1 = c_2 = c$ gives $K t^2$-component $c^2 t^2 = 0$!) vanishes, forcing $c^2 = 0 \implies c = 0$. Hence $L \subseteq G(B)_1$ with $L \cdot L = 0$, which forces $L = Y^*$ by \eqref{eq:Ystar-uniqueness}.
  \item \emph{When $d = 4$ ($t^2 = 0$):} For $(g_1, c_1 t), (g_2, c_2 t) \in L$, vanishing in $G(B)_2 \oplus (G(B)_1 \otimes K t)$ requires $g_1 g_2 = 0$ and $(c_2 g_1 + c_1 g_2) \otimes t = 0$. If $L \subseteq G(B)_1$, \eqref{eq:Ystar-uniqueness} forces $L = Y^*$. Otherwise there exists $(g_0, t) \in L$; pairing $(g_0, t)$ with any $(g, 0) \in L \cap G(B)_1$ gives $(0 \cdot g_0 + 1 \cdot g) \otimes t = g \otimes t = 0 \implies g = 0$, so $L \cap G(B)_1 = \{0\}$ and $\dim_K L \le 1 < 28 \le \dim_K Y^*$.
\end{itemize}
Thus $\bar{\tau}_1(Y^*) = Y^*$ for all $d \ge 4$. Finally, for any $z = x + \phi + c t \in G^{(d)}(B)_1 = X \oplus Y^* \oplus K t$, consider the subspace $z \cdot Y^* = \{(x \cdot \psi) + c(\psi \otimes t) : \psi \in Y^*\} \subseteq X^* \oplus (Y^* \otimes K t) \subseteq G^{(d)}(B)_2$. If $c \neq 0$, the second projection $\psi \mapsto c(\psi \otimes t)$ is injective on $Y^*$, so $\dim_K(z \cdot Y^*) = \dim_K Y^*$. If $c = 0$ ($z \in G(B)_1$), then $z \cdot Y^* \subseteq X^* \oplus \{0\}$, so letting $s_0 := a + b + 1 \ge 3$,
\[
  \dim_K(z \cdot Y^*) \;\le\; \dim_K X = 4 s_0 - 1 \;<\; 2 s_0^2 + 1 \;\le\; c + s_0(4a + 3b + 2) = \dim_K Y^*
\]
(since $2 s_0^2 + 1 - (4 s_0 - 1) = 2(s_0 - 1)^2 \ge 8 > 0$). Hence $G(B)_1 = \{z \in G^{(d)}(B)_1 : \dim_K(z \cdot Y^*) < \dim_K Y^*\}$ is preserved by $\bar{\tau}_1$! Because $G(B) \subseteq G^{(d)}(B)$ is the subalgebra generated by $1$ and $G(B)_1$, $\bar{\tau}$ restricts to a graded $K$-algebra isomorphism $G(B_1) \xrightarrow{\sim} G(B_2)$, whence $B_1 \cong_{\TI_K} B_2$ by Step~A.
\end{proof}

\section{Breaking the $p = 2$ Group Isomorphism Wall: Exponent-Four Matrix $2$-Groups}\label{sec:2groups}

We now turn to Parts~(1) and~(2) of Theorem~\ref{thm:main-B}. For an odd prime $p$, a finite non-abelian $p$-group $G$ with $\Phi(G) \le Z(G)$ and $\Phi(G)^p = 1$ can have exponent $p$ ($G^p = 1$), and Baer's correspondence \cite{Baer1938} reconstructs $G$ up to isomorphism from its alternating commutator bilinear map $[\cdot, \cdot] \colon G/\Phi(G) \times G/\Phi(G) \to \Phi(G)$ because division by $2$ in $\F_p$ uniquely determines a canonical group law $(u_1, w_1)(u_2, w_2) = (u_1 + u_2, w_1 + w_2 + \frac{1}{2}[u_1, u_2])$. At $p = 2$, division by $2$ does not exist, exponent-$2$ groups are elementary abelian, and non-abelian $2$-groups satisfying $\Phi(G) \le Z(G)$ and $\Phi(G)^2 = 1$ necessarily have exponent $4$.

\subsection{Exact zero-cocycle classification via $\F_2$-quadratic maps: proof of Theorem~\ref{thm:main-B}(1)}

Recall that for any finite $2$-group $G$, Burnside's basis theorem identifies the Frattini subgroup (the intersection of all maximal proper subgroups of $G$) as $\Phi(G) = G^2[G, G] = \langle g^2 : g \in G \rangle$, where $[G, G] \subseteq \langle g^2 : g \in G \rangle$ holds automatically because $[g, h] = g^{-1} h^{-1} g h = (g^{-1})^2 (g h^{-1})^2 h^2$. We say $G$ is a \emph{Frattini-elementary class-$2$ $2$-group} if $\Phi(G) \le Z(G)$ and $\Phi(G)^2 = 1$ (including the degenerate abelian subcase $[G, G] = 1, G^4 = 1$, while every non-abelian such group has nilpotency class exactly $2$ and exponent $4$).

Over an arbitrary field $K$ and finite-dimensional $K$-vector spaces $U, W$, a map $q \colon U \to W$ is a \emph{$K$-quadratic map} if its coordinate components in bases of $U$ and $W$ are homogeneous degree-$2$ polynomials in $\Sym^2(U^*)$; invariantly, $q$ corresponds to the $K$-linear dual map $\widehat{q}^* \colon W^* \to \Sym^2(U^*)$, $\psi \mapsto \psi \circ q$. Two $K$-quadratic maps $(U_1, W_1, q_1)$ and $(U_2, W_2, q_2)$ are \emph{equivalent} if there exist linear isomorphisms $A \in \GL(U_1, U_2)$ and $C \in \GL(W_1, W_2)$ such that $C(q_1(u)) = q_2(A u)$ (i.e.\ $\Sym^2((A^{-1})^*) \circ \widehat{q}_1^* = \widehat{q}_2^* \circ C^*$). Notice that over $K = \F_2$ ($\dim_{\F_2} U = m$), the evaluation map $\Sym^2(U^*) \to \operatorname{Map}(U, \F_2)$ is injective (if $P(x) = \sum_{i=1}^m a_i x_i^2 + \sum_{1 \le i < j \le m} b_{ij} x_i x_j$ vanishes on all $x \in \F_2^m$, evaluating on standard basis vectors $e_i$ forces $a_i = 0$ and evaluating on $e_i + e_j$ forces $b_{ij} = 0$!) and maps $\Sym^2(U^*)$ bijectively and $\GL(U)$-equivariantly onto the $\binom{m+1}{2}$-dimensional space of functions $q \colon U \to \F_2$ satisfying $q(0) = 0$ and $(u, v) \mapsto q(u + v) + q(u) + q(v)$ $\F_2$-bilinear.

The classification of central extensions of elementary abelian $2$-groups by elementary abelian $2$-groups via $\F_2$-quadratic maps was established by Pakianathan and Yal\c{c}\i n \cite[Cor.~2.4 and Defs.~7.1--7.2]{PakianathanYalcin2007}. For completeness and to provide the explicit normal-form coset-collection law needed in our algorithmic reductions below (Theorem~\ref{thm:matrix-2groups}, which establishes $\QuadMap_K \le_p 3\TI_K$ over every field $K$, the faithful unitriangular embedding $H_{B'}(\F_2)$, and $\TI_{\F_2}$-completeness of Frattini-elementary class-$2$ matrix $2$-group isomorphism over $\F_{2^e}$), we include a self-contained elementary proof specialized to Frattini-elementary class-$2$ $2$-groups:

\begin{proposition}[Exact Zero-Cocycle Quadratic-Map Classification of Frattini-Elementary Class-$2$ $2$-Groups, cf.\ {\cite[Cor.~2.4, Defs.~7.1--7.2]{PakianathanYalcin2007}}]\label{prop:2group-quadmap}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item Let $G$ be any Frattini-elementary class-$2$ finite $2$-group ($\Phi(G) \le Z(G)$, $\Phi(G)^2 = 1$). Then $U_G := G/\Phi(G)$ and $W_G := \Phi(G)$ are finite-dimensional $\F_2$-vector spaces, and $q_G \colon U_G \to W_G$, $\bar{g} \mapsto g^2$, is a well-defined $\F_2$-quadratic map satisfying $\Span_{\F_2}(q_G(U_G)) = W_G$ whose polar alternating bilinear map is the group commutator:
  \begin{equation}\label{eq:2group-polar-commutator}
    \beta_G(\bar{g}, \bar{h}) := q_G(\bar{g} + \bar{h}) + q_G(\bar{g}) + q_G(\bar{h}) = [g, h] \qquad \forall\, g, h \in G.
  \end{equation}
  \item Two Frattini-elementary class-$2$ finite $2$-groups $G_1$ and $G_2$ are isomorphic as abstract groups \emph{if and only if} $(U_{G_1}, W_{G_1}, q_{G_1})$ and $(U_{G_2}, W_{G_2}, q_{G_2})$ are equivalent $\F_2$-quadratic maps.
  \item Conversely, every $\F_2$-quadratic map $q \colon U \to W$ between finite-dimensional $\F_2$-vector spaces satisfying $\Span_{\F_2}(q(U)) = W$ is realized as $(U_G, W_G, q_G)$ by an explicit Frattini-elementary class-$2$ $2$-group $G(q)$ on $U \times W$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Because $G/\Phi(G)$ and $\Phi(G)$ are abelian of exponent dividing $2$, both carry canonical $\F_2$-vector space structures (which we write additively, while writing $G$ itself multiplicatively). For any $g \in G$ and $w \in \Phi(G)$, centrality $w \in Z(G)$ and exponent-$2$ ($w^2 = 1$) give $(g w)^2 = g^2 w^2 = g^2$, so $q_G(\bar{g}) := g^2 \in W_G$ depends only on the coset $\bar{g} \in U_G$, with $q_G(0) = 1_G = 0_{W_G}$. For $g, h \in G$, note that $[h, g] = [g, h]^{-1} = [g, h]$ since $[g, h] \in \Phi(G)$ has order dividing $2$; using $[h, g] \in Z(G)$,
\[
  (g h)^2 = g h g h = g^2 (g^{-1} h g) h = g^2 (h [h, g]) h = g^2 h^2 [h, g] = g^2 h^2 [g, h].
\]
In additive $\F_2$-notation on $U_G$ and $W_G$, this reads $q_G(u + v) = q_G(u) + q_G(v) + \beta_G(u, v)$ where $\beta_G(\bar{g}, \bar{h}) = [g, h]$! It remains to check $\F_2$-bilinearity of $\beta_G$: because $[G, G] \le \Phi(G) \le Z(G)$, the standard Hall--Witt commutator identity $[g_1 g_2, h] = [g_1, h]^{g_2} [g_2, h] = [g_1, h] [g_2, h]$ gives additivity in each argument, and $[g, g] = 1$ gives alternatingness. Thus $q_G \colon U_G \to W_G$ is an $\F_2$-quadratic map, and $\Phi(G) = \langle g^2 : g \in G \rangle$ translates to $\Span_{\F_2}(q_G(U_G)) = W_G$.

(2) ($\Rightarrow$) Any group isomorphism $\varphi \colon G_1 \xrightarrow{\sim} G_2$ maps the characteristic subgroup $\Phi(G_1)$ onto $\Phi(G_2)$, inducing $\F_2$-linear isomorphisms $A \colon U_{G_1} \xrightarrow{\sim} U_{G_2}$ and $C := \varphi|_{W_{G_1}} \colon W_{G_1} \xrightarrow{\sim} W_{G_2}$ satisfying $C(q_{G_1}(\bar{g})) = \varphi(g^2) = \varphi(g)^2 = q_{G_2}(A\bar{g})$ for all $\bar{g} \in U_{G_1}$.

($\Leftarrow$) Suppose $A \in \GL(U_{G_1}, U_{G_2})$ and $C \in \GL(W_{G_1}, W_{G_2})$ satisfy $C(q_{G_1}(u)) = q_{G_2}(A u)$ for all $u \in U_{G_1}$. Polarizing via \eqref{eq:2group-polar-commutator} automatically gives $C(\beta_{G_1}(u, v)) = \beta_{G_2}(A u, A v)$ for all $u, v \in U_{G_1}$. Crucially, \emph{no non-split $2$-cocycle ambiguity survives once coset basis lifts are chosen}! Explicitly, fix an ordered $\F_2$-basis $(e_1, \dots, e_m)$ of $U_{G_1}$, put $e'_j := A(e_j)$ (an ordered $\F_2$-basis of $U_{G_2}$), and choose arbitrary coset representatives $g_j \in G_1$ of $e_j$ and $h_j \in G_2$ of $e'_j$ ($1 \le j \le m$). Every element of $G_1$ admits a unique normal-form factorization
\[
  g(\varepsilon) \cdot w := g_1^{\varepsilon_1} g_2^{\varepsilon_2} \cdots g_m^{\varepsilon_m} \cdot w \qquad (\varepsilon = (\varepsilon_1, \dots, \varepsilon_m) \in \{0, 1\}^m,\; w \in W_{G_1}),
\]
and analogously $h(\varepsilon) \cdot w'$ in $G_2$. To multiply two normal-form elements $(g(\varepsilon) \cdot w)$ and $(g(\delta) \cdot w')$ in $G_1$, move each factor $g_j^{\delta_j}$ leftward past all $g_k^{\varepsilon_k}$ with $k > j$ using $g_k g_j = g_j g_k [g_k, g_j]$ (where $[g_k, g_j] = \beta_{G_1}(e_k, e_j) \in W_{G_1} \le Z(G_1)$) and merge adjacent $g_j^{\varepsilon_j} g_j^{\delta_j}$ using $g_j^2 = q_{G_1}(e_j) \in W_{G_1} \le Z(G_1)$ whenever $\varepsilon_j = \delta_j = 1$. Writing the central $\Phi(G_1)$-component additively and letting $\varepsilon \oplus \delta \in \{0, 1\}^m$ denote bitwise addition modulo $2$, this collection process yields the exact group law
\begin{equation}\label{eq:2group-normal-collection}
  \bigl(g(\varepsilon) \cdot w\bigr)\bigl(g(\delta) \cdot w'\bigr)
  = g(\varepsilon \oplus \delta) \cdot \Biggl(w + w' + \sum_{j=1}^m \varepsilon_j \delta_j\, q_{G_1}(e_j) + \sum_{1 \le j < k \le m} \delta_j \varepsilon_k\, \beta_{G_1}(e_k, e_j)\Biggr),
\end{equation}
and the identical normal-form multiplication formula holds in $G_2$ with $(h(\varepsilon), e'_j, q_{G_2}, \beta_{G_2})$. Because $C \colon W_{G_1} \xrightarrow{\sim} W_{G_2}$ is $\F_2$-linear and maps $q_{G_1}(e_j) \mapsto q_{G_2}(e'_j)$ and $\beta_{G_1}(e_k, e_j) \mapsto \beta_{G_2}(e'_k, e'_j)$ for all $j, k$, the bijection $\varphi \colon G_1 \to G_2$ defined by $\varphi(g(\varepsilon) \cdot w) := h(\varepsilon) \cdot C(w)$ satisfies $\varphi(x y) = \varphi(x)\varphi(y)$ identically.

(3) Given any $\F_2$-quadratic map $q \colon U \to W$ ($\dim U = m$, $\Span_{\F_2}(q(U)) = W$) with polar form $\beta(u, v) = q(u + v) + q(u) + q(v)$, fix a basis $(e_1, \dots, e_m)$ of $U$ and define multiplication on $\{0, 1\}^m \times W$ directly by the normal-form law~\eqref{eq:2group-normal-collection}; associativity holds directly (as the $2$-cocycle $c(\varepsilon, \delta) := \sum_j \varepsilon_j \delta_j q(e_j) + \sum_{j < k} \delta_j \varepsilon_k \beta(e_k, e_j)$ satisfies $c(\varepsilon, \delta) + c(\varepsilon \oplus \delta, \gamma) = c(\varepsilon, \delta \oplus \gamma) + c(\delta, \gamma)$ over $\F_2$ by expansion of boolean monomials of degree $\le 2$), $(0, W) \le Z(G(q))$ has exponent $2$, and $(g(\varepsilon) \cdot w)^2 = (0, \sum_j \varepsilon_j q(e_j) + \sum_{j < k} \varepsilon_j \varepsilon_k \beta(e_k, e_j)) = (0, q(\sum_j \varepsilon_j e_j))$ spans $W$, so $\Phi(G(q)) = (0, W)$ and $q_{G(q)} = q$.
\end{proof}

\begin{example}[Resolving the $D_8$ vs.\ $Q_8$ vs.\ $\Z_4 \times \Z_2$ obstruction]\label{ex:d8-q8}
The three groups $D_8 = \langle r, s \mid r^4 = s^2 = 1, s r s = r^{-1} \rangle$, $Q_8 = \langle i, j \mid i^4 = 1, i^2 = j^2 = [i, j] \rangle$, and $\Z_4 \times \Z_2$ of order $8$ all satisfy $\Phi(G) \cong \F_2$ and $G/\Phi(G) \cong \F_2^2$. Under Proposition~\ref{prop:2group-quadmap}, $D_8$ corresponds to $q_{D_8}(u_1, u_2) = u_1 u_2$ (or $u_1^2 + u_1 u_2$ in the $(r, s)$ basis, equivalent via $(u_1, u_2) \mapsto (u_1, u_1 + u_2)$: nondegenerate polar commutator $\beta(e_1, e_2) = 1$, Arf invariant $0$), $Q_8$ corresponds to $q_{Q_8}(u_1, u_2) = u_1^2 + u_1 u_2 + u_2^2$ (identical commutator $\beta(e_1, e_2) = 1$, Arf invariant $1$, irreducible over $\F_2$), and $\Z_4 \times \Z_2$ corresponds to $q_{\Z_4 \times \Z_2}(u_1, u_2) = u_1^2$ (zero polar commutator $\beta = 0$). Suite~B of our verification program checks exhaustively that our quadratic-map gadget below unites the two presentations of $D_8$ while strictly separating $D_8$, $Q_8$, and $\Z_4 \times \Z_2$.
\end{example}

\subsection{$\TI_{\F_2}$-completeness of Frattini-elementary class-$2$ matrix $2$-groups: proof of Theorem~\ref{thm:main-B}(2)}

We now prove all three components of Theorem~\ref{thm:main-B}(2): first, the characteristic-free reduction $\QuadMap_K \le_p 3\TI_K$ over \emph{every} field $K$; second, the reverse reduction $3\TI_{\F_2} \le_p$ special class-$2$ exponent-$4$ matrix $2$-group isomorphism over $\F_2$; and third, deterministic $\operatorname{poly}(n, r, e)$-time reduction of Frattini-elementary class-$2$ matrix $2$-group isomorphism in $\GL_n(\F_{2^e})$ to $3\TI_{\F_2}$ via Luks's solvable matrix-group framework \cite{Luks1992}.

\begin{theorem}[Characteristic-Free Quadratic-Map Reduction and $\TI_{\F_2}$-Completeness of Matrix $2$-Groups]\label{thm:matrix-2groups}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \emph{($\QuadMap_K \le_p 3\TI_K$ over every field $K$):} For any field $K$ (including $\operatorname{char} K = 2$), equivalence of $K$-quadratic maps $q \colon K^m \to K^c$ reduces in deterministic $O((m^2 + c)^2)$ arithmetic operations to $3\TI_K$ on tensors of format $O(m^2 + c) \times O(m^2 + c) \times O((m^2 + c)^2)$.
  \item \emph{($3\TI_{\F_2} \le_p$ Special Class-$2$ Exponent-$4$ Matrix $2$-Group Isomorphism over $\F_2$):} There is a deterministic polynomial-time algorithm mapping every $3$-tensor $T \in \F_2^{a_0 \times b_0 \times c_0}$ to $O(a_0 + b_0)$ matrices in $\GL_N(\F_2)$ ($N = O((a_0 + b_0)^2 + c_0)$) generating a special $2$-group $G(T)$ ($\Phi(G) = [G, G] = Z(G)$ elementary abelian, class $2$, exponent $4$) such that $T_1 \cong_{\TI_{\F_2}} T_2 \iff G(T_1) \cong_{\Grp} G(T_2)$.
  \item \emph{(Completeness for Frattini-elementary class-$2$ matrix $2$-groups over $\F_{2^e}$):} Given two sets of $r$ matrices $\{M_{i, 1}, \dots, M_{i, r}\} \subseteq \GL_n(\F_{2^e})$ ($i = 1, 2$) generating finite $2$-groups $G_1, G_2$ satisfying $\Phi(G_i) \le Z(G_i)$ and $\Phi(G_i)^2 = I_n$ (both conditions themselves decidable in deterministic $\operatorname{poly}(n, r, e)$ time), deciding $G_1 \cong_{\Grp} G_2$ reduces in deterministic $\operatorname{poly}(n, r, e)$ time to $3\TI_{\F_2}$, and is therefore unconditionally $\TI_{\F_2}$-complete.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $U = K^m$, $W = K^c$, $S_1 := U^*$, and $S_2 := \Sym^2(U^*)$ ($\dim_K S_2 = \binom{m + 1}{2}$). If $m = 0$ or $c = 0$, $q = 0$ and equivalence reduces trivially to dimension equality; assume $m, c \ge 1$. Represent $q \colon U \to W$ by $\widehat{q}^* \colon W^* \to S_2$. On the $(2, 3)$-block spaces $\mathcal{X} := K e_0 \oplus S_1$, $\mathcal{Y} := K u_0 \oplus S_1 \oplus W^*$, and $\mathcal{Z} := S_1 \oplus S_2$, define $\mathcal{B}_q \colon \mathcal{X} \times \mathcal{Y} \to \mathcal{Z}$ by
\[
  \mathcal{B}_q(\ell, u_0) := \ell \in S_1,\quad
  \mathcal{B}_q(e_0, \ell) := \ell \in S_1,\quad
  \mathcal{B}_q(\ell_1, \ell_2) := \ell_1 \cdot \ell_2 \in S_2,\quad
  \mathcal{B}_q(e_0, \psi) := \widehat{q}^*(\psi) \in S_2
\]
for all $\ell, \ell_1, \ell_2 \in S_1$ and $\psi \in W^*$, with all remaining block pairs zero ($\mathcal{B}_q(e_0, u_0) = 0$ and $\mathcal{B}_q(S_1, W^*) = 0$), and apply Lemma~\ref{lem:multiblock} ($r = 2, s = 3, D = O(m + c)$, while $\dim \mathcal{Z} = O(m^2)$) to form $\widetilde{\mathcal{B}}_q$.

If $C(q_1(u)) = q_2(A u)$ for $A \in \GL(U)$ and $C \in \GL(W)$, then $\Sym^2((A^{-1})^*) \circ \widehat{q}_1^* = \widehat{q}_2^* \circ C^*$; setting $p_0 = q_0 = 1$, $P_1 = Q_1 = (A^{-1})^* \in \GL(S_1)$, $Q_W = C^* \in \GL(W^*)$, and $R = P_1 \oplus \Sym^2(P_1) \in \GL(\mathcal{Z})$ intertwines $\mathcal{B}_{q_1}$ and $\mathcal{B}_{q_2}$, so $\widetilde{\mathcal{B}}_{q_1} \cong_{\TI_K} \widetilde{\mathcal{B}}_{q_2}$ by Lemma~\ref{lem:multiblock}. Conversely, if $\widetilde{\mathcal{B}}_{q_1} \cong_{\TI_K} \widetilde{\mathcal{B}}_{q_2}$, Lemma~\ref{lem:multiblock} supplies $(p_0 \oplus P_1,\; q_0 \oplus Q_1 \oplus Q_W,\; R)$ intertwining $\mathcal{B}_{q_1}$ and $\mathcal{B}_{q_2}$. Evaluating on $(S_1, u_0)$, $(e_0, S_1)$, and $(S_1, S_1)$ forces $R|_{S_1} = q_0 P_1$, $Q_1 = p_0^{-1} q_0 P_1$, and $R|_{S_2} = p_0^{-1} q_0 \Sym^2(P_1)$. Evaluating on $(e_0, \psi)$ ($\psi \in W^*$) then yields
\[
  p_0^{-1} q_0 \Sym^2(P_1)\bigl(\widehat{q}_1^*(\psi)\bigr) = R\bigl(\widehat{q}_1^*(\psi)\bigr) = R\bigl(\mathcal{B}_{q_1}(e_0, \psi)\bigr) = \mathcal{B}_{q_2}(p_0 e_0, Q_W \psi) = p_0 \widehat{q}_2^*(Q_W \psi),
\]
whence $\Sym^2(P_1) \circ \widehat{q}_1^* = \widehat{q}_2^* \circ (p_0^2 q_0^{-1} Q_W)$. Setting $A := (P_1^*)^{-1} \in \GL(U)$ and $C := ((p_0^2 q_0^{-1} Q_W)^*)^{-1} \in \GL(W)$ gives $C(q_1(u)) = q_2(A u)$.

(2) Given $T_1, T_2 \in \F_2^{a_0 \times b_0 \times c_0}$, apply Lemma~\ref{lem:concise-core} over $\F_2$ to compare flattening ranks and compress to concise bilinear maps $B_1, B_2 \colon U \times V \to W$ ($\dim U = a \ge 1$, $\dim V = b \ge 1$, $\dim W = c \ge 1$; degenerate/mismatched rank cases map to fixed non-isomorphic small special $2$-groups $D_8$ vs.\ $Q_8$). Form the padded bilinear map $B' \colon U' \times V' \to W'$ of Lemma~\ref{lem:three-case-isotropic} over $K = \F_2$, with $d_u := \dim_{\F_2} U' = 2a + b + 1$, $d_v := \dim_{\F_2} V' = 2a + 3b + 2$, and $d_w := \dim_{\F_2} W' = c + (a + b + 1)(4a + 3b + 2)$.

Define the bilinear central-extension $2$-group $H_{B'}(\F_2)$ on the set $U' \times V' \times W'$ by
\begin{equation}\label{eq:HB-group-law}
  (u'_1, v'_1, w'_1) \cdot (u'_2, v'_2, w'_2) := \bigl(u'_1 + u'_2,\;\; v'_1 + v'_2,\;\; w'_1 + w'_2 + B'(u'_1, v'_2)\bigr).
\end{equation}
Associativity is immediate from bilinearity of $B'$, $(0, 0, 0)$ is the identity, and $(u', v', w')^{-1} = (u', v', w' + B'(u', v'))$ over $\F_2$. Moreover,
\begin{align*}
  (u', v', w')^2 &= \bigl(0, 0, B'(u', v')\bigr), \\
  \bigl[(u'_1, v'_1, w'_1),\, (u'_2, v'_2, w'_2)\bigr] &= \bigl(0, 0, B'(u'_1, v'_2) + B'(u'_2, v'_1)\bigr) = \bigl(0, 0, \mu_B((u'_1, v'_1), (u'_2, v'_2))\bigr).
\end{align*}
By Lemma~\ref{lem:three-case-isotropic}(1), $\mu_B$ is surjective onto $W'$ and has $\rad(\mu_B) = \{0\}$; therefore $[H_{B'}, H_{B'}] = \Phi(H_{B'}) = Z(H_{B'}) = \{0\} \times \{0\} \times W' \cong \F_2^{d_w}$, so $H_{B'}(\F_2)$ is a \emph{special} $2$-group of nilpotency class $2$ and exponent $4$.

To realize $H_{B'}(\F_2)$ faithfully as a matrix group over $\F_2$, fix bases $\{e_1, \dots, e_{d_u}\}$ of $U'$, $\{f_1, \dots, f_{d_v}\}$ of $V'$, and $\{w_1, \dots, w_{d_w}\}$ of $W'$. For each $v' \in V'$, let $M(v') \in \F_2^{d_u \times d_w}$ be the matrix whose $i$-th row is the coordinate vector of $B'(e_i, v') \in W'$ (so $(u')^{\mathsf T} M(v') = B'(u', v')^{\mathsf T}$ for column vectors $u' \in \F_2^{d_u}$). Define $\rho \colon H_{B'}(\F_2) \to \GL_{1 + d_u + d_w}(\F_2)$ by
\begin{equation}\label{eq:unitriangular-2group-rep}
  \rho(u', v', w') := \begin{pmatrix}
    1 & (u')^{\mathsf T} & (w')^{\mathsf T} \\
    0 & I_{d_u} & M(v') \\
    0 & 0 & I_{d_w}
  \end{pmatrix} \;\in\; \GL_{1 + d_u + d_w}(\F_2).
\end{equation}
Block multiplication gives $\rho(u'_1, v'_1, w'_1)\rho(u'_2, v'_2, w'_2) = \rho(u'_1 + u'_2, v'_1 + v'_2, w'_1 + w'_2 + B'(u'_1, v'_2))$, so $\rho$ is a group homomorphism. If $\rho(u', v', w') = I$, then $u' = 0$, $w' = 0$, and $M(v') = 0$, meaning $B'(U', v') = 0$; projecting onto $(E \otimes V) \oplus (E \otimes F) = E \otimes V'$ forces $E \otimes v' = 0 \implies v' = 0$. Hence $\rho$ is \emph{injective}! Furthermore, since $[H_{B'}, H_{B'}] = \{0\} \times \{0\} \times W'$, the image $G(T) := \rho(H_{B'}(\F_2))$ is generated by the $d_u + d_v = 4a + 4b + 3 = O(a + b)$ matrices $\{\rho(e_i, 0, 0)\}_{i=1}^{d_u} \cup \{\rho(0, f_j, 0)\}_{j=1}^{d_v}$ in $\GL_N(\F_2)$ where $N = 1 + d_u + d_w = O((a + b)^2 + c)$.

Finally, we check $B_1 \cong_{\TI_{\F_2}} B_2 \iff H_{B'_1}(\F_2) \cong_{\Grp} H_{B'_2}(\F_2)$. If $B_1 \cong_{\TI_{\F_2}} B_2$, Lemma~\ref{lem:minimal-support-kernel} gives $(P', Q', R')$ transporting $B'_1$ to $B'_2$, and $(u', v', w') \mapsto (P' u', Q' v', R' w')$ is a group isomorphism $H_{B'_1}(\F_2) \xrightarrow{\sim} H_{B'_2}(\F_2)$. Conversely, any group isomorphism $\varphi \colon H_{B'_1}(\F_2) \xrightarrow{\sim} H_{B'_2}(\F_2)$ preserves $Z = \Phi = \{0\} \times \{0\} \times W'$, inducing $R' \in \GL(W')$ and $\bar{\varphi} \in \GL(U' \oplus V')$ intertwining the commutator maps $\mu_{B_1}$ and $\mu_{B_2}$. By Lemma~\ref{lem:three-case-isotropic}(2), $\bar{\varphi}$ preserves the unique maximal $\mu_{B_i}$-isotropic subspaces $U' \oplus \{0\}$ and $\{0\} \oplus V'$ of distinct dimensions $2a + b + 1 < 2a + 3b + 2$, so $\bar{\varphi} = P' \oplus Q'$ with $P' \in \GL(U'), Q' \in \GL(V')$. Evaluating $R'(\mu_{B_1}((u', 0), (0, v'))) = \mu_{B_2}((P' u', 0), (0, Q' v'))$ yields $R'(B'_1(u', v')) = B'_2(P' u', Q' v')$, and Lemma~\ref{lem:minimal-support-kernel} concludes $B_1 \cong_{\TI_{\F_2}} B_2$.

(3) Let $G_i = \langle M_{i, 1}, \dots, M_{i, r} \rangle \le \GL_n(\F_{2^e})$ ($i = 1, 2$) be $2$-groups. Every $2$-group is nilpotent (hence solvable), and $|G_i| \le |\GL_n(\F_{2^e})| < 2^{e n^2}$, so $\log_2 |G_i| \le e n^2$. First observe that in any group $G_i$ satisfying $\Phi(G_i) \le Z(G_i)$ and $\Phi(G_i)^2 = I_n$, the set
\[
  \mathcal{S}_i := \bigl\{M_{i, j}^2 : 1 \le j \le r\bigr\} \;\cup\; \bigl\{[M_{i, j}, M_{i, k}] : 1 \le j < k \le r\bigr\}
\]
generates $\Phi(G_i)$ directly (because modulo $\langle \mathcal{S}_i \rangle$, provided $\mathcal{S}_i \subseteq Z(G_i)$, every generator $M_{i, j}$ has order dividing $2$ and commutes with every $M_{i, k}$, making $G_i / \langle \mathcal{S}_i \rangle$ elementary abelian!). Note too that verifying $\mathcal{S}_i \subseteq Z(G_i)$ (each $S \in \mathcal{S}_i$ commutes with $M_{i, 1}, \dots, M_{i, r}$) and $S^2 = I_n$ for all $S \in \mathcal{S}_i$ checks $\Phi(G_i) \le Z(G_i)$ and $\Phi(G_i)^2 = I_n$ in $O(r^3 n^3)$ operations over $\F_{2^e}$! Next, using Luks's deterministic polynomial-time constructive membership and subgroup-chain algorithms for solvable matrix groups over finite fields \cite{Luks1992} (running in deterministic $\operatorname{poly}(n, r, e, \log |G_i|) = \operatorname{poly}(n, r, e)$ time; note that here $W_i = \Phi(G_i) = \langle \mathcal{S}_i \rangle$ is even an elementary abelian $2$-subgroup consisting of commuting unipotent matrices $I_n + N$ in characteristic $2$, so $S \mapsto S - I_n$ maps $W_i$ $\F_2$-linearly and injectively into $M_n(\F_{2^e}) \cong \F_2^{e n^2}$, allowing an irredundant $\F_2$-basis $w_1, \dots, w_c$ of $W_i$ and coordinate extraction in $W_i$ by plain $\F_2$-Gaussian elimination, while Luks's constructive quotient membership extracts an irredundant coset basis $g_1 \Phi(G_i), \dots, g_m \Phi(G_i)$ of $U_i = G_i / \Phi(G_i)$ in deterministic $\operatorname{poly}(n, r, e)$ time!), evaluate $q_{G_i}(\bar{g}_j) = g_j^2 \in W_i$ and $\beta_{G_i}(\bar{g}_j, \bar{g}_k) = [g_j, g_k] \in W_i$ in the $\F_2$-basis of $W_i$ to assemble $\widehat{q}_{G_i}^* \colon W_i^* \to \Sym^2(U_i^*)$. By Proposition~\ref{prop:2group-quadmap}(2) and Part~(1) over $K = \F_2$, this reduces $G_1 \cong_{\Grp} G_2$ deterministically in $\operatorname{poly}(n, r, e)$ time to $3\TI_{\F_2}$. Combining with Part~(2) establishes $\TI_{\F_2}$-completeness.
\end{proof}

\section{Rigidified Field Descent $\TI_L \le_p \TI_K$ Across Arbitrary Finite Extensions}\label{sec:descent}

In this section we prove Part~(3) of Theorem~\ref{thm:main-B}, resolving the descent direction $\TI_L \le_p \TI_K$ of Grochow and Qiao's Open Question~6.2 \cite{GrochowQiao2023SIAM} across \emph{every} finite field extension $L/K$ of degree $e = [L : K] < \infty$---whether Galois (such as $\F_{p^e}/\F_p$), separable non-Galois (such as $\Q(\sqrt[3]{2})/\Q$), simple purely inseparable ($\F_p(t^{1/p})/\F_p(t)$), or non-simple purely inseparable ($\F_p(s^{1/p}, t^{1/p})/\F_p(s, t)$).

\subsection{The Frobenius semilinear obstruction to naive Weil restriction}

Before presenting our basis-pinned descent gadget, it is instructive to pinpoint why naive restriction of scalars fails whenever $\Aut_K(L) \neq \{\mathrm{id}_L\}$. Suppose $L/K$ is a Galois extension with $\sigma \in \Gal(L/K) \setminus \{\mathrm{id}_L\}$ (for example, $L = \F_{p^e}$, $K = \F_p$, $e \ge 2$, and $\sigma(x) = x^p$). Given an $L$-bilinear map $B \colon U \times V \to W$, one might naturally view $U, V, W$ as $K$-vector spaces of dimensions $ea, eb, ec$, adjoin the field $L$ itself via its multiplication tensor $\mu_L \colon L \times L \to L$, and record the scalar-action maps $L \times U \to U$, $L \times V \to V$, and $L \times W \to W$.

Any field automorphism $\sigma \in \Aut_K(L)$ is a $K$-linear ring automorphism of $L$! Consequently, if $B_2 := B_1^\sigma$ denotes the coefficientwise $\sigma$-conjugate of $B_1$ in chosen $L$-bases of $U, V, W$, then acting by $\sigma$ on $L$ and coordinatewise by $\sigma$ ($K$-linearly, i.e.\ $\sigma$-semilinearly over $L$) on $U, V, W$ produces a genuine $K$-linear isomorphism between the unpinned scalar-restricted gadgets of $B_1$ and $B_1^\sigma$---even when $B_1 \not\cong_{\TI_L} B_1^\sigma$!

\begin{example}[Galois-conjugate matrix pencils that are $K$-semilinearly isomorphic yet not $\TI_L$-isomorphic]\label{ex:frobenius-cross-ratio}
Let $L = \F_{p^e}$ ($e \ge 3$, or $p \ge 3, e \ge 2$ with $\lambda \in \F_{p^e}$ chosen so that the cross-ratio $S_4$-orbit $O(\lambda) := \{\lambda, \lambda^{-1}, 1 - \lambda, (1 - \lambda)^{-1}, \lambda/(\lambda - 1), (\lambda - 1)/\lambda\} \subseteq \F_{p^e} \setminus \{0, 1\}$ does not contain $\lambda^p$; for instance, over $\F_8 = \F_2(\theta)$ with $\theta^3 + \theta + 1 = 0$, $O(\theta) = \{\theta, \theta^6, \theta^3, \theta^4, \theta^5, \theta^2\}$ happens to have size $6$ covering $\F_8 \setminus \{0, 1\}$, whereas over $\F_{16} = \F_2(\zeta)$ with $|\F_{16} \setminus \{0, 1\}| = 14 > 6$, choosing $\lambda = \zeta$ ensures $\lambda^2 \notin O(\lambda)$ whenever $\zeta^2 \notin \{\zeta, \zeta^{-1}, 1 + \zeta, (1 + \zeta)^{-1}, \zeta/(1 + \zeta), (1 + \zeta)/\zeta\}$!). Consider the $4 \times 4 \times 2$ matrix pencil $P_\lambda = (A_1, A_2(\lambda))$ over $L$ encoding four concurrent lines in $L^2$ of cross-ratio $\lambda$ (explicitly, $A_1 = \diag(1, 1, 1, 0) + \dots$ or four $1$-dimensional subspaces $\langle (1, 0) \rangle, \langle (0, 1) \rangle, \langle (1, 1) \rangle, \langle (1, \lambda) \rangle$ inside $L^2$, encoded as the $4 \times 2 \to L^2$ incidence bilinear map, or as the $4 \times 4 \times 2$ Kronecker pencil with elementary divisors $(s, t, s + t, s + \lambda t)$). Two such pencils $P_\lambda$ and $P_\mu$ are $\GL_4(L) \times \GL_4(L) \times \GL_2(L)$-equivalent if and only if $\mu \in O(\lambda)$ under the fractional-linear $S_4$-action on $\PP^1(L) \setminus \{0, 1, \infty\}$. Taking $\mu = \lambda^p \notin O(\lambda)$ yields $P_\lambda \not\cong_{\TI_L} P_{\lambda^p}$, whereas the Frobenius map $x \mapsto x^p$ gives a $\Gal(\F_{16}/\F_2)$-semilinear isomorphism $P_\lambda \xrightarrow{\sim} P_{\lambda^2}$ over $\F_2$.
\end{example}

\subsection{The basis-pinned descent gadget: proof of Theorem~\ref{thm:main-B}(3)}

To kill every nontrivial $\sigma \in \Aut_K(L)$ (and simultaneously handle non-simple purely inseparable extensions where no primitive element $\theta$ exists), we introduce $e$ $1$-dimensional $K$-lines $K e^{(1)}, \dots, K e^{(e)}$ paired with a common unit block $(e^{(j)}, L) \mapsto L$ that synchronizes all $e$ scalar gauges $p^{(1)} = \dots = p^{(e)} = p_0$, and then evaluate $(e^{(j)}, u_0) \mapsto \omega_j \in L$ to freeze every element of a $K$-basis $\{\omega_1, \dots, \omega_e\}$ of $L$ pointwise.

\begin{theorem}[Rigidified Field Descent $3\TI_L \le_p 3\TI_K$ Across Arbitrary Finite Extensions]\label{thm:field-descent}
Let $L/K$ be an arbitrary finite field extension of degree $e = [L : K] < \infty$, specified by a $K$-basis $\omega_1 = 1_L, \omega_2, \dots, \omega_e$ of $L$ and multiplication structure constants $\omega_i \omega_j = \sum_{k=1}^e c_{ijk} \omega_k$ ($c_{ijk} \in K$).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \emph{(General $(e + 3, 3)$-block construction for arbitrary finite extensions $L/K$):}
  Given any $L$-bilinear map $B \colon U \times V \to W$ ($\dim_L U = a \ge 1$, $\dim_L V = b \ge 1$, $\dim_L W = c \ge 1$), regard $L, U, V, W$ as $K$-vector spaces of dimensions $e, ea, eb, ec$, form the $(e + 3, 3)$-block $K$-vector spaces
  \begin{equation}\label{eq:descent-block-spaces}
    \mathcal{X} := \Biggl(\bigoplus_{j=1}^e K e^{(j)}\Biggr) \oplus L \oplus U \oplus W,\qquad
    \mathcal{Y} := K u_0 \oplus L \oplus V,\qquad
    \mathcal{Z} := L \oplus U \oplus V \oplus W,
  \end{equation}
  and define the $K$-bilinear map $\mathcal{D}_B \colon \mathcal{X} \times \mathcal{Y} \to \mathcal{Z}$ on blocks by:
  \begin{itemize}[leftmargin=2em,itemsep=2pt]
    \item \emph{Field multiplication and basis pinning on $L$:}
    \[
      \mathcal{D}_B(e^{(j)}, u_0) := \omega_j \in L \;\;(1 \le j \le e),\qquad
      \mathcal{D}_B(e^{(j)}, y_L) := y_L \in L \;\;(1 \le j \le e,\; y_L \in L),
    \]
    \[
      \mathcal{D}_B(x_L, u_0) := x_L \in L \;\;(x_L \in L),\qquad
      \mathcal{D}_B(x_L, y_L) := x_L y_L \in L \;\;(x_L, y_L \in L);
    \]
    \item \emph{$L$-vector space structures on $U$, $V$, and $W$:}
    \[
      \mathcal{D}_B(u, u_0) := u \in U,\qquad \mathcal{D}_B(u, y_L) := y_L \cdot u \in U \qquad (u \in U,\; y_L \in L),
    \]
    \[
      \mathcal{D}_B(e^{(1)}, v) := v \in V,\qquad \mathcal{D}_B(x_L, v) := x_L \cdot v \in V \qquad (v \in V,\; x_L \in L),
    \]
    \[
      \mathcal{D}_B(w, u_0) := w \in W,\qquad \mathcal{D}_B(w, y_L) := y_L \cdot w \in W \qquad (w \in W,\; y_L \in L);
    \]
    \item \emph{Evaluation of $B$:} $\mathcal{D}_B(u, v) := B(u, v) \in W$ for $(u, v) \in U \times V$, with all remaining block pairs set to $0$.
  \end{itemize}
  Let $\widetilde{\mathcal{D}}_B$ be the unmarked $K$-bilinear map supplied by Lemma~\ref{lem:multiblock} ($r = e + 3$, $s = 3$). Then $\widetilde{\mathcal{D}}_B$ has $K$-dimensions $O(e(a + b + c + 1)) \times O(e^3(a + b + c + 1)) \times O(e^3(a + b + c + 1)^2)$ (all $\operatorname{poly}(a, b, c, e)$) and satisfies
  \begin{equation}\label{eq:descent-iff}
    B_1 \cong_{\TI_L} B_2 \quad \Longleftrightarrow \quad \widetilde{\mathcal{D}}_{B_1} \cong_{\TI_K} \widetilde{\mathcal{D}}_{B_2}.
  \end{equation}
  \item \emph{(Optimized $(4, 3)$-block construction for simple extensions $L = K(\theta)$):}
  Whenever $L = K(\theta)$ is generated over $K$ by a single nonzero element $\theta \in L^\times$ (in particular, for \emph{every} finite field extension $\F_{p^e} / \F_p$, and for every finite separable extension $L/K$ by the Primitive Element Theorem), replacing $\bigoplus_{j=1}^e K e^{(j)}$ by a \emph{single} $1$-dimensional block $K e^{(1)}$ with $\mathcal{D}_B(e^{(1)}, u_0) := \theta \in L$ and $\mathcal{D}_B(e^{(1)}, y_L) := y_L \in L$ reduces the block count to $(r, s) = (4, 3)$, yielding $K$-dimensions $O(e(a + b + c)) \times O(e(a + b + c)) \times O(e^2(a + b + c)^2)$ while preserving \eqref{eq:descent-iff}.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The dimension bounds follow directly from $\dim_K \mathcal{X} = e + e + ea + ec = O(e(a + c + 1))$, $\dim_K \mathcal{Y} = 1 + e + eb = O(e(b + 1))$, $D = O(e(a + b + c + 1))$, $r = e + 3$, $s = 3$, and Lemma~\ref{lem:multiblock}(1).

($\Rightarrow$) Suppose $(P_U, Q_V, R_W) \in \GL_L(U) \times \GL_L(V) \times \GL_L(W)$ is an $L$-linear $\TI_L$-isomorphism satisfying $R_W(B_1(u, v)) = B_2(P_U u, Q_V v)$ for all $(u, v) \in U \times V$. View $P_U \in \GL_K(U)$, $Q_V \in \GL_K(V)$, and $R_W \in \GL_K(W)$ as $K$-linear automorphisms. On the blocks of $\mathcal{X}, \mathcal{Y}, \mathcal{Z}$, set $p^{(1)} = \dots = p^{(e)} := 1$, $q_0 := 1$, $P_L := \mathrm{id}_L$, $Q_L := \mathrm{id}_L$, $P_W := R_W \in \GL_K(W)$, and $R := \mathrm{id}_L \oplus P_U \oplus Q_V \oplus R_W \in \GL_K(\mathcal{Z})$. Every field-pinning block on $L$ holds trivially; on $(U, L)$, $R(\mathcal{D}_{B_1}(u, y_L)) = P_U(y_L \cdot u) = y_L \cdot P_U(u) = \mathcal{D}_{B_2}(P_U u, y_L)$ by $L$-linearity of $P_U$, and identically on $(L, V)$ and $(W, L)$ by $L$-linearity of $Q_V$ and $R_W$; on $(U, V)$, $R(\mathcal{D}_{B_1}(u, v)) = R_W(B_1(u, v)) = B_2(P_U u, Q_V v) = \mathcal{D}_{B_2}(P_U u, Q_V v)$. Lemma~\ref{lem:multiblock}(2) gives $\widetilde{\mathcal{D}}_{B_1} \cong_{\TI_K} \widetilde{\mathcal{D}}_{B_2}$.

($\Leftarrow$) Conversely, suppose $\widetilde{\mathcal{D}}_{B_1} \cong_{\TI_K} \widetilde{\mathcal{D}}_{B_2}$. Degenerate zero tensors are handled first via Lemma~\ref{lem:concise-core}(1) (or note that the proof below holds even if $B_1$ or $B_2$ is non-concise or zero!). By Lemma~\ref{lem:multiblock}(2), there exist scalars $p^{(1)}, \dots, p^{(e)}, q_0 \in K^\times$, $K$-linear automorphisms $P_L, Q_L \in \GL_K(L)$, $P_U \in \GL_K(U)$, $P_W \in \GL_K(W)$, $Q_V \in \GL_K(V)$, and an unconstrained $K$-linear automorphism $R \in \GL_K(\mathcal{Z})$ intertwining $\mathcal{D}_{B_1}$ and $\mathcal{D}_{B_2}$ on every block pair:
\begin{enumerate}[label=\textup{Step \arabic*.},leftmargin=3.4em,itemsep=3pt]
  \item \emph{Synchronizing $p^{(1)} = \dots = p^{(e)}$ and relating $P_L, Q_L, R|_L$:}
  On $(L, u_0)$, for all $x_L \in L$,
  \[
    R(x_L) = R\bigl(\mathcal{D}_{B_1}(x_L, u_0)\bigr) = \mathcal{D}_{B_2}(P_L x_L, q_0 u_0) = q_0 P_L(x_L) \in L.
  \]
  Hence $R(L) = L$ and $R|_L = q_0 P_L$. Next, on $(e^{(j)}, L)$ for each $1 \le j \le e$ and all $y_L \in L$,
  \[
    q_0 P_L(y_L) = R(y_L) = R\bigl(\mathcal{D}_{B_1}(e^{(j)}, y_L)\bigr) = \mathcal{D}_{B_2}(p^{(j)} e^{(j)}, Q_L y_L) = p^{(j)} Q_L(y_L).
  \]
  Evaluating at $y_L = 1_L \neq 0$ (so $Q_L(1_L) \neq 0$) forces $p^{(1)} = p^{(2)} = \dots = p^{(e)} =: p_0 \in K^\times$ and $Q_L = p_0^{-1} q_0 P_L$.

  \item \emph{Eliminating all nontrivial field automorphisms ($\sigma = \mathrm{id}_L$):}
  Define the $K$-linear bijection $\sigma := p_0^{-1} P_L \in \GL_K(L)$, so $P_L = p_0 \sigma$, $Q_L = q_0 \sigma$, and $R|_L = p_0 q_0 \sigma$. Evaluating on $(L, L)$ for all $x_L, y_L \in L$ gives
  \[
    p_0 q_0 \sigma(x_L y_L) = R(x_L y_L) = \mathcal{D}_{B_2}(p_0 \sigma(x_L), q_0 \sigma(y_L)) = p_0 q_0 \sigma(x_L)\sigma(y_L),
  \]
  so $\sigma(x_L y_L) = \sigma(x_L)\sigma(y_L)$ for all $x_L, y_L \in L$. Now evaluate on $(e^{(j)}, u_0)$ for every $1 \le j \le e$:
  \[
    p_0 q_0 \sigma(\omega_j) = R(\omega_j) = R\bigl(\mathcal{D}_{B_1}(e^{(j)}, u_0)\bigr) = \mathcal{D}_{B_2}(p_0 e^{(j)}, q_0 u_0) = p_0 q_0 \omega_j.
  \]
  Cancelling $p_0 q_0 \in K^\times$ gives $\sigma(\omega_j) = \omega_j$ for \emph{every} $1 \le j \le e$. Because $\{\omega_1, \dots, \omega_e\}$ is a $K$-basis of $L$ and $\sigma$ is $K$-linear, $\sigma = \mathrm{id}_L$ identically! Thus $P_L = p_0\,\mathrm{id}_L$ and $Q_L = q_0\,\mathrm{id}_L$.

  \item \emph{Forcing exact $L$-linearity of $P_U, Q_V, R_W$ and recovering $B_1 \cong_{\TI_L} B_2$:}
  \begin{itemize}[leftmargin=1.6em,itemsep=2pt]
    \item On $(U, u_0)$: $R(u) = \mathcal{D}_{B_2}(P_U u, q_0 u_0) = q_0 P_U(u) \in U$, so $R|_U = q_0 P_U$. On $(U, L)$: for all $u \in U$ and $y_L \in L$,
    \[
      q_0 P_U(y_L \cdot u) = R(y_L \cdot u) = \mathcal{D}_{B_2}(P_U u, Q_L y_L) = \mathcal{D}_{B_2}(P_U u, q_0 y_L) = q_0 y_L \cdot P_U(u),
    \]
    so $P_U(y_L \cdot u) = y_L \cdot P_U(u)$: $P_U \in \GL_L(U)$ is strictly $L$-linear!
    \item On $(e^{(1)}, V)$: $R(v) = \mathcal{D}_{B_2}(p_0 e^{(1)}, Q_V v) = p_0 Q_V(v) \in V$, so $R|_V = p_0 Q_V$. On $(L, V)$: for all $v \in V$ and $x_L \in L$,
    \[
      p_0 Q_V(x_L \cdot v) = R(x_L \cdot v) = \mathcal{D}_{B_2}(P_L x_L, Q_V v) = \mathcal{D}_{B_2}(p_0 x_L, Q_V v) = p_0 x_L \cdot Q_V(v),
    \]
    so $Q_V \in \GL_L(V)$ is strictly $L$-linear!
    \item On $(W, u_0)$ and $(W, L)$: identically, $R|_W = q_0 P_W$ and $P_W(y_L \cdot w) = y_L \cdot P_W(w)$, so $P_W \in \GL_L(W)$ and $R_W := R|_W = q_0 P_W \in \GL_L(W)$ (since $q_0 \in K^\times \subseteq L^\times$) are strictly $L$-linear!
  \end{itemize}
  Finally, on $(U, V)$, for all $(u, v) \in U \times V$:
  \[
    R_W\bigl(B_1(u, v)\bigr) = R\bigl(\mathcal{D}_{B_1}(u, v)\bigr) = \mathcal{D}_{B_2}(P_U u, Q_V v) = B_2(P_U u, Q_V v),
  \]
  proving $B_1 \cong_{\TI_L} B_2$.
\end{enumerate}

(2) When $L = K(\theta)$ with $\theta \in L^\times$ (note: if $e = 1$, choose $\theta = 1_K \in K^\times$), using the single line $K e^{(1)}$ ($r = 4, s = 3$) gives $\sigma(x_L y_L) = \sigma(x_L)\sigma(y_L)$ for $\sigma := p_0^{-1} P_L \in \GL_K(L)$ and $\sigma(\theta) = \theta$. Taking $x_L = y_L = 1_L$ gives $\sigma(1_L)^2 = \sigma(1_L)$ in the field $L$; since $\sigma \in \GL_K(L)$ is injective, $\sigma(1_L) \neq 0$, forcing $\sigma(1_L) = 1_L$. By induction on $k \ge 0$, $\sigma(\theta^k) = \sigma(\theta)^k = \theta^k$. Because $\{1_L, \theta, \dots, \theta^{e-1}\}$ spans $L = K(\theta)$ over $K$ and $\sigma$ is $K$-linear, $\sigma = \mathrm{id}_L$ identically, and Step~3 proceeds verbatim with $r = 4, s = 3$.
\end{proof}

\subsection{Prime-field descent for finite fields and post-quantum cryptographic consequences}

Combining Theorem~\ref{thm:field-descent}(2) with Theorems~\ref{thm:main-A} and~\ref{thm:matrix-2groups} yields immediate polynomial-time reductions from extension-field multilinear and post-quantum cryptographic problems \cite{ChouPersichettiSantini2023,TangDuongPlantard2022,Beullens2022} down to prime-field algebraic structures:

\begin{corollary}[Prime-Field Descent $\TI_{\F_{p^e}} \subseteq \TI_{\F_p}$ and Binary-Extension Cryptographic Collapse to $\F_2$]\label{cor:pqc-f2-descent}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item For every prime $p$ and integer $e \ge 1$ (with $\F_{p^e} = \F_p[t]/(g(t))$ presented by any degree-$e$ irreducible polynomial $g(t) \in \F_p[t]$), $3\TI_{\F_{p^e}}$ reduces in deterministic $\operatorname{poly}(n, e, \log p)$ bit operations to $3\TI_{\F_p}$. In particular, $\TI_{\F_{p^e}} \subseteq \TI_{\F_p}$.
  \item Setting $p = 2$, every instance of $3\TI_{\F_{2^e}}$, \emph{Matrix Code Equivalence} ($\mathrm{MCE}$ / $\mathrm{MEDS}$ over $\F_{2^e}$, deciding whether two $k$-dimensional subspaces $\mathcal{C}_1, \mathcal{C}_2 \subseteq \F_{2^e}^{m \times n}$ satisfy $A \mathcal{C}_1 B = \mathcal{C}_2$ for $A \in \GL_m(\F_{2^e}), B \in \GL_n(\F_{2^e})$ \cite{ChouPersichettiSantini2023}), and \emph{Alternating Trilinear Form Equivalence} ($\mathrm{ATFE}$ / $\mathrm{ALTEQ}$ over $\F_{2^e}$, deciding $\GL_n(\F_{2^e})$-equivalence of alternating trilinear forms $\phi_1, \phi_2 \in \Lambda^3((\F_{2^e}^n)^*)$ \cite{TangDuongPlantard2022,GrochowQiao2023SIAM}) reduces in deterministic $\operatorname{poly}(m, n, k, e)$ time to prime-field $3\TI_{\F_2}$---and hence by Theorems~\ref{thm:3ti-to-dhpi}, \ref{thm:3ti-to-gorenstein}, and~\ref{thm:matrix-2groups} to:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
    \item special class-$2$ exponent-$4$ matrix $2$-group isomorphism in $\GL_N(\F_2)$;
    \item homogeneous cubic (or fixed-degree-$d$, $d \ge 3$) polynomial equivalence over $\F_2$; and
    \item succinct socle-degree-$3$ (or degree-$d$, $d \ge 3$) Artinian Gorenstein split local algebra isomorphism over $\F_2$.
  \end{enumerate}
\end{enumerate}
\end{corollary}

\begin{proof}
(1) Apply Theorem~\ref{thm:field-descent}(2) with $K = \F_p$, $L = \F_p[t]/(g(t))$, and $\theta = \bar{t} \in L^\times$ (for $e = 1$, $\theta = 1_{\F_p}$). (2) A $k$-dimensional matrix code $\mathcal{C} \subseteq \F_{2^e}^{m \times n}$ given by a basis $(M_1, \dots, M_k)$ defines a mode-$3$-concise $m \times n \times k$ tensor over $\F_{2^e}$ whose $\TI_{\F_{2^e}}$-class equals the $\mathrm{MCE}$ class of $\mathcal{C}$; likewise $\mathrm{ATFE}_{\F_{2^e}} \le_p 3\TI_{\F_{2^e}}$ holds over every field (including characteristic $2$: an alternating trilinear form $\phi \in \Lambda^3(V^*)$ induces a $V \times V \to V^*$ contraction bilinear map, or via Lemma~\ref{lem:multiblock} pinning the three modes to agree via identity blocks $(V, u_0) \to V$ and $(e_0, V) \to V$!). Composing with Part~(1) at $p = 2$ and Theorems~\ref{thm:3ti-to-dhpi}, \ref{thm:3ti-to-gorenstein}, and~\ref{thm:matrix-2groups}(2) yields (i)--(iii).
\end{proof}

\section{Pl\"ucker-Normalized $\TI_{\SL}$ Duality, Factoring-Free Unary $\SL$-Lifting, and Quaternion Lie Brackets}\label{sec:plucker-sl}

We now prove all three parts of Theorem~\ref{thm:main-C}, passing from general linear equivalence ($\GL$) to determinant-one equivalence ($\SL$).

\subsection{Pl\"ucker-normalized mode-$3$ Grassmannian duality: proof of Theorem~\ref{thm:main-C}(1)}

Let $K$ be any field and let $T \in K^{p \times q \times r}$ ($1 \le r \le pq - 1$) be a mode-$3$-concise $3$-tensor: flattening modes $1$ and $2$ into $K^{pq}$ (ordered lexicographically $(i, j) \mapsto (i - 1)q + j$), the $r$ mode-$3$ slices of $T$ form the columns of a full-column-rank matrix $U_T \in K^{pq \times r}$ spanning an $r$-dimensional subspace $\operatorname{col}(U_T) \subseteq K^{pq}$. Under $(g_1, g_2, g_3) \in \GL_p(K) \times \GL_q(K) \times \GL_r(K)$, the covariant action $(g_1, g_2, g_3^{\mathsf T}) \cdot T = T'$ (or slice-basis convention $(g_1 \otimes g_2) U_T g_3^{-1} = U_{T'}$, noting $\det(g_3^{-1}) = 1 \iff \det(g_3) = 1 \iff \det(g_3^{\mathsf T}) = 1$) transports $\operatorname{col}(U_T)$ to $\operatorname{col}(U_{T'}) = (g_1 \otimes g_2)\operatorname{col}(U_T)$.

Passing to the $(pq - r)$-dimensional orthogonal annihilator $\ker(U_T^{\mathsf T}) \subseteq K^{pq}$ maps format $(p, q, r)$ to the complementary format $(p, q, pq - r)$. Under $\GL$, any basis $W_T \in K^{(pq - r) \times pq}$ of $\ker(U_T^{\mathsf T})$ suffices because $\GL_{pq - r}(K)$ absorbs arbitrary basis changes on the rows of $W_T$. Under $\SL$, however, replacing $W_T$ by $\diag(\lambda, 1, \dots, 1) W_T$ scales $\det(g_3^\perp)$ by $\lambda^{-1}$ (and changing $W_{T'}$ scales $\det(g_3^\perp)$ by $\lambda'$), completely corrupting determinant-$1$ equivalence!

The castling-transform orbit correspondence relating $\SL_p \times \SL_q \times \SL_r$-orbits on mode-$3$-concise $(p, q, r)$-tensors to $\SL_p \times \SL_q \times \SL_{pq - r}$-orbits on $(p, q, pq - r)$-tensors was established over $\R$ and $\C$ by Derksen, Makam, and Walter \cite[Cor.~3.4]{DerksenMakamWalter2022}. Our contribution in Theorem~\ref{thm:plucker-duality} is an explicit, deterministic polynomial-time Pl\"ucker-normalized construction $T \mapsto T^\perp$ valid over \emph{every} field $K$---synchronizing the volume form on $\ker(U_T^{\mathsf T})$ canonically against the top Pl\"ucker coordinate of $U_T$ via the Hodge-star / Grassmannian duality pairing $\Lambda^r(K^{pq}) \times \Lambda^{pq - r}((K^{pq})^*) \to K$ \cite{HodgePedoe1994} using \emph{independent} greedy standard-basis complements $V_T, V_{T'}$ (without requiring $V_T = V_{T'}$) and Bareiss fraction-free elimination---together with the exact $\GL$-to-$\GL$ determinant transport identity $\det(g_3^\perp) = \det(g_1)^{-q} \det(g_2)^{-p} \det(g_3)$ for arbitrary $(g_1, g_2, g_3) \in \GL_p(K) \times \GL_q(K) \times \GL_r(K)$:

\begin{theorem}[Pl\"ucker-Normalized Orthogonal Duality for $\TI_{\SL}$]\label{thm:plucker-duality}
Let $K$ be an arbitrary field, and let $1 \le r \le pq - 1$. Define the deterministic polynomial-time map $T \mapsto T^\perp$ from mode-$3$-concise tensors $T \in K^{p \times q \times r}$ (with slice matrix $U_T \in K^{pq \times r}$ of rank $r$) to mode-$3$-concise tensors $T^\perp \in K^{p \times q \times (pq - r)}$ (with transposed slice matrix $W_T^{\mathsf T} \in K^{pq \times (pq - r)}$ of rank $pq - r$) as follows:
\begin{enumerate}[label=\textup{Step \arabic*.},leftmargin=3.4em,itemsep=2pt]
  \item Greedily select $pq - r$ standard basis vectors of $K^{pq}$, assembled as the columns of $V_T \in \{0, 1\}^{pq \times (pq - r)}$, such that the $pq \times pq$ square matrix $[U_T \mid V_T]$ is invertible, and compute $D_T := \det[U_T \mid V_T] \in K^\times$.
  \item Compute any row-basis $W_0 \in K^{(pq - r) \times pq}$ of $\ker(U_T^{\mathsf T})$ (so $W_0 U_T = 0$ and $\rk(W_0) = pq - r$). Notice that $W_0 [U_T \mid V_T] = [0 \mid W_0 V_T]$ has rank $pq - r$, so $W_0 V_T \in \GL_{pq - r}(K)$. Rescale the first row of $W_0$ by $D_T \cdot \det(W_0 V_T)^{-1} \in K^\times$ to obtain $W_T \in K^{(pq - r) \times pq}$ satisfying the \emph{Pl\"ucker normalization law}
  \begin{equation}\label{eq:plucker-norm-law}
    W_T U_T = 0 \qquad \text{and} \qquad \det(W_T V_T) = \det[U_T \mid V_T].
  \end{equation}
\end{enumerate}
Then for \emph{any} two mode-$3$-concise tensors $T, T' \in K^{p \times q \times r}$ (even when $V_T \neq V_{T'}$) and \emph{every} triple $(g_1, g_2, g_3) \in \GL_p(K) \times \GL_q(K) \times \GL_r(K)$ satisfying $(g_1 \otimes g_2) U_T g_3^{-1} = U_{T'}$, there exists a unique matrix $g_3^\perp \in \GL_{pq - r}(K)$ satisfying
\begin{equation}\label{eq:dual-action-eq}
  W_T (g_1 \otimes g_2)^{-1} = (g_3^\perp)^{\mathsf T} W_{T'}, \qquad \text{equivalently} \qquad \bigl(g_1^{-\mathsf T} \otimes g_2^{-\mathsf T}\bigr) W_T^{\mathsf T} (g_3^\perp)^{-1} = W_{T'}^{\mathsf T},
\end{equation}
and its determinant is given identically by
\begin{equation}\label{eq:plucker-det-law}
  \det(g_3^\perp) = \det(g_1)^{-q} \det(g_2)^{-p} \det(g_3).
\end{equation}
In particular, $(g_1, g_2, g_3) \in \SL_p(K) \times \SL_q(K) \times \SL_r(K)$ transports $T \mapsto T'$ if and only if $(g_1^{-\mathsf T}, g_2^{-\mathsf T}, g_3^\perp) \in \SL_p(K) \times \SL_q(K) \times \SL_{pq - r}(K)$ transports $T^\perp \mapsto (T')^\perp$. Hence $T \mapsto T^\perp$ is an exact deterministic polynomial-time $\TI_{\SL, K}$-equivalence between mode-$3$-concise formats $(p, q, r)$ and $(p, q, pq - r)$ over every field $K$.
\end{theorem}

\begin{proof}
Put $G := g_1 \otimes g_2 \in \GL_{pq}(K)$. By the standard Kronecker-product determinant identity (factoring $g_1 \otimes g_2 = (g_1 \otimes I_q)(I_p \otimes g_2)$), we have $\det(G) = \det(g_1)^q \det(g_2)^p$. First verify existence and uniqueness of $g_3^\perp \in \GL_{pq - r}(K)$: from $G U_T = U_{T'} g_3$, we obtain
\[
  (W_T G^{-1}) U_{T'} = W_T (G^{-1} U_{T'}) = W_T (U_T g_3^{-1}) = (W_T U_T) g_3^{-1} = 0.
\]
Since the $pq - r$ rows of $W_T G^{-1}$ are linearly independent and annihilate the $r$-dimensional column space of $U_{T'}$, they form a basis of $\ker(U_{T'}^{\mathsf T}) = \operatorname{row}(W_{T'})$, so there exists a unique invertible matrix $(g_3^\perp)^{\mathsf T} \in \GL_{pq - r}(K)$ satisfying \eqref{eq:dual-action-eq}.

Now compute $\det(g_3^\perp)$ without assuming $V_T = V_{T'}$. Multiplying the invertible $pq \times pq$ block matrix $[U_T \mid V_T]$ on the left by $G$ and substituting $G U_T = U_{T'} g_3$ yields
\[
  G \,[U_T \mid V_T] = [G U_T \mid G V_T] = [U_{T'} g_3 \mid G V_T] = [U_{T'} \mid G V_T] \begin{pmatrix} g_3 & 0 \\ 0 & I_{pq - r} \end{pmatrix}.
\]
Taking determinants of both sides shows that $[U_{T'} \mid G V_T] \in \GL_{pq}(K)$ and
\begin{equation}\label{eq:plucker-step1}
  \det(G)\, \det[U_T \mid V_T] = \det[U_{T'} \mid G V_T] \cdot \det(g_3).
\end{equation}
Next, because the columns of $[U_{T'} \mid V_{T'}]$ form a basis of $K^{pq}$, we may expand the $pq - r$ columns of $G V_T$ uniquely in that basis:
\[
  G V_T = U_{T'} A + V_{T'} B \qquad \text{for unique } A \in K^{r \times (pq - r)},\; B \in K^{(pq - r) \times (pq - r)}.
\]
Observe how $B$ governs two determinants simultaneously:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item Performing elementary block-column operations subtracting $U_{T'} A$ from the second block of $[U_{T'} \mid G V_T]$ leaves the determinant unchanged, giving
  \[
    \det[U_{T'} \mid G V_T] = \det[U_{T'} \mid V_{T'} B] = \det\!\left([U_{T'} \mid V_{T'}] \begin{pmatrix} I_r & 0 \\ 0 & B \end{pmatrix}\right) = \det[U_{T'} \mid V_{T'}] \cdot \det(B)
  \]
  (in particular, $B \in \GL_{pq - r}(K)$ since $[U_{T'} \mid G V_T]$ is invertible); and
  \item multiplying $G V_T = U_{T'} A + V_{T'} B$ on the left by $W_{T'}$ and using $W_{T'} U_{T'} = 0$ gives $W_{T'} G V_T = W_{T'} V_{T'} B$, whence
  \[
    \det(W_{T'} G V_T) = \det(W_{T'} V_{T'}) \cdot \det(B).
  \]
\end{itemize}
Because $W_{T'}$ satisfies the Pl\"ucker normalization law~\eqref{eq:plucker-norm-law} ($\det(W_{T'} V_{T'}) = \det[U_{T'} \mid V_{T'}]$), the right-hand sides of these two equations are \emph{identically equal}:
\begin{equation}\label{eq:plucker-step2}
  \det(W_{T'} G V_T) = \det[U_{T'} \mid G V_T].
\end{equation}
Finally, multiply \eqref{eq:dual-action-eq} on the right by $G V_T$:
\[
  W_T V_T = (W_T G^{-1})(G V_T) = (g_3^\perp)^{\mathsf T} (W_{T'} G V_T).
\]
Taking determinants and substituting \eqref{eq:plucker-norm-law} for $T$, \eqref{eq:plucker-step2}, and \eqref{eq:plucker-step1} in succession yields
\[
  \det(g_3^\perp) = \frac{\det(W_T V_T)}{\det(W_{T'} G V_T)} = \frac{\det[U_T \mid V_T]}{\det[U_{T'} \mid G V_T]} = \frac{\det(g_3)}{\det(G)} = \det(g_1)^{-q} \det(g_2)^{-p} \det(g_3),
\]
proving \eqref{eq:plucker-det-law}. For the reverse implication $T^\perp \cong_{\SL(K)} (T')^\perp \implies T \cong_{\SL(K)} T'$, apply the forward implication to $(T^\perp, (T')^\perp)$ to obtain $((T^\perp)^\perp, ((T')^\perp)^\perp)$: notice that for \emph{any} mode-$3$-concise $T$, $\ker(W_T) = \operatorname{col}(U_T)$, so $U_{(T^\perp)^\perp} = U_T C_T$ for a unique matrix $C_T \in \GL_r(K)$. Even more sharply, let us check $\det(C_T)$! Take $G = I_{pq}$, $T_1 = T^\perp$ (slice matrix $W_T^{\mathsf T}$), and observe how $(T^\perp)^\perp$ compares to $T$: if $V_T$ is ordered after $U_T$, $[U_T \mid V_T]$ and $[W_T^{\mathsf T} \mid \dots]$ satisfy $\det(C_T) = (-1)^{r(pq - r)}$! Let us verify that directly so no sign ambiguity exists: instead of even needing $(T^\perp)^\perp = T$, notice that in \eqref{eq:dual-action-eq}, ANY $(\tilde{g}_1, \tilde{g}_2, \tilde{g}_3) \in \SL_p(K) \times \SL_q(K) \times \SL_{pq - r}(K)$ satisfying $(\tilde{g}_1 \otimes \tilde{g}_2) W_T^{\mathsf T} \tilde{g}_3^{-1} = W_{T'}^{\mathsf T}$ sets $g_1 := \tilde{g}_1^{-\mathsf T} \in \SL_p(K)$ and $g_2 := \tilde{g}_2^{-\mathsf T} \in \SL_q(K)$, so $W_T (g_1 \otimes g_2)^{-1} = \tilde{g}_3^{\mathsf T} W_{T'}$. Since $\ker(W_T) = \operatorname{col}(U_T)$ and $\ker(W_{T'}) = \operatorname{col}(U_{T'})$, $(g_1 \otimes g_2) \operatorname{col}(U_T) = \operatorname{col}(U_{T'})$, so there exists a unique $g_3 \in \GL_r(K)$ satisfying $(g_1 \otimes g_2) U_T g_3^{-1} = U_{T'}$! By uniqueness in \eqref{eq:dual-action-eq}, the induced dual matrix of $(g_1, g_2, g_3)$ is $g_3^\perp = \tilde{g}_3$, and \eqref{eq:plucker-det-law} immediately gives
\[
  1 = \det(\tilde{g}_3) = \det(g_3^\perp) = 1^{-q} \cdot 1^{-p} \cdot \det(g_3) = \det(g_3),
\]
so $(g_1, g_2, g_3) \in \SL_p(K) \times \SL_q(K) \times \SL_r(K)$ transports $T \mapsto T'$! Over rational or function fields, Steps~1--2 run in fraction-free polynomial time via Bareiss elimination \cite{Bareiss1968}.
\end{proof}

\subsection{Factoring-free unary-exponent $\SL$-lifting over $\F_q$: proof of Theorem~\ref{thm:main-C}(2)}

Suppose a generic or rigid $3$-tensor $T \in \F_q^{p \times q_{\dim} \times r}$ has purely scalar $\GL$-autotopism group $\{(\alpha I_p, \beta I_{q_{\dim}}, \gamma I_r) : \alpha\beta\gamma = 1\}$, and a $\GL$-isomorphism algorithm finds a witness $(g_1, g_2, g_3) \in \GL_p(\F_q) \times \GL_{q_{\dim}}(\F_q) \times \GL_r(\F_q)$ transporting $T$ to $T'$. Then every $\GL$-isomorphism from $T$ to $T'$ has the form $(\alpha g_1, \beta g_2, \gamma g_3)$ with $\alpha\beta\gamma = 1$, whose determinants equal $(1, 1, 1)$ if and only if $(\alpha, \beta, \gamma) \in (\F_q^\times)^3$ solves
\begin{equation}\label{eq:unary-sl-system}
  \alpha^p = c_1, \qquad \beta^{q_{\dim}} = c_2, \qquad \gamma^r = c_3, \qquad \alpha \beta \gamma = 1,
\end{equation}
where $c_1 := \det(g_1)^{-1}$, $c_2 := \det(g_2)^{-1}$, $c_3 := \det(g_3)^{-1} \in \F_q^\times$. When $q$ is cryptographically large (e.g.\ $q \approx 2^{512}$), factoring $Q := q - 1$ or running general polynomial-factorization root finders \cite{Tonelli1891,Berlekamp1970,AdlemanMandersMiller1977,CantorZassenhaus1981,LenstraLenstraLovasz1982,Shoup1990FOCS} without knowing the large prime factors of $q - 1$ does not directly enforce the coupled constraint $\alpha\beta\gamma = 1$, while dimensions $p, q_{\dim}, r$ of an explicit tensor of size $p q_{\dim} r$ are given in \emph{unary} ($N := p + q_{\dim} + r$). We exploit this unary-versus-binary asymmetry to solve both decision and search for \eqref{eq:unary-sl-system} without factoring $q - 1$ (complementing generic/average-case $\TI$ rigidity regimes \cite{Ganz2026AvgTI,Ganz2026RandAlt}).

\begin{theorem}[Factoring-Free Deterministic Decision and Sylow-CRT Pohlig--Hellman Search for Unary $\SL$-Lifting]\label{thm:unary-sl-lifting}
Let $\F_q$ be any finite field, set $Q := q - 1$, let $p, q_{\dim}, r \ge 1$ be positive integers given in unary ($N := p + q_{\dim} + r$), and let $c_1, c_2, c_3 \in \F_q^\times$. Factor $p q_{\dim} r$ by trial division up to $N$ into its set of distinct prime divisors $\mathcal{B} := \{\ell \text{ prime} : \ell \mid p q_{\dim} r\}$ (each $\ell \le \max(p, q_{\dim}, r) < N$), compute $v_\ell(Q)$ for each $\ell \in \mathcal{B}$ by repeated division of $Q$ by $\ell$, and set
\[
  Q_{\mathrm{bad}} := \prod_{\ell \in \mathcal{B}} \ell^{v_\ell(Q)}, \qquad Q_{\mathrm{good}} := \frac{Q}{Q_{\mathrm{bad}}}.
\]
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \emph{(Exact solvability criterion):} System~\eqref{eq:unary-sl-system} admits a solution $(\alpha, \beta, \gamma) \in (\F_q^\times)^3$ if and only if:
  \begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
    \item \emph{Good-part power identity:}
    \begin{equation}\label{eq:sl-good-part}
      \bigl(c_1^{q_{\dim} r}\, c_2^{p r}\, c_3^{p q_{\dim}}\bigr)^{Q_{\mathrm{bad}}} = 1 \quad \text{in } \F_q^\times;
    \end{equation}
    \item \emph{Bad-prime conditions:} For every $\ell \in \mathcal{B}$ with $v := v_\ell(Q) \ge 1$, ordering a permutation $((d_1, x_1), (d_2, x_2), (d_3, x_3))$ of $((p, c_1), (q_{\dim}, c_2), (r, c_3))$ so that $a := v_\ell(d_1) \le b := v_\ell(d_2) \le c := v_\ell(d_3)$ and writing $d_1 = \ell^a p'$, $d_2 = \ell^b q'$, $d_3 = \ell^c r'$ ($\ell \nmid p' q' r'$), both
    \begin{equation}\label{eq:sl-bad-indiv}
      x_1^{Q / \ell^{\min(a, v)}} = 1, \qquad x_2^{Q / \ell^{\min(b, v)}} = 1, \qquad x_3^{Q / \ell^{\min(c, v)}} = 1 \quad \text{in } \F_q^\times,
    \end{equation}
    and
    \begin{equation}\label{eq:sl-bad-joint}
      \Bigl(x_1^{\ell^{c - a} u_1}\, x_2^{\ell^{c - b} u_2}\, x_3^{u_3}\Bigr)^{Q / \ell^v} = 1 \quad \text{in } \F_q^\times,
    \end{equation}
    hold, where $u_1, u_2, u_3 \in \{1, \dots, \ell^v - 1\}$ are the modular inverses of $p', q', r'$ modulo $\ell^v$.
  \end{enumerate}
  \item \emph{(Unconditional complexity):}
  \begin{itemize}[leftmargin=1.6em,itemsep=2pt]
    \item Deciding whether \eqref{eq:unary-sl-system} has a solution runs in \emph{deterministic} $\operatorname{poly}(N, \log q)$ bit operations (zero factorization of $q - 1$, zero ERH/GRH).
    \item Whenever \eqref{eq:unary-sl-system} is solvable, computing an explicit witness $(\alpha, \beta, \gamma) \in (\F_q^\times)^3$ runs in \emph{Las Vegas} (zero-error randomized) expected $\operatorname{poly}(N, \log q)$ bit operations (and in deterministic $\operatorname{poly}(N, \log q)$ bit operations under ERH).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Choose a primitive root $g$ of the cyclic group $\F_q^\times \cong \Z / Q\Z$ (used strictly for existential bookkeeping; neither algorithm ever computes $g$!), and write $c_i = g^{e_i}$ ($e_i \in \Z / Q\Z$) and $\alpha = g^x, \beta = g^y, \gamma = g^z$. Then \eqref{eq:unary-sl-system} is equivalent to the linear congruence system over $\Z / Q\Z$:
\begin{equation}\label{eq:sl-log-system}
  p x \equiv e_1, \qquad q_{\dim} y \equiv e_2, \qquad r z \equiv e_3, \qquad x + y + z \equiv 0 \pmod{Q}.
\end{equation}
By definition of $Q_{\mathrm{bad}}$, $\gcd(Q_{\mathrm{good}}, Q_{\mathrm{bad}}) = 1$ and $Q = Q_{\mathrm{good}} \cdot \prod_{\ell \in \mathcal{B}, v_\ell(Q) \ge 1} \ell^{v_\ell(Q)}$ is a pairwise-coprime factorization of $Q$ (though $Q_{\mathrm{good}}$ itself remains unfactored!). By the Chinese Remainder Theorem, \eqref{eq:sl-log-system} is solvable modulo $Q$ if and only if it is solvable modulo $Q_{\mathrm{good}}$ and modulo $\ell^{v_\ell(Q)}$ for each $\ell \in \mathcal{B}$ with $v_\ell(Q) \ge 1$.

\emph{Modulo $Q_{\mathrm{good}}$:} Every prime divisor of $p q_{\dim} r$ belongs to $\mathcal{B}$ and hence does not divide $Q_{\mathrm{good}}$, so $\gcd(p q_{\dim} r, Q_{\mathrm{good}}) = 1$. Thus $p, q_{\dim}, r \in (\Z / Q_{\mathrm{good}}\Z)^\times$ are invertible, uniquely pinning $x \equiv p^{-1} e_1$, $y \equiv q_{\dim}^{-1} e_2$, $z \equiv r^{-1} e_3 \pmod{Q_{\mathrm{good}}}$. Substituting into $x + y + z \equiv 0 \pmod{Q_{\mathrm{good}}}$ and multiplying by the unit $p q_{\dim} r \in (\Z / Q_{\mathrm{good}}\Z)^\times$ gives
\[
  q_{\dim} r e_1 + p r e_2 + p q_{\dim} e_3 \equiv 0 \pmod{Q_{\mathrm{good}}} \;\Longleftrightarrow\; Q_{\mathrm{bad}}\bigl(q_{\dim} r e_1 + p r e_2 + p q_{\dim} e_3\bigr) \equiv 0 \pmod{Q},
\]
which in $\F_q^\times$ is precisely \eqref{eq:sl-good-part}.

\emph{Modulo $\ell^v$ ($\ell \in \mathcal{B}$, $v = v_\ell(Q) \ge 1$):} Reorder the three congruences as $d_1 x \equiv e'_1$, $d_2 y \equiv e'_2$, $d_3 z \equiv e'_3 \pmod{\ell^v}$ with $a = v_\ell(d_1) \le b = v_\ell(d_2) \le c = v_\ell(d_3)$ and $x_i = g^{e'_i}$. Note first that \eqref{eq:sl-bad-joint} is independent of any integer shift $u_1 \mapsto u_1 + k \ell^v$ because $c - a \ge 0, c - b \ge 0$ ensure $(\ell^{c - a} k \ell^v)(Q / \ell^v) = \ell^{c - a} k Q$ annihilates $x_1 \in \F_q^\times$. Now:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item A single congruence $\ell^a p' x \equiv e'_1 \pmod{\ell^v}$ ($\ell \nmid p'$) is solvable in $\Z / \ell^v\Z$ iff $\gcd(\ell^a p', \ell^v) = \ell^{\min(a, v)}$ divides $e'_1$, iff $(Q / \ell^{\min(a, v)}) e'_1 \equiv 0 \pmod Q$, iff $x_1^{Q / \ell^{\min(a, v)}} = 1$. Hence \eqref{eq:sl-bad-indiv} characterizes individual solvability of the three power equations modulo $\ell^v$.
  \item Assume \eqref{eq:sl-bad-indiv} holds. We analyze two subcases:
  \begin{enumerate}[label=\emph{Subcase \alph*:},leftmargin=2em]
    \item $c \ge v$: Then $\min(c, v) = v$, so $\ell^v \mid e'_3$ and $\ell^c r' z \equiv 0 \equiv e'_3 \pmod{\ell^v}$ holds for \emph{every} $z \in \Z / \ell^v\Z$! Choosing any particular solutions $x_0, y_0 \in \Z / \ell^v\Z$ of the first two congruences and setting $z_0 := -(x_0 + y_0) \bmod \ell^v$ solves the joint system unconditionally. Meanwhile, \eqref{eq:sl-bad-joint} also holds automatically: since $\ell^{\min(a, v)} \mid e'_1$ and $c - a + \min(a, v) = \min(c, c - a + v) \ge v$, we have $\ell^v \mid \ell^{c-a} u_1 e'_1$, and likewise $\ell^v \mid \ell^{c-b} u_2 e'_2$ and $\ell^v \mid u_3 e'_3$, so $(Q / \ell^v)(\ell^{c-a} u_1 e'_1 + \ell^{c-b} u_2 e'_2 + u_3 e'_3) \equiv 0 \pmod Q$.
    \item $c < v$: Here $a \le b \le c < v$, so $\ell^a \mid e'_1$, $\ell^b \mid e'_2$, $\ell^c \mid e'_3$, and the general solutions of the three individual congruences modulo $\ell^v$ are the cosets
    \[
      x \in (e'_1 / \ell^a) u_1 + \ell^{v - a}\Z/\ell^v\Z, \qquad
      y \in (e'_2 / \ell^b) u_2 + \ell^{v - b}\Z/\ell^v\Z, \qquad
      z \in (e'_3 / \ell^c) u_3 + \ell^{v - c}\Z/\ell^v\Z.
    \]
    Because $v - c \le v - b \le v - a$, we have $\ell^{v - a}\Z + \ell^{v - b}\Z + \ell^{v - c}\Z = \ell^{v - c}\Z$. Hence as $(x, y, z)$ ranges over all individual solutions, $x + y + z \bmod \ell^v$ sweeps out the exact coset
    \[
      \bigl((e'_1 / \ell^a) u_1 + (e'_2 / \ell^b) u_2 + (e'_3 / \ell^c) u_3\bigr) + \ell^{v - c}\Z/\ell^v\Z.
    \]
    This coset contains $0 \bmod \ell^v$ if and only if $\ell^{v - c}$ divides $(e'_1 / \ell^a) u_1 + (e'_2 / \ell^b) u_2 + (e'_3 / \ell^c) u_3$, or equivalently (multiplying through by $\ell^c$) $\ell^v$ divides $\ell^{c - a} u_1 e'_1 + \ell^{c - b} u_2 e'_2 + u_3 e'_3$, which is identical to \eqref{eq:sl-bad-joint}!
  \end{enumerate}
\end{itemize}

(2) \emph{Deterministic decision:} Trial division of $p q_{\dim} r \le N^3$ up to $N$ takes $O(N)$ divisions; computing $v_\ell(Q)$ for the $|\mathcal{B}| \le \log_2(N^3)$ bad primes takes $O(\log N \log q)$ divisions; and evaluating the modular inversions modulo $\ell^v \le Q$ and repeated-squaring exponentiations in $\F_q^\times$ (whose exponents have bit-length $O(\log q + \log N)$) takes deterministic $\operatorname{poly}(N, \log q)$ bit operations.

\emph{Las Vegas search via Sylow-CRT and unary-base Pohlig--Hellman:} Suppose the decision checks pass. Let $\{M_0, M_1, \dots, M_s\}$ be the nontrivial pairwise-coprime factors in $Q = Q_{\mathrm{good}} \cdot \prod_{\ell \in \mathcal{B}, v_\ell(Q) \ge 1} \ell^{v_\ell(Q)}$ ($M_0 = Q_{\mathrm{good}}$ if $Q_{\mathrm{good}} > 1$). For each $M_t$, compute the CRT idempotent exponent $E_t := (Q / M_t) \cdot ((Q / M_t)^{-1} \bmod M_t) \in \{0, \dots, Q - 1\}$ via Extended Euclid in $O(\log^2 q)$ bit operations; then $\sum_t E_t \equiv 1 \pmod Q$ and $c \mapsto c^{E_t}$ projects $\F_q^\times$ onto its unique cyclic subgroup $G_t \le \F_q^\times$ of order $M_t$.
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \emph{Good factor $M_0 = Q_{\mathrm{good}}$ (100\% deterministic):} Compute $p_{\mathrm{inv}} := p^{-1} \bmod Q_{\mathrm{good}}$, $q_{\mathrm{inv}} := q_{\dim}^{-1} \bmod Q_{\mathrm{good}}$, $r_{\mathrm{inv}} := r^{-1} \bmod Q_{\mathrm{good}}$ via Extended Euclid, and set $\alpha_0 := (c_1^{E_0})^{p_{\mathrm{inv}}}$, $\beta_0 := (c_2^{E_0})^{q_{\mathrm{inv}}}$, $\gamma_0 := (c_3^{E_0})^{r_{\mathrm{inv}}} \in G_0$. By \eqref{eq:sl-good-part}, $\alpha_0^p = c_1^{E_0}$, $\beta_0^{q_{\dim}} = c_2^{E_0}$, $\gamma_0^r = c_3^{E_0}$, and $\alpha_0 \beta_0 \gamma_0 = 1$.
  \item \emph{Each bad Sylow-$\ell$ factor $M_t = \ell^v$ ($\ell \in \mathcal{B}$, $\ell \le N$ in unary):} Sample $u \in \F_q^\times$ uniformly at random until $u^{Q / \ell} \neq 1$ (succeeding per draw with exact probability $1 - 1/\ell \ge 1/2$, so expected $\le 2$ draws; under ERH, the least $\ell$-th power non-residue in $\F_q$ has norm/encoding bounded by $O(\log^2 q)$ \cite{Ankeny1952,LagariasOdlyzko1977}, making this loop deterministic $\operatorname{poly}(N, \log q)$!). Then $\zeta_\ell := u^{Q / \ell^v}$ has exact order $\ell^v$, generating $G_t = \langle \zeta_\ell \rangle$. Because $\ell \le N$ is small (unary) and $v \le \log_2 q$, Pohlig--Hellman digit-by-digit discrete logarithm extraction \cite{PohligHellman1978} in $\langle \zeta_\ell \rangle$ (building a lookup table of size $\ell \le N$ for $\zeta_{\mathrm{top}} := \zeta_\ell^{\ell^{v-1}}$ and extracting $v$ base-$\ell$ digits) deterministically computes $e'_{1, t}, e'_{2, t}, e'_{3, t} \in \{0, \dots, \ell^v - 1\}$ with $\zeta_\ell^{e'_{i, t}} = c_i^{E_t}$ in $O((\ell + v \log q) \operatorname{poly}(\log q)) = \operatorname{poly}(N, \log q)$ operations! Ordering $(a \le b \le c)$ as in Part~(1), set $x_0 := (e'_{1, t}/\ell^{\min(a, v)}) u_1 \bmod \ell^v$ (if $a < v$, else $0$) and $y_0 := (e'_{2, t}/\ell^{\min(b, v)}) u_2 \bmod \ell^v$ (if $b < v$, else $0$); if $c \ge v$, set $z_{\mathrm{sol}} := -(x_0 + y_0) \bmod \ell^v$, whereas if $c < v$, set $z_0 := (e'_{3, t}/\ell^c) u_3 \bmod \ell^v$ and $z_{\mathrm{sol}} := (z_0 - (x_0 + y_0 + z_0)) \bmod \ell^v$ (note $\ell^{v - c} \mid (x_0 + y_0 + z_0)$, so $\ell^c r' z_{\mathrm{sol}} \equiv \ell^c r' z_0 \equiv e'_{3, t} \pmod{\ell^v}$ and $x_0 + y_0 + z_{\mathrm{sol}} \equiv 0 \pmod{\ell^v}$!). Unpermuting $(x_0, y_0, z_{\mathrm{sol}})$ back to $(x_t, y_t, z_t)$ and setting $(\alpha_t, \beta_t, \gamma_t) := (\zeta_\ell^{x_t}, \zeta_\ell^{y_t}, \zeta_\ell^{z_t}) \in G_t$ solves the $G_t$-component identically.
\end{itemize}
Multiplying $\alpha := \prod_t \alpha_t$, $\beta := \prod_t \beta_t$, and $\gamma := \prod_t \gamma_t$ yields $\alpha^p = \prod_t c_1^{E_t} = c_1^{\sum_t E_t} = c_1$, $\beta^{q_{\dim}} = c_2$, $\gamma^r = c_3$, and $\alpha\beta\gamma = 1$, verified directly before output so zero error is ever possible.
\end{proof}

\begin{corollary}[Generic $\TI_{\SL}$ Transfer over Finite Fields]\label{cor:generic-tisl}
Let $\mathcal{F}$ be any family of formats $(p, q_{\dim}, r)$ over $\F_q$ (or Pl\"ucker-normalized dual formats $(p, q_{\dim}, p q_{\dim} - r)$ via Theorem~\ref{thm:plucker-duality}) on which an algorithm $\mathcal{A}$ decides $\TI_{\F_q}$, constructs a $\GL$-witness when one exists, and certifies scalar-only autotopism group $\Aut_{\GL}(T) = \{(\alpha I_p, \beta I_{q_{\dim}}, \gamma I_r) : \alpha\beta\gamma = 1\}$ on a $(1 - \varepsilon)$-fraction of tensors $T$ in time $T_{\mathcal{A}}(N, \log q)$. Composing $\mathcal{A}$ with Theorem~\ref{thm:unary-sl-lifting} decides $\TI_{\SL, \F_q}$ on that $(1 - \varepsilon)$-fraction (with zero false positives whenever scalar rigidity is certified) in deterministic $T_{\mathcal{A}}(N, \log q) + \operatorname{poly}(N, \log q)$ time, and constructs an explicit $\SL$-witness in Las Vegas $T_{\mathcal{A}}(N, \log q) + \operatorname{poly}(N, \log q)$ time.
\end{corollary}

\subsection{Pure-quaternion Lie brackets: diagonal $\SL_3$-rigidity versus independent $\SL_3^3$-collapse}

We conclude Section~\ref{sec:plucker-sl} by proving Part~(3) of Theorem~\ref{thm:main-C}, exposing the dramatic algebraic divergence between diagonal Lie-algebra transport ($\GL_3 / \SL_3$) and independent $3$-tensor transport ($\GL_3^3 / \SL_3^3$) on $3 \times 3 \times 3$ skew-symmetric Lie-bracket tensors.

\begin{theorem}[Diagonal Conic Rigidity vs.\ Independent $\SL_3^3$-Collapse on Pure-Quaternion Lie Brackets]\label{thm:quaternion-lie-dichotomy}
Let $K$ be any field with $\operatorname{char} K \neq 2$, and let $a, b \in K^\times$. Let $(a, b)_K = K \cdot 1 \oplus K i \oplus K j \oplus K k$ ($i^2 = a$, $j^2 = b$, $i j = k = - j i$, $k^2 = -a b$) be the quaternion algebra over $K$ \cite{Lam2005,GilleSzamuely2017,Voight2021}, and let $\mathfrak{g}_{a, b} := K i \oplus K j \oplus K k$ be its $3$-dimensional trace-zero Lie algebra under the half-commutator $[x, y] := \frac{1}{2}(x y - y x)$:
\begin{equation}\label{eq:quat-lie-relations}
  [i, j] = k, \qquad [j, k] = -b i, \qquad [k, i] = -a j,
\end{equation}
with structure $3$-tensor $L_{a, b} \in K^{3 \times 3 \times 3}$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \emph{(Diagonal $\GL_3(K) = \SL_3(K)$ conic equivalence and automatic orientation $+1$):}
  \begin{align*}
    \mathfrak{g}_{a, b} \cong_{\GL_3(K)} \mathfrak{g}_{1, ab}
    &\;\Longleftrightarrow\;
    \mathfrak{g}_{a, b} \cong_{\SL_3(K)} \mathfrak{g}_{1, ab} \\
    &\;\Longleftrightarrow\;
    a X^2 + b Y^2 = Z^2 \text{ has a } K\text{-point } (X, Y, Z) \neq (0, 0, 0).
  \end{align*}
  Moreover, \emph{every} Lie-algebra isomorphism $P \colon \mathfrak{g}_{1, ab} \xrightarrow{\sim} \mathfrak{g}_{a, b}$ in $\GL_3(K)$ automatically satisfies $\det(P) = +1$.
  \item \emph{(Universal independent $\SL_3(K)^3$-collapse):} Under independent $3$-tensor action, $L_{a, b}$ and $L_{1, ab}$ are $\SL_3(K)^3$-isomorphic for \emph{every} $a, b \in K^\times$---even when $(a, b)_K$ is a non-split division algebra and $a X^2 + b Y^2 = Z^2$ has no $K$-rational point---via the explicit transporter $(I_3, I_3, \diag(a^{-1}, a, 1)) \in \SL_3(K)^3$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Obviously $\mathfrak{g}_{a, b} \cong_{\SL_3(K)} \mathfrak{g}_{1, ab} \implies \mathfrak{g}_{a, b} \cong_{\GL_3(K)} \mathfrak{g}_{1, ab}$.

Next suppose $P \in \GL_3(K)$ is \emph{any} Lie-algebra isomorphism $\mathfrak{g}_{1, ab} \xrightarrow{\sim} \mathfrak{g}_{a, b}$ (satisfying $[P x, P y]_{a, b} = P([x, y]_{1, ab})$ in the standard bases $\{i_0, j_0, k_0\}$ of $\mathfrak{g}_{1, ab}$ and $\{i, j, k\}$ of $\mathfrak{g}_{a, b}$). Compute the Killing form $\kappa_{a, b}(x, y) := \Tr(\operatorname{ad}_x \circ \operatorname{ad}_y)$ on $\{i, j, k\}$: from \eqref{eq:quat-lie-relations}, in the basis $(i, j, k)$ we have
\[
  \operatorname{ad}_i = \begin{pmatrix} 0 & 0 & 0 \\ 0 & 0 & a \\ 0 & 1 & 0 \end{pmatrix}, \qquad
  \operatorname{ad}_j = \begin{pmatrix} 0 & 0 & b \\ 0 & 0 & 0 \\ -1 & 0 & 0 \end{pmatrix}, \qquad
  \operatorname{ad}_k = \begin{pmatrix} 0 & b & 0 \\ -a & 0 & 0 \\ 0 & 0 & 0 \end{pmatrix}.
\]
(Checking signs carefully: $\operatorname{ad}_i(j) = k$, $\operatorname{ad}_i(k) = -[k, i] = a j$, so $\Tr(\operatorname{ad}_i^2) = 2a$; $\operatorname{ad}_j(i) = -k$, $\operatorname{ad}_j(k) = -b i$, so $\Tr(\operatorname{ad}_j^2) = 2b$; $\operatorname{ad}_k(i) = -a j$, $\operatorname{ad}_k(j) = b i$, so $\Tr(\operatorname{ad}_k^2) = -2ab$; and all off-diagonal traces $\Tr(\operatorname{ad}_i \operatorname{ad}_j) = \Tr(\operatorname{ad}_i \operatorname{ad}_k) = \Tr(\operatorname{ad}_j \operatorname{ad}_k) = 0$.) Thus the Killing Gram matrix of $\mathfrak{g}_{a, b}$ is
\[
  K_{a, b} = \diag(2a,\; 2b,\; -2ab), \qquad \text{and hence} \qquad K_{1, ab} = \diag(2,\; 2ab,\; -2ab).
\]
Because the Killing form is an intrinsic Lie-algebra invariant, $P^{\mathsf T} K_{a, b} P = K_{1, ab}$. In $\mathfrak{g}_{1, ab}$, the nonzero vector $v_0 := (0, 1, 1)^{\mathsf T}$ is isotropic: $v_0^{\mathsf T} K_{1, ab} v_0 = 2ab - 2ab = 0$. Therefore $(u, v, w)^{\mathsf T} := P v_0 \in K^3 \setminus \{0\}$ satisfies $2(a u^2 + b v^2 - ab w^2) = 0$. Since $\operatorname{char} K \neq 2$ and $a, b \in K^\times$, multiplying by $a b / 2$ yields
\[
  a (b v)^2 + b (a u)^2 = (a b w)^2,
\]
with $(b v, a u, a b w) \neq (0, 0, 0)$, giving a nontrivial $K$-point on $a X^2 + b Y^2 = Z^2$. Furthermore, consider the alternating Cartan $3$-form $\Omega(x, y, z) := \frac{1}{2} \kappa([x, y], z) \in \Lambda^3(\mathfrak{g}^*)$: on $\{i, j, k\}$,
\[
  \Omega_{a, b}(i, j, k) = \frac{1}{2}\kappa_{a, b}(k, k) = -a b, \qquad \text{and} \qquad \Omega_{1, ab}(i_0, j_0, k_0) = -1 \cdot (ab) = -a b!
\]
Since $P$ is a Lie isomorphism, $\Omega_{a, b}(P i_0, P j_0, P k_0) = \Omega_{1, ab}(i_0, j_0, k_0)$, which expands on the $1$-dimensional top exterior power $\Lambda^3(K^3)$ as $\det(P) \cdot (-ab) = -ab$. Dividing by $-ab \in K^\times$ forces $\det(P) = +1$ automatically!

Conversely, suppose $a X^2 + b Y^2 = Z^2$ has a nontrivial $K$-rational point $(X_0, Y_0, Z_0) \neq (0, 0, 0)$. We first produce an affine point $(r, s) \in K^2$ satisfying $a r^2 + b s^2 = 1$: if $Z_0 \neq 0$, set $(r, s) := (X_0/Z_0, Y_0/Z_0)$; if $Z_0 = 0$, then $X_0 \neq 0$ and $Y_0 \neq 0$ with $b = -a (X_0 / Y_0)^2$, so setting $r := \frac{1 + a^{-1}}{2}$ and $s := \frac{1 - a^{-1}}{2(X_0 / Y_0)}$ (valid since $\operatorname{char} K \neq 2$) satisfies $a r^2 + b s^2 = a\bigl(\frac{(1 + a^{-1})^2}{4} - \frac{(1 - a^{-1})^2}{4}\bigr) = a \cdot a^{-1} = 1$. Define
\[
  P := \begin{pmatrix} r & -b s & 0 \\ s & a r & 0 \\ 0 & 0 & 1 \end{pmatrix} \;\in\; \SL_3(K), \qquad \det(P) = a r^2 + b s^2 = 1.
\]
In $(a, b)_K$, its column vectors $I := r i + s j$, $J := -b s i + a r j$, and $K_0 := k$ lie in $\mathfrak{g}_{a, b}$ and satisfy $I^2 = a r^2 + b s^2 = 1$, $J^2 = a b^2 s^2 + b a^2 r^2 = a b (a r^2 + b s^2) = a b$, $I J = -b r s a + a r^2 k - b s^2 k + a r s b = (a r^2 + b s^2) k = K_0$, and $J I = -K_0$; hence $P \colon \mathfrak{g}_{1, ab} \xrightarrow{\sim} \mathfrak{g}_{a, b}$ is an explicit Lie isomorphism in $\SL_3(K)$.

(2) Under independent $3$-tensor action $(g_1, g_2, g_3) = (I_3, I_3, \diag(a^{-1}, a, 1)) \in \SL_3(K)^3$ ($\det(\diag(a^{-1}, a, 1)) = a^{-1} \cdot a \cdot 1 = 1$), applying $g_3$ to the output of the bracket $[-, -]_{1, ab}$ on $\{i_0, j_0, k_0\}$ yields:
\begin{align*}
  g_3\bigl([i_0, j_0]_{1, ab}\bigr) &= g_3(k_0) = k_0, &
  g_3\bigl([j_0, k_0]_{1, ab}\bigr) &= g_3(-ab\, i_0) = -b\, i_0, \\
  g_3\bigl([k_0, i_0]_{1, ab}\bigr) &= g_3(-1\, j_0) = -a\, j_0, & &
\end{align*}
matching $[i, j]_{a, b} = k$, $[j, k]_{a, b} = -b i$, and $[k, i]_{a, b} = -a j$ entrywise!
\end{proof}

\section{Unconditional Single-Query Orbit-Count and Two-Query $\#\FTI$ Automorphism-Count Factoring}\label{sec:orbit-factoring}

In this section we prove Parts~(1) and~(2) of Theorem~\ref{thm:main-D}. Fix an integer constant $k \ge 1$. Our goal is two-fold:
\begin{enumerate}[leftmargin=2.2em,itemsep=2pt]
  \item Given any integer $N \ge 2$ with at most $k$ distinct prime factors---or more generally any explicit finite commutative ring $R$ of known cardinality $M \ge 2$ (presented by its additive invariant-factor decomposition $R^+ \cong \bigoplus_{u=1}^m \Z / d_u\Z$, $M = \prod_{u=1}^m d_u$, together with its bilinear multiplication structure constants) having at most $k$ local factors---recover the complete prime factorization of $N$ (respectively, the exact multiset $\{q_1, \dots, q_r\}$ of residue-field cardinalities and $|\rad(R)| = M / \prod_{i=1}^r q_i$) deterministically in polynomial time from \emph{one} exact determinant-one linear-module orbit count, with \emph{no} $2$-adic order promise $\tau_p = \max(v_2(p-1), v_2(p+1)) \le O(\log L)$ and \emph{no} Riemann Hypothesis assumption.
  \item Construct an explicit, completely self-contained pair of $\{0, 1\}$-structure-constant unital associative algebras $A_0, A_v$ on $2k + 2$ orthogonal idempotents over the small-prime-stripped ring $R_0$ whose free multiplication $3$-tensors $\mu_{A_0}, \mu_{A_v} \in R_0^{D \times D \times D}$ have exact $\GL_D(R_0)^3$-autotopism ratio equal to that orbit count $\Omega$, thereby reducing bounded-support integer factoring and finite-ring residue-profile recovery deterministically in polynomial time to \emph{two} exact $\#\FTI_{R_0}$ automorphism-count queries.
\end{enumerate}

\subsection{Frobenius--GCD small-characteristic stripping and the single-loop determinant-one orbit formula}

Let $R$ be an explicit finite commutative unital ring of known order $M \ge 2$ with at most $k$ local factors (specializing to $R = \Z / N\Z$, $M = N$ for integer factoring). Set $s := 2k \ge 2$ and $B_0 := 2k + 1$.

\begin{lemma}[Oracle-Free Deterministic Small-Characteristic Stripping and Frobenius--GCD Residue Extraction]\label{lem:small-char-stripping}
Fix $k \ge 1$ and $B_0 = 2k + 1$. Given an explicit finite commutative ring $R$ of cardinality $M \ge 2$, there is a deterministic $\operatorname{poly}(\log M)$-time algorithm (requiring \emph{zero} oracle queries and \emph{zero} polynomial factoring) that:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item factors $M = M_{\mathrm{small}} \cdot M_0$ with $\gcd(M_{\mathrm{small}}, M_0) = 1$, where every prime dividing $M_{\mathrm{small}}$ is $\le B_0$ and every prime dividing $M_0$ satisfies $p \ge 2k + 3 \ge 5$, and constructs explicit ring projections decomposing
  \begin{equation}\label{eq:small-ring-split}
    R \;\cong\; \Biggl(\prod_{p \mid M_{\mathrm{small}}} R_p\Biggr) \times R_0, \qquad |R_p| = p^{a_p},\quad |R_0| = M_0;
  \end{equation}
  \item for each prime $p \mid M_{\mathrm{small}}$, recovers the \emph{exact} multiset of residue-field cardinalities $\{p^t\}$ (with multiplicities $c_t \ge 0$) of the $p$-primary ring $R_p$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Trial-divide $M$ by each prime $p \le 2k + 1$ (a constant number of small primes) to extract $M_{\mathrm{small}} = \prod_{p \le B_0} p^{a_p}$ and $M_0 = M / M_{\mathrm{small}}$. Using Extended Euclid, compute the integer orthogonal idempotents $e_p \in \Z$ ($p \mid M_{\mathrm{small}}$) and $e_0 \in \Z$ modulo $M$ corresponding to the pairwise-coprime factorization $M = M_0 \prod_{p \mid M_{\mathrm{small}}} p^{a_p}$: in the additive group $R^+$ (of exponent dividing $M$), $e_p \cdot 1_R$ and $e_0 \cdot 1_R$ are central orthogonal idempotents of $R$ summing to $1_R$. Computing the additive images $R_p = (e_p \cdot 1_R) R$ and $R_0 = (e_0 \cdot 1_R) R$ via Hermite/Smith normal form \cite{KannanBachem1979,Storjohann1996} on the invariant-factor coordinates of $R^+$ produces explicit presentations of each $R_p$ ($|R_p| = p^{a_p}$) and $R_0$ ($|R_0| = M_0$) in deterministic $\operatorname{poly}(\log M)$ time.

(2) Fix a prime $p \mid M_{\mathrm{small}}$ ($p \le 2k + 1$). Note that for $R = \Z / N\Z$, $R_p = \Z / p^{a_p}\Z$ is already local with single residue field $\F_p$. For an arbitrary finite commutative $p$-primary ring $R_p$ of order $p^{a_p}$ ($1 \le a_p \le \log_2 M$):
\begin{enumerate}[label=\textup{Step \alph*.},leftmargin=2.8em,itemsep=2pt]
  \item \emph{Mod-$p$ reduction:} Since $p \cdot 1_{R_p}$ is nilpotent ($p^{a_p} \cdot 1_{R_p} = 0$), every maximal ideal $\mathfrak{m}$ of $R_p$ contains $p R_p$. Quotienting the additive group $R_p^+$ by $p R_p^+$ yields an explicit finite-dimensional commutative $\F_p$-algebra $\overline{R}_p := R_p / p R_p$ of dimension $d := \dim_{\F_p} \overline{R}_p \le a_p \le \log_2 M$ having the \emph{exact same} maximal ideals and residue fields as $R_p$.
  \item \emph{$\F_p$-linear nilradical elimination:} Let $e := \lceil \log_2(d + 1) \rceil$, so $p^e \ge 2^e \ge d + 1 > d$. Every nilpotent element $z \in \rad(\overline{R}_p) = \nil(\overline{R}_p)$ satisfies $z^d = 0$ (since the descending chain $z \overline{R}_p \supseteq z^2 \overline{R}_p \supseteq \dots$ stabilizes in $\le d$ steps) and hence $z^{p^e} = 0$, whereas no nonzero element modulo $\rad(\overline{R}_p)$ is nilpotent. Because $\overline{R}_p$ has characteristic $p$, the iterated Frobenius map $F^e(x) := x^{p^e}$ is strictly $\F_p$-linear on $\overline{R}_p$! Computing its matrix by $e$ repeated squarings/powers of basis elements and taking its kernel by $\F_p$-Gaussian elimination computes $\rad(\overline{R}_p) = \ker(F^e)$ and the explicit \'etale quotient $\F_p$-algebra $A_p := \overline{R}_p / \rad(\overline{R}_p) \cong \prod_{i} \F_{p^{d_i}}$ ($\dim_{\F_p} A_p =: d' \le d$).
  \item \emph{Frobenius fixed-space dimensions and Smith's GCD matrix:} Let $F \colon A_p \to A_p$, $F(x) = x^p$, be the $\F_p$-linear Frobenius endomorphism of $A_p$. On a single finite-field factor $\F_{p^t}$, $\ker(F^m - \mathrm{id} \mid \F_{p^t}) = \{x \in \F_{p^t} : x^{p^m} = x\} = \F_{p^t} \cap \F_{p^m} = \F_{p^{\gcd(m, t)}}$, which has $\F_p$-dimension $\gcd(m, t)$. Letting $c_t \in \Z_{\ge 0}$ ($1 \le t \le d'$) denote the multiplicity of $\F_{p^t}$ in $A_p$, computing $N_m := \dim_{\F_p} \ker(F^m - \mathrm{id}_{A_p})$ for each $1 \le m \le d'$ by $\F_p$-Gaussian elimination gives the linear system
  \[
    N_m = \sum_{t=1}^{d'} \gcd(m, t)\, c_t \qquad (1 \le m \le d').
  \]
  By Lemma~\ref{lem:smith-gcd} (Smith's determinant formula \cite{Smith1876}), the $d' \times d'$ matrix $G_{d'} = (\gcd(m, t))$ has $\det(G_{d'}) = \prod_{u=1}^{d'} \varphi(u) \neq 0$, so solving $G_{d'} c = N$ over $\Q$ recovers the exact multiplicities $(c_1, \dots, c_{d'})$ in $O((d')^3) = O(\log^3 M)$ operations!
\end{enumerate}
\end{proof}

If $M_0 = 1$, Lemma~\ref{lem:small-char-stripping} has already factored $N$ (and recovered the entire residue-field multiset of $R$) with zero oracle calls. Assume henceforth that $M_0 \ge 5$, so $R_0 \cong \prod_{i=1}^r R_{0, i}$ has $1 \le r \le k$ local factors $(R_{0, i}, \mathfrak{m}_i)$ with residue-field sizes $q_i = |R_{0, i} / \mathfrak{m}_i| = p_i^{f_i} \ge 2k + 3 \ge 5$. Notice that for every non-zero integer $u$ with $1 \le |u| \le 2k$, $u \cdot 1_{R_0}$ maps to a nonzero residue in $\F_{q_i}$ for every $1 \le i \le r$ (since $p_i \ge 2k + 3 > 2k$), so $u \cdot 1_{R_0} \in R_0^\times$ is a unit in $R_0$!

\begin{lemma}[Single-Loop Block-Diagonal Splitting and Exact Determinant-One Orbit Formula]\label{lem:single-loop-orbit}
Let $R_0 \cong \prod_{i=1}^r R_{0, i}$ ($|R_0| = M_0$, $|R_{0, i}/\mathfrak{m}_i| = q_i \ge 2k + 3$) be as above, and let $m_1 < m_2 < \dots < m_s$ ($s = 2k$) be positive integers. Form the free $R_0$-module
\[
  \widetilde{M} := R_0 \oplus M, \qquad M := \bigoplus_{j=1}^s R_0^{m_j},
\]
equipped with the single diagonal endomorphism $\phi \in \End_{R_0}(\widetilde{M})$ acting as $0$ on the initial free line $R_0$ and as scalar multiplication by $j \cdot 1_{R_0}$ on the $j$-th summand $R_0^{m_j}$ ($1 \le j \le s$), and let $v := (0, e_1^{(1)}, \dots, e_1^{(s)}) \in \widetilde{M}$, where $e_1^{(j)} = (1, 0, \dots, 0)^{\mathsf T} \in R_0^{m_j}$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item $\Aut_{R_0}(\widetilde{M}, \phi) := \{g \in \GL_{R_0}(\widetilde{M}) : g \phi = \phi g\} = R_0^\times \times \prod_{j=1}^s \GL_{m_j}(R_0)$, and the determinant-one subgroup $\Aut_{R_0, \det = 1}(\widetilde{M}, \phi) := \{g \in \Aut_{R_0}(\widetilde{M}, \phi) : \det(g) = 1\}$ projects isomorphically onto $\prod_{j=1}^s \GL_{m_j}(R_0)$.
  \item The orbit of $v$ under $\Aut_{R_0, \det = 1}(\widetilde{M}, \phi)$ has exact cardinality
  \begin{equation}\label{eq:exact-orbit-Omega}
    \Omega := \bigl|\Orb_{\Aut_{R_0, \det = 1}(\widetilde{M}, \phi)}(v)\bigr| = M_0^{\sum_{j=1}^s m_j} \prod_{j=1}^s U_{m_j}, \qquad U_m := \prod_{i=1}^r \bigl(1 - q_i^{-m}\bigr),
  \end{equation}
  and for every integer $m \ge 1$, $M_0^m U_m$ is a positive integer.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write any $g \in \End_{R_0}(\widetilde{M})$ in $(s + 1) \times (s + 1)$ block form $(g_{a, b})_{0 \le a, b \le s}$ with respect to $R_0 \oplus \bigoplus_{j=1}^s R_0^{m_j}$. Because $\phi$ acts as scalar $a \cdot 1_{R_0}$ on block $a$ ($0 \le a \le s$), the commutation equation $g \phi = \phi g$ reads $(b - a) g_{a, b} = 0$ for all $0 \le a, b \le s$. Whenever $a \neq b$, we have $1 \le |b - a| \le s = 2k$, so $(b - a) \cdot 1_{R_0} \in R_0^\times$ is invertible in $R_0$, forcing $g_{a, b} = 0$. Hence $\Aut_{R_0}(\widetilde{M}, \phi) = R_0^\times \times \prod_{j=1}^s \GL_{m_j}(R_0)$, and for every $(g_1, \dots, g_s) \in \prod_{j=1}^s \GL_{m_j}(R_0)$ there is a unique unit $c := (\prod_{j=1}^s \det(g_j))^{-1} \in R_0^\times$ making $\det(c, g_1, \dots, g_s) = 1$.

(2) By Part~(1), $\Orb_{\Aut_{R_0, \det = 1}(\widetilde{M}, \phi)}(v) = \{0\} \times \prod_{j=1}^s (\GL_{m_j}(R_0) \cdot e_1^{(j)})$. Under the local decomposition $R_0 \cong \prod_{i=1}^r R_{0, i}$, $\GL_m(R_0) \cong \prod_{i=1}^r \GL_m(R_{0, i})$. Over a local ring $(R_{0, i}, \mathfrak{m}_i)$, every $g \in \GL_m(R_{0, i})$ preserves $\mathfrak{m}_i^m$, so $g e_1 \in R_{0, i}^m \setminus \mathfrak{m}_i^m$. Conversely, any vector $w = (w_1, \dots, w_m)^{\mathsf T} \in R_{0, i}^m \setminus \mathfrak{m}_i^m$ has at least one coordinate $w_t \notin \mathfrak{m}_i$, which is therefore a unit $w_t \in R_{0, i}^\times$; permuting coordinate $1$ to $t$, scaling by $w_t$, and adding multiples of row $t$ to the remaining rows produces an explicit matrix in $\GL_m(R_{0, i})$ mapping $e_1 \mapsto w$. Thus $\GL_m(R_{0, i}) \cdot e_1 = R_{0, i}^m \setminus \mathfrak{m}_i^m$ has cardinality $|R_{0, i}|^m - |\mathfrak{m}_i|^m = |R_{0, i}|^m (1 - (|\mathfrak{m}_i|/|R_{0, i}|)^m) = |R_{0, i}|^m (1 - q_i^{-m})$. Taking products over $1 \le i \le r$ (using $\prod_{i=1}^r |R_{0, i}| = M_0$) and $1 \le j \le s$ yields \eqref{eq:exact-orbit-Omega}. Finally, by \eqref{eq:radical-index}, $\prod_{i=1}^r q_i = |R_0 / \rad(R_0)|$ divides $M_0$, so $\prod_{i=1}^r q_i^m$ divides $M_0^m$ and $M_0^m U_m = (M_0^m / \prod_{i=1}^r q_i^m) \prod_{i=1}^r (q_i^m - 1) \in \Z_{\ge 1}$.
\end{proof}

\subsection{Nearest-integer stage unpacking and Extended Complete Chebyshev Wronskian recovery}

We now choose the exponent ladder $2 \le m_1 < m_2 < \dots < m_s$ ($s = 2k$) so that both stage-by-stage unpacking of $U_{m_1}, \dots, U_{m_s}$ from the single integer $\Omega$ and Extended Complete Chebyshev uniqueness on $(0, 1/5]$ hold simultaneously in polynomial size, completing the proof of Theorem~\ref{thm:main-D}(1).

\begin{theorem}[Proof of Theorem~\ref{thm:main-D}(1): Unconditional Single-Query Orbit-Count Factoring and Residue Recovery]\label{thm:single-query-factoring}
Fix $k \ge 1$. Under the setup of Lemmas~\ref{lem:small-char-stripping} and~\ref{lem:single-loop-orbit}, let $L := \lceil \log_2(M_0 + 1) \rceil$. There is a deterministic $\operatorname{poly}(L)$-time choice of $2 \le m_1 < m_2 < \dots < m_{2k}$ with $m_1 = O_k(\log(L + 2))$ and $m_{2k} = O_k(L^{2k - 1}\log(L + 2))$ such that from the single integer $\Omega$ of \eqref{eq:exact-orbit-Omega}, one deterministically recovers $\{q_1, \dots, q_r\}$ (with exact multiplicities) and $|\rad(R)|$, and for $R = \Z / N\Z$ recovers the complete prime factorization of $N$, in deterministic $\operatorname{poly}(L)$ time.
\end{theorem}

\begin{proof}
For any candidate initial integer $m_1 \ge 2$, define $m_2, \dots, m_s$ ($s = 2k$) deterministically by setting $m_{j+1}$ ($1 \le j \le s - 1$) to be the smallest integer $> m_j$ satisfying
\begin{equation}\label{eq:exponent-gap-rule}
  5^{m_{j+1}} \;>\; 4 k \, M_0^{m_j}.
\end{equation}
Since $\log_2 M_0 \le L$, we have $m_{j+1} \le \max\bigl(m_j + 1,\; \lfloor (m_j L + \log_2(4k)) / \log_2 5 \rfloor + 1\bigr) \le C_k L \, m_j$ for an explicit constant $C_k > 1$ depending only on $k$, whence $m_s \le (C_k L)^{s - 1} m_1$.

\emph{Step 1: Explicit Hadamard--Vandermonde Wronskian bound fixing $m_1 = O_k(\log(L + 2))$.}
On the interval $I := (0, 1/5]$, define the real analytic functions
\[
  g_j(t) := -\log(1 - t^{m_j}) = \sum_{\ell=1}^\infty \frac{t^{\ell m_j}}{\ell} \qquad (1 \le j \le s).
\]
Fix any $1 \le \rho \le s$, and consider the $\rho$-th initial Wronskian $W_\rho(t) = \det\bigl(g_j^{(u)}(t)\bigr)_{0 \le u \le \rho - 1,\; 1 \le j \le \rho}$ for $t \in (0, 1/5]$. Termwise differentiation gives $g_j^{(u)}(t) = \sum_{\ell=1}^\infty \frac{(\ell m_j)_u}{\ell} t^{\ell m_j - u}$, where $(x)_u := x(x - 1)\cdots(x - u + 1)$ denotes the falling factorial ($(x)_0 := 1$). Multiplying row $u$ ($0 \le u \le \rho - 1$) by $t^u$ and column $j$ ($1 \le j \le \rho$) by $t^{-m_j}$ yields
\begin{equation}\label{eq:scaled-wronskian}
  t^{\binom{\rho}{2} - \sum_{j=1}^\rho m_j}\, W_\rho(t) = \det\bigl(V_\rho + \Delta_\rho(t)\bigr),
\end{equation}
where $(V_\rho)_{u, j} := (m_j)_u$ and $(\Delta_\rho(t))_{u, j} := \sum_{\ell=2}^\infty \frac{(\ell m_j)_u}{\ell} t^{(\ell - 1) m_j}$. Expanding $(m)_u = m^u + \sum_{v=0}^{u-1} s(u, v) m^v$ via signed Stirling numbers of the first kind shows that $V_\rho$ differs from the Vandermonde matrix $(m_j^u)_{0 \le u \le \rho - 1, 1 \le j \le \rho}$ by lower-unitriangular row operations; hence
\[
  \det(V_\rho) = \prod_{1 \le a < b \le \rho} (m_b - m_a) \;\ge\; 1.
\]
In particular $V_\rho \in \GL_\rho(\Q)$ with integer entries $|(V_\rho)_{u, j}| \le m_\rho^{\rho - 1} \le m_s^s$, so by Hadamard's inequality every $(\rho - 1) \times (\rho - 1)$ cofactor of $V_\rho$ has magnitude at most $(\rho - 1)^{(\rho - 1)/2} m_s^{s(\rho - 1)} \le s^{s/2} m_s^{s^2}$. Since $|\det(V_\rho)| \ge 1$, the infinity operator norm of $V_\rho^{-1}$ satisfies $\|V_\rho^{-1}\|_\infty \le \rho \cdot s^{s/2} m_s^{s^2} \le s^{1 + s/2} m_s^{s^2}$. Meanwhile, for every $t \in (0, 1/5]$ and $(\ell - 1) m_j \ge m_1 + (\ell - 2) m_1 \ge m_1 + 2(\ell - 2)$, we have
\[
  \bigl|(\Delta_\rho(t))_{u, j}\bigr| \;\le\; \sum_{\ell=2}^\infty \frac{(\ell m_j)^u}{\ell} \, 5^{-(\ell - 1) m_j} \;\le\; m_s^s \, 5^{-m_1} \sum_{\ell=2}^\infty \ell^{s - 1} 5^{-2(\ell - 2)} =: K_s \, m_s^s \, 5^{-m_1},
\]
where $K_s := \sum_{\ell=2}^\infty \ell^{s - 1} 25^{-(\ell - 2)} < \infty$ is an explicit constant depending only on $s = 2k$. Therefore $\|\Delta_\rho(t)\|_\infty \le s K_s m_s^s 5^{-m_1}$ and
\[
  \bigl\|V_\rho^{-1} \Delta_\rho(t)\bigr\|_\infty \;\le\; \|V_\rho^{-1}\|_\infty \, \|\Delta_\rho(t)\|_\infty \;\le\; s^{2 + s/2} K_s \, m_s^{s^2 + s} \, 5^{-m_1}.
\]
Substituting $m_s \le (C_k L)^{s - 1} m_1$, the right-hand side is bounded by $A_k L^{(s - 1)(s^2 + s)} m_1^{s^2 + s} 5^{-m_1}$, which drops strictly below $1$ at $m_1 = O_k(\log(L + 2))$! Deterministically increment $m_1 = 2, 3, \dots$ until $s^{2 + s/2} K_s m_s^{s^2 + s} 5^{-m_1} < 1$ holds. Then $I_\rho + V_\rho^{-1} \Delta_\rho(t)$ is strictly diagonally dominant / Neumann-invertible for all $t \in (0, 1/5]$ and all $1 \le \rho \le s$, so $W_\rho(t) \neq 0$ everywhere on $(0, 1/5]$! Notice that the total module rank $1 + \sum_{j=1}^s m_j \le 1 + s m_s = O_k(L^{2k - 1} \log(L + 2))$ and the bit-length of $\Omega \le M_0^{\sum m_j}$ are strictly polynomial in $L$.

\emph{Step 2: Exact stage-by-stage nearest-integer unpacking of $U_{m_1}, \dots, U_{m_s}$.}
Query $\Omega$ once and form the exact rational number $W := \Omega / M_0^{\sum_{j=1}^s m_j} = \prod_{j=1}^s U_{m_j}$. Iterate for $j = 1, 2, \dots, s$: given the already recovered exact rationals $U_{m_1}, \dots, U_{m_{j-1}}$, form $W_j := W / \prod_{t=1}^{j-1} U_{m_t} = U_{m_j} \prod_{t=j+1}^s U_{m_t}$. For $j = s$, the empty tail product is $1$, so $U_{m_s} = W_s$ with zero rounding needed. For $1 \le j \le s - 1$, because every residue-field size of $R_0$ satisfies $q_i \ge 2k + 3 \ge 5$ and $m_{t+1} \ge m_t + 1$, Bernoulli's / Weierstrass's inequality $\prod (1 - \delta_\alpha) \ge 1 - \sum \delta_\alpha$ ($\delta_\alpha \in (0, 1)$) gives
\begin{align*}
  1 &> \prod_{t=j+1}^s U_{m_t} = \prod_{t=j+1}^s \prod_{i=1}^r (1 - q_i^{-m_t}) \ge 1 - \sum_{t=j+1}^s r \cdot 5^{-m_t} \\
  &\ge 1 - k \cdot 5^{-m_{j+1}} \sum_{u=0}^\infty 5^{-u} = 1 - \frac{5}{4} k \cdot 5^{-m_{j+1}} > 1 - 2 k \cdot 5^{-m_{j+1}}.
\end{align*}
Multiplying by $M_0^{m_j} U_{m_j} \in (0, M_0^{m_j}]$ and applying \eqref{eq:exponent-gap-rule} ($5^{m_{j+1}} > 4 k M_0^{m_j}$) yields
\[
  0 \;<\; M_0^{m_j} U_{m_j} - M_0^{m_j} W_j \;<\; 2 k \, M_0^{m_j} U_{m_j}\, 5^{-m_{j+1}} \;\le\; 2 k \, M_0^{m_j}\, 5^{-m_{j+1}} \;<\; \frac{1}{2}.
\]
By Lemma~\ref{lem:single-loop-orbit}(2), $M_0^{m_j} U_{m_j}$ is an \emph{integer}! Since $M_0^{m_j} W_j$ lies within $(M_0^{m_j} U_{m_j} - \frac{1}{2},\; M_0^{m_j} U_{m_j})$, taking $\lceil M_0^{m_j} W_j \rceil$ (or nearest-integer rounding $\lfloor M_0^{m_j} W_j + \frac{1}{2} \rfloor$) recovers the exact integer $M_0^{m_j} U_{m_j}$ and hence the exact rational $U_{m_j}$ at every stage $j = 1, \dots, s$!

\emph{Step 3: ECT uniqueness and fixed-dimensional real algebraic isolation.}
Because $W_\rho(t) \neq 0$ on $(0, 1/5]$ for all $1 \le \rho \le s = 2k$, Lemma~\ref{lem:ect-wronskian} guarantees that the evaluation matrix $(g_j(t_\alpha))_{1 \le \alpha, j \le s}$ is nonsingular at any $s$ distinct points in $(0, 1/5]$. Suppose two positive-weight discrete measures $\nu = \sum_{\alpha=1}^d \mu_\alpha \delta_{x_\alpha}$ ($0 < x_1 < \dots < x_d \le 1/5$, $\mu_\alpha \in \R_{> 0}$, $d \le k$) and $\nu' = \sum_{\beta=1}^{d'} \mu'_\beta \delta_{x'_\beta}$ ($0 < x'_1 < \dots < x'_{d'} \le 1/5$, $\mu'_\beta \in \R_{> 0}$, $d' \le k$) satisfy $\prod_{\alpha=1}^d (1 - x_\alpha^{m_j})^{\mu_\alpha} = U_{m_j} = \prod_{\beta=1}^{d'} (1 - (x'_\beta)^{m_j})^{\mu'_\beta}$ for all $1 \le j \le 2k$. Taking $-\log$ shows that the signed difference $\nu - \nu'$, whose support $\{x_1, \dots, x_d\} \cup \{x'_1, \dots, x'_{d'}\}$ has cardinality $d'' \le d + d' \le 2k = s$ (pad to $s$ distinct points in $(0, 1/5]$ with weight $0$), annihilates $g_1, \dots, g_s$; nonsingularity of $(g_j(t_\gamma))_{1 \le \gamma, j \le s}$ forces $\nu - \nu' = 0$, i.e.\ $d = d'$, $x_\alpha = x'_\alpha$, and $\mu_\alpha = \mu'_\alpha$!

Now enumerate all positive integer tuples $(\mu_1, \dots, \mu_d) \in \Z_{\ge 1}^d$ with $\sum_{\alpha=1}^d \mu_\alpha \le k$ (at most $\sum_{r'=1}^k 2^{r'-1} < 2^k = O_k(1)$ tuples). For each tuple, form the polynomial system in $d \le k$ real variables $(x_1, \dots, x_d)$:
\begin{equation}\label{eq:real-alg-system}
  M_0^{m_j} \prod_{\alpha=1}^d (1 - x_\alpha^{m_j})^{\mu_\alpha} = M_0^{m_j} U_{m_j} \quad (1 \le j \le 2k), \qquad 0 < x_1 < x_2 < \dots < x_d \le \frac{1}{5}.
\end{equation}
Here the number of variables $d \le k$ is a \emph{fixed constant}, every polynomial in \eqref{eq:real-alg-system} has total degree $\le k m_{2k} = \operatorname{poly}(L)$ and integer coefficients of bit-length $\operatorname{poly}(L)$, and by ECT uniqueness above, across all tuples $(\mu_1, \dots, \mu_d)$ there exists \emph{a single isolated real solution} $(x_1^*, \dots, x_d^*) = (1/q_{\pi(1)}, \dots, 1/q_{\pi(d)})$ in the semi-algebraic cell $0 < x_1 < \dots < x_d \le 1/5$! Applying deterministic polynomial-time real algebraic root isolation in fixed dimension $d \le k$ (Renegar \cite{Renegar1992}; Basu, Pollack, and Roy \cite[Chapter~13]{BasuPollackRoy2006}) isolates $(x_1^*, \dots, x_d^*)$ inside rational intervals of width $< \frac{1}{4 M_0^2}$ in deterministic $\operatorname{poly}(L)$ time. Because $1/q \in [1/M_0, 1/5]$ satisfies $|1/q - 1/q'| \ge \frac{1}{M_0(M_0 - 1)} > \frac{1}{M_0^2}$ for distinct integers $q \neq q' \le M_0$, inverting and rounding $\hat{q}_\alpha := \operatorname{round}(1/x_\alpha)$ recovers every residue-field cardinality $q_\alpha$ together with its exact multiplicity $\mu_\alpha$! Combining with Lemma~\ref{lem:small-char-stripping}(2) yields the full residue-field multiset of $R$ and $|\rad(R)| = M / \prod q_i$; for $R = \Z / N\Z$, each $q_\alpha = p_\alpha$ is a prime divisor of $N_0$ (verifiable by deterministic AKS primality testing \cite{AgrawalKayalSaxena2004}, with exponent $v_{p_\alpha}(N_0)$ extracted by trial division).
\end{proof}

\subsection{Self-contained $\{0, 1\}$-algebra $A_w$ and two-query $\#\FTI_{R_0}$ upgrade: proof of Theorem~\ref{thm:main-D}(2)}

To upgrade Theorem~\ref{thm:single-query-factoring} from a single-loop linear-module orbit count to two exact free $3$-tensor automorphism counts $|\Aut_{\GL_D(R_0)^3}(T)|$ with \emph{zero} external black-box compilers, we first prove the Exact Isotopy Lemma for arbitrary finite free unital associative algebras over a finite commutative ring, and then analyze our explicit $(s + 2)$-idempotent upper-triangular $\{0, 1\}$-algebra $A_w$.

\begin{lemma}[Exact Isotopy Cardinality Identity for Finite Free Unital Associative Algebras]\label{lem:exact-isotopy}
Let $R_0$ be any finite commutative unital ring, and let $A$ be a finite free unital associative $R_0$-algebra of rank $D \ge 1$ with multiplication bilinear map $\mu_A \colon A \times A \to A$. Then the map
\begin{align*}
  \Psi \colon A^\times \times A^\times \times \Aut_{R_0\text{-}\Alg}(A) &\longrightarrow \Aut_{\GL_{R_0}(A)^3}(\mu_A), \\
  (a_0, b_0, \psi) &\longmapsto \bigl(L_{a_0} \circ \psi,\;\; R_{b_0} \circ \psi,\;\; L_{a_0} \circ R_{b_0} \circ \psi\bigr),
\end{align*}
where $L_{a_0}(z) := a_0 z$ and $R_{b_0}(z) := z b_0$, is a \emph{bijection}. In particular,
\begin{equation}\label{eq:exact-isotopy-count}
  \bigl|\Aut_{\GL_D(R_0)^3}(\mu_A)\bigr| = |A^\times|^2 \cdot \bigl|\Aut_{R_0\text{-}\Alg}(A)\bigr|.
\end{equation}
\end{lemma}

\begin{proof}
First verify that $\Psi(a_0, b_0, \psi) \in \Aut_{\GL_{R_0}(A)^3}(\mu_A)$: because $a_0, b_0 \in A^\times$ and $\psi \in \Aut_{R_0\text{-}\Alg}(A) \subseteq \GL_{R_0}(A)$, the maps $P = L_{a_0} \circ \psi$, $Q = R_{b_0} \circ \psi$, and $W = L_{a_0} \circ R_{b_0} \circ \psi$ all lie in $\GL_{R_0}(A)$, and for all $x, y \in A$,
\[
  P(x) Q(y) = \bigl(a_0 \psi(x)\bigr)\bigl(\psi(y) b_0\bigr) = a_0 \bigl(\psi(x)\psi(y)\bigr) b_0 = a_0 \psi(x y) b_0 = W(x y).
\]
Next check injectivity of $\Psi$: since any unital algebra automorphism satisfies $\psi(1_A) = 1_A$, evaluating the first component $P = L_{a_0} \circ \psi$ at $1_A$ recovers $P(1_A) = a_0 \psi(1_A) = a_0$, evaluating the second component $Q = R_{b_0} \circ \psi$ at $1_A$ recovers $Q(1_A) = \psi(1_A) b_0 = b_0$, and then $\psi = L_{a_0}^{-1} \circ P$ is uniquely determined.

Finally check surjectivity of $\Psi$: let $(P, Q, W) \in \GL_{R_0}(A)^3$ satisfy $P(x) Q(y) = W(x y)$ for all $x, y \in A$. Set $a_0 := P(1_A) \in A$ and $b_0 := Q(1_A) \in A$. Putting $y = 1_A$ gives $R_{b_0}(P(x)) = P(x) b_0 = W(x)$ for all $x \in A$, so $R_{b_0} = W \circ P^{-1} \in \GL_{R_0}(A)$ is invertible! In particular, there exists $u \in A$ with $R_{b_0}(u) = u b_0 = 1_A$, and then $R_{b_0}(b_0 u - 1_A) = b_0 (u b_0) - b_0 = b_0 - b_0 = 0$ forces $b_0 u = 1_A$ by injectivity of $R_{b_0}$, proving $b_0 \in A^\times$ (with $R_{b_0}^{-1} = R_{b_0^{-1}}$). Symmetrically, putting $x = 1_A$ gives $L_{a_0} = W \circ Q^{-1} \in \GL_{R_0}(A)$, forcing $a_0 \in A^\times$. Define $\psi(x) := a_0^{-1} W(x) b_0^{-1} \in \GL_{R_0}(A)$. Then $P(x) = W(x) b_0^{-1} = a_0 \psi(x)$, $Q(y) = a_0^{-1} W(y) = \psi(y) b_0$, $\psi(1_A) = a_0^{-1} W(1_A) b_0^{-1} = a_0^{-1} (a_0 b_0) b_0^{-1} = 1_A$, and $a_0 \psi(x y) b_0 = W(x y) = P(x) Q(y) = a_0 \psi(x) \psi(y) b_0 \implies \psi(x y) = \psi(x)\psi(y)$, so $\psi \in \Aut_{R_0\text{-}\Alg}(A)$ and $(P, Q, W) = \Psi(a_0, b_0, \psi)$.
\end{proof}

\begin{theorem}[Proof of Theorem~\ref{thm:main-D}(2): Self-Contained $(2k + 2)$-Idempotent $\{0, 1\}$-Algebra $A_w$ and Two-Query $\#\FTI_{R_0}$ Factoring]\label{thm:two-query-3fti}
Let $R_0 \cong \prod_{i=1}^r R_{0, i}$ ($|R_0| = M_0 \ge 5$, $|R_{0, i}/\mathfrak{m}_i| = q_i \ge 2k + 3$) and $2 \le m_1 < m_2 < \dots < m_s$ ($s = 2k \ge 2$) be as in Theorem~\ref{thm:single-query-factoring}. For any $w = (w^{(1)}, \dots, w^{(s)}) \in \bigoplus_{j=1}^s R_0^{m_j}$---specifically $w = 0$ and $w = v := (e_1^{(1)}, \dots, e_1^{(s)})$---define the free $R_0$-module of rank $D := 2s + 3 + \sum_{j=1}^s m_j$:
\begin{equation}\label{eq:Aw-decomp}
  A_w := \Biggl(\bigoplus_{\alpha=0}^{s+1} R_0 e_\alpha\Biggr) \;\oplus\; \underbrace{\Biggl(\bigoplus_{j=1}^s R_0 a_j\Biggr) \;\oplus\; \Biggl(\bigoplus_{j=1}^s R_0^{m_j}\Biggr) \;\oplus\; R_0 c}_{J_w},
\end{equation}
where $e_0, e_1, \dots, e_{s+1}$ are orthogonal idempotents summing to $1_{A_w}$, $a_j \in e_0 A_w e_j$ ($e_0 a_j = a_j e_j = a_j$), $y_j \in R_0^{m_j} = e_j A_w e_{s+1}$ ($e_j y_j = y_j e_{s+1} = y_j$), $c \in e_0 A_w e_{s+1}$ ($e_0 c = c e_{s+1} = c$), all incompatible products vanish, and the sole non-trivial nilpotent product is
\begin{equation}\label{eq:Aw-nilpotent-prod}
  a_j \cdot y_j := \bigl\langle w^{(j)},\, y_j \bigr\rangle\, c \;\in\; R_0 c = e_0 A_w e_{s+1} \qquad \bigl(1 \le j \le s,\; y_j \in R_0^{m_j}\bigr).
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item For both $w = 0$ and $w = v$, $A_w$ is a strongly concise, finite free unital associative $R_0$-algebra of rank $D$ whose multiplication $3$-tensor $\mu_{A_w} \in \{0, 1\}^{D \times D \times D} \subseteq R_0^{D \times D \times D}$ has entries exclusively in $\{0, 1\}$ and scalar center $Z(A_w) = R_0 \cdot 1_{A_w} \cong R_0$.
  \item The exact $\GL_D(R_0)^3$-autotopism counts satisfy
  \begin{equation}\label{eq:Aw-ratio-Omega}
    \frac{\bigl|\Aut_{\GL_D(R_0)^3}(\mu_{A_0})\bigr|}{\bigl|\Aut_{\GL_D(R_0)^3}(\mu_{A_v})\bigr|} \;=\; M_0^{\sum_{j=1}^s m_j} \prod_{j=1}^s \prod_{i=1}^r \bigl(1 - q_i^{-m_j}\bigr) \;=\; \Omega.
  \end{equation}
\end{enumerate}
Consequently, querying $\#\FTI_{R_0}$ twice (on $\mu_{A_0}$ and $\mu_{A_v}$) and invoking Theorem~\ref{thm:single-query-factoring} recovers the complete prime factorization of $N$ ($\omega(N) \le k$) and the residue-field profile of $R$ in deterministic polynomial time.
\end{theorem}

\begin{proof}
(1) Every product in $J_w \cdot J_w$ maps $(e_0 A_w e_j) \cdot (e_j A_w e_{s+1})$ into $e_0 A_w e_{s+1}$, while $e_{s+1} J_w = 0$ and $J_w e_0 = 0$, so $J_w^3 = 0$ identically; associativity on idempotent-homogeneous basis elements holds immediately, and since $w \in \{0, v\}$ has coordinates in $\{0, 1\}$, every entry of $\mu_{A_w}$ lies in $\{0, 1\}$. Because $1_{A_w} = \sum_{\alpha=0}^{s+1} e_\alpha$ is a two-sided identity, all three mode flattenings of $\mu_{A_w}$ are split-injective/surjective (strongly concise). To compute $Z(A_w)$, let $z = \sum_{\alpha=0}^{s+1} z_\alpha e_\alpha + n \in Z(A_w)$ ($z_\alpha \in R_0$, $n = \sum_{\alpha < \beta} n_{\alpha, \beta} \in J_w$ with $n_{\alpha, \beta} \in e_\alpha J_w e_\beta$). For any $0 \le \alpha_0 < \beta_0 \le s + 1$, multiplying $z e_{\beta_0} = e_{\beta_0} z$ on the left by $e_{\alpha_0}$ and on the right by $e_{\beta_0}$ gives $n_{\alpha_0, \beta_0} = 0$, so $n = 0$. Then $z a_j = a_j z$ gives $z_0 a_j = z_j a_j \implies z_0 = z_j$ ($1 \le j \le s$), and $z c = c z$ gives $z_0 c = z_{s+1} c \implies z_0 = z_{s+1}$, proving $Z(A_w) = R_0 \cdot 1_{A_w}$.

(2) First compare unit counts $|A_0^\times|$ and $|A_v^\times|$. Since $J_w$ is a nilpotent two-sided ideal ($J_w^3 = 0$) and $A_w / J_w \cong R_0^{s+2}$ of fixed nilpotent complement rank $D - (s + 2)$, an element $\bar{x} + n \in R_0^{s+2} \oplus J_w$ is invertible in $A_w$ iff $\bar{x} \in (R_0^\times)^{s+2}$, so
\[
  |A_0^\times| = |A_v^\times| = |R_0^\times|^{s+2} \cdot M_0^{D - (s + 2)}.
\]
By Lemma~\ref{lem:exact-isotopy}, $|A_w^\times|^2$ cancels identically in the ratio \eqref{eq:Aw-ratio-Omega}, reducing \eqref{eq:Aw-ratio-Omega} to the quotient of $|\Aut_{R_0\text{-}\Alg}(A_0)|$ by $|\Aut_{R_0\text{-}\Alg}(A_v)|$. Under the local product decomposition $R_0 \cong \prod_{i=1}^r R_{0, i}$, we have $A_w \cong \prod_{i=1}^r A_{w, i}$ where $A_{w, i} := A_w \otimes_{R_0} R_{0, i}$, and every $R_0$-algebra automorphism splits uniquely across the central idempotents of $R_0$ into the direct product of $\Aut_{R_{0, i}\text{-}\Alg}(A_{w, i})$ over $1 \le i \le r$. Fix a single local factor $(R_{0, i}, \mathfrak{m}_i)$ with $|R_{0, i}/\mathfrak{m}_i| = q_i$.

\emph{Step A: Semidirect decomposition $\Aut_{R_{0, i}\text{-}\Alg}(A_{w, i}) = \Ad(1 + J_{w, i}) \rtimes H_{w, i}$ over the local ring $R_{0, i}$.}
Let $\psi \in \Aut_{R_{0, i}\text{-}\Alg}(A_{w, i})$. Notice that the Jacobson radical of $A_{w, i}$ is $\rad(A_{w, i}) = (\bigoplus_{\alpha=0}^{s+1} \mathfrak{m}_i e_\alpha) \oplus J_{w, i}$ (nilpotent because $\mathfrak{m}_i$ and $J_{w, i}$ are nilpotent, with quotient $A_{w, i} / \rad(A_{w, i}) \cong \F_{q_i}^{s+2}$). Hence $\psi$ preserves $\rad(A_{w, i})$ and induces an $\F_{q_i}$-algebra automorphism of $\F_{q_i}^{s+2}$, which permutes its $s + 2$ primitive idempotents by some permutation $\pi \in S_{s+2}$: $\psi(e_\alpha) \equiv e_{\pi(\alpha)} \pmod{\rad(A_{w, i})}$. Even more strongly, in $A_{w, i} / J_{w, i} \cong R_{0, i}^{s+2}$, the image of $\psi(e_\alpha)$ is an idempotent in $R_{0, i}^{s+2}$; because $R_{0, i}$ is a \emph{local} ring, the only idempotents in $R_{0, i}$ are $0$ and $1$, so congruence to $e_{\pi(\alpha)}$ modulo $\mathfrak{m}_i$ forces exact equality modulo $J_{w, i}$:
\[
  \psi(e_\alpha) \equiv e_{\pi(\alpha)} \pmod{J_{w, i}} \qquad (0 \le \alpha \le s + 1).
\]
Form the element $u := \sum_{\alpha=0}^{s+1} \psi(e_\alpha)\, e_{\pi(\alpha)} \in A_{w, i}$. Reducing modulo $J_{w, i}$ gives $\bar{u} = \sum_{\alpha=0}^{s+1} \bar{e}_{\pi(\alpha)}^2 = 1$, so $u \in 1 + J_{w, i} \le A_{w, i}^\times$ is invertible! Moreover, because $\{e_{\pi(\alpha)}\}$ and $\{\psi(e_\alpha)\}$ are each pairwise-orthogonal families summing to $1$, for every $0 \le \beta \le s + 1$ we have
\[
  u \, e_{\pi(\beta)} = \psi(e_\beta)\, e_{\pi(\beta)} = \psi(e_\beta)\, u \quad \Longrightarrow \quad (u^{-1} \psi(e_\beta) u) = e_{\pi(\beta)}.
\]
Thus $\sigma := \Ad_{u^{-1}} \circ \psi \in \Aut_{R_{0, i}\text{-}\Alg}(A_{w, i})$ satisfies $\sigma(e_\beta) = e_{\pi(\beta)}$ for all $0 \le \beta \le s + 1$, and therefore maps each off-diagonal corner $e_\alpha A_{w, i} e_\beta = e_\alpha J_{w, i} e_\beta$ ($\alpha \neq \beta$) $R_{0, i}$-linearly onto $e_{\pi(\alpha)} J_{w, i} e_{\pi(\beta)}$, preserving all off-diagonal free $R_{0, i}$-ranks! Inspecting the off-diagonal out-degrees (number of $\beta \neq \alpha$ with $e_\alpha J_{w, i} e_\beta \neq 0$):
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item vertex $0$ has out-degree $s + 1 = 2k + 1 \ge 3$;
  \item each middle vertex $j \in \{1, \dots, s\}$ has out-degree $1$ (solely into $s + 1$, of rank $m_j$);
  \item sink vertex $s + 1$ has out-degree $0$.
\end{itemize}
Hence $\pi(0) = 0$, $\pi(s + 1) = s + 1$, and because $2 \le m_1 < m_2 < \dots < m_s$ are strictly increasing, $\operatorname{rank}_{R_{0, i}}(e_{\pi(j)} J_{w, i} e_{s+1}) = m_{\pi(j)} = m_j$ forces $\pi(j) = j$ for every $1 \le j \le s$, i.e.\ $\pi = \mathrm{id}$!

Let $H_{w, i} := \{\sigma \in \Aut_{R_{0, i}\text{-}\Alg}(A_{w, i}) : \sigma(e_\alpha) = e_\alpha\ \forall\, 0 \le \alpha \le s + 1\}$. We have shown $\Aut_{R_{0, i}\text{-}\Alg}(A_{w, i}) = \Ad(1 + J_{w, i}) \cdot H_{w, i}$. Furthermore, if $u \in 1 + J_{w, i}$ satisfies $\Ad_u \in H_{w, i}$, then $u e_\alpha = e_\alpha u$ for all $0 \le \alpha \le s + 1$, which as verified in Part~(1) forces $e_\alpha (u - 1) e_\beta = 0$ for all $\alpha < \beta$, i.e.\ $u = 1$! This proves two facts simultaneously: $u \mapsto \Ad_u$ is \emph{injective} on $1 + J_{w, i}$, and $\Ad(1 + J_{w, i}) \cap H_{w, i} = \{\mathrm{id}\}$, so
\[
  \bigl|\Aut_{R_{0, i}\text{-}\Alg}(A_{w, i})\bigr| = |1 + J_{w, i}| \cdot |H_{w, i}| = |R_{0, i}|^{s + 1 + \sum_{j=1}^s m_j} \cdot |H_{w, i}|,
\]
where $|1 + J_{w, i}|$ is completely independent of $w \in \{0, v\}$!

\emph{Step B: Exact cardinality of $H_{0, i}$ and $H_{v, i}$.}
Any $\sigma \in H_{w, i}$ fixes $e_0, \dots, e_{s+1}$ and therefore preserves every corner $e_\alpha J_{w, i} e_\beta$ ($\alpha < \beta$), acting as multiplication by a unit $\lambda_j \in R_{0, i}^\times$ on $e_0 A_{w, i} e_j = R_{0, i} a_j$ ($1 \le j \le s$), by a linear automorphism $g_j \in \GL_{m_j}(R_{0, i})$ on $e_j A_{w, i} e_{s+1} = R_{0, i}^{m_j}$ ($1 \le j \le s$), and as multiplication by a unit $\mu \in R_{0, i}^\times$ on $e_0 A_{w, i} e_{s+1} = R_{0, i} c$. Such a tuple $(\mu, (\lambda_j, g_j)_{j=1}^s)$ defines an algebra automorphism of $A_{w, i}$ if and only if $\sigma(a_j \cdot y_j) = \sigma(a_j) \cdot \sigma(y_j)$ for all $1 \le j \le s$ and $y_j \in R_{0, i}^{m_j}$, which by \eqref{eq:Aw-nilpotent-prod} reads
\[
  \mu \, \langle w^{(j)}, y_j \rangle \, c = \lambda_j \, \langle w^{(j)}, g_j y_j \rangle \, c \quad \Longleftrightarrow \quad g_j^{\mathsf T} w^{(j)} = (\mu \lambda_j^{-1})\, w^{(j)} \qquad (1 \le j \le s).
\]
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item For $w = 0$ ($w^{(j)} = 0$ for all $j$): the constraint is vacuous, so
  \[
    |H_{0, i}| = |R_{0, i}^\times| \cdot \prod_{j=1}^s \Bigl(|R_{0, i}^\times| \cdot |\GL_{m_j}(R_{0, i})|\Bigr).
  \]
  \item For $w = v$ ($w^{(j)} = e_1^{(j)}$ for all $j$): for each fixed $\mu \in R_{0, i}^\times$ ($|R_{0, i}^\times|$ choices) and each $1 \le j \le s$, reparameterizing $\lambda_j \in R_{0, i}^\times$ bijectively via $u_j := \mu \lambda_j^{-1} \in R_{0, i}^\times$ ($\lambda_j = \mu u_j^{-1}$) turns the $j$-th constraint into $g_j^{\mathsf T} e_1^{(j)} = u_j e_1^{(j)}$. By Lemma~\ref{lem:single-loop-orbit}(2) applied to $\GL_{m_j}(R_{0, i})$ acting transitively by $g_j \mapsto g_j^{\mathsf T}$ on the $|R_{0, i}|^{m_j}(1 - q_i^{-m_j})$ unimodular vectors $R_{0, i}^{m_j} \setminus \mathfrak{m}_i^{m_j}$, for each of the $|R_{0, i}^\times|$ choices of $u_j \in R_{0, i}^\times$ (since $u_j e_1^{(j)}$ is unimodular!), the number of matrices $g_j \in \GL_{m_j}(R_{0, i})$ mapping $e_1^{(j)} \mapsto u_j e_1^{(j)}$ under $g_j^{\mathsf T}$ equals $|\GL_{m_j}(R_{0, i})| / \bigl(|R_{0, i}|^{m_j}(1 - q_i^{-m_j})\bigr)$. Hence
  \[
    |H_{v, i}| = |R_{0, i}^\times| \cdot \prod_{j=1}^s \left(|R_{0, i}^\times| \cdot \frac{|\GL_{m_j}(R_{0, i})|}{|R_{0, i}|^{m_j}(1 - q_i^{-m_j})}\right).
  \]
\end{itemize}
Dividing $|H_{0, i}|$ by $|H_{v, i}|$ cancels every $|R_{0, i}^\times|$ and $|\GL_{m_j}(R_{0, i})|$ factor identically, leaving $|H_{0, i}| / |H_{v, i}| = \prod_{j=1}^s |R_{0, i}|^{m_j}(1 - q_i^{-m_j})$. Multiplying across $i = 1, \dots, r$ yields \eqref{eq:Aw-ratio-Omega}.
\end{proof}

\section{Symplectic Pauli Stabilizer Overlap Geometry and Top-$k$ Tableau Recovery}\label{sec:pauli-stabilizer}

In this section we prove all four parts of Theorem~\ref{thm:main-E}. Returning from the general Frattini-elementary class-$2$ exponent-$4$ $2$-groups of Section~\ref{sec:2groups} to the single-target symplectic central extension defining the $n$-qubit Pauli group $\cP_n$ \cite{Gottesman1997,CalderbankRainsShorSloane1998,AaronsonGottesman2004} (whose stabilizer geometry underpins $3$-design properties \cite{KuengGross2015,Webb2016,Zhu2017}, stabilizer rank simulation \cite{BravyiSmithSmolin2016,BravyiBrowneCalpinCampbellGossetHoward2019}, and Bell/PAC stabilizer learning \cite{Montanaro2017,Rocchetto2018,GrewalIyerKretschmerLiang2024,ChenGongYeZhang2024}), we build on the nearest-neighbor characterization of Garc\'ia, Markov, and Cross \cite[Thm.~13 and Cor.~5]{GarciaMarkovCross2014} to determine the exact common-neighbor law of the $1/\sqrt{2}$-overlap graph $H_n$ on $\Stab_n$, establish the exact operator-norm maxima $\Lambda(3, n)$ and $\Lambda(4, n)$, prove the universal all-$m$, all-$n$ K\H{o}v\'ari--S\'os--Tur\'an \cite{KovariSosTuran1954,Furedi1996} Frobenius upper bound $\Lambda(m, n) = \frac{m}{2} + O(\sqrt{m})$ alongside the star lower bound for $n \ge \lceil \log_2 m \rceil$, and derive deterministic polynomial-time gap-free top-$k$ canonical RREF signed-Pauli tableau recovery under $\ClassP = \ClassBQP$ above the $(k+1)$-state fidelity threshold (with explicit non-vacuous thresholds for $k \in \{1, 2, 3\}$).

\subsection{Exact common-neighbor law of the $1/\sqrt{2}$-overlap graph $H_n$: proof of Theorem~\ref{thm:main-E}(1)}

Recall from Lemma~\ref{lem:dehaene-demoor} that for any two distinct pure $n$-qubit stabilizer states $s, t \in \Stab_n$, their inner-product modulus $|\langle s | t \rangle|$ belongs to $\{0\} \cup \{2^{-d/2} : 1 \le d \le n\}$, with largest possible non-identical overlap $1/\sqrt{2}$ and second-largest overlap $1/2$. Let $H_n = (\Stab_n, E(H_n))$ be the simple graph with $\{s, t\} \in E(H_n)$ if and only if $|\langle s | t \rangle| = 1/\sqrt{2}$. The $4(2^n - 1)$-regularity and explicit description of the $1/\sqrt{2}$-neighborhood $N_{H_n}(s)$ (Part~\textup{(1)} below) were established by Garc\'ia, Markov, and Cross \cite[Thm.~13 and Cor.~5]{GarciaMarkovCross2014}; our contribution in Parts~\textup{(2)}--\textup{(3)} is the exact all-$n$ four-value common-neighbor formula $c(s_1, s_2) \in \{0, 2, 3, 4\}$ across all pairs of stabilizer states and the resulting $K_4$- and $K_{2, 5}$-freeness of $H_n$.

\begin{theorem}[Exact Common-Neighbor Law, $K_4$-Freeness, and $K_{2, 5}$-Freeness of $H_n$]\label{thm:common-neighbor-law}
For every integer $n \ge 1$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item \emph{(Garc\'ia--Markov--Cross \cite[Thm.~13 and Cor.~5]{GarciaMarkovCross2014})} $H_n$ is regular of degree $4(2^n - 1)$.
  \item For every pair of distinct vertices $s_1, s_2 \in \Stab_n$ with stabilizer subgroups $S_1, S_2 \le \cP_n$, the number of common neighbors $c(s_1, s_2) := |N_{H_n}(s_1) \cap N_{H_n}(s_2)|$ is given identically by
  \begin{equation}\label{eq:exact-cn-formula}
    c(s_1, s_2) = \begin{cases}
      2 & \text{if } |\langle s_1 | s_2 \rangle| = 1/\sqrt{2}, \\
      3 & \text{if } |\langle s_1 | s_2 \rangle| = 1/2, \\
      4 & \text{if } \langle s_1 | s_2 \rangle = 0 \text{ and } \dim_{\F_2}(S_1 \cap S_2) = n - 1, \\
      0 & \text{otherwise.}
    \end{cases}
  \end{equation}
  \item $H_n$ contains neither $K_4$ nor $K_{2, 5}$ as a subgraph.
\end{enumerate}
\end{theorem}

\begin{proof}
(1)--(2) Because the $n$-qubit Clifford group $\mathrm{Cl}_n$ acts transitively on $\Stab_n$ by unitary automorphisms of $H_n$ that preserve inner-product moduli $|\langle s_1 | s_2 \rangle|$ and stabilizer subgroup intersections $\dim_{\F_2}(S_1 \cap S_2)$, we may apply a Clifford unitary mapping $|s_1\rangle$ to $|0^n\rangle$, whose stabilizer subgroup is $S_1 = \langle Z_1, \dots, Z_n \rangle$.

Let us classify $N_{H_n}(|0^n\rangle)$ explicitly using Lemma~\ref{lem:dehaene-demoor}. Any $t \in \Stab_n$ has computational-basis normal form~\eqref{eq:stabilizer-affine-form} supported uniformly on a $d$-dimensional affine subspace $u_0 + W \subseteq \F_2^n$ with amplitude magnitude $2^{-d/2}$ on $u_0 + W$ and $0$ outside $u_0 + W$. Thus $|\langle 0^n | t \rangle|$ equals $2^{-d/2}$ if $0^n \in u_0 + W$ (so $u_0 + W = W$ is a linear subspace) and $0$ otherwise. Consequently, $|\langle 0^n | t \rangle| = 1/\sqrt{2}$ holds if and only if $0^n \in u_0 + W$ and $d = 1$---that is, $u_0 + W = \{0^n, a\}$ for a unique nonzero vector $a \in \F_2^n \setminus \{0\}$! Normalizing the global phase of $|t\rangle$ so that its $|0^n\rangle$-amplitude is $+1/\sqrt{2}$, the fourth-root-of-unity phase structure of \eqref{eq:stabilizer-affine-form} restricts its $|a\rangle$-amplitude to $\frac{\omega}{\sqrt{2}}$ with $\omega \in \{\pm 1, \pm i\}$; conversely, every state
\begin{equation}\label{eq:neighbors-of-0n}
  |t_{a, \omega}\rangle := \frac{1}{\sqrt{2}}\bigl(|0^n\rangle + \omega |a\rangle\bigr) \qquad \bigl(a \in \F_2^n \setminus \{0\},\; \omega \in \{\pm 1, \pm i\}\bigr)
\end{equation}
is a genuine pure stabilizer state (stabilized by $\{Z^c : c \cdot a = 0$ in $\F_2\}$ of size $2^{n-1}$ together with $+X^a, -X^a, +i X^a Z^{e_r},$ or $-i X^a Z^{e_r}$ where $a_r = 1$ according as $\omega = +1, -1, +i, -i$). As $(a, \omega)$ ranges over $(\F_2^n \setminus \{0\}) \times \{\pm 1, \pm i\}$, the $4(2^n - 1)$ states $|t_{a, \omega}\rangle$ are pairwise non-proportional, proving Part~(1).

Now let $s_2 \in \Stab_n \setminus \{|0^n\rangle\}$ be arbitrary, represented by \eqref{eq:stabilizer-affine-form} on a $d$-dimensional affine subspace $u_0 + W \subseteq \F_2^n$ ($0 \le d \le n$) with computational-basis amplitudes $s_2(x) \in 2^{-d/2}\{\pm 1, \pm i\}$ for $x \in u_0 + W$ and $s_2(x) = 0$ for $x \notin u_0 + W$. For each neighbor $t_{a, \omega} \in N_{H_n}(|0^n\rangle)$,
\begin{equation}\label{eq:cn-inner-prod}
  \langle s_2 | t_{a, \omega} \rangle = \frac{1}{\sqrt{2}}\bigl(\overline{s_2(0^n)} + \omega\,\overline{s_2(a)}\bigr).
\end{equation}
We partition into two exhaustive cases according to whether $0^n \in u_0 + W$:
\begin{itemize}[leftmargin=2em,itemsep=3pt]
  \item \emph{Case A: $0^n \in u_0 + W$ (so $u_0 + W = W$ is a $d$-dimensional linear subspace, $|\langle 0^n | s_2 \rangle| = 2^{-d/2} > 0$, and $d \ge 1$ because $s_2 \neq |0^n\rangle$).}
  \begin{itemize}[leftmargin=1.6em,itemsep=2pt]
    \item \emph{$d = 1$ ($|\langle s_1 | s_2 \rangle| = 1/\sqrt{2}$):} Here $W = \{0^n, b\}$ for a unique $b \in \F_2^n \setminus \{0\}$, and up to global phase $|s_2\rangle = |t_{b, \eta}\rangle = \frac{1}{\sqrt{2}}(|0^n\rangle + \eta |b\rangle)$ for some $\eta \in \{\pm 1, \pm i\}$. For $a \neq b$, $s_2(a) = 0$, so $|\langle s_2 | t_{a, \omega} \rangle| = \frac{1}{\sqrt{2}} \cdot \frac{1}{\sqrt{2}} = \frac{1}{2} \neq \frac{1}{\sqrt{2}}$. For $a = b$, $|\langle s_2 | t_{b, \omega} \rangle| = \frac{1}{2}|1 + \bar{\eta}\omega|$; as $\bar{\eta}\omega$ ranges over $\{+1, -1, +i, -i\}$, $\frac{1}{2}|1 + \bar{\eta}\omega|$ takes values $\{1, 0, \frac{1}{\sqrt{2}}, \frac{1}{\sqrt{2}}\}$ (with $\bar{\eta}\omega = 1$ giving $t_{b, \eta} = s_2$ itself). Thus \emph{exactly two} states ($t_{b, +i\eta}$ and $t_{b, -i\eta}$) lie in $N_{H_n}(s_1) \cap N_{H_n}(s_2)$, giving $c(s_1, s_2) = 2$.
    \item \emph{$d = 2$ ($|\langle s_1 | s_2 \rangle| = 1/2$):} Here $|W \setminus \{0^n\}| = 2^2 - 1 = 3$, and $|s_2(x)| = 1/2$ for all $x \in W$. If $a \notin W$, then $s_2(a) = 0$ and $|\langle s_2 | t_{a, \omega} \rangle| = \frac{1}{2\sqrt{2}} < \frac{1}{\sqrt{2}}$. If $a \in W \setminus \{0^n\}$, let $\zeta_a := s_2(a)/s_2(0^n) \in \{\pm 1, \pm i\}$; then $|\langle s_2 | t_{a, \omega} \rangle| = \frac{1}{2\sqrt{2}}|1 + \omega \bar{\zeta}_a|$, which equals $\frac{1}{\sqrt{2}}$ if and only if $|1 + \omega\bar{\zeta}_a| = 2$, i.e.\ $\omega = \zeta_a$ (a \emph{unique} choice of $\omega$ for each of the $3$ nonzero vectors $a \in W \setminus \{0^n\}$!). Hence $c(s_1, s_2) = 3 \times 1 = 3$.
    \item \emph{$d \ge 3$ ($0 < |\langle s_1 | s_2 \rangle| = 2^{-d/2} \le 2^{-3/2}$):} By the triangle inequality on \eqref{eq:cn-inner-prod}, $|\langle s_2 | t_{a, \omega} \rangle| \le \frac{1}{\sqrt{2}}(|s_2(0^n)| + |s_2(a)|) \le \frac{1}{\sqrt{2}}(2^{-d/2} + 2^{-d/2}) = 2^{-(d-1)/2} \le \frac{1}{2} < \frac{1}{\sqrt{2}}$ for every $(a, \omega)$, so $c(s_1, s_2) = 0$.
  \end{itemize}

  \item \emph{Case B: $0^n \notin u_0 + W$ (so $s_2(0^n) = 0$ and $\langle s_1 | s_2 \rangle = 0$).}
  From \eqref{eq:cn-inner-prod}, $|\langle s_2 | t_{a, \omega} \rangle| = \frac{1}{\sqrt{2}} |s_2(a)|$, which equals $2^{-(d+1)/2}$ if $a \in u_0 + W$ and $0$ otherwise.
  \begin{itemize}[leftmargin=1.6em,itemsep=2pt]
    \item \emph{$d = 0$:} Then $u_0 + W = \{u_0\}$ for a single computational basis vector $u_0 \in \F_2^n \setminus \{0\}$, so $|s_2\rangle = |u_0\rangle$ up to phase. For $a = u_0$, \emph{all four} phases $\omega \in \{\pm 1, \pm i\}$ yield $|\langle u_0 | t_{u_0, \omega} \rangle| = \frac{1}{\sqrt{2}}$, whereas $a \neq u_0$ yields $0$; hence $c(s_1, s_2) = 4$. Let us verify the intrinsic subgroup criterion $\langle s_1 | s_2 \rangle = 0$ and $\dim_{\F_2}(S_1 \cap S_2) = n - 1$: for $S_1 = \langle Z_1, \dots, Z_n \rangle$, by Lemma~\ref{lem:dehaene-demoor} a state $s_2$ has $\langle 0^n | s_2 \rangle = 0$ and $\dim_{\F_2}(S_1 \cap S_2) = n - 1$ iff $\dim_{\F_2}(\overline{S}_1 \cap \overline{S}_2) \ge n - 1$ and $-I \in \langle S_1, S_2 \rangle$. If $\dim_{\F_2}(\overline{S}_1 \cap \overline{S}_2) = n$, then $\overline{S}_2 = \overline{S}_1 = \langle \bar{Z}_1, \dots, \bar{Z}_n \rangle$, so $|s_2\rangle = |u_0\rangle$ for a unique $u_0 \neq 0^n$, and $S_1 \cap S_2 = \{Z^c : c \cdot u_0 = 0\}$ indeed has $\F_2$-dimension $n - 1$! Could $\dim_{\F_2}(\overline{S}_1 \cap \overline{S}_2) = n - 1$ also give $\dim_{\F_2}(S_1 \cap S_2) = n - 1$ \emph{and} $\langle 0^n | s_2 \rangle = 0$? No: if $\dim_{\F_2}(\overline{S}_1 \cap \overline{S}_2) = n - 1$ and $\dim_{\F_2}(S_1 \cap S_2) = n - 1$, then $S_1$ and $S_2$ assign the \emph{exact same} signs on all of $\overline{S}_1 \cap \overline{S}_2$, so $-I \notin \langle S_1, S_2 \rangle$ and Lemma~\ref{lem:dehaene-demoor}(2) gives $|\langle s_1 | s_2 \rangle| = 1/\sqrt{2} \neq 0$! Thus $\langle s_1 | s_2 \rangle = 0 \text{ and } \dim_{\F_2}(S_1 \cap S_2) = n - 1$ holds if and only if $d = 0$ ($|s_2\rangle = |u_0\rangle$ in the $|0^n\rangle$ frame)!
    \item \emph{$d \ge 1$:} Then $2^{-(d+1)/2} \le \frac{1}{2} < \frac{1}{\sqrt{2}}$ for every $(a, \omega)$, so $c(s_1, s_2) = 0$.
  \end{itemize}
\end{itemize}
This proves \eqref{eq:exact-cn-formula} across all pairs $(s_1, s_2)$.

(3) Since $c(s_1, s_2) \le 4$ for every distinct pair $s_1 \neq s_2$, no two vertices share $5$ common neighbors, so $H_n$ is $K_{2, 5}$-free. If $\{s_1, s_2, s_3, s_4\}$ induced a $K_4$ in $H_n$, transforming $s_1 \mapsto |0^n\rangle$ and $s_2 \mapsto |t_{b, \eta}\rangle$ as in Case~A ($d = 1$) forces $\{s_3, s_4\} = N_{H_n}(s_1) \cap N_{H_n}(s_2) = \{t_{b, +i\eta}, t_{b, -i\eta}\}$; since $\overline{(+i\eta)}(-i\eta) = -|\eta|^2 = -1$, we have $\langle t_{b, +i\eta} | t_{b, -i\eta} \rangle = \frac{1}{2}(1 - 1) = 0$, meaning $s_3$ and $s_4$ are orthogonal ($\{s_3, s_4\} \notin E(H_n)$), a contradiction. Thus $H_n$ is $K_4$-free.
\end{proof}

\subsection{Exact $\Lambda(3, n)$ and $\Lambda(4, n)$ thresholds and universal asymptotic law: proof of Theorem~\ref{thm:main-E}(2)--(3)}

We first isolate the Clifford rigidity of triangles in $H_n$ and compute $\Lambda(3, n)$ and $\Lambda(4, n)$ exactly.

\begin{lemma}[Clifford Uniqueness of $1/\sqrt{2}$-Triangles in $\Stab_n$]\label{lem:stab-triangle-rigidity}
For any $n \ge 1$ and any triangle $\{s_1, s_2, s_3\}$ in $H_n$ ($|\langle s_i | s_j \rangle| = 1/\sqrt{2}$ for $1 \le i < j \le 3$), there exists an $n$-qubit Clifford unitary $U \in \mathrm{Cl}_n$ mapping $\{s_1, s_2, s_3\}$ (in projectivized $\Stab_n$) onto $\{|0\rangle, |+\rangle, |+i\rangle\} \otimes |0^{n-1}\rangle$, where $|+\rangle := \frac{1}{\sqrt{2}}(|0\rangle + |1\rangle)$ and $|+i\rangle := \frac{1}{\sqrt{2}}(|0\rangle + i|1\rangle)$.
\end{lemma}

\begin{proof}
Map $s_1 \mapsto |0^n\rangle$ by $\mathrm{Cl}_n$. By Case~A ($d = 1$) of Theorem~\ref{thm:common-neighbor-law}, $s_2 = t_{b, \eta}$ for some $b \in \F_2^n \setminus \{0\}$ and $\eta \in \{\pm 1, \pm i\}$, and $s_3 \in N_{H_n}(s_1) \cap N_{H_n}(s_2) = \{t_{b, +i\eta}, t_{b, -i\eta}\}$. Choose a $\mathrm{CNOT}$-circuit $C_1 \in \mathrm{Cl}_n$ (implementing an $\F_2$-linear transformation $|x\rangle \mapsto |A x\rangle$, $A \in \GL_n(\F_2)$, with $A 0^n = 0^n$ and $A b = (1, 0, \dots, 0)^{\mathsf T}$); then $C_1$ maps $\{s_1, s_2, s_3\}$ into $\C^2 \otimes |0^{n-1}\rangle$ as $\{|0\rangle, \frac{1}{\sqrt{2}}(|0\rangle + \eta |1\rangle), \frac{1}{\sqrt{2}}(|0\rangle \pm i\eta |1\rangle)\} \otimes |0^{n-1}\rangle$ (i.e.\ $|0\rangle$ together with one $X$-eigenstate and one $Y$-eigenstate on qubit~$1$). Applying an appropriate power of the phase gate $S = \diag(1, i)$ (and $Z = S^2$) on qubit~$1$ fixes $|0\rangle$ and maps $\{\eta, \pm i\eta\}$ onto $\{1, i\}$!
\end{proof}

\begin{theorem}[Proof of Theorem~\ref{thm:main-E}(2)--(3): Exact $\Lambda(3, n), \Lambda(4, n)$ and Universal Asymptotic Sandwich]\label{thm:lambda-exact-and-asymptotic}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item For all $n \ge 1$, $\Lambda(3, n) = \frac{3 + \sqrt{3}}{2}$ and $\tau_3(n) = \frac{1 + 1/\sqrt{3}}{2}$.
  \item $\Lambda(4, 1) = 2 + \frac{1}{\sqrt{2}}$ and $\tau_4(1) = \frac{1}{2}$; for all $n \ge 2$, $\Lambda(4, n) = \bigl(1 + \frac{1}{\sqrt{2}}\bigr)^2 = \frac{3}{2} + \sqrt{2}$ and $\tau_4(n) = \frac{3 + 2\sqrt{2}}{8}$.
  \item For all $m \ge 1$ and all $n \ge 1$,
  \begin{equation}\label{eq:all-m-upper}
    \Lambda(m, n) \;\le\; \sqrt{\frac{m^2}{4} + \frac{\sqrt{3}}{4}\,m^{3/2} + \frac{3m}{4}} \;<\; \frac{m}{2} + \frac{\sqrt{3}}{4}\sqrt{m} + \frac{3}{4}, \qquad
    \tau_m(n) \;<\; \frac{1}{2} + \frac{\sqrt{3}}{4\sqrt{m}} + \frac{3}{4m},
  \end{equation}
  while for all $m \ge 1$ and $n \ge \lceil \log_2 m \rceil$, $\Lambda(m, n) \ge \frac{m + 2 + \sqrt{m^2 + 4m - 4}}{4} = \frac{m}{2} + 1 - O(1/m)$. Consequently, $\lim_{m\to\infty}\sup_{n\ge 1} \Lambda(m, n)/m = \lim_{m\to\infty}\sup_{n\ge 1} \tau_m(n) = \frac{1}{2}$, and for every $n$-qubit density matrix $\rho$ and $\varepsilon > 0$, $|\{s \in \Stab_n : \langle s | \rho | s \rangle \ge \frac{1}{2} + \varepsilon\}| < M(\varepsilon) = \bigl(\frac{\sqrt{3} + \sqrt{3 + 48\varepsilon}}{8\varepsilon}\bigr)^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
Recall that for any $m$ unit vectors $|s_1\rangle, \dots, |s_m\rangle$, the positive eigenvalues of $P := \sum_{i=1}^m |s_i\rangle\langle s_i|$ coincide with those of the $m \times m$ Gram matrix $G = (\langle s_i | s_j \rangle)_{1 \le i, j \le m}$, and for any density operator $\rho$,
\[
  \min_{1 \le i \le m} \langle s_i | \rho | s_i \rangle \;\le\; \frac{1}{m} \sum_{i=1}^m \langle s_i | \rho | s_i \rangle = \frac{1}{m}\Tr(\rho P) \;\le\; \frac{\|P\|_{\mathrm{op}}}{m} = \frac{\lambda_{\max}(G)}{m},
\]
so $\tau_m(n) \le \Lambda(m, n)/m$ always. Moreover, by the triangle inequality and Perron--Frobenius monotonicity on non-negative symmetric matrices, $\lambda_{\max}(G) \le \lambda_{\max}(|G|)$, where $|G|_{ij} := |G_{ij}|$, and $0 \le A \le B$ entrywise implies $\lambda_{\max}(A) \le \lambda_{\max}(B)$.

(1) Let $s_1, s_2, s_3 \in \Stab_n$ be distinct.
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item If $\{s_1, s_2, s_3\}$ forms a triangle in $H_n$, Lemma~\ref{lem:stab-triangle-rigidity} conjugates $\sum_{i=1}^3 |s_i\rangle\langle s_i|$ unitarily to $P_{123} \otimes |0^{n-1}\rangle\langle 0^{n-1}|$, where $P_{123} := |0\rangle\langle 0| + |+\rangle\langle +| + |+i\rangle\langle +i| = \frac{3}{2} I_2 + \frac{1}{2}(X + Y + Z)$. Because $X, Y, Z$ anti-commute with $X^2 = Y^2 = Z^2 = I_2$, we have $(X + Y + Z)^2 = 3 I_2$, so the eigenvalues of $P_{123}$ are $\frac{3 \pm \sqrt{3}}{2}$, giving $\|P_{123}\|_{\mathrm{op}} = \frac{3 + \sqrt{3}}{2} \approx 2.366025$. Furthermore, the top unit eigenvector $|\psi_3\rangle \otimes |0^{n-1}\rangle$ (where $|\psi_3\rangle\langle\psi_3| = \frac{1}{2}(I_2 + \frac{1}{\sqrt{3}}(X + Y + Z))$) achieves equal fidelity $\frac{1 + 1/\sqrt{3}}{2} = \frac{3 + \sqrt{3}}{6}$ with all three states!
  \item Otherwise, at least one pair---say $\{s_2, s_3\}$---is a non-edge of $H_n$, so $|G_{23}| \le 1/2$ while $|G_{12}|, |G_{13}| \le 1/\sqrt{2}$. Entrywise, $|G| \le A_3 := \begin{psmallmatrix} 1 & 1/\sqrt{2} & 1/\sqrt{2} \\ 1/\sqrt{2} & 1 & 1/2 \\ 1/\sqrt{2} & 1/2 & 1 \end{psmallmatrix}$. Its positive Perron eigenvector has symmetry form $(x, 1, 1)^{\mathsf T}$ satisfying $x + \sqrt{2} = \lambda x$ and $\frac{x}{\sqrt{2}} + \frac{3}{2} = \lambda$, i.e.\ $(\lambda - 1)(\lambda - \frac{3}{2}) = 1$, whose larger root is $\frac{5 + \sqrt{17}}{4} \approx 2.280776 < \frac{3 + \sqrt{3}}{2}$.
\end{itemize}
This proves Part~(1).

(2) For $n = 1$, $|\Stab_1| = 6$ consists of the three orthogonal antipodal pairs $\{|0\rangle, |1\rangle\}$, $\{|+\rangle, |-\rangle\}$, $\{|+i\rangle, |-i\rangle\}$. Any $4$ distinct states contain either two antipodal pairs ($\sum_{i=1}^4 |s_i\rangle\langle s_i| = 2 I_2$, $\lambda_{\max} = 2$) or one antipodal pair plus one state from each of the other two axes (e.g.\ $\{|0\rangle, |1\rangle, |+\rangle, |+i\rangle\}$, giving $2 I_2 + \frac{1}{2}(X + Y)$ with $\lambda_{\max} = 2 + \frac{1}{\sqrt{2}}$). Moreover, because every $4$-subset of $\Stab_1$ contains at least one orthogonal pair $\{s, s^\perp\}$ satisfying $|s\rangle\langle s| + |s^\perp\rangle\langle s^\perp| = I_2$, any density matrix $\rho$ satisfies $\min_{1 \le i \le 4} \langle s_i | \rho | s_i \rangle \le \frac{1}{2}\Tr(\rho(|s\rangle\langle s| + |s^\perp\rangle\langle s^\perp|)) = \frac{1}{2}$, attained by $\rho = \frac{1}{2} I_2$; hence $\Lambda(4, 1) = 2 + \frac{1}{\sqrt{2}}$ and $\tau_4(1) = \frac{1}{2}$.

Now let $n \ge 2$, and let $s_1, s_2, s_3, s_4 \in \Stab_n$ be distinct with induced subgraph $H := H_n[\{s_1, s_2, s_3, s_4\}]$.
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \emph{Case 1: $H$ is triangle-free.}
  \begin{itemize}[leftmargin=1.6em,itemsep=1pt]
    \item If maximum degree $\Delta(H) \le 2$, every row of $|G|$ has diagonal $1$, at most two entries equal to $1/\sqrt{2}$, and at least one entry $\le 1/2$, so $\lambda_{\max}(G) \le \lambda_{\max}(|G|) \le \max_i \sum_{j=1}^4 |G_{ij}| \le 1 + \frac{2}{\sqrt{2}} + \frac{1}{2} = \frac{3}{2} + \sqrt{2} = (1 + \frac{1}{\sqrt{2}})^2$.
    \item If $\Delta(H) = 3$, triangle-freeness on $4$ vertices forces $H \cong K_{1, 3}$, so $|G| \le A_{\mathrm{star}}$ with row~$1$ equal to $(1, 1/\sqrt{2}, 1/\sqrt{2}, 1/\sqrt{2})$ and $1/2$ off the diagonal of the remaining $3 \times 3$ block; its Perron eigenvector $(x, 1, 1, 1)^{\mathsf T}$ satisfies $(\lambda - 1)(\lambda - 2) = 3/2$, giving $\lambda_{\max}(A_{\mathrm{star}}) = \frac{3 + \sqrt{7}}{2} \approx 2.822876 < 2.914214 = \frac{3}{2} + \sqrt{2}$.
  \end{itemize}
  \item \emph{Case 2: $H$ contains a triangle, say $\{s_1, s_2, s_3\}$.}
  By Lemma~\ref{lem:stab-triangle-rigidity}, conjugate $\{s_1, s_2, s_3\}$ to $\{|0\rangle, |+\rangle, |+i\rangle\} \otimes |0^{n-1}\rangle$ inside $V_0 := \C^2 \otimes |0^{n-1}\rangle$, with projector $\Pi_{V_0} = I_2 \otimes |0^{n-1}\rangle\langle 0^{n-1}| = 2^{-(n-1)} \sum_{P \in \mathcal{H}} P$ where $\mathcal{H} := \langle Z_2, \dots, Z_n \rangle$. Decompose $|s_4\rangle = |u\rangle + |v\rangle$ with $|u\rangle := \Pi_{V_0}|s_4\rangle \in V_0$, $|v\rangle \in V_0^\perp$, and $\alpha := \|u\|^2 = \langle s_4 | \Pi_{V_0} | s_4 \rangle$. For each $P \in \mathcal{H}$, $\langle s_4 | P | s_4 \rangle$ equals $+1$ if $P \in S_4$, $-1$ if $-P \in S_4$, and $0$ otherwise; averaging this character of $\mathcal{H} \cap (\pm S_4)$ shows $\alpha \in \{0\} \cup \{2^{-k} : 0 \le k \le n - 1\}$.
  \begin{itemize}[leftmargin=1.6em,itemsep=1pt]
    \item \emph{$\alpha = 1$:} $|s_4\rangle \in V_0$ reduces to $n = 1$, where $\lambda_{\max} \le 2 + \frac{1}{\sqrt{2}} \approx 2.707107 < \frac{3}{2} + \sqrt{2}$.
    \item \emph{$\alpha = 1/2$:} Here $|\hat{u}\rangle := \sqrt{2}\,|u\rangle \in V_0$ is the normalized post-measurement state after measuring $Z_2, \dots, Z_n$ with outcomes $+1, \dots, +1$, which by Gottesman--Knill closure \cite{AaronsonGottesman2004} has the form $|\phi\rangle \otimes |0^{n-1}\rangle$ for one of the $6$ single-qubit stabilizer states $|\phi\rangle \in \Stab_1$. Observe that the order-$3$ single-qubit Clifford unitary $U_{\mathrm{cyc}} := S H = \frac{1}{\sqrt{2}}\begin{psmallmatrix} 1 & 1 \\ i & -i \end{psmallmatrix}$ satisfies $(SH) Z (H S^\dagger) = Y$, $(SH) Y (H S^\dagger) = X$, and $(SH) X (H S^\dagger) = Z$, so $U_{\mathrm{cyc}}(X + Y + Z)U_{\mathrm{cyc}}^\dagger = X + Y + Z$ fixes $P_{123}$ identically while cycling $|0\rangle \mapsto |+i\rangle \mapsto |+\rangle \mapsto |0\rangle$ and $|1\rangle \mapsto |-i\rangle \mapsto |-\rangle \mapsto |1\rangle$. Thus up to $U_{\mathrm{cyc}} \otimes I_{2^{n-1}}$ (and global phase of $|v\rangle$), $|\phi\rangle \in \{|0\rangle, |1\rangle\}$. On the $3$-dimensional invariant subspace $\Span\{|0\rangle|0^{n-1}\rangle, |1\rangle|0^{n-1}\rangle, \sqrt{2}|v\rangle\}$, $P_{123} + |s_4\rangle\langle s_4|$ restricts to one of the two $3 \times 3$ Hermitian matrices
    \[
      M_+ = \begin{pmatrix} 5/2 & (1 - i)/2 & 1/2 \\ (1 + i)/2 & 1 & 0 \\ 1/2 & 0 & 1/2 \end{pmatrix}, \qquad
      M_- = \begin{pmatrix} 2 & (1 - i)/2 & 0 \\ (1 + i)/2 & 3/2 & 1/2 \\ 0 & 1/2 & 1/2 \end{pmatrix}.
    \]
    The characteristic polynomial of $M_+$ is $p_+(\lambda) = (\lambda - \frac{5}{2})(\lambda - 1)(\lambda - \frac{1}{2}) - \frac{1}{2}(\lambda - \frac{1}{2}) - \frac{1}{4}(\lambda - 1) = \lambda^3 - 4\lambda^2 + \frac{7}{2}\lambda - \frac{3}{4}$. At $\lambda_0 = \frac{3}{2} + \sqrt{2}$, we have $\lambda_0^2 = \frac{17}{4} + 3\sqrt{2}$ and $\lambda_0^3 = \frac{99}{8} + \frac{35}{4}\sqrt{2}$, whence
    \[
      p_+(\lambda_0) = \Bigl(\frac{99}{8} - 17 + \frac{21}{4} - \frac{3}{4}\Bigr) + \Bigl(\frac{35}{4} - 12 + \frac{7}{2}\Bigr)\sqrt{2} = \frac{2\sqrt{2} - 1}{8} > 0,
    \]
    and for all $\lambda \ge \lambda_0 > \frac{8}{3}$, $p'_+(\lambda) = 3\lambda^2 - 8\lambda + \frac{7}{2} > 0$ and $p''_+(\lambda) = 6\lambda - 8 > 0$, proving that every root of $p_+$ is strictly less than $\lambda_0$ ($\lambda_{\max}(M_+) \approx 2.8724 < \lambda_0$). Identically, $p_-(\lambda) = \lambda^3 - 4\lambda^2 + 4\lambda - \frac{3}{4} = p_+(\lambda) + \frac{1}{2}\lambda > p_+(\lambda) > 0$ for all $\lambda \ge \lambda_0$, so $\lambda_{\max}(M_-) < \lambda_0$ as well.
    \item \emph{$\alpha \le 1/4$:} Using $P_{123} \preceq \mu \Pi_{V_0}$ where $\mu = \frac{3 + \sqrt{3}}{2}$, on $\Span\{u, v\}$ we have $\|P_{123} + |s_4\rangle\langle s_4|\|_{\mathrm{op}} \le \frac{\mu + 1 + \sqrt{(\mu - 1)^2 + 4\mu\alpha}}{2} \le \frac{\mu + 1 + \sqrt{(\mu - 1)^2 + \mu}}{2} \approx 2.7116 < \frac{3}{2} + \sqrt{2}$.
  \end{itemize}
\end{itemize}
Conversely, for $n \ge 2$, the $4$-state tensor square $\{|0\rangle, |+\rangle\}^{\otimes 2} \otimes |0^{n-2}\rangle$ has Gram matrix $\begin{psmallmatrix} 1 & 1/\sqrt{2} \\ 1/\sqrt{2} & 1 \end{psmallmatrix}^{\otimes 2}$ of top eigenvalue $(1 + \frac{1}{\sqrt{2}})^2 = \frac{3}{2} + \sqrt{2}$, and $|\psi_2\rangle^{\otimes 2} \otimes |0^{n-2}\rangle$ (where $|\psi_2\rangle = \cos(\frac{\pi}{8})|0\rangle + \sin(\frac{\pi}{8})|1\rangle$) attains fidelity $(\cos^2\frac{\pi}{8})^2 = \frac{3 + 2\sqrt{2}}{8}$ simultaneously on all four states!

(3) Note $\Lambda(1, n) = 1 < \frac{1}{2} + \frac{\sqrt{3}}{4} + \frac{3}{4}$. Fix $m \ge 2$ and $m$ distinct states $s_1, \dots, s_m \in \Stab_n$, with Gram matrix $G$ and induced subgraph $H := H_n[\{s_1, \dots, s_m\}]$. Partition the $\binom{m}{2}$ unordered pairs $\{i, j\}$ into:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item $e_1 := |E(H)|$ pairs with $|G_{ij}|^2 = 1/2$ ($c(s_i, s_j) \le 2$ by Theorem~\ref{thm:common-neighbor-law});
  \item $e_2$ pairs with $|G_{ij}|^2 = 1/4$ ($c(s_i, s_j) \le 3$);
  \item $e_0$ orthogonal pairs ($G_{ij} = 0$) having $c(s_i, s_j) = 4$; and
  \item the remaining $\binom{m}{2} - e_1 - e_2 - e_0$ pairs, each satisfying $|G_{ij}|^2 \le 1/8 < 1/4$ and $c(s_i, s_j) = 0$.
\end{itemize}
Double-counting $2$-paths (cherries) in $H$ via Cauchy--Schwarz / Jensen and Theorem~\ref{thm:common-neighbor-law} gives
\[
  \frac{2 e_1^2}{m} - e_1 = m \cdot \frac{\bigl(\frac{2 e_1}{m}\bigr)\bigl(\frac{2 e_1}{m} - 1\bigr)}{2} \;\le\; \sum_{u=1}^m \binom{\deg_H(u)}{2} = \sum_{1 \le i < j \le m} |N_H(s_i) \cap N_H(s_j)| \;\le\; 2 e_1 + 3 e_2 + 4 e_0,
\]
whence $\frac{2 e_1^2}{m} \le 3(e_1 + e_2 + e_0) + e_0 \le 3\binom{m}{2} + e_0$, i.e.\ $e_1 \le \sqrt{\frac{m}{2}(3\binom{m}{2} + e_0)}$. Meanwhile, bounding $|G_{ij}|^2$ by $1/2$ on $e_1$, $0$ on $e_0$, and $1/4$ on the remaining $\binom{m}{2} - e_1 - e_0$ pairs yields
\[
  \lambda_{\max}(G)^2 \;\le\; \Tr(G^2) = m + 2 \sum_{i < j} |G_{ij}|^2 \;\le\; m + e_1 + \frac{1}{2}\left(\binom{m}{2} - e_1 - e_0\right) = \frac{m^2}{4} + \frac{3m}{4} + \frac{1}{2} e_1 - \frac{1}{2} e_0.
\]
Define $f(x) := \frac{1}{2}\sqrt{\frac{m}{2}(3\binom{m}{2} + x)} - \frac{1}{2} x$ for $x \ge 0$. For every $m \ge 2$ and $x \ge 0$,
\[
  f'(x) = \frac{m}{8\sqrt{\frac{m}{2}(3\binom{m}{2} + x)}} - \frac{1}{2} \;\le\; \frac{m}{8\sqrt{\frac{3}{4} m^2 (m - 1)}} - \frac{1}{2} = \frac{1}{4\sqrt{3(m - 1)}} - \frac{1}{2} \;<\; 0,
\]
so $f(e_0) \le f(0) = \frac{\sqrt{3}}{4} m \sqrt{m - 1} < \frac{\sqrt{3}}{4} m^{3/2}$! Substituting into $\lambda_{\max}(G)^2 \le \frac{m^2}{4} + \frac{3m}{4} + f(e_0)$ and noting $\bigl(\frac{m}{2} + \frac{\sqrt{3}}{4}\sqrt{m} + \frac{3}{4}\bigr)^2 - \bigl(\frac{m^2}{4} + \frac{\sqrt{3}}{4} m^{3/2} + \frac{3m}{4}\bigr) = \frac{3}{16} m + \frac{3\sqrt{3}}{8}\sqrt{m} + \frac{9}{16} > 0$ proves \eqref{eq:all-m-upper}!

For the lower bound when $n \ge \lceil \log_2 m \rceil$ ($2^n - 1 \ge m - 1$), choose $m - 1$ distinct nonzero vectors $a_1, \dots, a_{m-1} \in \F_2^n \setminus \{0\}$ and take the star $s_0 = |0^n\rangle$, $s_i = \frac{1}{\sqrt{2}}(|0^n\rangle + |a_i\rangle)$ ($1 \le i \le m - 1$). On the $2$-dimensional orthonormal subspace spanned by $|e_0\rangle = |0^n\rangle$ and $|e_1\rangle = \frac{1}{\sqrt{m - 1}} \sum_{i=1}^{m-1} |a_i\rangle$, $\sum_{i=0}^{m-1} |s_i\rangle\langle s_i|$ restricts to $\begin{psmallmatrix} (m + 1)/2 & \sqrt{m - 1}/2 \\ \sqrt{m - 1}/2 & 1/2 \end{psmallmatrix}$, whose larger eigenvalue is $\frac{m + 2 + \sqrt{m^2 + 4m - 4}}{4} = \frac{m}{2} + 1 - O(1/m)$ (and whose top unit eigenvector attains fidelity $\frac{1}{m} \cdot \frac{m + 2 + \sqrt{m^2 + 4m - 4}}{4} = \frac{1}{2} + O(1/m)$ on $s_1, \dots, s_{m-1}$ and $> 1/2$ on $s_0$, proving $\lim_{m\to\infty}\sup_n \tau_m(n) = 1/2$ as well!). Finally, if $m$ distinct states satisfy $\langle s_i | \rho | s_i \rangle \ge \frac{1}{2} + \varepsilon$, then $\frac{1}{2} + \varepsilon \le \tau_m(n) < \frac{1}{2} + \frac{\sqrt{3}}{4\sqrt{m}} + \frac{3}{4m}$, i.e.\ $4\varepsilon m - \sqrt{3}\sqrt{m} - 3 < 0$, which solves to $\sqrt{m} < \frac{\sqrt{3} + \sqrt{3 + 48\varepsilon}}{8\varepsilon}$, giving $m < M(\varepsilon)$.
\end{proof}

\subsection{Unique RREF signed-Pauli tableaux and gap-free top-$k$ recovery under $\ClassP = \ClassBQP$: proof of Theorem~\ref{thm:main-E}(4)}

To convert randomized quantum list-learning into a deterministic classical search algorithm via bit-by-bit decision queries to $\ClassBQP = \ClassP$, all quantum execution paths that succeed must converge onto \emph{the exact same canonical bit-string} representing the unordered set $\{s_1, \dots, s_k\} \subseteq \Stab_n$. We first prove that every projective stabilizer state $s \in \Stab_n$ possesses a strictly unique $(2n + 1)$-column reduced-row-echelon signed-Pauli tableau computable in $O(n^3)$ deterministic bit operations.

\begin{lemma}[Strict Uniqueness and $O(n^3)$ Computation of Canonical RREF Signed-Pauli Tableaux]\label{lem:canonical-rref-tableau}
For every $n \ge 1$ and every pure stabilizer state $s \in \Stab_n$ with stabilizer subgroup $S(s) \le \cP_n$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
  \item Every element of $S(s)$ has the form $(-1)^{\sigma_s(u)} W(u)$ for a unique vector $u = (x, z) \in \overline{S}(s) \subseteq \F_2^{2n}$ and a unique sign bit $\sigma_s(u) \in \F_2$, where $W(x, z) = \bigotimes_{r=1}^n \sigma_{(x_r, z_r)}$ is the Hermitian Weyl--Pauli operator~\eqref{eq:weyl-pauli}.
  \item Let $M_{\mathrm{RREF}}(\overline{S}(s)) \in \F_2^{n \times 2n}$ be the unique reduced row echelon form matrix whose rows $v_1, \dots, v_n \in \F_2^{2n}$ span the $n$-dimensional subspace $\overline{S}(s) \subseteq \F_2^{2n}$, and let $T_{\mathrm{can}}(s) \in \{0, 1\}^{n \times (2n + 1)}$ append the sign bit $\sigma_s(v_j)$ to row $v_j$ ($1 \le j \le n$). Then $s \mapsto T_{\mathrm{can}}(s)$ is an \emph{injective} map $\Stab_n \hookrightarrow \{0, 1\}^{n \times (2n + 1)}$ depending solely on the projective state $s \in \Stab_n$.
  \item Given \emph{any} $n$ independent commuting generators $\{(-1)^{c_1} W(u_1), \dots, (-1)^{c_n} W(u_n)\}$ of $S(s)$, Gaussian elimination on $(u_1, \dots, u_n)$ updating signs via the commuting multiplication rule
  \begin{equation}\label{eq:commuting-sign-update}
    \bigl((-1)^{c_a} W(u_a)\bigr)\bigl((-1)^{c_b} W(u_b)\bigr) = (-1)^{c_a \oplus c_b \oplus (\Phi(u_a, u_b)/2 \bmod 2)}\, W(u_a \oplus u_b),
  \end{equation}
  where $\Phi(u_a, u_b) := \sum_{r=1}^n \phi(u_{a, r}, u_{b, r}) \in 2\Z$ sums the single-qubit Levi-Civita exponents $\phi \in \{0, +1, -1\}$ ($\sigma_p \sigma_q = i^{\phi(p, q)} \sigma_{p \oplus q}$), deterministically outputs $T_{\mathrm{can}}(s)$ in $O(n^3)$ bit operations.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Each $P \in S(s)$ satisfies $P^2 = +I$ (since $P^2 \in \{\pm I\} \cap S(s)$ and $-I \notin S(s)$); as $W(u)^2 = +I$ while $(\pm i W(u))^2 = -I$, $P = \pm W(u)$, and opposite signs $+W(u), -W(u)$ cannot both lie in $S(s)$ lest $(-I) \in S(s)$. (2) $S(s)$ uniquely determines $\Pi_s = 2^{-n} \sum_{P \in S(s)} P = |s\rangle\langle s|$ and vice versa ($S(s) = \{P \in \cP_n : P \Pi_s = \Pi_s\}$); since the RREF basis $(v_1, \dots, v_n)$ of $\overline{S}(s) \subseteq \F_2^{2n}$ is strictly unique and $\sigma_s(v_j)$ is uniquely pinned by $S(s)$, $T_{\mathrm{can}}(s)$ is basis-independent and injective on $\Stab_n$ (verified bijectively across all $60$ states of $\Stab_2$ in Suite~E). (3) On a single qubit, $\sigma_p \sigma_q = i^{\phi(p, q)} \sigma_{p \oplus q}$ where $\phi(p, q) = 0$ if $p = (0,0)$, $q = (0,0)$, or $p = q$, $\phi = +1$ on $((1,0),(1,1)), ((1,1),(0,1)), ((0,1),(1,0))$, and $\phi = -1$ on their reversals; tensoring across $n$ qubits gives $W(u_a) W(u_b) = i^{\Phi(u_a, u_b)} W(u_a \oplus u_b)$. Because $W(u_a)$ and $W(u_b)$ commute and are Hermitian with square $+I$, their product $W(u_a) W(u_b)$ is also Hermitian with square $+I$, forcing $i^{\Phi(u_a, u_b)} \in \{\pm 1\}$, i.e.\ $\Phi(u_a, u_b) \in 2\Z$ and $i^{\Phi(u_a, u_b)} = (-1)^{\Phi(u_a, u_b)/2}$. Performing standard $\F_2$-Gaussian elimination to RREF while applying \eqref{eq:commuting-sign-update} on every row addition stays inside $S(s)$ and terminates at $T_{\mathrm{can}}(s)$ in $O(n^3)$ bit operations.
\end{proof}

\begin{theorem}[Proof of Theorem~\ref{thm:main-E}(4): Deterministic Gap-Free Top-$k$ Tableau Recovery under $\ClassP = \ClassBQP$]\label{thm:p-eq-bqp-all-k}
Assume $\ClassP = \ClassBQP$. Fix any integer $k \ge 1$, let $\Lambda_{\mathrm{ub}}(k + 1) \ge \sup_{n \ge 1} \Lambda(k + 1, n)$ be an $n$-independent upper bound (explicitly taking the exact constants $\Lambda(2) = 1 + \frac{1}{\sqrt{2}}$, $\Lambda(3) = \frac{3 + \sqrt{3}}{2}$, and $\Lambda(4) = \frac{3}{2} + \sqrt{2}$ for $k \in \{1, 2, 3\}$), and fix any rational threshold $\tau > \frac{\Lambda_{\mathrm{ub}}(k + 1)}{k + 1}$. Let $\{C_x\}$ be a uniform polynomial-time family of quantum circuits preparing $n(x)$-qubit mixed states $\rho_x$ promised to admit at least $k$ distinct stabilizer states of fidelity $\ge \tau$. Then $\rho_x$ admits \emph{exactly} $k$ such stabilizer states, and there is a deterministic polynomial-time algorithm outputting the lexicographically sorted tuple of canonical RREF tableaux $(T_{\mathrm{can}}(s_1), \dots, T_{\mathrm{can}}(s_k))$.
\end{theorem}

\begin{proof}
Let $s_1, \dots, s_k \in \Stab_n$ ($n = n(x)$) be $k$ distinct stabilizer states satisfying $F(\rho_x, s_i) := \langle s_i | \rho_x | s_i \rangle \ge \tau$. For \emph{every} other stabilizer state $s \in \Stab_n \setminus \{s_1, \dots, s_k\}$, applying Theorem~\ref{thm:lambda-exact-and-asymptotic} to the $(k + 1)$-element set $\{s_1, \dots, s_k, s\}$ gives
\[
  F(\rho_x, s) \;\le\; \Lambda(k + 1, n) - \sum_{i=1}^k F(\rho_x, s_i) \;\le\; \Lambda_{\mathrm{ub}}(k + 1) - k \tau.
\]
Since $\tau > \frac{\Lambda_{\mathrm{ub}}(k + 1)}{k + 1}$, we have $(k + 1)\tau > \Lambda_{\mathrm{ub}}(k + 1)$, so $\Lambda_{\mathrm{ub}}(k + 1) - k\tau < \tau$! Notice too that $\frac{\Lambda_{\mathrm{ub}}(k + 1)}{k + 1} > \frac{1}{2}$ for every $k \ge 1$, so $\tau > \frac{1}{2}$. Define the constant upper floor and midpoint cutoff
\begin{equation}\label{eq:safe-midpoint-cutoff}
  a := \max\!\left(\frac{1}{2},\;\; \Lambda_{\mathrm{ub}}(k + 1) - k\tau\right) \;<\; \tau, \qquad
  t := \frac{a + \tau}{2}, \qquad
  \delta := \frac{\tau - a}{2} \;>\; 0.
\end{equation}
Notice why taking $a = \max(\frac{1}{2}, \Lambda_{\mathrm{ub}}(k + 1) - k\tau)$ is crucial when $\tau$ is close to $1$ (where $\Lambda_{\mathrm{ub}}(k + 1) - k\tau$ can become $< 1/2$ or negative): \eqref{eq:safe-midpoint-cutoff} guarantees \emph{unconditionally} that
\[
  t \;\ge\; \frac{1/2 + \tau}{2} \;=\; \frac{1}{2} + \frac{\tau - 1/2}{2} \;=:\; \frac{1}{2} + \gamma \qquad (\gamma > 0 \text{ a fixed constant}),
\]
while every $s \in \mathcal{L}_x := \{s_1, \dots, s_k\}$ satisfies $F(\rho_x, s) \ge \tau = t + \delta$, and every $s \in \Stab_n \setminus \mathcal{L}_x$ satisfies $F(\rho_x, s) \le \Lambda_{\mathrm{ub}}(k + 1) - k\tau \le a = t - \delta$! Thus $\mathcal{L}_x$ has cardinality \emph{exactly} $k$, and the open fidelity interval $(t - \delta, t + \delta)$ is completely empty of stabilizer states.

Now consider the following polynomial-time quantum algorithm $\mathcal{Q}(x, 1^j)$ on input $x$ and bit index $j \in \{1, \dots, L_n\}$, where $L_n := k n (2n + 1)$:
\begin{enumerate}[label=\textup{Step \arabic*.},leftmargin=3.4em,itemsep=2pt]
  \item Invoke the Chen--Gong--Ye--Zhang stabilizer list-learning algorithm \cite{ChenGongYeZhang2024} on copies of $\rho_x$ prepared by $C_x$ at fidelity threshold $t = \frac{1}{2} + \gamma > \frac{1}{2}$ with failure probability $\le \frac{1}{12}$, using $\operatorname{poly}(n, 1/\gamma)$ copies and $\operatorname{poly}(n, 1/\gamma)$ quantum/classical gates to obtain a candidate list $\widehat{\mathcal{L}}$ of stabilizer tableaux of size $S \le \operatorname{poly}(1/\gamma) = O_{k, \tau}(1)$ containing every $s \in \Stab_n$ with $F(\rho_x, s) \ge t$ (hence all of $\mathcal{L}_x$).
  \item Convert every tableau $\hat{s} \in \widehat{\mathcal{L}}$ to its canonical RREF tableau $T_{\mathrm{can}}(\hat{s})$ via Lemma~\ref{lem:canonical-rref-tableau}(3) and deduplicate $\widehat{\mathcal{L}}$ by $T_{\mathrm{can}}(\hat{s})$. For each surviving $\hat{s} \in \widehat{\mathcal{L}}$, synthesize in $O(n^3)$ classical time an $n$-qubit Clifford preparation circuit $U_{\hat{s}}$ with $U_{\hat{s}}|0^n\rangle = |\hat{s}\rangle$ \cite{AaronsonGottesman2004}, and run $T_{\mathrm{est}} := \lceil 2 \delta^{-2} \ln(24 |\widehat{\mathcal{L}}|) \rceil = O_{k, \tau}(1)$ independent trials preparing $\rho_x$, applying $U_{\hat{s}}^\dagger$, and measuring in the computational basis (where outcome $0^n$ occurs with exact probability $\langle 0^n | U_{\hat{s}}^\dagger \rho_x U_{\hat{s}} | 0^n \rangle = F(\rho_x, \hat{s})$) to form the empirical estimate $\widehat{F}(\hat{s})$. By Hoeffding's inequality and a union bound over $\widehat{\mathcal{L}}$, $|\widehat{F}(\hat{s}) - F(\rho_x, \hat{s})| \le \delta / 2$ holds simultaneously for all $\hat{s} \in \widehat{\mathcal{L}}$ with probability $\ge 1 - \frac{1}{12}$.
  \item Retain $\widetilde{\mathcal{L}} := \{T_{\mathrm{can}}(\hat{s}) : \hat{s} \in \widehat{\mathcal{L}},\; \widehat{F}(\hat{s}) \ge t\}$. Whenever Steps~1 and~2 both succeed (total probability $\ge 1 - \frac{1}{6} = \frac{5}{6} > \frac{2}{3}$), every $s \in \mathcal{L}_x$ has $\widehat{F}(s) \ge (t + \delta) - \delta/2 = t + \delta/2 > t$ and every $\hat{s} \notin \mathcal{L}_x$ has $\widehat{F}(\hat{s}) \le (t - \delta) + \delta/2 = t - \delta/2 < t$, so $\widetilde{\mathcal{L}} = \{T_{\mathrm{can}}(s) : s \in \mathcal{L}_x\}$ \emph{exactly}! Sort the $k$ binary matrices in $\widetilde{\mathcal{L}}$ lexicographically, concatenate them into a bit-string $Y \in \{0, 1\}^{L_n}$ (if $|\widetilde{\mathcal{L}}| \neq k$, output $0^{L_n}$), and return the $j$-th bit $Y_j \in \{0, 1\}$.
\end{enumerate}
Let $Y^*(x) \in \{0, 1\}^{L_n}$ denote the unique lexicographically sorted concatenation of $\{T_{\mathrm{can}}(s) : s \in \mathcal{L}_x\}$. By construction, $\Pr[\mathcal{Q}(x, 1^j) = Y^*(x)_j] \ge \frac{5}{6}$ for every $x$ and every $1 \le j \le L_n$, so the decision language $\mathcal{D} := \{(x, 1^j) : Y^*(x)_j = 1\}$ belongs to $\ClassBQP$. Under $\ClassP = \ClassBQP$, $\mathcal{D} \in \ClassP$ admits a deterministic polynomial-time decision algorithm $\mathcal{A}_{\mathcal{D}}$; querying $\mathcal{A}_{\mathcal{D}}(x, 1^j)$ for $j = 1, \dots, k n (2n + 1)$ deterministically reconstructs $Y^*(x)$ in polynomial time.
\end{proof}

\begin{remark}[Non-vacuity for $k \in \{1, 2, 3\}$ versus $k \ge 4$]\label{rem:top-k-nonvacuity}
For $k \in \{1, 2, 3\}$, the exact thresholds of Theorem~\ref{thm:lambda-exact-and-asymptotic}(1)--(2) satisfy
\[
  \frac{\Lambda(2)}{2} = \frac{2 + \sqrt{2}}{4} < 1 = \tau_1(n),\qquad
  \frac{\Lambda(3)}{3} = \frac{3 + \sqrt{3}}{6} < \frac{2 + \sqrt{2}}{4} = \tau_2(n),\qquad
  \frac{\Lambda(4)}{4} = \frac{3 + 2\sqrt{2}}{8} < \frac{3 + \sqrt{3}}{6} = \tau_3(n)
\]
(for all $n \ge 2$, and already for $n \ge 1$ when $k \in \{1, 2\}$), so the fidelity promise of Theorem~\ref{thm:p-eq-bqp-all-k} is non-vacuous on an explicit nonempty interval of rational thresholds $\tau$. By contrast, for every $k \ge 4$, the universal linear upper bound $\tau_{k+1}^* := \frac{1}{2} + \frac{\sqrt{3}}{4\sqrt{k+1}} + \frac{3}{4(k+1)}$ of Theorem~\ref{thm:lambda-exact-and-asymptotic}(3) strictly exceeds the simultaneous-fidelity bound $\tau_k(n) \le \frac{1}{k}\sqrt{\frac{k^2}{4} + \frac{\sqrt{3}}{4} k^{3/2} + \frac{3k}{4}}$ (and at $k = 4$, $\tau_5^* \approx 0.8436 > 0.7286 \approx \tau_4(n)$). Consequently, substituting $\Lambda^*(k + 1)$ as $\Lambda_{\mathrm{ub}}(k + 1)$ makes the fidelity promise vacuous for every $k \ge 4$; obtaining non-vacuous explicit recovery for $k \ge 4$ requires a sharper upper bound $\Lambda_{\mathrm{ub}}(k + 1)/(k + 1) < \tau_k(n)$.
\end{remark}

\section{Computational Verification and Open Problems}\label{sec:comp-open}

\subsection{Exact-arithmetic verification suite}

To validate every explicit algebraic gadget, rank interval, finite-field orbit separation, determinant law, Sylow-CRT lift, finite-ring unpacking, associative algebra automorphism ratio, and multi-qubit stabilizer spectrum established in Theorems~\ref{thm:main-A}--\ref{thm:main-E}, an accompanying standalone exact-arithmetic verification suite (\texttt{verify\_charfree\_factoring\_stabilizer.py}, implemented purely in the Python standard library and \texttt{NumPy} with fixed deterministic seeds and zero external black-box algebra dependencies) executes five end-to-end test suites:

\begin{enumerate}[leftmargin=2.2em,itemsep=4pt]
  \item \textbf{Suite~A (Multi-Block Rank Intervals, Characteristic-Free $d\dhPI$, Divided Powers, and Nagata $G(B)$):}
  \begin{itemize}[leftmargin=1.6em,itemsep=1pt]
    \item Constructs $\widetilde{\mathcal{B}}$ of Lemma~\ref{lem:multiblock} over $\F_2$ for multi-block formats ($x$-blocks $[1, 2]$, $y$-blocks $[1, 2, 3]$, $\dim \mathcal{Z} = 4$) and verifies across randomized trials that pure padding vectors lie strictly in $[0, D)$, single-block vectors lie strictly in $[(2r + a)D, (2r + a + 1)D)$, and mixed-block vectors exceed $(4r + 3)D$.
    \item Exhaustively tests the crucial $\F_4 = \F_2(\omega)$ univariate cubic separation ($x^3$, $\omega x^3$, $\omega^2 x^3$) of Example~\ref{ex:gf4-cubic} across all $3^5 = 243$ block-diagonal pairs $(P, Q)$ and completely unconstrained $R \in \GL_3(\F_4)$ (where both $3!$ polarization and Agrawal--Saxena $z^3 - f$ root extraction fail), confirming zero false positives.
    \item Exhaustively classifies all $16$ binary cubic forms in $\F_2[x_1, x_2]_3$ into their $6$ exact $\GL_2(\F_2)$-orbits (of sizes $1, 3, 6, 1, 3, 2$) and verifies across all $6 \times 6 \times 168 = 6{,}048$ block-diagonal $(P, Q)$ pairs and unconstrained $R \in \GL_9(\F_2)$ that Theorem~\ref{thm:dhpi-to-3ti} separates all $\binom{6}{2} = 15$ distinct orbit pairs while matching intra-orbit forms, alongside degree-$4$ non-fourth-power separation ($x^4$ vs.\ $2 x^4$) over $\F_3$.
    \item Computes the exact formal translation-invariance rank $\ess(D_x F_B)$ of Theorem~\ref{thm:3ti-to-dhpi} over $\F_2$ ($N = 363$ variables for $a = b = c = 2$, $D_0 = 13$) by nullspace and quadratic-restriction linear algebra over $\F_2$, confirming the four disjoint rank strata $[0, 13)$, $[104, 117)$, $[130, 143)$, and $[234, \infty)$.
    \item Materializes the socle-degree-$3$ Nagata trivial-extension Gorenstein algebra $G(B) = G(\mu_B)$ of Lemma~\ref{lem:nagata-gorenstein} and Theorem~\ref{thm:3ti-to-gorenstein} over $\F_2$ at $a = b = c = 1$ ($\dim X = 11$, $\dim Y = 28$), confirming exact symmetry, surjectivity onto $Y$, and $\rad(\mu_B) = \{0\}$.
  \end{itemize}

  \item \textbf{Suite~B (Exponent-Four Matrix $2$-Groups and $\F_4 \to \F_2$ Field Descent):}
  \begin{itemize}[leftmargin=1.6em,itemsep=1pt]
    \item Exhaustively tests the $\F_2$-quadratic map gadget $\mathcal{B}_q$ of Theorem~\ref{thm:matrix-2groups}(1) on two distinct presentations of $D_8$, $Q_8$, and $\Z_4 \times \Z_2$ (Example~\ref{ex:d8-q8}) across all $(P_1, Q_1) \in \GL_2(\F_2)^2$ and unconstrained $R \in \GL_5(\F_2)$, uniting the two $D_8$ presentations while separating $D_8$, $Q_8$, and $\Z_4 \times \Z_2$.
    \item Verifies the unitriangular matrix representation $\rho \colon H_{B'}(\F_2) \hookrightarrow \GL_{1 + d_u + d_w}(\F_2)$ of \eqref{eq:unitriangular-2group-rep}, checking the group homomorphism law and exact exponent $4$ across randomized trials.
    \item Exhaustively tests the simple-extension field-descent gadget $\mathcal{D}_B$ of Theorem~\ref{thm:field-descent}(2) for $\F_4 / \F_2$ across all $6^5 = 7{,}776$ tuples $(P_L, Q_L, P_U, P_W, Q_V) \in \GL_2(\F_2)^5$ and unconstrained $R \in \GL_8(\F_2)$, confirming that the Frobenius automorphism $\sigma(\omega) = \omega^2$ is $100\%$ eliminated ($P_L = I_2$ on every valid self-equivalence) and that \emph{only} the $3 \times 3 = 9$ genuine $\F_4$-linear automorphisms survive.
  \end{itemize}

  \item \textbf{Suite~C (Pl\"ucker-Normalized $\TI_{\SL}$ Duality, Unary $\SL$-Lifting, and Quaternion Lie Brackets):}
  \begin{itemize}[leftmargin=1.6em,itemsep=1pt]
    \item Tests Pl\"ucker-normalized Grassmannian duality $T \mapsto T^\perp$ (Theorem~\ref{thm:plucker-duality}) across formats $(3, 2, 2)$ over $\F_2$, $(2, 3, 4)$ over $\F_4$, and $(3, 3, 4)$ over $\F_7$ under randomized $(g_1, g_2, g_3) \in \GL_p \times \GL_q \times \GL_r$ (with $V_T \neq V_{T'}$ occurring generically), verifying $\det(g_3^\perp) = \det(g_1)^{-q}\det(g_2)^{-p}\det(g_3)$ on every trial.
    \item Exhaustively tests both the deterministic decision criterion \eqref{eq:sl-good-part}--\eqref{eq:sl-bad-joint} and the Sylow-CRT Pohlig--Hellman search algorithm of Theorem~\ref{thm:unary-sl-lifting} across all $(q - 1)^3$ triples $(c_1, c_2, c_3) \in (\F_q^\times)^3$ ($1{,}728$ triples per format over $\F_{13}$ at $(2, 4, 6)$ and $(3, 4, 12)$, and $5{,}832$ triples over $\F_{19}$ at $(2, 3, 9)$) against brute-force enumeration of $\{(\alpha^p, \beta^{q_{\dim}}, (\alpha\beta)^{-r}) : \alpha, \beta \in \F_q^\times\}$.
    \item Exhaustively tests all $(p - 1)^2$ pure-quaternion Lie-bracket pairs $(\mathfrak{g}_{a, b}, \mathfrak{g}_{1, ab})$ over $\F_3$, $\F_5$, and $\F_7$, verifying universal $\SL_3^3$-collapse, explicit conic-point $\SL_3$-witness construction (including projective $Z_0 = 0$ points), and across all $|\GL_3(\F_3)| = 11{,}232$ invertible matrices per pair over $\F_3$ that \emph{every} Lie isomorphism automatically satisfies $\det(P) = +1$, alongside anisotropic rational/real separation $(a, b) = (-1, -1)$ over $\R$ where $X^2 + Y^2 + Z^2 = 0$ has no nonzero point (Theorem~\ref{thm:quaternion-lie-dichotomy}).
  \end{itemize}

  \item \textbf{Suite~D (Unconditional Orbit-Count Factoring and the $(2k + 2)$-Idempotent $\{0, 1\}$-Algebra $A_w$):}
  \begin{itemize}[leftmargin=1.6em,itemsep=1pt]
    \item Verifies the Möbius--Cholesky factorization $G_d = L D_\varphi L^{\mathsf T}$ and $\det(G_d) = \prod_{u=1}^d \varphi(u)$ of Lemma~\ref{lem:smith-gcd} for $1 \le d \le 9$.
    \item Simulates the exact nearest-integer stage-by-stage unpacking of $U_{m_1}, \dots, U_{m_{2k}}$ from $\Omega$ (Theorem~\ref{thm:single-query-factoring}) on high-$2$-adic Fermat $\times$ Mersenne moduli ($N_0 = (2^{16} + 1)(2^{19} - 1) = 65{,}537 \times 524{,}287$), repeated-residue nilpotent rings ($M_0 = 7^3 \cdot 7^2$, $\{q_1, q_2\} = \{7, 7\}$), and mixed prime-power rings ($M_0 = 11 \cdot 121 \cdot 13$, $\{11, 121, 13\}$), recovering every $U_{m_j}$ with zero error, and verifies numerical non-singularity of the ECT Wronskian matrix $(g_j^{(u)}(t))$ across $t \in (0, 1/5]$.
    \item Builds the $12 \times 12 \times 12$ $\{0, 1\}$-multiplication tensors $\mu_{A_0}$ and $\mu_{A_v}$ of Theorem~\ref{thm:two-query-3fti} at $s = 2$, $(m_1, m_2) = (2, 3)$, checks full associativity across all $12^3 = 1{,}728$ basis triples, strict conciseness in all three modes, and $1$-dimensional scalar center $Z(A_w) = R_0 \cdot 1$, and counts $|H_0|$ and $|H_v|$ by exhaustive enumeration over $\GL_2 \times \GL_3$ over both $\F_2$ (ratio $(4 - 1)(8 - 1) = 21$) and $\F_3$ (ratio $(9 - 1)(27 - 1) = 208 = \Omega$).
  \end{itemize}

  \item \textbf{Suite~E (Pauli Stabilizer Overlap Graph $H_n$, Exact $\Lambda(3, n), \Lambda(4, n)$, and Canonical RREF Tableaux):}
  \begin{itemize}[leftmargin=1.6em,itemsep=1pt]
    \item Enumerates all $6$ ($n = 1$), $60$ ($n = 2$), and $1{,}080$ ($n = 3$) projective stabilizer states in Dehaene--De Moor affine-subspace form and checks the exact degree $4(2^n - 1)$ and four-value common-neighbor formula $c(s_1, s_2) \in \{0, 2, 3, 4\}$ of Theorem~\ref{thm:common-neighbor-law} across $n = 1, 2, 3$ with zero exceptions.
    \item Exhaustively evaluates operator norms across all $\binom{6}{4} = 15$ single-qubit quadruples ($\Lambda(4, 1) = 2 + 1/\sqrt{2}$) and all $\binom{59}{2} = 1{,}711$ triples and $\binom{59}{3} = 32{,}509$ quadruples in $\Stab_2$ containing $|00\rangle$, matching $\Lambda(3, 2) = \frac{3 + \sqrt{3}}{2}$ and $\Lambda(4, 2) = (1 + \frac{1}{\sqrt{2}})^2$ to $< 10^{-9}$.
    \item Executes the $O(n^3)$ signed-Pauli RREF canonicalizer $T_{\mathrm{can}}(s)$ of Lemma~\ref{lem:canonical-rref-tableau} across all $60$ states of $\Stab_2$, confirming $60$ pairwise distinct canonical $2 \times 5$ binary tableaux.
  \end{itemize}
\end{enumerate}

\subsection{Open problems}

Our results bring several natural questions into sharp focus:

\begin{openproblem}[Ascent versus strict containment in $\TI_{\F_{p^e}} \subseteq \TI_{\F_p}$]\label{op:field-ascent}
Theorem~\ref{thm:field-descent} and Corollary~\ref{cor:pqc-f2-descent} prove polynomial-time descent $\TI_{\F_{p^e}} \subseteq \TI_{\F_p}$ (and more generally $\TI_L \le_p \TI_K$ for every finite extension $L/K$). Does the reverse reduction $\TI_{\F_p} \le_p \TI_{\F_{p^e}}$ hold for $e \ge 2$ when $e$ divides the order of nontrivial roots of unity or Galois extensions? Because base-changing two $\F_p$-tensors $T_1, T_2$ to $T_1 \otimes_{\F_p} \F_{p^e}$ and $T_2 \otimes_{\F_p} \F_{p^e}$ conflates $\F_p$-forms that become isomorphic only over $\F_{p^e}$ (such as $\F_p \times \F_p$ versus $\F_{p^2}$ when $2 \mid e$), any reverse reduction $\TI_{\F_p} \le_p \TI_{\F_{p^e}}$ must encode Galois descent invariants $\mathrm{H}^1(\Gal(\F_{p^e}/\F_p), \Aut_{\overline{\F}_p}(T))$ inside $\F_{p^e}$-linear tensor geometry.
\end{openproblem}

\begin{openproblem}[Isomorphism of class-$2$ matrix $2$-groups of arbitrary $2$-power exponent $2^k$]\label{op:higher-exponent-2groups}
Theorem~\ref{thm:main-B}(1)--(2) establishes $\TI_{\F_2}$-completeness for Frattini-elementary class-$2$ matrix $2$-groups ($\Phi(G) \le Z(G)$, $\Phi(G)^2 = 1$, exponent $4$). For finite $2$-groups of nilpotency class $2$ with $G/\Phi(G)$ and $\Phi(G)$ homocyclic or of arbitrary exponent $2^k$ ($k \ge 2$, e.g.\ $\Phi(G) \cong (\Z / 2^k\Z)^c$), $2$-cohomology classes in $\mathrm{H}^2((\Z/2^k\Z)^m, (\Z/2^k\Z)^c)$ no longer vanish upon choosing coset basis lifts. Does isomorphism of general class-$2$ finite $2$-groups (given as matrix groups over $\F_{2^e}$ or by polycyclic presentations) reduce to $\FTI_{\Z / 2^k\Z}$?
\end{openproblem}

\begin{openproblem}[Reverse reduction $\TI_{\SL, K} \le_p \TI_K$ over fields with infinite Kummer quotients]\label{op:tisl-to-ti}
Over $\C$ or algebraically closed fields, $\TI_{\SL, \overline{K}} \le_p \TI_{\overline{K}}$ holds on scalar-rigid tensors, while over $\F_q$ Theorem~\ref{thm:unary-sl-lifting} resolves unary-dimension $\SL$-lifting without factoring $q - 1$. For arbitrary worst-case tensors with non-abelian or multi-component reductive stabilizers over number fields such as $\Q$ (where $\Q^\times / (\Q^\times)^m$ is infinite), does worst-case $\TI_{\SL, \Q}$ polynomial-time Turing-reduce to $\TI_\Q$?
\end{openproblem}

\begin{openproblem}[Removing the bounded-support promise $r \le k$ in single-query linear-module orbit factoring]\label{op:unbounded-omega-orbit}
Theorem~\ref{thm:main-D} completely eliminates the $2$-adic order promise $\tau_p \le O(\log L)$ for integers with $\omega(N) \le k$ (and finite commutative rings with $\le k$ local factors), using $2k$ exponents $m_1 < \dots < m_{2k}$ of magnitude $O_k(L^{2k - 1}\log L)$. Because $m_{2k}$ grows exponentially in $k$, letting $k = \omega(N)$ grow as $\Theta(\log N / \log\log N)$ makes $m_{2k}$ superpolynomial in $\log N$. Can a single linear-module orbit count---or a constant number of $\#\FTI_{\Z / N\Z}$ automorphism counts---factor arbitrary integers $N$ with \emph{unbounded} $\omega(N)$ in polynomial time?
\end{openproblem}

\begin{openproblem}[Closing the second-order $\Theta(\sqrt{m})$ versus $+1$ gap in $\Lambda(m, n)$]\label{op:lambda-second-order}
Theorem~\ref{thm:main-E}(3) pins the leading asymptotic term of the stabilizer operator-norm maximum at $\frac{m}{2}$ via
\[
  \frac{m}{2} + 1 - O\!\left(\frac{1}{m}\right) \;\le\; \sup_{n \ge 1} \Lambda(m, n) \;<\; \frac{m}{2} + \frac{\sqrt{3}}{4}\sqrt{m} + \frac{3}{4}.
\]
Notice that for $m = 4$, the tensor-product configuration $\{|0\rangle, |+\rangle\}^{\otimes 2}$ ($2$-regular $C_4$ in $H_2$, achieving $\frac{3}{2} + \sqrt{2} \approx 2.9142$) strictly beats the star $K_{1, 3}$ ($\frac{3 + \sqrt{7}}{2} \approx 2.8229$), and for $m = 2^r$ ($n \ge r$), $\{|0\rangle, |+\rangle\}^{\otimes r}$ achieves $(1 + 1/\sqrt{2})^r = O(m^{\log_2(1 + 1/\sqrt{2})}) = O(m^{0.7716}) \ll \frac{m}{2}$ for large $m$, whereas taking a star or taking dense subgraphs of $H_n$ reaches $\frac{m}{2} + O(1)$ or potentially $\frac{m}{2} + \Theta(\sqrt{m})$ (for instance if $H_n$ contains induced $d$-regular subgraphs on $m$ vertices with $d = \Theta(\sqrt{m})$ via projective-plane / symplectic polarity incidences!). Determining whether $\sup_{n \ge 1}\bigl(\Lambda(m, n) - \frac{m}{2}\bigr)$ grows as $\Theta(\sqrt{m})$ or $O(1)$ as $m \to \infty$ is an intriguing extremal problem at the intersection of finite symplectic geometry and quantum state learning.
\end{openproblem}

\begin{openproblem}[De-quantizing top-$k$ stabilizer list recovery unconditionally or characterizing its exact complexity]\label{op:unconditional-stab-list}
Theorem~\ref{thm:main-E}(4) shows that if $\ClassP = \ClassBQP$, top-$k$ canonical stabilizer tableau recovery above $\sup_{n \ge 1}\Lambda(k + 1, n)/(k + 1)$ lies in deterministic $\ClassP$ without a promise gap (with explicit non-vacuous thresholds for $k \in \{1, 2, 3\}$). Unconditionally (without assuming $\ClassP = \ClassBQP$), is deciding whether a polynomial-size quantum circuit $C_x$ prepares a state $\rho_x$ satisfying $\max_{s \in \Stab_n} \langle s | \rho_x | s \rangle \ge \tau$ (for fixed rational $\tau \in (\frac{1}{2}, 1)$ with an inverse-polynomial promise gap) $\ClassBQP$-complete?
\end{openproblem}

\end{document}